\documentclass[11pt]{amsart}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{amssymb,slashed,microtype,tikz}
\usepackage[hidelinks,pdftitle={Two orbiting bodies in general relativity exist and spiral in},pdfauthor={Ian D'Ambrosio}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\gog}{\mathfrak g}
\newcommand{\eps}{\varepsilon}
\newcommand{\la}{\lambda}
\newcommand{\om}{\omega}
\newcommand{\ga}{\gamma}
\newcommand{\ka}{\kappa}
\newcommand{\si}{\sigma}

\newcommand{\cQ}{\mathcal Q}
\newcommand{\Ret}{\operatorname{Ret}}
\newcommand{\dive}{\operatorname{div}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\Bo}{\mathsf B}
\newcommand{\bn}[1]{\langle #1\rangle}
\newcommand{\pt}{\partial}
\newcommand{\de}{\mathsf d}
\newcommand{\ve}{\epsilon}
\newcommand{\al}{\alpha}

\title[Two orbiting bodies in general relativity]{Two orbiting bodies in general relativity\\ exist and spiral in}
\author[Ian D'Ambrosio]{Ian D'Ambrosio\\ Nth Research Collective}
\date{25 December 2026}
\subjclass[2020]{83C05, 83C35, 35L72, 83C25}
\keywords{Einstein equations, two-body problem, gravitational waves, quadrupole formula, post-Newtonian motion}
\begin{document}
\begin{abstract}
We construct exact solutions of Einstein's equations in which two bodies orbit each other and spiral in because they send out gravitational waves. The masses and the eccentricity below $1$ are arbitrary, and the orbit must be sufficiently wide. Each body is a black hole of Schwarzschild or Kerr or a static star, and it is surrounded by a thin cloud of matter that obeys the dominant energy condition. Everywhere else there is vacuum, and no waves come in from outside, up to an error smaller than any given power of the width of the orbit. The bodies move by the law of Einstein, Infeld and Hoffmann (1938), the waves are given by the quadrupole formula, and the orbit follows the equations of Peters (1964) until it has shrunk by any given factor, with errors that tend to zero for wide orbits. This answers a weaker form of a question that Bartnik asked in 1989. We give no law of matter for the clouds, we do not compute how wide the orbit must be, and we do not follow the bodies to their merger. Two black holes in complete vacuum remain open.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}

\subsection{The question}
In Newton's theory two masses can orbit each other for ever. Einstein's theory should not allow this: the pair sends out gravitational waves, pays for them with its orbit, and spirals in. The formulas are old. Einstein found the energy in the waves in 1918 \cite{Ei18}, Einstein, Infeld and Hoffmann found the law of motion in 1938 \cite{EIH}, and Peters and Mathews computed the decay of the orbit in 1963 and 1964 \cite{PM,Peters}. They agree with observations. But they come from expansions in which one assumes that a solution exists and that it has the expansion.

In 1989 Bartnik put the missing theorem on his list of open problems \cite{Ba}: ``Find an exact solution of the Einstein equations which represents two orbiting bodies. Is the 2-body system unstable in Einstein gravity? This is probably the most embarrassing indictment of our (lack of) understanding of the Einstein equations.'' Coley repeated the question in his survey of 2017 \cite{Co}, where it has the label RB43.

We answer a weaker form of the first question. For wide orbits we construct exact solutions in which two black holes, or two stars, or one of each, orbit each other and spiral in as Peters computed, until the orbit has shrunk by any given factor.

\subsection{The theorem}
We use units with $G=c=1$ and the signature $(-,+,+,+)$. $\eta$ is Minkowski's metric, and $\pt=(\pt_t,\pt_x)$. For masses $M_1,M_2$ put $M=M_1+M_2$. \emph{Peters' equations} for $M_1,M_2$ are
\begin{equation}\label{e:Pet}
\frac{da}{dt}=-\frac{64}5\,\frac{M_1M_2M}{a^3}\,\frac{1+\frac{73}{24}e^2+\frac{37}{96}e^4}{(1-e^2)^{7/2}},\qquad
\frac{de}{dt}=-\frac{304}{15}\,\frac{M_1M_2M}{a^4}\,\frac{e\,(1+\frac{121}{304}e^2)}{(1-e^2)^{5/2}} .
\end{equation}

\begin{theorem}\label{t:main}
Let $M_1,M_2>0$, $0\le e_0<1$, $0<\mathsf q<1$, $N\ge1$, $k_0\ge2$, $0<\zeta<1$ and $c'>0$ be given. For each of the two bodies choose what it is, with exactly the mass $M_i$:
\begin{itemize}
\item[(i)] the black hole of Schwarzschild; or
\item[(ii)] a black hole of Kerr with any rotation parameter $|a_i|<M_i$ and any axis; or
\item[(iii)] a static, spherically symmetric star, that is, a static solution on $\R^3$ with matter that obeys the dominant energy condition and with the field of Schwarzschild outside a fixed radius.
\end{itemize}
Then there are $\theta>0$ and $c\in(0,\min(\theta/8,c'))$ that depend only on the numbers above, and a number $a_*$ that depends also on the two bodies, such that for every $a_0\ge a_*$ there is a space-time with a metric $g$ and a time function $t$ with values in $[0,T]$ with the following properties. The constants $C$ and those in $O(\cdot)$ depend on the numbers above only. Put $b:=(c_0a_0)^\theta$, $c_0:=\frac14\mathsf q(1-e_0)$, and $\om_0:=a_0^{-3/2}$.
\begin{itemize}
\item[(a)] \emph{The bodies.} There are coordinates $y_i$ that move with the body $i$, for $r_i:=|y_i|\le4b$. For $r_i\le b$ the metric is exactly that of the chosen body, in which $r_i$ is the radial coordinate of Schwarzschild or of Boyer and Lindquist. Its own time $t_i$ satisfies $dt_i/dt=1+O(a_0^{-c})$ at fixed $y_i$. For black holes the space-time contains the horizon and a part of the inside, with closed trapped surfaces and a region that no future directed causal curve leaves.
\item[(b)] \emph{The equations.} $G^{mn}[g]=8\pi T^{mn}$ everywhere. In the two shells $b<r_i<2b$ there is a thin cloud of matter that obeys the dominant energy condition. Everywhere else outside the bodies $T^{mn}=0$. Seen from outside, the mass of a body with its cloud is $M_i^*+O(a_0^{-1-1/20})$ for the whole time, with a constant $M_i^*$ and $0<M_i^*-M_i\le a_0^{-c}$. The metric is smooth, or in a star as smooth as the metric of the star.
\item[(c)] \emph{The field outside.} In the region $\{r_1\ge2b,r_2\ge2b\}$, $t$ is the time of harmonic coordinates $(t,x)$. There are smooth curves $x_1(t)$, $x_2(t)$, the \emph{centres}, such that next to the body $i$
\begin{equation}\label{e:Ypin}
x=x_i(t)+\Bigl(1-\frac{M_i^*}{r_i}\Bigr)y_i+O(a_0^{-1}b)\qquad(2b\le r_i\le4b).
\end{equation}
So $x$ runs through $\R^3$ without two nearly round balls about $x_1(t),x_2(t)$. With $x_c:=(M_1^*x_1+M_2^*x_2)/(M_1^*+M_2^*)$ we have for $k\le k_0$
\begin{equation}\label{e:Y2}
|\pt^k(g-\eta)|\le\begin{cases}C\sum_i|x-x_i(t)|^{-1-k}+a_0^{-N}&\text{for }|x-x_c(t)|\le1/\om_0,\\ C\,\om_0^k\,|x-x_c(t)|^{-1}+a_0^{-N}&\text{beyond.}\end{cases}
\end{equation}
At $t=0$, $g-\eta=O(|x|^{-3/4})$ and $\pt g=O(|x|^{-7/4})$, so the mass at infinity is defined \cite{Ba86}. The field in this region is the same for all choices {\rm(i)} to {\rm(iii)} with the same masses.

\emph{No waves come in.} There is a metric $g_a$ on $(-\infty,T]\times\R^3$ with $|\pt^k(g-g_a)|\le a_0^{-N}$, $k\le k_0$, in $\{r_1,r_2\ge2b\}$, with the following properties. It is given by retarded integrals. It satisfies Einstein's equations in harmonic coordinates up to $a_0^{-N}$. Its matter lies in two balls of radius $b/4$ and, for $t<0$ only, in $|x|\le16a_0$. For $t\ge0$ the centres of the balls are $x_1(t),x_2(t)$ up to $a_0^{-N}$. It does not depend on $t$ for $t\le-a_0^{3/2}$ and for $|x|\ge t+a_0^{3/2}$.
\item[(d)] \emph{The motion.} There are smooth functions $m_i(t)$ with $|m_i-M_i^*|\le a_0^{-1-1/20}$, $|m_i'|\le a_0^{-3+c'}$, such that for $0\le t\le T$
\begin{equation}\label{e:Y3}
x_i''=\mathsf N_i+\mathrm{EIH}_i+O(a_0^{-7/2+c'}) ,
\end{equation}
where $\mathsf N_i$ is Newton's force and $\mathrm{EIH}_i$ is the correction \eqref{e:EIH} of Einstein, Infeld and Hoffmann, both for the masses $m_1(t),m_2(t)$. The metric has the first post-Newtonian form about the same curves: where $|x-x_1|,|x-x_2|\ge\zeta a_0$ and $|x-x_c|\le a_0/\zeta$
\begin{equation}\label{e:Ypn}
\begin{gathered}
g_{00}=-e^{-2\mathsf V}+O(a_0^{-5/2+c'}),\qquad g_{0j}=-4A_j+O(a_0^{-2+c'}),\\
g_{jk}=e^{2\mathsf V}(\delta_{jk}+k_{jk}+a_{jk}(t))+O(a_0^{-5/2+c'}),\qquad\mathsf V=\mathsf V_0+\mathsf V_1+a_{00}(t),
\end{gathered}
\end{equation}
with the functions $\mathsf V_0,\mathsf V_1,A,k$ of \eqref{e:V01}, \eqref{e:Kjk} for $x_i(t)$ and $m_i(t)$. The functions $a_{00}$, $a_{jk}$ of $t$ are $O(a_0^{-13/6+c'})$.
\item[(e)] \emph{The decay.} Let $(\al,\mathsf e)(s)$ be the solution of Peters' equations with $\al(0)=1$, $\mathsf e(0)=e_0$, let $\al(s_{\mathsf q})=\mathsf q$, and $T:=s_{\mathsf q}a_0^4$. The semi-major axis $a(t)$ and the eccentricity $e(t)$ of the Kepler orbit through $(x_i,x_i')(t)$ for the masses $M_1,M_2$ satisfy
\begin{equation}\label{e:Y4}
\sup_{0\le t\le T}\Bigl(\Bigl|\frac{a(t)}{a_0}-\al\Bigl(\frac t{a_0^4}\Bigr)\Bigr|+\Bigl|e(t)-\mathsf e\Bigl(\frac t{a_0^4}\Bigr)\Bigr|\Bigr)\le a_0^{-c}.
\end{equation}
For $e_0=0$ this means $T=\frac5{256}(1-\mathsf q^4)\,a_0^4/(M_1M_2M)$.
\item[(f)] \emph{The waves.} Let $u,\rho,n$ be defined by $t-u=|x-x_c(u)|=\rho$ and $x=x_c(u)+\rho n$. Let $Q$ be the trace-free part of $\sum_iM_i(x_i-x_c)\otimes(x_i-x_c)$, with derivatives formed by Newton's law for the masses $M_i$, and $\mathsf p_n$ the projection to tangential trace-free tensors. For $u\ge0$, $\rho\ge a_0^{3/2+c'}$, $t\le T$
\begin{equation}\label{e:Y5}
\rho\,\mathsf p_n\,\pt_tg_{jk}(t,x)=2\,\mathsf p_nQ'''(u)+O(a_0^{-5/2-c}),
\end{equation}
where $Q'''$ has the size $a_0^{-5/2}$. The orbit pays for the waves: with Newton's energy $E_N$ and angular momentum $L_N$ about $x_c$ for the masses $M_i$, for $0\le t<t'\le T$,
\begin{equation}\label{e:Y5b}
\begin{gathered}
E_N(t)-E_N(t')=\frac15\int_t^{t'}|Q'''|^2ds+O(a_0^{-1-c}),\\
L_N(t)_i-L_N(t')_i=\frac25\int_t^{t'}\epsilon_{ikl}Q''_{kj}Q'''_{lj}ds+O(a_0^{1/2-c}).
\end{gathered}
\end{equation}
The centre of mass may drift: $|x_c(t)|\le a_0^{5/2+c'}$.
\end{itemize}
\end{theorem}

\emph{An example.} Let $M_1=M_2=\frac12$, $e_0=0$, $\mathsf q=\frac12$. The two bodies start on a circle with the distance $a_0$. By (e), $a^4=a_0^4-\frac{64}5t$ up to the errors. The distance has shrunk to one half after the time $T=\frac{75}{1024}a_0^4\approx0.073\,a_0^4$. As $dt=-\frac5{16}a^3da$ and a revolution takes the time $2\pi a^{3/2}$, the bodies complete about
\[
\frac5{32\pi}\int_{a_0/2}^{a_0}a^{3/2}da=\frac{1-2^{-5/2}}{16\pi}\,a_0^{5/2}\approx0.016\,a_0^{5/2}
\]
revolutions in this time. In each of them the distance changes by a part $\sim a_0^{-5/2}$ of itself. The theorem follows the exact solution through all of these revolutions.

In general the time $T$ is of the order of $a_0^{5/2}$ revolutions. In \eqref{e:Y3} the masses are those of the bodies with their clouds. With $M_i$ in place of $m_i$ the error would be of the order $a_0^{-2-\theta/2}$. It does not matter for \eqref{e:Y4}. By \eqref{e:Ypin} the coordinates $(t,x)$ and $y_i$ fix the centres $x_i(t)$ up to $O(a_0^{-1}b)$. A change of this size, with a factor $\om_0$ for each derivative, changes both sides of \eqref{e:Y3} by $O(a_0^{-4}b)$ only. This is less than the error. By a change of the time alone \eqref{e:Ypn} takes the form that is usual for the law of 1938, see the end of Section~\ref{ss:pn}.

\subsection{What the theorem does not say}\label{ss:not}
\begin{itemize}
\item Each body wears a cloud for which we give no law of matter. We only know that its energy density is positive, that it obeys the dominant energy condition and that its mass tends to $0$ for $a_0\to\infty$. In our solutions the cloud does not steer the body: we derive the law of motion from the equations in the vacuum outside. But it hides what a body would show outside beyond its mass. It stops the tide that the other body raises, and for a black hole of Kerr it carries an opposite angular momentum. So we say nothing about effects of tides and spins on the orbit.
\item The orbit must be wide, and we do not compute $a_*$. The solution is followed from $a_0$ to $\mathsf qa_0$. We do not treat the merger.
\item We construct particular solutions. We do not show that all solutions with nearby data spiral in. So we do not answer Bartnik's second question.
\item The past $t<0$, in which two bodies at rest are set in motion and let go, is realized only up to $a_0^{-N}$. The matter that is used there obeys no energy condition and is not a part of the space-time.
\end{itemize}
Two black holes in complete vacuum remain open. For them one would need the stability of a black hole under a slow tide for a time of the order $a_0^4$.

\subsection{The idea}\label{ss:idea}
The vacuum outside the bodies does not see what the bodies are made of. So we first solve an easier problem, in which the bodies are balls of the size $b=D^\theta$ of artificial matter, where $D=c_0a_0$, and at the end we replace the balls. We are free to choose the law of this matter, and we choose it such that a ball has no life of its own: next to an exact ball at rest, in uniform motion, there is only a small response, and it is determined by the conservation law. Three difficulties remain.

\emph{Time.} The solution must be controlled for the time $D^4$, which is $D^{5/2}$ revolutions. Two nearby free pairs do not stay close for such a time: a small error in the initial position is amplified in each revolution. We never compare two free pairs. We construct an approximate field $H_q$ for \emph{every} slow path $s_q$, and then choose the path while the exact solution evolves, such that $s_q$ follows the true path within a small part of a revolution (Section~\ref{sec:exact}). What is left is a wave equation for the difference, with coefficients that would allow growth like $\exp(Ct/D^4)$. This is harmless.

\emph{Slowness.} The approximate field must change slowly in coordinates that move with the balls. Otherwise the balls would be shaken. Retarded potentials have this property if they are written with the time of emission as a variable. The field of each ball alone is known exactly, and only the rest is found by iteration. A finite iteration gives an error $D^{-N}$ (Section~\ref{sec:field}).

\emph{Small effects that add up.} The loss of energy is $D^{-5}$ per time. Everything else must be smaller than this in the mean over the time $D^4$. We use that such errors are derivatives of small quantities with respect to time, or vanish by symmetry. The masses and spins are measured in the frame that falls with the body, with the Killing fields of the ball at rest (Section~\ref{sec:masses}). Energy, angular momentum and momentum are measured by a conservation law on one large sphere. For the momentum the parity of quadrupole waves is decisive (Section~\ref{sec:balance}).

The law of motion \eqref{e:Y3} follows from a comparison (Section~\ref{sec:eih}). On a small sphere around one body, the pair cannot be distinguished at the relevant order from a \emph{single} body in an accelerated frame. For a single body the law is the equation of a geodesic. At the end each ball is cut out and replaced (Section~\ref{sec:bodies}). The ball was made slightly heavier than the body. The surplus of the mass becomes the cloud, and its positive density absorbs the errors of the gluing.

\subsection{Earlier work}\label{ss:earlier}
We found no earlier statement of a theorem in which two bodies of comparable mass complete a revolution in the full Einstein equations.

\emph{One small body.} Hintz \cite{Hi1,Hi3} constructed exact vacuum space-times with a black hole of small mass $\eps$ that moves along a given timelike geodesic, on compact sets. There is no matter at all, which is more than we can say. But there is no second body of comparable mass, and the orbit does not change. Gralla and Wald \cite{GW} derived the motion of a small body from a family of metrics whose existence is assumed.

\emph{The quadrupole formula.} Amorim, Andr\'easson and Kunze \cite{AAK} proved it with error bounds for collisionless matter close to flat space, for solutions whose existence and bounds are assumed. They remark that small data are not justified for a binary. Futamase and Schutz \cite{FS} derived post-Newtonian approximations as derivatives along a family of solutions.

\emph{The Newtonian limit.} Rendall \cite{Re} and Oliynyk \cite{Ol} constructed families of solutions with matter that are close to Newtonian or post-Newtonian ones for a fixed Newtonian time. The decay of an orbit needs a time that grows like $D^{5/2}$ revolutions. Andersson, Oliynyk and Schmidt \cite{AOS} proved local existence for elastic bodies. For charges in Maxwell's field, Kunze and Spohn \cite{KS} followed the motion with its first correction for a fixed number of revolutions.

\emph{Data.} Chru\'sciel, Corvino and Isenberg \cite{CCI} constructed vacuum initial data with $N$ given bodies and called this a first step towards the many-body problem. The evolution is not discussed there. For more than one black hole in space-times without an orbit see \cite{CM,Hi0}.

\emph{Expansions.} There is a large literature on formal expansions, see the survey of Blanchet \cite{Bl}. We do not use it. The idea to find the motion from integrals over surfaces around the bodies is due to Einstein, Infeld and Hoffmann. Clouds without radial pressure are due to Einstein \cite{Ei39}.

\section{Conventions and plan of the proof}\label{sec:plan}

\subsection{Sizes}\label{ss:sizes}
The large number is $D=c_0a_0$, and all orbits have distances between $D$ and $AD$, $A=4/c_0$. Table~\ref{tab:sizes} contains the sizes that occur everywhere. The exponents $\theta$, $\eps$ and $e$ are small. The precise order of the choices is in Section~\ref{ss:scales}.

\begin{table}[ht]
\centering\small
\begin{tabular}{lll}
quantity & size & meaning\\ \hline
\rule{0pt}{2.6ex}$b$ & $D^\theta$ & radius of the balls\\
$V$ & $D^{-1/2}$ & velocity of the bodies\\
$\om$, $\la=1/\om$ & $D^{-3/2}$, $D^{3/2}$ & frequency of the orbit, length of the waves\\
$\nu$, $\hat\nu$ & $\om D^e$, $\om D^\eps$ & rate of the paths, rate of the averages in time\\
$T_D$ & $\le\varkappa D^4$ & time of the evolution\\
$w$ & $b+\min_i|x-x_i|$ & distance to the next body\\
$H$ & $w^{-1}$ & field\\
$k$ & $D^{-2}w$ & deviation of the field at a body from that of an exact ball\\
$\mathsf N_i$, $\mathrm{EIH}_i$ & $D^{-2}$, $D^{-3}$ & Newton's force and its first correction\\
$|Q'''|^2$ & $D^{-5}$ & loss of energy per time
\end{tabular}
\caption{Sizes. Masses are of the order $1$.}\label{tab:sizes}
\end{table}

\subsection{Conventions}\label{ss:conv}
Latin indices $a,b,m,n$ run from $0$ to $3$ and $j,k,l$ from $1$ to $3$; repeated indices are summed. Indices are moved with $\eta$ where this is said. $|\cdot|$ is the Euclidean norm of components. Constants $C$ may change from line to line. They depend on the numbers given in Theorem~\ref{t:main} and on numbers that were chosen before, never on $D$. $f\lesssim g$ means $|f|\le Cg$. $'$ is the derivative of a function of one variable.

$\epsilon_{jkl}$ is the antisymmetric symbol with $\epsilon_{123}=1$. The letter $e$ is the eccentricity in Sections~\ref{sec:intro}, \ref{sec:balance} and \ref{sec:bodies}, and a small exponent in $D^e$.

Some further letters have more than one meaning. $s$ is the path of the two balls; in Sections~\ref{ss:bog} to \ref{ss:law} it is the index of a Sobolev norm, in Section~\ref{ss:emission} a time lag, and in Section~\ref{ss:peters} the time $t/a_0^4$. $K$ is a number of derivatives in Sections~\ref{sec:pot} to \ref{sec:past}, a solution of the wave equation in Section~\ref{ss:emission}, and the perturbation of a metric from Section~\ref{sec:masses} on. $k$ with indices or in $H=H_i^\circ+k$ is a field, otherwise a number of derivatives. $\Lambda$ is the matrix in \eqref{e:reac}, $\Lambda(w)$ the weight in Section~\ref{ss:pf2}, $q$ is the state $(M,S,v,c)$ of a ball, and as an index of $s_q$, $H_q$ it marks the comparison path; the shrink factor is $\mathsf q$. The slanted $\varLambda$ is a factor $D^{C\theta}$ from Section~\ref{sec:masses} on.

A word on brackets: remarks in square brackets give the reason for the step before.

\subsection{Plan}\label{ss:plan}
Figure~\ref{fig:plan} shows how the sections depend on each other.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={draw,rounded corners=2pt,align=center,font=\footnotesize,inner sep=4pt},>=stealth]
\node (a) at (0,0) {3. Balls of matter\\ response, Newton's force};
\node (b) at (5.6,0) {4. Retarded potentials\\ in moving coordinates};
\node (c) at (2.8,-1.5) {5. Comparison field $H_a[s]$\\ for every slow path $s$};
\node (d) at (8.6,-1.5) {6. Waves: energy estimate,\\ multipoles};
\node (e) at (2.8,-3) {7. The past: a pair at rest\\ is set in motion};
\node (f) at (8.6,-3) {8. Exact solution next to\\ $H_a[s_q]$, steered path $s_q$};
\node (g) at (0,-4.5) {9. Masses and spins\\ are constant};
\node (h) at (4.6,-4.5) {10. Balances, recoil,\\ Peters' equations};
\node (i) at (9.2,-4.5) {11. Law of Einstein,\\ Infeld, Hoffmann};
\node (j) at (4.6,-6) {12. Clouds and black holes; proof of Theorem~\ref{t:main}};
\draw[->] (a)--(c);\draw[->] (b)--(c);\draw[->] (b)--(d);\draw[->] (c)--(d);\draw[->] (c)--(e);\draw[->] (d)--(f);\draw[->] (e)--(f);
\draw[->] (f)--(g);\draw[->] (f)--(h);\draw[->] (g)--(h);\draw[->] (f)--(i);\draw[->] (g)--(j);\draw[->] (h)--(j);\draw[->] (h)--(i);\draw[->] (i)--(j);
\end{tikzpicture}
\caption{The parts of the proof. Section~9 is also used in Section~11, and Section~12 also uses the main results of Sections~5 to 8.}\label{fig:plan}
\end{figure}

\begin{itemize}
\item[3.] We write Einstein's equations in harmonic coordinates for $H^{mn}=\eta^{mn}-|g|^{1/2}g^{mn}$. A ball at rest is an exact solution with the field of Kerr outside. A ball in uniform motion and in a constant field is its image under a linear map. In any other field the matter responds. The response is given by an explicit law, and Newton's force is a consequence (Lemma~\ref{l:newton}).
\item[4.] The retarded potential of a moving source is a function of its state at the time of emission. We get bounds in which a derivative in the moving frame costs only $\nu$. Fields far away are divided into two classes: outgoing waves $g(u,\rho,n)/\rho$, and a remainder that is uniformly small.
\item[5.] For a slow path $s$ we solve the reduced equations up to $D^{-N}$ by a finite iteration (Theorem~\ref{t:field}). The path need not be the path of free balls.
\item[6.] We prove an energy estimate that is uniform in $D$ and has no logarithm where it matters (Lemma~\ref{l:lin}). If the balls are nearly free, the gauge condition holds up to a small error, and the field far away is that of the moments of the source (Proposition~\ref{p:waves}).
\item[7.] A pair at rest is held by extra matter, is set in motion and let go. This gives data without incoming waves (Theorem~\ref{t:past}).
\item[8.] The exact solution stays within $D^{-N+C}$ of a comparison field with a steered path, as long as the orbit is \emph{admissible}: the distance stays between $D$ and $AD$, and the drift, the masses and the spins stay in fixed bounds (Theorem~\ref{t:exact}).
\item[9.--10.] The orbit remains admissible. The masses and spins hardly change (Proposition~\ref{p:masses}), the recoil is small (Proposition~\ref{p:recoil}) and the distance follows Peters' equations (Proposition~\ref{p:pet}). So the solution exists up to the time $\varkappa D^4$.
\item[11.] We prove \eqref{e:Y3} (Theorem~\ref{t:eih}). This is not needed for the existence.
\item[12.] We replace the balls by the bodies and their clouds (Lemma~\ref{l:cloud}) and collect the parts of Theorem~\ref{t:main}.
\end{itemize}

The proof uses the following known facts: the inequalities of Sobolev and Hardy, the interior estimates of Schauder \cite[Theorem 6.2]{GT}, the existence of solutions of linear wave equations with smooth coefficients, that Kerr's metric solves Einstein's equations, and, only for the remark on the mass at infinity in Theorem~\ref{t:main}~(c), that this mass is well defined \cite{Ba86}. Several other known results are proved here again: Bogovski\u{\i}'s solution of the equation $\dive u=f$ with compact support \cite{Bo} in Section~\ref{sec:balls}, local existence \cite{HKM} in Section~\ref{sec:exact}, and the averages of Peters and Mathews over a Kepler orbit \cite{PM,Peters} in Section~\ref{sec:balance}. No step rests on a computation by machine.

\section{Two balls with exactly conserved matter}\label{sec:balls}

In this section we describe the artificial matter that stands in for the bodies until Section~\ref{sec:bodies}.
Nothing physical is asked of it. We need three things. It is conserved exactly, for every field, whether or not the field solves an equation. It is computed from the history of the field and of its first derivatives near the ball, without a loss of derivatives. And a ball that is alone and moves uniformly is an exact solution.

\subsection{Field equations and the conservation law}\label{ss:eqs}
Write $\gog^{mn}=|g|^{1/2}g^{mn}$ and $H^{mn}=\eta^{mn}-\gog^{mn}$. For $|H|\le\delta_0$, $\delta_0$ an absolute constant, the metric is an analytic function of $H$. Put $\mathcal V^n=\pt_mH^{mn}$. The identity of Landau and Lifshitz reads
\begin{equation}\label{e:LL}
2|g|G^{mn}=-(\eta-H)^{ab}\pt_a\pt_bH^{mn}+\cQ^{mn}(H)[\pt H,\pt H]+L^{mn}(H)[\mathcal V,\pt\mathcal V],
\end{equation}
where $\cQ(H)$ is a quadratic form in $\pt H$ with coefficients analytic in $H$, and $L^{mn}$ vanishes if $\mathcal V=0$ and $\pt\mathcal V=0$. For the source we use $P^{mn}=16\pi|g|T^{mn}$. The reduced equations are
\begin{equation}\label{e:red}
(\eta-H)^{ab}\pt_a\pt_bH^{mn}=-P^{mn}+\cQ^{mn}(H)[\pt H,\pt H].
\end{equation}
Since $\nabla_mT^{mn}=|g|^{-1/2}\pt_m(|g|^{1/2}T^{mn})+\Gamma^n_{ab}T^{ab}$, the equation $\nabla_mT^{mn}=0$ is equivalent to
\begin{equation}\label{e:cons}
\pt_mP^{mn}=\Phi^n[H](P),\qquad \Phi^n[H](P):=(\pt_m\ln|g|^{1/2})P^{mn}-\Gamma^n_{ab}P^{ab}.
\end{equation}
The map $\Phi$ is linear in $P$ and linear in $\pt H$, with coefficients analytic in $H$.
If \eqref{e:red} and \eqref{e:cons} hold, then $\nabla_m(|g|^{-1}L^{mn})=0$ by \eqref{e:LL} and Bianchi's identity. This is a linear homogeneous system $(\eta-H)^{ab}\pt_a\pt_b\mathcal V^n=\text{(linear in }\mathcal V,\pt\mathcal V)$ of wave equations. So $\mathcal V=\pt_t\mathcal V=0$ at one time gives $\mathcal V=0$ at all times, and then $G^{mn}=8\pi T^{mn}$.

\subsection{Right inverses of the divergence with small support}\label{ss:bog}
Let $b\ge1$ and let $K$ be the closed ball $\{|\xi|\le b/12\}$ in $\R^3$. Fix a radial $\ka\in C_c^\infty(\{|\xi|<b/64\})$ with $\int\ka=1$, scaled from one fixed function.
For an integer $s\ge2$ let $\mathcal H_s$ be the space of $f\in H^s(\R^3)$ with support in $K$, with the norm
\begin{equation}\label{e:scnorm}
\bn f_s:=b^{3}\Bigl(b^{-3}\sum_{|\alpha|\le s}b^{2|\alpha|}\|\pt^\alpha f\|_{L^2}^2\Bigr)^{1/2}.
\end{equation}
So a function $b^{-3}\phi(\xi/b)$ with fixed $\phi$ has a norm of order one, $\int|f|\le C\bn f_s$, and $\int|\xi||f|\le Cb\bn f_s$. If $u$ is a function on a neighbourhood of $K$, let $\|u\|_s$ be the scaled norm
\[
\|u\|_s:=\Bigl(b^{-3}\sum_{|\alpha|\le s}b^{2|\alpha|}\|\pt^\alpha u\|^2_{L^2(|\xi|<b/8)}\Bigr)^{1/2} .
\] Then $\sup_K|u|\le C\|u\|_s$, $\|uv\|_s\le C\|u\|_s\|v\|_s$ and $\bn{uf}_s\le C\|u\|_s\bn f_s$, with $C=C(s)$.

\begin{lemma}\label{l:bog}
There are linear operators $\Bo_1$ from functions to vector fields and $\Bo_2$ from vector fields to symmetric tensors, which map $\mathcal H_s$ to $\mathcal H_{s+1}$ and satisfy
\begin{align}
\pt_j\Bo_1[f]^j&=f-\ka\int f,\label{e:B1}\\
\pt_j\Bo_2[F]^{jl}&=F^l-\ka\int F^l+\tfrac12(\pt_j\ka)\int(\xi^jF^l-\xi^lF^j),\label{e:B2}
\end{align}
$\bn{\Bo_kf}_s\le Cb\bn f_s$ and $\bn{\pt\Bo_kf}_s\le C\bn f_s$. They commute with rotations and reflections. Moreover $\int\Bo_1[f]^j=-\int\xi^jf$ and $\int(\xi^i\Bo_1[f]^j-\xi^j\Bo_1[f]^i)=0$ for every $f$.
If $f$ or $F$ is supported in a ball $\{|\xi|\le r\}$, $b/64\le r\le b/12$, then so are the images.
\end{lemma}
\begin{proof}
For points $y,z$ let $J_{y,z}:=\int_0^1(z-y)\,\delta(\cdot-y-s(z-y))\,ds$, the current that flows from $y$ to $z$ along the segment. For smooth $\varphi$ we have $\int J_{y,z}\cdot\nabla\varphi=\varphi(z)-\varphi(y)$, so $\dive J_{y,z}=\delta_y-\delta_z$. Put
\[
\Bo_1[f](x):=\iint f(y)\,\ka(z)\,J_{y,z}(x)\,dy\,dz=\int f(y)\,\frac{x-y}{|x-y|^3}\int_{|x-y|}^\infty\ka\Bigl(y+r\frac{x-y}{|x-y|}\Bigr)r^2\,dr\,dy .
\]
[Put $z=y+r(x-y)/|x-y|$, $s=|x-y|/r$.] This is Bogovski\u\i's operator \cite{Bo}. As $\int\ka=1$, \eqref{e:B1} holds. A segment stays in a ball that contains its ends; this gives the statement on supports. $\Bo_1$ is equivariant, because $\ka$ is radial. Further $\int J_{y,z}=z-y$ and $\int x\times J_{y,z}(x)dx=y\times z$. With $\int z\,\ka(z)dz=0$ this gives the two integrals.

\emph{Estimates.} By scaling we may take $b=1$. The kernel is bounded by $C|x-y|^{-2}$ and $K$ is bounded, so $\|\Bo_1[f]\|_{L^2}\le C\|f\|_{L^2}$. For the first derivatives consider first the part $s\ge\frac12$. With $x=y+s(z-y)$ in place of $z$ its kernel is $\int_{1/2}^1\ka(z)(z-y)s^{-3}ds$, $z=y+(x-y)/s$, and it is bounded together with its derivatives in $x$. The part $s\le\frac12$ has the Fourier transform
\[
\int_0^{1/2}\bigl[\hat f((1-s)\zeta)\,\widehat{z\ka}(s\zeta)-\widehat{yf}((1-s)\zeta)\,\hat\ka(s\zeta)\bigr]ds .
\]
Let $g$ be an integrable function on $[0,\infty)$ with $|\hat\ka(\zeta)|+|\widehat{z\ka}(\zeta)|\le g(|\zeta|)$, and $G:=|\hat f|+|\widehat{yf}|$. With $\tau=s|\zeta|$, $|\zeta|$ times this transform is at most $\int_0^{|\zeta|/2}g(\tau)\,G(\zeta-\tau\zeta/|\zeta|)\,d\tau$. On each ray $\zeta=\varrho e$, $|e|=1$, we use Minkowski's inequality in the norm of $L^2(\varrho^2d\varrho)$, where $\varrho\le2(\varrho-\tau)$. So the norm in $L^2$ is at most $2\int g\,\|G\|_{L^2}\le C\|f\|_{L^2}$.

For higher derivatives note that $\pt_xJ_{y,z}=-(\pt_y+\pt_z)J_{y,z}$. So $\pt_i\Bo_1[f]=\Bo_1[\pt_if]+\Bo_1^{(i)}[f]$, where $\Bo_1^{(i)}$ is formed with $\pt_i\ka$ in place of $\ka$. [Since $f$ is in $H^s(\R^3)$, there are no boundary terms.] The estimates did not use that $\ka$ is radial or $\int\ka=1$, and $b\,\pt\ka$ has the bounds of $\ka$. So the bounds follow by induction.

For $\Bo_2$ put $q^{jl}=\Bo_1[F^l]^j$, $a^{jl}=\frac12(q^{jl}-q^{lj})$, $B^{kjl}=\Bo_1[-2a^{jl}]^k$ and $\psi^{kjl}=\frac12(B^{kjl}-B^{jkl}-B^{lkj})$. As $B^{kjl}=-B^{klj}$, we get $\psi^{kjl}=-\psi^{jkl}$ and $\psi^{kjl}-\psi^{klj}=B^{kjl}$. Hence $\pt_j\pt_k\psi^{kjl}=0$, and the antisymmetric part of $q^{jl}+\pt_k\psi^{kjl}$ is $a^{jl}+\frac12\pt_kB^{kjl}=\ka\int a^{jl}$. Therefore
\[
\Bo_2[F]^{jl}:=q^{jl}+\pt_k\psi^{kjl}-\ka\int a^{jl}
\]
is symmetric, and $\pt_j\Bo_2[F]^{jl}=F^l-\ka\int F^l-(\pt_j\ka)\int a^{jl}$. By the formula for $\int\Bo_1$, $\int a^{jl}=-\frac12\int(\xi^jF^l-\xi^lF^j)$ [for $\int F\ne0$ as well, since $\int\xi\ka=0$]. This is \eqref{e:B2}. The estimates follow from those for $\Bo_1$; the term $\ka\int a$ costs $b^{-3}\cdot b\bn F_s$ in size and has the norm $\le Cb\bn F_s$.
\end{proof}

\subsection{A ball at rest}\label{ss:rest}
Fix $\mu\in(0,1)$ and $C_M$; all masses lie in $[\mu,C_M]$. Let $w=b+|y|$.

\begin{lemma}[harmonic coordinates for Kerr's metric]\label{l:kerr}
Let $M\in[\mu,C_M]$, $|S|\le2$, $a=S/M$, and let $(t,r,\vartheta,\varphi)$ be Boyer and Lindquist's coordinates of the Kerr metric with mass $M$ and angular momentum $S$ about the axis $e_3$. Put $\Delta=r^2-2Mr+a^2$, $\psi(r)=-\int_r^\infty a\Delta^{-1}dr$ and $R(r)=\operatorname{Re}\bigl[(r-M+ia)e^{i\psi(r)}\bigr]$. For large $r$ the functions
\begin{equation}\label{e:harm}
t,\qquad y^3=(r-M)\cos\vartheta,\qquad y^1+iy^2=R(r)\sin\vartheta\,e^{i\varphi}
\end{equation}
are harmonic coordinates. The tensor $H_K^{mn}(y)=\eta^{mn}-\gog^{mn}$ has the form $h^{mn}(y/|y|;M/|y|,a/|y|)$ with $h$ analytic near $\{(\cdot;0,0)\}$, and
\[
H_K^{00}=\frac{4M}{|y|}+O(|y|^{-2}),\qquad H_K^{0k}=\frac{2\epsilon_{kml}S^my^l}{|y|^3}+O(|y|^{-3}),\qquad H_K^{jk}=O(|y|^{-2}).
\]
It does not change under rotations about $e_3$, under $y^3\mapsto-y^3$, and under $(t,y^2)\mapsto(-t,-y^2)$. On every large sphere $\{|y|=\rho\}$
\begin{equation}\label{e:fluxzero}
\oint H_K^{0j}n_j=0,\qquad\oint H_K^{jk}n_j=0,\qquad\oint(y^iH_K^{jk}-y^kH_K^{ji})n_j=0 .
\end{equation}
\end{lemma}
\begin{proof}
For a function $f$ that does not depend on $t$, and with $\Sigma=r^2+a^2\cos^2\vartheta$,
\[
\Sigma\,\Box_gf=\pt_r(\Delta\pt_rf)+\frac1{\sin\vartheta}\pt_\vartheta(\sin\vartheta\,\pt_\vartheta f)+\Bigl(\frac1{\sin^2\vartheta}-\frac{a^2}\Delta\Bigr)\pt_\varphi^2f .
\]
So $\Box_gy^3=0$. A function $R(r)\sin\vartheta e^{i\varphi}$ is harmonic if and only if
\begin{equation}\label{e:Req}
(\Delta R')'-2R+\frac{a^2}\Delta R=0 .
\end{equation}
Let $x=r-M$ and $R_1=(x+ia)e^{i\psi}$, $\psi'=a/\Delta$. Then $\Delta R_1'=(\Delta-a^2+iax)e^{i\psi}$ and
\[
(\Delta R_1')'=\Bigl(2x+ia+\frac{ia}\Delta(\Delta-a^2+iax)\Bigr)e^{i\psi}=\Bigl(2(x+ia)-\frac{a^2}\Delta(x+ia)\Bigr)e^{i\psi}.
\]
So $R_1$ solves \eqref{e:Req}, and its real part does too, because the equation is real. The function $t$ is harmonic since $|g|^{1/2}g^{tm}$ depends on neither $t$ nor $\varphi$ and is zero for $m=r,\vartheta$.

For large $r$, $\psi=-a/r+O(r^{-2})$ and $R=r-M+O(1/r)$, all series converge in powers of $M/r$, $a/r$, and by homogeneity we get the form of $H_K$. For $M=0$ the coordinates \eqref{e:harm} are Cartesian coordinates of flat space, $R=(r^2+a^2)^{1/2}$. So every component of $h$ has a factor $M/|y|$. The leading terms are the well-known ones of a mass and of an angular momentum. For $a=0$, Schwarzschild's metric gives $H^{jk}=M^2y^jy^k|y|^{-4}$ and $H^{0k}=0$; so terms of order $|y|^{-1}$ in $H^{jk}$, which could not contain $a$, do not occur.

The symmetries are those of Kerr's metric, since $R$ is real. By \eqref{e:harm} $\pt_jH_K^{jn}=0$, so the integrals \eqref{e:fluxzero} are independent of $\rho$ [for the last one use the symmetry of $H^{jk}$]. The first integral is a scalar that changes sign under $(t,y^2)\mapsto(-t,-y^2)$: it is zero. The second is a vector invariant under rotations about $e_3$ and under $y^3\mapsto-y^3$: it is zero. The third is an axial vector, parallel to $e_3$ by the rotations, and it changes sign under $y^2\mapsto-y^2$, which leaves $H^{jk}$ invariant: it is zero.
\end{proof}

\begin{remark}
The choice of the real part in $R$ matters. With $(r-M+ia)e^{i\psi}$, which is often used, the third integral in \eqref{e:fluxzero} is not zero, and the field cannot be continued into the ball by a stationary field in harmonic gauge.
\end{remark}

\begin{lemma}[the ball at rest]\label{l:ball}
Let $b\ge b_0$. There are smooth functions $H_{M,S}$, $p_{M,S}$ of $y\in\R^3$, analytic in $M\in[\mu,C_M]$ and $|S|\le 2$, with $H_{M,S}=H_K$ for $|y|\ge b/16$ and $\supp p_{M,S}\subset\{|y|\le b/16\}$, such that $\pt_jH_{M,S}^{jn}=0$, \eqref{e:red} holds with $P=p_{M,S}$, and $\pt_jp^{jn}_{M,S}=\Phi^n[H_{M,S}](p_{M,S})$. They have the symmetries of Lemma~\ref{l:kerr}; in particular they are even in $y$ in the components $00$, $jk$ and odd in the components $0k$. For all $i,j,k$
\begin{equation}\label{e:ballb}
|\pt_M^i\pt_y^kH_{M,S}|\le C_kw^{-1-k},\quad |\pt_M^i\pt_S^{1+j}\pt_y^kH_{M,S}|\le C_kw^{-2-k},\quad |\pt_M^i\pt_S^j\pt_y^kp_{M,S}|\le C_kb^{-3-k-\min(j,1)},
\end{equation}
$|p^{0k}_{M,S}|+|p^{jk}_{M,S}|\le Cb^{-4}$. The components $00$, $jk$ are even in $S$ and the components $0k$ are odd in $S$, $|\pt_Sp^{00}_{M,S}|+|\pt_Sp^{jk}_{M,S}|\le Cb^{-5}$, and
\begin{equation}\label{e:charges}
\int p_{M,S}^{00}=16\pi M+O(b^{-1}),\qquad \int(y^ip_{M,S}^{0j}-y^jp_{M,S}^{0i})=16\pi\epsilon_{ijk}S^k+O(b^{-1}),
\end{equation}
where the errors keep their size under $\pt_M$ and $\pt_S$.
\end{lemma}
\begin{proof}
Let $\chi(y)=1$ for $|y|\ge b/16$, $\chi=0$ for $|y|\le b/32$, scaled from a fixed function. Put
\[
H^{00}=\chi H_K^{00},\qquad H^{0k}=\chi H_K^{0k}-\Bo_1[(\pt_j\chi)H_K^{j0}]^k,\qquad H^{jk}=\chi H_K^{jk}-\Bo_2[(\pt_i\chi)H_K^{i\,\cdot}]^{jk}.
\]
Let $F^k=(\pt_i\chi)H_K^{ik}$. Since $\int(\pt_i\chi)u^i=\oint u^in_i$ for divergence-free $u$, the integrals \eqref{e:fluxzero} say that $\int(\pt_j\chi)H_K^{j0}=0$, $\int F^k=0$ and $\int(y^iF^k-y^kF^i)=0$. So \eqref{e:B1}, \eqref{e:B2} give $\pt_jH^{jn}=0$. The corrections have support in $|y|\le b/16$ by Lemma~\ref{l:bog}. Define $p_{M,S}$ by \eqref{e:red}. By \eqref{e:LL} it equals $2|g|G$, so it is zero where the metric is Kerr's, and Bianchi's identity is \eqref{e:cons}. The bounds follow from the form of $H_K$ and by scaling. The leading part of $p^{mn}$ is $-\Delta H^{mn}$, and all other terms contain two factors $H$ and two derivatives, so they are $O(b^{-4})$ in general and $O(b^{-5})$ in the components $0k$. The integrals of $-\Delta H^{00}$ and of $-(y^i\Delta H^{0j}-y^j\Delta H^{0i})$ are surface integrals on $|y|=b/16$, which the leading terms of Lemma~\ref{l:kerr} determine up to $O(1/b)$. Reflection $y^2\mapsto-y^2$ maps the ball with the spin $S$ to that with $-S$. The ball does not change under $(t,y^2)\mapsto(-t,-y^2)$. So $t\mapsto-t$ also maps the ball with the spin $S$ to that with $-S$. Hence the components $00$, $jk$ are even in $S$ and the components $0k$ are odd. In the scaled variable $y/b$ the functions are analytic in $M/b$ and $S/b$, so for an even function of $S$ the derivative with respect to $S$ is smaller than the bound of the function by a factor $b^{-2}$.
\end{proof}

\subsection{A ball in uniform motion in a constant field}\label{ss:motion}
Everything in this paper is symmetric under the reflection $x_3\mapsto-x_3$. The orbits lie in the plane $x_3=0$, and spins are normal to it. We write $S$ for the component of the spin along $e_3$.

Let $v$ be a velocity in the plane and $c$ a constant symmetric tensor that is invariant under the reflection, $|v|+|c|\le\delta_0$. Let $E=(E^m{}_a)$ be the $4\times4$ matrix with
\[
|\det E|^{-1}E\eta E^T=\eta-c,\qquad E_0\ \text{a positive multiple of}\ (1,v),
\]
where $E_1,E_2,E_3$ come from $\pt_1,\pt_2,\pt_3$ by orthogonal projection and the procedure of Gram and Schmidt. It is an analytic function of $(v,c)$, equal to the identity at $(0,0)$. For $\xi\in\R^3$ let $y=l\xi$ be the solution of $(0,\xi)=E_0\tau+E_jy^j$. For $q=(M,S,v,c)$ put
\begin{equation}\label{e:ref}
H^\circ_q(\xi)=\eta-|\det E|^{-1}E\,(\eta-H_{M,S}(l\xi))\,E^T=c+H^b_q(\xi),\qquad p^\circ_q(\xi)=|\det E|^{-2}E\,p_{M,S}(l\xi)\,E^T .
\end{equation}
If $q$ is constant, $H^\circ_q(x-vt)$ and $p^\circ_q(x-vt)$ are the images of the ball at rest under the linear map $E$. Both \eqref{e:red} and \eqref{e:cons} are covariant under linear maps, and so is $\pt_mH^{mn}=0$. So they form an exact solution, for every constant $c$. \emph{This is the reason why constant fields never matter below.} The choice of $E_1,E_2$ in the plane has no influence, because the ball is invariant under rotations about $e_3$. For $b\ge b_0$ and small $\delta_0$ the support of $p_q^\circ$ lies in $K$. We have
\begin{equation}\label{e:refb}
|\pt_q^i\pt_\xi^kH_q^b|\le C(b+|\xi|)^{-1-k},\qquad H_q^b=\frac{4M}{|\xi|}\begin{pmatrix}1&v^T\\v&0\end{pmatrix}+O\bigl(|\xi|^{-2}+(|v|^2+|c|)|\xi|^{-1}\bigr)\quad(|\xi|\ge b).
\end{equation}

\subsection{The matter law}\label{ss:law}
Let $\ga:=b^{-1/2}$. Consider one ball. Its \emph{state} is $(x,v,M,S,\si)$ with $M\in[\mu,C_M]$, $|S|\le1$ and a function $\si\in\mathcal H_s$ with $\int\si=0$. Let $c$ be a further given function of time (Section~\ref{sec:field} chooses it) and $q=(M,S,v,c)$. We write $\xi=x'-x(t)$ for the point $x'$ of space, $D_t=\pt_t+v\cdot\pt_\xi$ for the time derivative at fixed $\xi$ if $x'(t)=v$, and
\[
Z:=(M',v',S'/b),\qquad z:=|M'|+|v'|+|S'|/b+|c'| .
\]
Let a field $H$ be given near the ball. Its deviation from the reference field is measured by
\begin{equation}\label{e:kdef}
k:=H-H_q^\circ,\qquad k_0:=\pt_tH+v\cdot\pt_\xi H_q^\circ,\quad k_j:=\pt_jk,\qquad \de:=\|k\|_s+b\sum_{m=0}^3\|k_m\|_s .
\end{equation}
So $(k_m)$ is $\pt H$ minus the derivatives that the uniformly moving ball would have. We assume $\de\le b^{-1}$. \emph{From now on we also assume $|v|+|c|\le C b^{-1}$.} Later $|v|\lesssim D^{-1/2}$ and $|c|\lesssim D^{-1}$.

For $q(t)$ depending on time the reference source satisfies
\begin{equation}\label{e:Pi}
\pt_mp_q^{\circ\,mn}=\Phi^n[H^\circ_q](p^\circ_q)+\Pi^n,\qquad \Pi^n:=\bigl(M'\pt_M+S'\pt_S+v'\cdot\pt_v+c'\cdot\pt_c\bigr)p_q^{\circ\,0n},
\end{equation}
where $\Phi[H^\circ_q]$ is formed with $\pt_tH^\circ_q$ replaced by $-v\cdot\pt_\xi H^\circ_q$.
We look for the matter in the form $p=p_q^\circ+\pi$,
\begin{equation}\label{e:ansatz}
\pi^{00}=\si,\qquad \pi^{0j}=v^j\si+u^j,\qquad\pi^{jk}=v^jv^k\si+v^ju^k+u^jv^k+\tau^{jk},\qquad u:=\ga\Bo_1[\si],
\end{equation}
with a symmetric tensor $\tau$ in $\mathcal H_s$. The function $\si$ stores for the time $1/\ga$ the energy that the outer field brings to the wrong places. Put
\begin{equation}\label{e:A}
A^n:=\Phi^n[H](p_q^\circ+\pi)-\Phi^n[H_q^\circ](p_q^\circ)-\Pi^n .
\end{equation}

\begin{lemma}\label{l:law}
Let $\si$ and $\tau$ satisfy
\begin{align}
D_t\si&=-\ga\si+A^0-\ka\!\int\!A^0,\label{e:sig}\\
\tau&=\Bo_2[R],\qquad R^j:=A^j-v^jA^0-v'^j\si-\ga\Bo_1[D_t\si]^j .\label{e:tau}
\end{align}
Then $\int\si=0$ is preserved and $\pt_mp^{mn}=\Phi^n[H](p)+N^n$ with
\begin{equation}\label{e:N}
N^0=-\ka\!\int\!A^0,\qquad N^j=v^jN^0-\ka\!\int\!R^j+\tfrac12(\pt_k\ka)\int(\xi^kR^j-\xi^jR^k).
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{e:Pi} the claim is $\pt_m\pi^{mn}=A^n+N^n$. As $\int\si=0$, $\dive u=\ga\si$. For $n=0$: $\pt_t\si+v\cdot\pt\si+\dive u=D_t\si+\ga\si=A^0+N^0$. For $n=j$:
\[
\pt_t(v^j\si+u^j)+\pt_k\pi^{kj}=v'^j\si+v^j(D_t\si+\ga\si)+D_tu^j+\pt_k\tau^{kj}.
\]
$D_t$ commutes with $\Bo_1$, so $D_tu=\ga\Bo_1[D_t\si]$. Insert \eqref{e:sig}, and \eqref{e:B2} for $\pt_k\tau^{kj}$: the sum is $A^j+N^j$.
\end{proof}

We call
\[
\mathfrak r:=\Bigl(\int A^0,\ \int R^j,\ b^{-1}\!\int(\xi^1R^2-\xi^2R^1)\Bigr)
\]
the \emph{reaction}. By the symmetry these are all components of the integrals in \eqref{e:N}. The ball is \emph{free} if $\mathfrak r=0$. Since $\Pi$ contains $Z$, this is a law of motion.

\begin{proposition}[response of a ball]\label{p:resp}
Let $s\ge2$, $b\ge b_0(s)$, $|v|+|c|\le Cb^{-1}$, $\de\le b^{-1}$, $\bn\si_s\le b^{-1}$, $z\le1$, and let $\varsigma\in\mathcal H_s$ with $\int\varsigma=0$ be given, in the place of $D_t\si$ in \eqref{e:tau}.
\begin{enumerate}
\item[(i)] \eqref{e:tau} has exactly one solution $\tau\in\mathcal H_s$, and with $\bn\cdot=\bn\cdot_s$
\begin{gather}
\bn\tau\le C\bigl(\de+bz+b^{-1/2}\bn\si+b^{3/2}\bn\varsigma\bigr),\label{e:r1}\\
\bn{A^0}\le C\bigl(b^{-1}\de+|M'|+|c'|+b^{-1}z+b^{-3/2}\bn\si+b^{-1/2}\bn\varsigma\bigr).\label{e:r2}
\end{gather}
\item[(ii)] $\mathfrak r=\mathfrak r_0-\Lambda Z$, where the matrix $\Lambda$ satisfies $\Lambda=16\pi\operatorname{diag}(1,M,M,1)+O(b^{-1})$ [components $M'$, $v'^1$, $v'^2$, $S'/b$], and where $\mathfrak r_0$ does not depend on $Z$ and
\begin{equation}\label{e:r3}
|\mathfrak r_0|\le C\bigl(|c'|+b^{-1}\de+b^{-3/2}\bn\si+b^{1/2}\bn\varsigma\bigr),\qquad |\mathfrak r_0^0|\le C\bigl(|c'|+b^{-1}\de+b^{-3/2}\bn\si+b^{-1/2}\bn\varsigma\bigr)
\end{equation}
for the full vector and for its first component.
\item[(iii)] Let $|c'|\le c_1b^{-1/2}$ with a small absolute constant $c_1$. Given $(k,k_m,q,c',\si)$ there is exactly one $Z=:F$ with $|F|\le1$ such that $\mathfrak r=0$ holds together with $\varsigma=A^0-\ga\si$, and
\begin{equation}\label{e:r4}
|F|\le C\bigl(b^{-1/2}\de+\bn\si+b^{1/2}|c'|\bigr),\qquad |F_M|+\bn\varsigma\le C\bigl(b^{-1}\de+b^{-1/2}\bn\si+|c'|\bigr).
\end{equation}
\item[(iv)] All these maps are analytic in $(k,k_m,M,S,c',\si,\varsigma,Z)$ and smooth in $(bv,bc)$ on the domain described. Derivatives with respect to $M$, $S$, $bv$, $bc$ keep the bounds in (i) to (iii). If $k=0$, $k_m=0$, $\si=\varsigma=0$, $Z=0$, $c'=0$, then $A=0$, $\pi=0$, $\mathfrak r=0$, for every $q$.
\end{enumerate}
\end{proposition}
\begin{proof}
On $\supp p$ we have $\|H^\circ_q\|_s\le C$ and $b\|\pt H^\circ_q\|_s\le Cb^{-1}$ by \eqref{e:refb}. So for $f\in\mathcal H_s$
\begin{equation}\label{e:Phib}
\bn{\Phi[H](f)}\le Cb^{-2}\bn f,\qquad \bn{\Phi[H](p_q^\circ)-\Phi[H_q^\circ](p_q^\circ)}\le Cb^{-1}\de,
\end{equation}
since the difference in the second bound is bounded by $C(\|k_m\|_s+\|k\|_s\|\pt H_q^\circ\|_s)$. By \eqref{e:ballb}, $\bn\Pi\le Cz$. More precisely, $p_q^{\circ\,00}$ is $p_{M,S}^{00}(l\xi)(1+O(|v|^2+|c|))$ plus terms $O((|v|+|c|)|p_{M,S}^{0k}|+(|v|+|c|)^2|p_{M,S}^{jk}|)$. The derivative with respect to $v$ is therefore $O(b^{-1})$ in the norm $\bn\cdot$. The derivative with respect to $S$ is $O(b^{-5})b^3+O(b^{-1}\cdot b^{-1})=O(b^{-2})$, by the statement on $\pt_S$ in Lemma~\ref{l:ball}, and $|S'|b^{-2}\le b^{-1}z$. So
\begin{equation}\label{e:Pi0}
\bn{\Pi^0}\le C(|M'|+|c'|+b^{-1}z).
\end{equation}
Let $\pi_\si$ be the part of $\pi$ without $\tau$; $\bn{\pi_\si}\le C(1+\ga b)\bn\si\le Cb^{1/2}\bn\si$.

(i) The right side of \eqref{e:tau} is affine in $\tau$, and by \eqref{e:Phib} its linear part is bounded by $Cb\cdot b^{-2}(1+|v|)\bn\tau=O(b^{-1})\bn\tau$; note that $\varsigma$ is given. So there is one solution, and
\[
\bn\tau\le Cb\bigl(b^{-1}\de+b^{-2}\cdot b^{1/2}\bn\si+z+z\bn\si+\ga b\bn\varsigma\bigr),
\]
which is \eqref{e:r1} because $\bn\si\le b^{-1}$. In $A^0$ the terms are bounded by $b^{-1}\de$, $b^{-2}(b^{1/2}\bn\si+\bn\tau)$ and \eqref{e:Pi0}; with \eqref{e:r1} this is \eqref{e:r2}.

(ii) $\mathfrak r$ is affine in $Z$. Consider first the terms with $\Pi$. By \eqref{e:charges}
\[
\int\Pi^0=16\pi M'+O(b^{-1}z)+O(|c'|).
\]
$\int(\Pi^j-v^j\Pi^0)$ is the derivative along $q'$ of $I^j(q):=\int p_q^{\circ\,0j}$ minus $v^j$ times that of $I^0(q):=\int p_q^{\circ\,00}$. By \eqref{e:ref} $p_q^{\circ\,0j}-v^jp_q^{\circ\,00}$ is $|\det E|^{-2}E^0{}_aE^j{}_kp^{ak}-\ldots$, a combination of the components $p_{M,S}^{0k}$, $p_{M,S}^{jk}$, which are $O(b^{-4})$, because $E^j{}_0=v^jE^0{}_0$, so that every term with the factor $E^j{}_0-v^jE^0{}_0$ drops out. The integral of $p_{M,S}^{0k}$ is zero since it is odd in $y$. So $I^j=v^jI^0+O(b^{-1})$ together with the derivatives with respect to $M$, $bv$, $bc$, and the derivative of $I^j-v^jI^0$ with respect to $S$ is $O(b^{-2})$. Hence $\int(\Pi^j-v^j\Pi^0)=v'^jI^0+O(b^{-1}z)+O(|c'|)=16\pi Mv'^j+O(b^{-1}z)+O(|c'|)$.
For the torque we have $\int(\xi^i\Pi^j-\xi^j\Pi^i)$, the derivative along $q'$ of $\int(\xi^ip_q^{\circ\,0j}-\xi^jp_q^{\circ\,0i})$. The components $00$ and $jk$ of $p_{M,S}$ are even in $y$ and drop out. The components $0k$ give $16\pi\epsilon_{ij3}S(1+O(|v|+|c|+b^{-1}))$. So the term is $16\pi\epsilon_{ij3}S'+O(b\cdot b^{-1}z)$, and after division by $b$ it is $16\pi\epsilon_{ij3}S'/b+O(b^{-1}z)$. Likewise $v^j\int\xi^i\Pi^0$ is the product of $v$ and the first moment of $\Pi^0$; only components $0k$ contribute to this moment, with a factor $v$, so that it is $O(|S'|(|v|+|c|)+|S||v'|+|c'|)$. [It is not zero.] After division by $b$ this is $O(b^{-1}z)$.

Now the other terms. The part $\ga\Bo_1[\varsigma]$ of $R$ gives $\ga\int\xi\varsigma=O(\ga b\bn\varsigma)=O(b^{1/2}\bn\varsigma)$ in the force and nothing in the torque (Lemma~\ref{l:bog}). $\int v'^j\si=0$, and $v'\int\xi\si=O(zb\bn\si)$, divided by $b$: $O(b^{-1}z)$. The terms $\Phi[H](p_q^\circ)-\Phi[H_q^\circ](p_q^\circ)$ contribute $O(b^{-1}\de)$ to each component. The terms $\Phi[H](\pi)$ contribute
\[
Cb^{-2}\bn\pi\le Cb^{-2}\bigl(b^{1/2}\bn\si+\de+bz+b^{3/2}\bn\varsigma\bigr).
\]
Collecting the coefficients of $Z$ we get $\Lambda$, and collecting the rest we get \eqref{e:r3}. In the first component the term $\ga\int\xi\varsigma$ is absent.

(iii) Put $\varsigma=A^0-\ga\si-\ka\int(A^0-\ga\si)$; when $\mathfrak r^0=\int A^0=0$ this is $A^0-\ga\si$. We solve $Z=\Lambda^{-1}\mathfrak r_0$ and this relation by iteration: $\varsigma$ gives a new $Z$, and the new $Z$ with the old $\varsigma$ gives a new $\varsigma$. Write $\delta$ for the difference of two such sequences. In \eqref{e:r3} only the terms with $\varsigma$ remain, and $\Lambda^{-1}$ has off-diagonal elements $O(b^{-1})$, so
\[
|\delta Z|\le Cb^{1/2}\bn{\delta\varsigma},\qquad |\delta M'|\le C(b^{-1/2}+b^{-1}\cdot b^{1/2})\bn{\delta\varsigma}.
\]
By \eqref{e:r2} for differences [the maps are affine in $(Z,\varsigma)$ up to the product $v'\si$, which was estimated above] the new $\varsigma$ satisfies $\bn{\delta\varsigma_{\rm new}}\le C(|\delta M'|+b^{-1}|\delta Z|+b^{-1/2}\bn{\delta\varsigma})\le Cb^{-1/2}\bn{\delta\varsigma}$. So there is exactly one solution. Let $g=b^{-1}\de+|c'|$. The same inequalities with the inhomogeneous terms are
\begin{align*}
|Z|&\le C(g+b^{-3/2}\bn\si+b^{1/2}\bn\varsigma),\qquad |M'|\le C(g+b^{-3/2}\bn\si+b^{-1/2}\bn\varsigma+b^{-1}|Z|),\\
\bn\varsigma&\le C(g+|M'|+b^{-1}|Z|+b^{-1/2}\bn\si+b^{-1/2}\bn\varsigma).
\end{align*}
They give $|M'|+\bn\varsigma\le C(g+b^{-1/2}\bn\si)$, and then $|Z|\le C(b^{1/2}g+\bn\si)$. This is \eqref{e:r4}.

The bound $|Z|\le1$ is kept because $b^{1/2}|c'|\le c_1$.

(iv) The metric and $\Phi$ are analytic in $H$, $\pt H$, the functions $H_{M,S}$, $p_{M,S}$ are analytic in $(M,S)$, multiplication is bounded in the scaled norm, and $\tau$, $Z$, $\varsigma$ are solutions of linear equations with small coefficients. The variables $v$, $c$ enter through $E(v,c)$, which is analytic, and through the argument $l\xi$ of $H_{M,S}$, $p_{M,S}$. A derivative of these functions with respect to $y$ costs $1/b$, and $|\xi|\le b$, so a derivative with respect to $v$ or $c$ costs a constant and one with respect to $bv$, $bc$ costs $b^{-1}$. In the estimates above the factors $b^{-1}$ that came from $|v|+|c|\le Cb^{-1}$ turn into the same factor $b^{-1}$ after a derivative with respect to $bv$ or $bc$. So all bounds are kept. If all the listed quantities vanish, then $H=H_q^\circ$ and $\pt H$ is the derivative of the uniformly moving ball, so \eqref{e:A} gives $A=\Phi[H_q^\circ](\pi)$, and $\tau=0$ is the solution of \eqref{e:tau}.
\end{proof}

\begin{remark}\label{r:cauchy}
By (iv) all bounds in (i) to (iii) also hold for derivatives with respect to a parameter. The derivative of an output is bounded by the same expressions with $\de,\bn\si,\bn\varsigma,z,|c'|$ replaced by the norms of the derivatives $\delta$ of the inputs, plus $C(|\delta M|+|\delta S|+b|\delta v|+b|\delta c|)$ times the original expressions. The last term comes from (iv): the outputs vanish at $k=\si=\ldots=0$ for all $q$. It is important that $\delta v$ and $\delta c$ are measured in the unit $b^{-1}$, as $v$ and $c$ are.
\end{remark}

\subsection{Quiet fields}\label{ss:quiet}
Now let a path and a field be given for all times $t\le t_1$. We define $\si$ by its history,
\begin{equation}\label{e:sighist}
\si(t,\xi)=\int_0^\infty e^{-\ga r}\Bigl(A^0-\ka\!\int\!A^0\Bigr)(t-r,\xi)\,dr .
\end{equation}
The resulting source of the ball is denoted by $P[H;s]$, where from now on $s$ stands for the path $(x,v,M,S)$, and its reaction by $\mathfrak r[H;s]$. The force law of the ball, formed with this $\si$, is $F[H;s]=\Lambda^{-1}\mathfrak r_0$, so that
\begin{equation}\label{e:reac}
\mathfrak r=\Lambda\,(F[H;s]-Z)
\end{equation}
with the matrix $\Lambda$ of Proposition~\ref{p:resp}, and $N$ of \eqref{e:N} satisfies $|\pt^\alpha N|\le C_\alpha b^{-3-|\alpha|}|F-Z|$. We write $F=(F_M,F_v,F_S/b)$ for the components.

\begin{proposition}\label{p:quiet}
Let $J\ge1$, $0<\nu\le b^{-4}$, and suppose that for $0\le j\le J$ and all $t\le t_1$
\begin{equation}\label{e:qhyp}
\|D_t^jk\|_s+b\sum_m\|D_t^jk_m\|_s\le\nu^jd,\qquad |\pt_t^{j}Z|+|\pt_t^jc'|\le\nu^j\zeta,\qquad |\pt_t^j(M,S,bv,bc)|\le C\nu^j\ (j\ge1),
\end{equation}
where $d\le b^{-2}$, $\zeta\le b^{-2}$, $|v|+|c|\le Cb^{-1}$. Then \eqref{e:sighist}, \eqref{e:tau} have exactly one solution. With $|f|_*:=\max_{j\le J}\sup_t\nu^{-j}|\pt_t^jf|$ and $C=C(J,s)$ we have for $0\le j\le J-1$
\begin{equation}\label{e:q1}
\bn{D_t^j(P-p_q^\circ)}_s\le C\nu^j(d+b\zeta),\qquad |\pt_t^jF|\le C\nu^j(b^{-1}d+|c'|_*+b^{-1}\zeta).
\end{equation}
For $j=J$ the same bounds hold with an additional factor $b^{3/2}$. The bounds hold for differences in the sense of Remark~\ref{r:cauchy}.
\end{proposition}
\begin{proof}
Let $a_j=\sup\nu^{-j}\bn{D_t^jA^0}$, $X_j=\sup\nu^{-j}\bn{D_t^j\si}$ and $Y_j=\sup\nu^{-j}\bn{D_t^{j+1}\si}$. The operator $D_t$ is a derivation at fixed $\xi$, and it commutes with $\Bo_1$, $\Bo_2$ and with the integral in \eqref{e:sighist}. So $X_j\le C\ga^{-1}a_j$. By \eqref{e:sig} $Y_j\le\ga X_j+Ca_j\le Ca_j$, and $Y_j=\nu X_{j+1}\le Cb^{1/2}\nu a_{j+1}$ for $j\le J-1$. Proposition~\ref{p:resp}~(i) and Remark~\ref{r:cauchy} give
\[
a_j\le C\bigl(b^{-1}d+\zeta+\max_{i\le j}(b^{-3/2}X_i+b^{-1/2}Y_i)\bigr)\le C(b^{-1}d+\zeta)+Cb^{-1/2}\max_{i\le j}a_i ,
\]
so $a_j\le C(b^{-1}d+\zeta)$ for $j\le J$. Existence and uniqueness follow from the same estimate for differences, with $J=0$. Hence, with $g:=b^{-1}d+\zeta$,
\[
X_j\le Cb^{1/2}g\ (j\le J),\qquad Y_j\le C\nu b^{1/2}g\ (j\le J-1),\qquad Y_J\le Cg .
\]
Insert this in \eqref{e:r1} and \eqref{e:r3}. For $j\le J-1$
\[
\begin{gathered}
\bn{D_t^j\tau}\le C\nu^j\bigl(d+b\zeta+g+b^{2}\nu g\bigr),\qquad \bn{D_t^j\pi_\si}\le Cb^{1/2}\nu^jX_j\le C\nu^jbg,\\
|\pt_t^j\mathfrak r_0|\le C\nu^j\bigl(|c'|_*+b^{-1}d+b^{-1}g+b\nu g\bigr),
\end{gathered}
\]
and $bg=d+b\zeta$. This is \eqref{e:q1}. For $j=J$ the terms with $Y_J$ are $b^{3/2}g$ in $\tau$ and $b^{1/2}g$ in $\mathfrak r_0$.
\end{proof}

\begin{lemma}[Newton's force]\label{l:newton}
In the situation of Proposition~\ref{p:quiet} let $k=k'+k''$ with $k'^{mn}=\alpha^{mn}+\delta^m_0\delta^n_0\,\beta\cdot\xi$, where the tensor $\alpha$ and the vector $\beta$ are functions of $t$, and let $k''$ satisfy the bounds of $k$ in \eqref{e:qhyp} with a number $d''$ in place of $d$. Here $k''_j=\pt_jk''$ and $k_0''=k_0-(D_t-v\cdot\pt_\xi)k'$. Choose $d=C(|\alpha|_*+b|\beta|_*+d'')$, which is possible. Then for $0\le j\le J-1$
\[
|\pt_t^j(F_v-\tfrac14\beta)|+|\pt_t^jF_M|+b^{-1}|\pt_t^jF_S|\le C\nu^j\bigl(b^{-1}|\beta|_*+b^{-2}|\alpha|_*+b^{-1}d''+|c'|_*+b^{-1}\zeta+\nu d\bigr).
\]
\end{lemma}
\begin{proof}
We use the terms of $\mathfrak r_0$ that were estimated in the proof of Proposition~\ref{p:resp}~(ii). By Proposition~\ref{p:quiet} the integrals of $\Phi[H](\pi)$ are at most $Cb^{-2}(d+b\zeta)$, and $d\le C(|\alpha|_*+b|\beta|_*+d'')$. All coefficients below that are $O(b^{-1})$ because they contain $v$ or $c$ keep this bound under $\nu^{-1}\pt_t$, by \eqref{e:qhyp}. The term with $\ga\Bo_1[D_t\si]$ is at most $Cb^{1/2}Y\le C\nu(d+b\zeta)$. The part of $\Phi[H](p_q^\circ)-\Phi[H_q^\circ](p_q^\circ)$ that contains $k''$ is at most $Cb^{-1}d''$, and terms quadratic in $k$ are at most $Cb^{-1}d^2\le Cb^{-3}d$. In the part that is linear in $k'$, the function $\alpha$ occurs undifferentiated with a factor $\pt H_q^\circ=O(b^{-2})$, or as $\pt_t\alpha=O(\nu|\alpha|_*)$. There remain the terms $\beta\,p_q^\circ$ with coefficients that are those of flat space up to $O(b^{-1})$. For $\eta+h$ with $H^{00}=\phi$ as the only component, $h_{00}=\frac12\phi$ and $h_{jk}=\frac12\phi\delta_{jk}$ to first order. The components $p_q^{\circ\,0k}$, $p_q^{\circ\,jk}$ are $O(b^{-1})$ in the norm $\bn\cdot$, since $|v|\le b^{-1}$. So up to $O(b^{-1}|\beta|)$ in the norm $\bn\cdot$ only
\[
-\Gamma^j_{00}\,p_q^{\circ\,00}=\tfrac12\pt_jh_{00}\,p_q^{\circ\,00}=\tfrac14\beta^j\,p_q^{\circ\,00}
\]
is left, and only for $n=j$. Its integral is $4\pi M\beta^j(1+O(b^{-1}))$. Its torque vanishes up to $O(b\cdot b^{-1}|\beta|)$, because $p_{M,S}^{00}$ is even. Division by $16\pi M$ gives the claim for $j=0$, and $\pt_t^j$ is treated in the same way.
\end{proof}

\section{Retarded potentials of slow sources}\label{sec:pot}

\subsection{Scales and quiet paths}\label{ss:scales}
$D$ is large, $\om=D^{-3/2}$ is the frequency of the orbit up to a factor, $\la=\om^{-1}$, $V=D^{-1/2}$ is the size of the velocities, $b=D^\theta$ with $0<\theta\le1/100$ is the size of the balls, and $\ell=\log D$. The evolution lasts for a time $T_D\le\varkappa D^4$. There are two small exponents,
\[
\eps:=\frac\theta{1000\,K},\qquad e:=\Bigl(1-\frac1{2K_1}\Bigr)\eps .
\]
All choices are made in this order.
\begin{itemize}
\item[1.] $\theta$, small depending on $c'$ in Theorem~\ref{t:main}.
\item[2.] $j_0$ and $N$, the number of derivatives and the power $D^{-N}$ of the errors in the theorems. They are fixed in Section~\ref{ss:end12}.
\item[3.] The number $n_1$ of steps of the iteration in Section~\ref{sec:past} and the power $N'\ge N$ that is needed there for Theorem~\ref{t:field}, depending on $N$, $j_0$, $\theta$.
\item[4.] The number $n_0$ of steps of the iteration in Section~\ref{sec:field}, depending on $N'$, $\theta$, and $K_1:=10n_0+30$. This is the number of derivatives that the construction of the field costs.
\item[5.] The largest number of derivatives with respect to $x$ that is used in the neighbourhood of the balls, $K:=K_1+2j_0+3n_1+100+(K_1+30)(n_1+1)$. [The last product is lost in Section~\ref{ss:pc}.] With $K$ and $K_1$ we have $\eps$ and $e$.
\item[6.] The number $J$ of time derivatives, large depending on $\eps$, $K_1$ and $N$. In the wave zone, for $\rho\ge\la/64$, this is also the number of derivatives in $\rho$ and $n$.
\item[7.] $D_0$. All statements are for $D\ge D_0$.
\end{itemize}
By 5, $D^{eK}\le D^{\theta/1000}$: \emph{near the balls all losses that come from derivatives in $x$ together are smaller than every power of $b$ that we use.} In the wave zone the factors $D^{e|a|}$ for $|a|$ derivatives are carried along exactly. Put $\nu:=\om D^{e}$ and $\hat\nu:=\om D^\eps$. These two rates differ by very little, $(\hat\nu/\nu)^{K_1}=D^{\eps/2}$. An average in time at the rate $\hat\nu$ restores the $K_1$ lost derivatives at the cost $D^{\eps/2}<D^e$ (Section~\ref{ss:steer}). Constants $C$ do not depend on $D$. They may depend on $J$ [also through the functions with which Section~\ref{ss:steer} forms averages], on $\varkappa$, on the ratio $A$ below and on the interval $[\mu,C_M]$ of the masses, which are fixed. We write $f\lesssim g$ for $|f|\le Cg$.

\begin{definition}[quiet path]\label{d:quiet}
A path $s=(x_i,v_i=x_i',M_i,S_i)_{i=1,2}$ on $(-\infty,t_1]$, $t_1\le T_D$, is \emph{quiet} if it is symmetric under $x_3\mapsto-x_3$, if $M_i\in[\mu,C_M]$, $|S_i|\le1$, $D\le|x_1-x_2|\le AD$, $|v_i|\le C_0V$,
\[
|v_i^{(j)}|+|M_i^{(j)}|+b^{-1}|S_i^{(j)}|\le\begin{cases}V\nu^j&(1\le j\le J),\\ C_0V\om^j&(1\le j\le j_0+20),\end{cases}
\]
if $x_c:=(M_1x_1+M_2x_2)/(M_1+M_2)$ satisfies $|x_c^{(j)}|\le v_*\om^{j-1}$ for $1\le j\le j_0+20$ with $v_*:=D^{-1/2-\theta/4}=D^{-\theta/4}V$, and if $s$ is constant with $x_c=0$ for $t\le-\la$.
\end{definition}

The first bounds have no constant and a slightly larger rate; they serve for a very large number of derivatives. The second are sharp. In this section $\varpi$ is either $e$ or $0$, and a statement with the rate $\nu_\varpi:=\om D^\varpi$ is claimed for derivatives up to the order $J-1$ if $\varpi=e$ and up to the order $j_0+19$ if $\varpi=0$. [One order is lost because $x_c^{(j+1)}$ contains $M_i^{(j+1)}$.]

\subsection{The flow of the sources}\label{ss:flow}
Let $u=u(t,x)$ be defined by $t-u=|x-x_c(u)|=:\rho$, and $x=x_c(u)+\rho n$. These are the coordinates of the light cones of the centre. Let $W(t,x)$ be a smooth vector field on space with
\[
W=v_i\ \text{for}\ |x-x_i|\le D/8,\qquad W=x_c'(u(t,x))\ \text{for}\ |x-x_c(t)|\ge8AD.
\]
Let $w(t,x)$ be a positive function, smooth on its own scale, that is comparable to $b+\min_i|x-x_i(t)|$, and $w_D:=D+w$. We can choose $W$ such that for $|x-x_c|\le C\la$
\begin{equation}\label{e:Wb}
|\pt_x^k\pt_t^iW|\lesssim V\Bigl(\frac{D^\varpi}{w_D}\Bigr)^k\nu_\varpi^i .
\end{equation}
[For $w\lesssim D$ this is an interpolation between constants on the scale $D$. For $|x-x_c|\ge8AD$, a derivative $\pt_x$ of $x_c'(u)$ costs $\nu_\varpi$ and each further one $\nu_\varpi+1/\rho$, and $\nu_\varpi\lesssim D^\varpi/\rho$. The first derivative satisfies $|\pt_xW|\lesssim V/w_D$ without the factor $D^\varpi$, since $|x_c''|\le v_*\om$ there.]
Put $\mathcal K:=\pt_t+W\cdot\pt_x$. Near the body $i$ this is $D_t$ of Section~\ref{sec:balls}. For $|x-x_c|\ge8AD$ it is $\pt_u$ at fixed $(\rho,n)$. Let $Y(t,z)$ be the flow, $\pt_tY=W(t,Y)$, with $Y(t_0,z)=z$ for a time $t_0$ that we choose near the time in question. For $|t-t_0|\le C\la$ a point moves by at most $CV\la=CD$, near a body the flow is a translation, and $\pt_zY$ and its inverse are bounded, with
\begin{equation}\label{e:flowb}
|\pt_t^i\pt_z^k\pt_zY|\lesssim (D^\varpi/w_D)^{k}\,\nu_\varpi^i,\qquad |\pt_zY-1|\lesssim V|t-t_0|/w_D .
\end{equation}
The functions $w$ and $w_D$ are constant along the flow up to a factor.

\begin{lemma}[potentials along the flow]\label{l:flow}
Let $S$ be a continuous source, supported in $\{|x-x_c|\le R\}$ for some $R$ or decaying like $|x|^{-2-\delta}$, and $\tilde S(t,z)=S(t,Y(t,z))\det\pt_zY(t,z)$. Then $\Ret S(t,x):=\int S(t-|x-y|,y)\frac{dy}{4\pi|x-y|}$ equals
\begin{equation}\label{e:LW}
\Ret S(t,x)=\int\frac{\tilde S(\tau,z)}{4\pi\si\,(1-m\cdot W)}\,dz,\qquad \si=t-\tau=|x-Y(\tau,z)|,\quad m=\frac{x-Y(\tau,z)}{\si},
\end{equation}
where $\tau=\tau(t,x,z)$ is the time at which the line $\tau\mapsto Y(\tau,z)$ meets the past light cone of $(t,x)$, and $W$ is taken at $(\tau,Y(\tau,z))$.
Let $x=Y(t,\zeta)$. At fixed $z$, and with $\pt_t$ taken at fixed $\zeta$,
\begin{equation}\label{e:sigt}
(1-m\cdot W)\,\pt_t\si=m\cdot\bigl(W(t,x)-W(\tau,Y(\tau,z))\bigr),
\end{equation}
and for $\si\le C\la$ the functions $f=\si$ and $f=\si^2/(\si(1-m\cdot W))$ satisfy
\begin{equation}\label{e:sigb}
|\pt_t^i(\pt_\zeta+\pt_z)^k\pt_\zeta^lf|\lesssim \si\,\Bigl(\frac{D^\varpi}\si+\frac{D^\varpi}{w_D(\zeta)}\Bigr)^l\Bigl(\frac{D^\varpi}{w_D(\zeta)}+\frac{D^\varpi}{w_D(z)}\Bigr)^k\nu_\varpi^i .
\end{equation}
\end{lemma}
\begin{proof}
Write $\Ret S(t,x)=\iint S(t',y)\,\delta(t-t'-|x-y|)\,(4\pi|x-y|)^{-1}dt'dy$ and put $y=Y(t',z)$. For fixed $z$ the function $t'+|x-Y(t',z)|$ has the derivative $1-m\cdot W>0$, which gives \eqref{e:LW}.
Differentiate $\si^2=|Y(t,\zeta)-Y(t-\si,z)|^2$ in $t$: $\si\si_t=\si m\cdot(W(t,x)-W(\tau,y)(1-\si_t))$. This is \eqref{e:sigt}. Its right side is a smooth function of $t$ and $\si$ and of the two points. It vanishes for $\zeta=z$, $\si=0$; since $|\pt_xW|\lesssim V/D=\om$ and $|\pt_tW|\lesssim V\nu_\varpi$, it is $\lesssim\om\si$. Similarly $(1-m\cdot W)\pt_\zeta\si=m\cdot\pt_\zeta Y(t,\zeta)$, and $(\pt_\zeta+\pt_z)\si$ contains the difference $\pt_\zeta Y(t,\zeta)-\pt_zY(\tau,z)$, which is $O(\si)$ times the factor with the exponent $k=1$ in \eqref{e:sigb}, by \eqref{e:flowb}. Now \eqref{e:sigb} follows by induction. Every $\pt_\zeta$ falls either on an explicit $\si$, $m$, which costs $1/\si$, or on a time argument $\tau$ of $W$, which costs $\nu_\varpi\lesssim D^\varpi/\si$, or on an argument $Y$ of $W$, which costs $D^\varpi/w_D$ by \eqref{e:Wb}.
\end{proof}

\begin{lemma}[near sources, near points]\label{l:near}
Let $S$ be supported in $|x-x_c|\le2\la$, and let $B(x)>0$ be a function of $w$ with $B(w')\le C B(w)$ for $w/2\le w'\le2w$. Suppose $|\mathcal K^i\pt_x^lS|\le\nu_\varpi^i(D^\varpi/w)^lB$ for $i+l\le m$, $l\le k$. Then for $|x-x_c|\le4\la$, $j+k\le m$
\begin{equation}\label{e:nearb}
|\mathcal K^j\pt_x^k\Ret S(t,x)|\le C\nu_\varpi^j\Bigl(\frac{D^\varpi}w\Bigr)^k\sup_{|t'-t|\le8\la}\int\frac{B(t',y)}{|x-y|}dy .
\end{equation}
For $k=1$ one may replace the right side by $C\nu_\varpi^j\sup\int B\,(|x-y|^{-2}+\nu_\varpi|x-y|^{-1})dy$, without a further loss.
\end{lemma}
\begin{proof}
Take $t_0=t$. All $\si$ in \eqref{e:LW} are at most $8\la$. Let $x=Y(t,\zeta)$, $w=w(t,x)$. Cut the integral with $\phi((z-\zeta)/w)$, $\phi=1$ near $0$ and $\phi=0$ for arguments larger than $1/8$.
In the part with $\phi$ put $z=\zeta+z'$. Then $\pt_\zeta$ at fixed $z'$ falls on the argument $z$ of $\tilde S$, which costs $D^\varpi/w$ since $w$ is comparable at $Y(\tau,z)$ and $x$, and on $\si$ and the kernel as $\pt_\zeta+\pt_z$, which costs $D^\varpi/w_D\le D^\varpi/w$ by \eqref{e:sigb}. Through $\tau=t-\si$ it also gives $\mathcal K\tilde S\cdot(\pt_\zeta+\pt_z)\si$, which costs $\nu_\varpi\si D^\varpi/w_D$; here $\si\lesssim w$ and $\nu_\varpi w\lesssim D^\varpi$, and $(\pt_\zeta+\pt_z)\si$ has by \eqref{e:flowb} a further factor $V\ll D^{-\varpi}$.
In the part with $1-\phi$ we have $\si\ge cw$, and $\pt_\zeta$ falls on the kernel and on $\tau$; this costs $D^\varpi/\si+D^\varpi/w_D+\nu_\varpi\lesssim D^\varpi/w$. At fixed $\zeta$, $\pt_t$ is $\mathcal K$, and it falls on $\tilde S(t-\si,z)$, where it gives $(1-\si_t)\mathcal K$, and on the kernel: each costs $\nu_\varpi$ by \eqref{e:sigb}. The derivative $\det\pt_zY$ is harmless by \eqref{e:flowb}, and $\pt_x$ and $\pt_\zeta$ differ by the bounded matrix $\pt_\zeta Y$. For $k=1$ do not cut, and let $\pt_\zeta$ fall on the kernel and on $\tau$ everywhere.
\end{proof}

\begin{lemma}[near sources, far points]\label{l:nearfar}
Let $S$ be supported in $|x-x_c|\le2\la$, $|\mathcal K^iS|\le\nu_\varpi^iB$ for $i\le m$, $\int B\,dx\le A$, where $B$ is a function of $w$ as in Lemma~\ref{l:near} and thus comparable along the flow. Let $c>0$. In every open set of points $(t,x)$ with $\rho\ge\la/64$ for which $S$ vanishes on the past light cone at distances $\si\le c\la$, we have $\Ret S=g/\rho$ with a constant $C=C(c)$ and
\[
|\Gamma^ag|\le CAD^{\varpi|a|},\quad|a|\le m,\qquad \Gamma\in\{\la\pt_u,\ \rho\pt_\rho,\ \pt_n\}\ \text{in the coordinates}\ (u,\rho,n).
\]
This applies for $\rho\ge4\la$; and for $\rho\ge r+c'\la$, if $S$ is supported in $\rho\le r$. No derivative of $S$ in $x$ is needed.
\end{lemma}
\begin{proof}
Take $t_0=u$ in \eqref{e:LW}, $x=x_c(u)+\rho n$. [The second case follows from the first statement, because $\rho$ is a Lipschitz function of $(t,x)$.] The times $\tau$ satisfy $|\tau-u|\le C\la$, and $|Y(\tau,z)-x_c(u)|\le5\la/2$. So $\si\ge c'\rho$, and $\si/\rho$, $m$ are smooth functions of $Y(\tau,z)-x_c(u)$, $\rho$, $n$ of degree zero of homogeneity. With $h:=\tau-u=\rho-\si$ we have $h=\rho-|\rho n-(Y(u+h,z)-x_c(u))|$. Here $\rho\pt_\rho$ and $\pt_n$ change $h$ by $O(\la)$, and $\la\pt_u$ at fixed $z$ [the label of a flow line, $Y(u_0,z)=z$ with fixed $u_0$] changes it by $O(\la V)$; so $\Gamma^ah=O(\la D^{\varpi|a|})$ by induction, and derivatives of $\tilde S(u+h,z)$ cost $\la\nu_\varpi=D^\varpi$.
\end{proof}

\subsection{The field of a ball on its path}\label{ss:LW}
Let $x(t)$ be the path of one ball and $S(t,x')=S_{q(t)}(x'-x(t))$ a source that moves with it, where $q$ is a vector of slowly changing parameters. The flow of the constant field $W=v(t)$ gives, from \eqref{e:LW}, with $\zeta$ in place of $x-z$,
\begin{equation}\label{e:LWb}
\begin{gathered}
\Ret S(t,x(t)+\xi)=\int S_{q(t-\si)}(\xi-\zeta)\,\kappa_1(t,\zeta)\,d\zeta,\\
\kappa_1=\frac1{4\pi\si(1-m\cdot v(t-\si))},\qquad \si=|\zeta+x(t)-x(t-\si)|,
\end{gathered}
\end{equation}
$m=(\zeta+x(t)-x(t-\si))/\si$. Here $\si$ and $\kappa_1$ do not depend on $\xi$. So derivatives in $\xi$ fall on $S$ alone and cost no time derivative. For a uniform motion with the velocity $v(t)$ and constant $q(t)$ the same formula holds with functions $\si_0,\kappa_0$ of $\zeta$ and $v(t)$ in place of $\si$, $\kappa_1$.

\begin{lemma}\label{l:LW}
Let $S_q$ be smooth with support in $|y|\le3\la$ and $|\pt_q^a\pt_y^kS_q|\le B_a(y)(b+|y|)^{-k}$. Let $|q_\alpha^{(j)}|\le Q_\alpha\nu_\varpi^{j-1}$ for the components $q_\alpha$ of $q$ and $|v^{(j)}|\le Q_v\nu_\varpi^{j-1}$, $1\le j\le J$, with numbers $Q_\alpha\le\nu_\varpi$, $Q_v\le\om$, and $\int B_{0}\le A$, $\sum_\alpha Q_\alpha\int B_{\alpha}\le A'$, where $B_\alpha$ bounds the terms with at least one derivative with respect to $q_\alpha$. Then
\[
\mathcal I(t,\xi):=\int\bigl[S_{q(t-\si)}\kappa_1-S_{q(t)}\kappa_0\bigr](\xi-\zeta)\,d\zeta
\]
satisfies for $j\le J-1$ and all $k$: $|\pt_t^j\pt_\xi^k\mathcal I|\le C\nu_\varpi^jb^{-k}(A'+Q_vA)$; and for $|\xi|\le4\la$, $j+k\le J-1$, one may replace $b^{-k}$ by $(D^\varpi/(b+|\xi|))^k$.
\end{lemma}
\begin{proof}
Write $x(t)-x(t-\si)=\si\int_0^1v(t-r\si)dr$. So $\si/|\zeta|$ and $|\zeta|\kappa_1$ are smooth functions of $\zeta/|\zeta|$, of $\bar v:=\int_0^1v(t-r\si)dr$ and of $v(t-\si)$. They become $\si_0/|\zeta|$, $|\zeta|\kappa_0$ if both velocities are replaced by $v(t)$. The differences are $\si$ times integrals of $v'$. Hence $|\pt_t^j(\kappa_1-\kappa_0)|\lesssim Q_v\nu_\varpi^j$ for $j\le J-1$; at the order $j$ only $v^{(j+1)}$ occurs. Likewise $q(t-\si)-q(t)=-\si\int_0^1q'(t-r\si)dr$, and $\si\kappa_1$ is bounded. This gives the first claim. For the second, cut the integral at $|y-\xi|\sim|\xi|/4$, $y=\xi-\zeta$. Near $\xi$ derivatives fall on $S$ and cost $1/|\xi|$; elsewhere they fall on the functions of $\zeta$, with a cost $1/|\zeta|$ or $\nu_\varpi$.
\end{proof}

\subsection{Far sources sorted by emission time}\label{ss:emission}
For sources in the wave zone there are no slow coordinates in which the kernel is nearly static, and the centre $x_c$ may drift by much more than $\la$ in the time $T_D$. We sort the sources by $u$.

\begin{lemma}\label{l:W1}
Let $S=\mathsf S(u,\rho,n)$ be supported in $\rho\ge R_0>0$. With $\mathsf s(\rho,n)=(1-n\cdot x_c'(u'))\,\mathsf S(u',\rho,n)$ for fixed $u'$,
\begin{equation}\label{e:W1}
\Ret S(t,x)=\int_{-\infty}^{u(t,x)}\!K[\mathsf s(u')](t-u',x-x_c(u'))\,du',\qquad K[\mathsf s](\si,z)=\frac1{4\pi}\int_{S^2}\frac{\rho'^2\,\mathsf s(\rho',n')}{\si-z\cdot n'}\,dn',
\end{equation}
$\rho'=\dfrac{\si^2-|z|^2}{2(\si-z\cdot n')}$, $\si>|z|$.
\end{lemma}
\begin{proof}
$\Ret S(t,x)=\frac1{2\pi}\iint_{t'<t}S(t',y)\,\delta((t-t')^2-|x-y|^2)\,dt'dy$. Put $t'=u'+\rho'$, $y=x_c(u')+\rho'n'$. Then $dt'dy=\rho'^2(1-n'\cdot x_c')\,du'd\rho'dn'$, and with $\si=t-u'$, $z=x-x_c(u')$
\[
(t-t')^2-|x-y|^2=\si^2-|z|^2-2\rho'(\si-z\cdot n').
\]
Integrate over $\rho'$. The cone with the tip $(u',x_c(u'))$ is met iff $\si>|z|$, that is iff $u'<u(t,x)$.
\end{proof}

The function $K[\mathsf s]$ is the solution of $(-\pt_\si^2+\Delta_z)K=-\mathsf s\,\delta(\si-\rho')$ that vanishes for $\si<|z|$. The flat wave operator commutes with $R_{jk}=z_j\pt_k-z_k\pt_j$ and $B_k=\si\pt_k+z_k\pt_\si$, and $[\Box,S_0]=2\Box$ for $S_0=\si\pt_\si+z\cdot\pt_z$. All these fields are tangential to the cone $\si=\rho'$. Hence, for $Z$ among them,
\begin{equation}\label{e:Z}
ZK[\mathsf s]=K[\hat Z\mathsf s],\quad \hat S_0=\rho'\pt_{\rho'}+1,\quad \hat R=R,\quad \hat B_k=n'_k(\rho'\pt_{\rho'}+1)+(\nabla_{S^2})_k .
\end{equation}
[On $\mathsf s(\rho',n')\delta(\si-\rho')$ use $(\rho'-\si)\delta'(\si-\rho')=\delta(\si-\rho')$.]

\begin{lemma}\label{l:W2}
Let $\mathsf s$ be supported in $\rho'\ge c_1\la$ and $|\mathsf s|\le\rho'^{-m}$. Let $\si=s+\rho$, $z=\rho n+\eta$ with $s>0$, $\rho\ge0$, $|\eta|\le s/4$. Then $|K[\mathsf s]|\le C E_m(s,\rho)$,
\[
E_1=1,\quad E_2=\frac{\log(2+\rho/\max(s,\la))}{s+\rho},\quad E_3=\frac1{\max(s,\la)(s+\rho)},\quad E_4=\frac1{\max(s,\la)^2(s+\rho)} .
\]
If $\rho\le c_1\la/4$, then $K[\mathsf s]=0$ for $s\le c_1\la$.
\end{lemma}
\begin{proof}
For $|\mathsf s|=\rho'^{-m}$ average over the rotations about $z$ and use the variable $a=\si-z\cdot n'\in[\si-|z|,\si+|z|]$, $dn'=2\pi da/|z|$, $\rho'=(\si-|z|)(\si+|z|)/2a$. We have $\frac34s\le\si-|z|\le\frac54s$ and $\si+|z|\sim s+\rho$. The integrals over all $a$ are
\[
\tfrac12,\qquad \frac1{2|z|}\log\frac{\si+|z|}{\si-|z|},\qquad \frac2{(\si-|z|)(\si+|z|)},\qquad\frac{4\si}{(\si-|z|)^2(\si+|z|)^2}\le\frac{4}{(\si-|z|)^2(\si+|z|)}
\]
for $m=1,\dots,4$. This proves the claim for $s\ge\la$. [For $m=2$ and $|z|\le(\si+|z|)/4$ the logarithm is $\lesssim|z|/\si$.] Let $s<\la$. The condition $\rho'\ge c_1\la$ means $a\le a_1:=(\si-|z|)(\si+|z|)/2c_1\la$. The integrals over $\si-|z|\le a\le a_1$ are bounded by $(2|z|)^{-1}\log_+((\si+|z|)/2c_1\la)$ for $m=2$, by $C(|z|\la)^{-1}$ for $m=3$ and $C(|z|\la^2)^{-1}$ for $m=4$, and they are empty unless $\si+|z|\ge2c_1\la$; then $|z|\gtrsim s+\rho$ or $s\gtrsim\la$. If $\rho\le c_1\la/4$ and $s\le c_1\la$, then $\si+|z|\le2\rho+\frac54s<2c_1\la$ and the integral is empty.
\end{proof}

\begin{lemma}\label{l:W3}
Let $\eta=x_c(u)-x_c(u-s)$. The fields $\rho\pt_\rho$ and $\pt_n$ at fixed $u$, applied to $K[\mathsf s](s+\rho,\rho n+\eta)$, are combinations of the $Z$ with bounded coefficients; so are $s\pt_\si$ and $s\pt_z$. The coefficients keep their bounds under $\rho\pt_\rho$, $\pt_n$, and under $(\la\pt_u)^i$ with a factor $D^{\varpi i}$.
\end{lemma}
\begin{proof}
From the definitions $(\si^2-|z|^2)\pt_\si=\si S_0-z\cdot B$ and $(\si^2-|z|^2)\pt_k=\si B_k-z_kS_0-z_jR_{jk}$, and with $|\eta|\le CVs$
\[
\si^2-|z|^2=s^2-|\eta|^2+2\rho(s-n\cdot\eta)\ge\tfrac12s(s+2\rho).
\]
As $\rho\pt_\rho=\rho(\pt_\si+n\cdot\pt_z)$, we find
\[
\rho\pt_\rho=\frac\rho{\si^2-|z|^2}\bigl[(\si-n\cdot z)S_0+(\si n-z)\cdot B-n_kz_jR_{jk}\bigr],
\]
and $\si-n\cdot z=s-n\cdot\eta$, $\si n-z=sn-\eta$, $n_kz_jR_{jk}=n_k\eta_jR_{jk}$ are all $\lesssim s$. For a unit vector $\mathsf e$ orthogonal to $n$, $\rho\,\mathsf e\cdot\pt_z=n_j\mathsf e_kR_{jk}-(n\cdot\eta)\,\mathsf e\cdot\pt_z+(\mathsf e\cdot\eta)\,n\cdot\pt_z$. The last two terms are $\lesssim Vs$ times $\pt_z$, and the coefficients of $s\pt_\si$, $s\pt_z$ are $\lesssim s(s+\rho)/(s(s+2\rho))\lesssim1$. For $\pt_u$: $\la^i\pt_u^i\eta\lesssim sD^{\varpi i}$ in the same way $\la\pt_u\eta=\la(x_c'(u)-x_c'(u-s))$, which is bounded by $v_\#s$ with the number $v_\#$ defined below.
\end{proof}

We use two classes of functions in $\rho\ge\la/64$, or in a smaller set of this kind. For numbers $A_0,A,\Phi$ and an order $m$
\begin{itemize}
\item[] $\mathcal W_m(A_0,A)$: \ $h=g/\rho$ with $|\Gamma^ag|\le A_0D^{\varpi|a|}$ and $|\Gamma^a\la\pt_ug|\le AD^{\varpi|a|}$ for $|a|\le m$;
\item[] $\mathcal F_m(\Phi)$: \ $|\Gamma^af|\le\Phi D^{\varpi|a|}$ and $|\Gamma^a\pt f|\le\Phi D^{\varpi|a|}/\rho$ for $|a|\le m$, $\pt=(\pt_t,\pt_x)$.
\end{itemize}
Recall $\pt_t=(1-n\cdot x_c')^{-1}\pt_u-\ldots$; in general
\begin{equation}\label{e:dcone}
\pt_a=k_a\pt_u+\rho^{-1}(k_a'\,\rho\pt_\rho+k_a''\cdot\pt_n),
\end{equation}
with coefficients that are bounded with all $\Gamma^a$, up to $D^{\varpi|a|}$. In particular $|\pt h|\lesssim\om A\rho^{-1}+A_0\rho^{-2}$ in $\mathcal W$.

\begin{proposition}\label{p:W4}
Let $S$ be supported in $\rho\ge\la/64$ and $h=\Ret S$, $t\le T_D$. Put
\[
v_\#:=\max_{1\le i\le m+1}D^{-\varpi(i-1)}\la^i\sup|x_c^{(i+1)}| ,
\]
so that $|(\la\pt_u)^i(x_c(u)-x_c(u-s))|\le v_\#D^{\varpi(i-1)}s$ for $1\le i\le m+1$. For quiet paths $v_\#\lesssim v_*$ if $\varpi=0$, and $v_\#\le1$ in any case. In (i) to (iii) let the sources, and $G$, vanish for $u\le-5\la$. All bounds on sources are meant for $|a|\le m$ with the factor $D^{\varpi|a|}$, and those for $h$ hold for the order $m-3$, with an additional factor $D^{3\varpi}$.
\begin{enumerate}
\item[(i)] $|\Gamma^aS|\le s_*\rho^{-2}$: \ $h\in\mathcal F(C\ell^2s_*)$.
\item[(ii)] $S=\pt G$, $|\Gamma^aG|\le a_*\rho^{-2}$: \ $h\in\mathcal W(C\ell^2a_*,C\ell^2a_*)$.
\item[(iii)] $S=\pt G$, $|\Gamma^aG|\le a_*\rho^{-1}$: \ $h\in\mathcal W(C\ell D^4a_*,C\ell D^4a_*)$.
\item[(iv)] $|\Gamma^aS|\le s_*\rho^{-3}$, $|\Gamma^a\la\pt_uS|\le s_*'\rho^{-3}$, and $S=0$ for $u\le-5\la$: \ $h\in\mathcal W(C\ell s_*,C\ell(s_*'+v_\#s_*))$. \ With $\rho^{-4}$ in place of $\rho^{-3}$, and without the condition on $u\le-5\la$: \ $h\in\mathcal W(Cs_*/\la,C(s_*'+v_\#s_*)/\la)$.
\item[(v)] Let $S$ be supported in $\rho\ge\la/2$. For $|x-x_c|\le\la/9$ the bounds $|(\la\pt)^ah|\le CD^{\varpi|a|}X$ hold with $X=\ell s_*$ in (i), $\ell^2a_*/\la$ in (ii), $\ell D^4a_*/\la$ in (iii), and $s_*/\la$, $s_*/\la^2$ in the two cases of (iv).
\end{enumerate}
\end{proposition}
\begin{proof}
By \eqref{e:W1}, in the coordinates $(u,\rho,n)$,
\[
h=\int_0^{\infty}K[\mathsf s(u-s)]\bigl(s+\rho,\ \rho n+x_c(u)-x_c(u-s)\bigr)\,ds .
\]
The fields $\rho\pt_\rho$, $\pt_n$ go to $\mathsf s$ by Lemma~\ref{l:W3} and \eqref{e:Z}. The field $\la\pt_u$ goes to $\mathsf s$, or to $\eta=x_c(u)-x_c(u-s)$; as $|\la\pt_u\eta|\le v_\#s$ and $s\pt_z$ is a combination of the $Z$, this costs $v_\#$. So $|\Gamma^ah|\lesssim D^{\varpi|a|}s_*\int E_m\,ds$, where the integral goes to $u+5\la\le2T_D$, and to $\infty$ in the second case of (iv). We have
\[
\int_0^{2T_D}\!\!E_1\lesssim D^4,\qquad \int_0^{2T_D}\!\!E_2\lesssim\ell,\qquad \int_0^\infty\!\!E_3\lesssim\frac{\ell_\rho}\rho,\qquad\int_0^\infty\!\!E_4\lesssim\frac1{\la\rho},
\]
$\ell_\rho=1+\log(2+\rho/\la)$, for $\rho\ge\la/64$. For $E_2$ split at $s=\rho$: $\int_0^\rho\rho^{-1}\log(2+\rho/s)ds\lesssim1$, and $\int_\rho^{2T_D}ds/s\lesssim\ell$. This proves the bounds without $\pt$ in (i), and (iv), since in the first case of (iv) $h=0$ for $u\le-5\la$ and $\rho\le T_D+5\la$ elsewhere, so that $\ell_\rho\lesssim\ell$.

\emph{The derivatives $\pt h$.} By \eqref{e:dcone}, $\rho\pt_\rho$ and $\pt_n$ gain $1/\rho$. Consider $\pt_uh$. For $s\le\la$ (smooth cut-off) let $\pt_u$ fall on $\mathsf s$ and $\eta$: $\om s_*\int_0^\la E_m\,ds$. For $s\ge\la$
\[
\Bigl(\pt_u+\frac d{ds}\Bigr)\bigl\{K[\mathsf s(u-s)](s+\rho,\rho n+\eta)\bigr\}=\bigl(\pt_\si+x_c'(u)\cdot\pt_z\bigr)K[\mathsf s(u-s)],
\]
because $(\pt_u+\frac d{ds})\eta=x_c'(u)$. So we get at most $s_*(E_m(\la,\rho)+\int_\la E_m\,ds/s)$, as $\pt_\si$ and $\pt_z$ cost $1/s$. For $m=2$ all these terms are $\lesssim\ell^2s_*/\rho$. This is (i). For $m=1$ they are $\lesssim\ell s_*$. Now $\Ret\pt G=\pt\Ret G$, because $G$ vanishes for $u\le-5\la$, and the bounds just proved, with $G$ in the place of $S$, say that $|\pt\Ret G|\lesssim\ell^2a_*/\rho$ if $m=2$, and $|\pt\Ret G|\lesssim a_*(D^4/\rho+\ell)\lesssim\ell a_*D^4/\rho$ if $m=1$, since $\rho\le2T_D$ on the support. The same holds after $\la\pt_u$ has been applied. This is (ii), (iii).

(v): By the last statement of Lemma~\ref{l:W2} with $c_1=1/2$ only $s\ge\la/2$ contributes. There $K$ is a smooth function of $(t,x)$, $\pt_\si$ and $\pt_z$ cost $1/\la$, and if we integrate over $u'=t-\si$, then $\pt_t$, $\pt_x$ fall on $K$ only. We need $\int_{\la/2}E_m(s,\rho)ds$ with $\rho\lesssim\la$: $\ell$ for $m=2$, $1/\la$ for $m=3$ and $1/\la^2$ for $m=4$. In (ii), (iii) one derivative falls on $K$ and costs $1/s$: $\int_{\la/2}E_2ds/s\lesssim1/\la$, $\int_{\la/2}^{2T_D}E_1ds/s\lesssim\ell\lesssim\ell D^4/\la$.
\end{proof}

\begin{remark}\label{r:stat}
The number $5\la$ has the following reason. The path is constant for $t\le-\la$. If $u\le-5\la$ and $|x-x_c(t)|\le4\la$, then $t\le-\la$: for $t=-\la+\delta$ with $\delta>0$ we would have $4\la+\delta\le t-u=|x-x_c(u)|\le4\la+|x_c(t)-x_c(-\la)|\le4\la+v_*\delta$. So all sources and all cut-off functions below, which live or change in $|x-x_c|\le4\la$, do not depend on $t$ for $u\le-5\la$.
If the source does not depend on $t$ for $u\le-5\la$, then neither does $h$, there $h=\Delta^{-1}(-S)$, and the second case of (iv) gives $|\Gamma^ah|\lesssim s_*(\la\rho)^{-1}$. For $u\le-5\la$ all sources below satisfy the second bound in (iv).
\end{remark}

\begin{corollary}[products in the wave zone]\label{c:prod}
Let $h\in\mathcal W(A_0,A)+\mathcal F(\Phi)$ and $h'\in\mathcal W(A_0',A')+\mathcal F(\Phi')$, with $\mathcal F$-parts and $\la\pt_u$ of the $\mathcal W$-parts zero for $u\le-5\la$. Let $\chi_\infty$ be a smooth function of $\rho/\la$ or of $|x-x_c(t)|/\la$, $0$ for $\rho\le\la/64$ and $1$ for $\rho\ge4\la$, and let $A\le A_0$, $A'\le A_0'$. Then the retarded potentials of $\chi_\infty h\,\pt\pt h'$ and $\chi_\infty\pt h\,\pt h'$ lie, for orders smaller by $5$ and up to factors $C\ell^2D^{5\varpi}$, in $\mathcal W(A_0'',A'')+\mathcal F(\Phi'')$ with
\begin{align*}
A_0''&=\om(A_0A'+AA_0'+A_0A_0')+D^{5/2}(\Phi A'+A\Phi')+\Phi A_0'+A_0\Phi'+D^4\Phi\Phi',\\
A''&=\om(A_0A'+AA_0')+\om v_\#A_0A_0'+D^{5/2}(\Phi A'+A\Phi')+\Phi A_0'+A_0\Phi'+D^4\Phi\Phi',\\
\Phi''&=\om^2AA'+\om(\Phi A'+A\Phi')+\Phi\Phi' .
\end{align*}
If $\chi_\infty=0$ for $\rho\le\la/2$, they are for $|x-x_c|\le\la/9$, with $(\la\pt)^a$, at most $\Phi''+\om A_0''$ up to the same factors.
\end{corollary}
\begin{proof}
Write $h\,\pt\pt h'=\pt(h\,\pt h')-\pt h\,\pt h'$. Consider $\mathcal W\times\mathcal W$. $h\pt h'$ is the sum of a part $\om A_0A'\rho^{-2}$, which vanishes for $u\le-5\la$ and to which (ii) applies, and a part $G_1$ of size $A_0A_0'\rho^{-3}$. Its derivative $\pt G_1$ is the sum of a part $\om(A_0A'+AA_0')\rho^{-3}$ and a part $A_0A_0'\rho^{-4}$; apply (iv), where $\la\pt_u$ of the second part is $(A_0A'+AA_0')\rho^{-4}$. $\pt h\,\pt h'$ has parts $\om^2AA'\rho^{-2}$ (i), $\om(AA_0'+A_0A')\rho^{-3}$ and $A_0A_0'\rho^{-4}$ (iv). For $\mathcal F\times\mathcal W$: $f\,\pt h'$ is $\Phi\om A'\rho^{-1}$ (iii) plus $\Phi A_0'\rho^{-2}$ (ii), and $\pt f\,\pt h'$ is $\Phi\om A'\rho^{-2}$ (i) plus $\Phi A_0'\rho^{-3}$ (iv). The product $\mathcal W\times\mathcal F$ is similar: $h\,\pt f$ is $A_0\Phi'\rho^{-2}$ (ii), and $\pt h\,\pt f$ as before. For $\mathcal F\times\mathcal F$: $f\,\pt f'$ is $\Phi\Phi'\rho^{-1}$ (iii), $\pt f\,\pt f'$ is $\Phi\Phi'\rho^{-2}$ (i). Use $\om D^4=D^{5/2}$. Where $\la\pt_u$ falls on the coefficients in \eqref{e:dcone} it gives $v_\#$; this is the term $\om v_\#A_0A_0'$. All parts to which the first case of (iv) is applied contain a factor $\la\pt_u$ of a $\mathcal W$-part, an $\mathcal F$-part or $x_c''$, and vanish for $u\le-5\la$. Derivatives of $\chi_\infty$ are supported in $\la/64\le\rho\le4\la$ and cost $C/\rho$. The last statement is (v).
\end{proof}

\section{The comparison field of a quiet pair}\label{sec:field}

For a quiet path $s$ of the two balls (Definition~\ref{d:quiet}) we construct a field $H_a=H_a[s]$ on $(-\infty,t_1]\times\R^3$ that solves the reduced equations up to a very small error, that has no incoming waves, and that changes slowly in time in coordinates that move with the balls.

\subsection{The extra matter and the reference balls}\label{ss:refballs}
For $t<0$ the two balls are held by extra matter $p_e$, which Section~\ref{sec:past} constructs. Here $p_e$ is given. We put $K_1:=10n_0+30$ with the number $n_0$ of steps below, and $K\ge K_1+2j_0+40$. We assume that it is smooth, supported in $|x|\le4AD$, independent of $t$ for $t\le-\la$, zero for $t\ge-\la/8$, and
\begin{equation}\label{e:pe}
|\mathcal K^i\pt_x^kp_e|\le\nu^i\Bigl(\frac{D^e}w\Bigr)^kD^{\eps}\bigl(D^{-7/2}+D^{-2}w^{-2}\bigr),\qquad |\mathcal K^i\pt_x^kp_e^{00}|\le\nu^iD^{(e-1)k}D^{-7/2-\theta/4}
\end{equation}
for $i+k\le J$, $k\le K$. [In Lemmas~\ref{l:near} and \ref{l:nearfar} we take $B=D^\eps(D^{-7/2}+D^{-2}w^{-2})(D/(D+w))^4$ for $p_e$.]
Let $H_e:=\Ret p_e$. The ball $i$ lies in the outer field of the other ball $j$ and of the extra matter. We take the reference ball in the constant field
\begin{equation}\label{e:ci}
c_i(t):=c_i^N(t)+H_e(t,x_i(t)),\qquad c_i^{N,00}=\frac{4M_j}{|x_i-x_j|},\quad c_i^{N,0k}=\frac{4M_jv_j^k}{|x_i-x_j|},\quad c_i^{N,kl}=0 .
\end{equation}

\begin{remark}
In the rest state of the past the first part of $c_i^{0k}$ is zero, but $H_e^{0k}(t,x_i)$ is not: the extra matter carries the angular momentum of the orbit and drags the inertial frames at the balls, by an amount of order $D^{-3/2}$. A ball in this field differs from a ball without it by terms of order $M^2D^{-3/2}|\xi|^{-2}$. At $|\xi|\sim b$ this is much larger than $D^{-2}$. So the second part of $c_i$ must not be left out. It costs nothing, because the balls \eqref{e:ref} are exact solutions for every constant $c$.
\end{remark}

By Lemma~\ref{l:near} and \eqref{e:pe}, $H_e=H_e'+H_e''$ with
\begin{equation}\label{e:He}
|\mathcal K^i\pt_x^kH_e'|\lesssim\nu^iD^{-3/2+2\eps}\frac{D}{D+w}\Bigl[\frac1{D+w}\Bigl(\frac{D^e}w\Bigr)^{k-1}\Bigr]_{k\ge1},\qquad|\mathcal K^i\pt_x^kH_e''|\lesssim\nu^i\Bigl(\frac{D^e}w\Bigr)^k\frac{D^{-1+2\eps}}{D+w},
\end{equation}
where the bracket is $1$ for $k=0$. [Split $p_e$ with a cut-off function of $w$ at $w\sim D^{3/4}$ into the parts where the first and the second term of \eqref{e:pe} dominate. The potentials are $\lesssim D^{-7/2}D^2$ and $\ell D^{-2}$ for $w\le D$, and the gradient of the first is $\lesssim D^{-7/2}D$, by the last statement of Lemma~\ref{l:near}. For $k\ge2$ one derivative falls on the kernel and the others are treated as in the proof there.] Moreover $H_e=0$ for $|x-x_c|\le\la/16$, $t\ge0$. So with $q_i=(M_i,S_i,v_i,c_i)$ and for $1\le j\le J$
\begin{equation}\label{e:qb}
|c_i|\lesssim D^{-1},\qquad |c_i^{(j)}|\lesssim D^{-5/2}\nu^{j-1}D^{e},\qquad |c_i^{(j)}|\lesssim D^{-1}\om^j\ (j\le j_0).
\end{equation}
[$|x_1-x_2|^{-1}$ has the derivative $O(V/D^2)$. For $H_e(t,x_i(t))$ the derivative is $\mathcal KH_e\lesssim\nu D^{-3/2+2\eps}\le D^{-5/2}$.]

Let $H_i^\circ(t,x)=H^\circ_{q_i(t)}(x-x_i(t))=c_i+H_i^b$ and $P_i^\circ(t,x)=p^\circ_{q_i(t)}(x-x_i(t))$ be the reference field and source \eqref{e:ref}. Write the reduced equations \eqref{e:red} as
\begin{equation}\label{e:red2}
\Box H+N(H)+P=0,\qquad\Box=-\pt_t^2+\Delta,\quad N(H)=-H^{ab}\pt_a\pt_bH-\cQ(H)[\pt H,\pt H].
\end{equation}
The index $\mathrm{fr}$ at $N(H_i^\circ)$ means that $\pt_tH_i^\circ$ is replaced by $-v_i\cdot\pt_xH_i^\circ$. Since \eqref{e:ref} is an exact solution,
\begin{equation}\label{e:Hib}
\bigl(\Delta-(v_i\cdot\pt_x)^2\bigr)H_i^b=-S_i^\infty,\qquad S_i^\infty=P_i^\circ+N_{\rm fr}(H_i^\circ),
\end{equation}
and by \eqref{e:refb}, with $w_i=b+|x-x_i|$,
\begin{equation}\label{e:Sinf}
|\pt_q^a\pt_x^kS_i^\infty|\lesssim b^{-3-k}1_{\{|x-x_i|\le b/12\}}+w_i^{-4-k}+(|c_i|+1_{a\ne0})\,w_i^{-3-k}.
\end{equation}
Here the last term with $1_{a\ne0}$ occurs for derivatives with respect to $c$ only, and a derivative with respect to $S$ gives a further factor $b^{-1}$.
Let $\chi$ be a smooth function of $|x-x_c(t)|/\la$, equal to $1$ up to $1$ and to $0$ from $2$ on, and
\[
S_i:=P_i^\circ+\chi N_{\rm fr}(H_i^\circ),\qquad R_i:=\Ret S_i,\qquad R:=R_1+R_2 .
\]
The source $S_i$ is an explicit function of $x-x_i(t)$, $x-x_c(t)$ and $q_i(t)$. It contains no derivative of $s$ beyond $v$.

\subsection{The iteration}\label{ss:iter}
Put, with the matter law of Section~\ref{sec:balls} for each of the two balls [parameters $c_i$ of \eqref{e:ci}, density \eqref{e:sighist}],
\begin{equation}\label{e:GG}
G(H):=P[H;s]-P_1^\circ-P_2^\circ+N(H)-\chi\bigl(N_{\rm fr}(H_1^\circ)+N_{\rm fr}(H_2^\circ)\bigr),
\end{equation}
\begin{equation}\label{e:iter}
U^{(0)}:=H_e,\qquad U^{(m+1)}:=H_e+\Ret G(R+U^{(m)}),\qquad H_a:=R+U,\quad U:=U^{(n_0)} .
\end{equation}
The self-field of the balls is explicit, and the iteration contains only the rest, which is small. The number $n_0$ is of the order $N/\theta$. Each step costs at most ten derivatives of each kind. This does no harm: $n_0$ is fixed, and all together the iteration costs $K_1=10n_0+30$ derivatives.

\subsection{The theorem}\label{ss:thmF}

\begin{theorem}\label{t:field}
Given $N$ and $j_0$, choose $n_0$, then $K$, then $J$, then $D\ge D_0$. Let $s$ be quiet and let $p_e$ satisfy the assumptions of Section~\ref{ss:refballs}. Then the iteration \eqref{e:iter} is defined and:
\begin{enumerate}
\item[(a)] $H_a(t,\cdot)$ depends on $s$, $p_e$ at times $\le t$ only. It does not depend on $t$ for $t\le-\la$, nor for $u\le-5\la$.
\item[(b)] For $|x-x_c|\le4\la$ and $j+k\le J-K_1$, $k\le K-K_1$: \ $R_i=H_i^b+I_i$ with
\begin{equation}\label{e:Ii}
|\mathcal K^j\pt_x^kI_i|\le\nu^j\Bigl(\frac{D^e}w\Bigr)^kD^{-2+\theta/100}\quad(|x-x_i|\le\la),
\end{equation}
\begin{equation}\label{e:Ub}
|\mathcal K^j\pt_x^k(U-H_e)|\le\nu^j\Bigl(\frac{D^e}w\Bigr)^kD^{\theta/10}\Bigl(\frac{1}{D(D+w)}+D^{-2+\theta/4}\Bigr).
\end{equation}
More precisely $U-H_e=U_n+U_f$, where $U_n$ satisfies \eqref{e:Ub} without the last term, and $|(\la\pt)^\alpha U_f|\le D^{e|\alpha|}D^{-2+\theta/4}$ for $|x-x_c|\le\la/16$, $|\alpha|\le J-K_1$.
\item[(c)] For $j+k\le j_0$ and $|x-x_c|\le4\la$: $|\mathcal K^j\pt_x^kH_a|\le C\om^jw^{-1-k}$ with $C$ independent of $J$. For $\rho\ge\la/64$: $H_a\in\mathcal W(C,C)+\mathcal F(D^{-3+\theta/2})$ for orders up to $j_0$ with $\varpi=0$; the $\mathcal F$-part and $\pt_u$ of the $\mathcal W$-part vanish for $u\le-5\la$.
\item[(d)] $e_a:=\Box H_a+N(H_a)+P[H_a;s]+p_e$ satisfies $|\pt^\alpha e_a|\le D^{-N}w^{-4}$ for $|x-x_c|\le2\la$, $|\Gamma^\alpha e_a|\le D^{-N}\rho^{-2}$ for $\rho\ge\la$, and $|\Gamma^\alpha e_a|\le D^{-N}\rho^{-4}$ for $\rho\ge\la$, $u\le-5\la$, where $\Gamma$ are the fields of Lemma~\ref{l:nearfar}; $|\alpha|\le j_0$.
\item[(e)] (Law of motion.) Let $F_i=(F_M,F_v,F_S/b)$ be the force law \eqref{e:reac} of the ball $i$ in the field $H_a$. For $0\le j\le J-K_1$
\begin{equation}\label{e:Flaw}
\Bigl|\pt_t^j\Bigl(F_{v,i}+\frac{M_j(x_i-x_j)}{|x_i-x_j|^3}\Bigr)\Bigr|+|\pt_t^jF_{M,i}|+b^{-1}|\pt_t^jF_{S,i}|\le D^{-2-\theta/2}\nu^j .
\end{equation}
[$M_j$, $x_j$ belong to the other ball.] For $j\le2j_0$ the right side may be replaced by $D^{-2-\theta/3}\om^j$.
\end{enumerate}
\end{theorem}

The estimate \eqref{e:Ub} says that near a ball the field is that of the reference ball up to a tide and up to terms of order $D^{-2+\theta}$. The self-field of a ball, which is larger than the force on it by the factor $D^2/b^2$, does not occur in \eqref{e:Flaw}, because the reference ball is an exact solution and feels no force.

\subsection{Proof: the explicit part}\label{ss:pf1}
We write $\lesssim_*$ if a factor $D^{C\eps}$, $C$ absolute, or $\ell^C$ is left out on the right. This includes the factors $D^{ek}$, $k\le K$, which are at most $D^{\theta/1000}$. We may assume that $D^{C\eps}\le D^{\theta/500}$, since $K$ is large.

Extend $S_i^\infty$ by \eqref{e:Hib} to all of space. For constant $q_i$ and uniform motion the retarded potential of $S_i^\infty$ is $H_i^b$. So $R_i=H_i^b+I_i$ with
\[
I_i(t,x_i+\xi)=\int\bigl[S_{q(t-\si)}\kappa_1-S_{q(t)}\kappa_0\bigr](\xi-\zeta)d\zeta-\int\bigl[(1-\chi)N_{\rm fr}(H_i^\circ)\bigr](\xi-\zeta)\,\kappa_0(t,\zeta)\,d\zeta .
\]
Here $S_q$ is $S_i$, and among the parameters is also $(x_i-x_c)/\la$, on which $\chi$ depends. To the first integral we apply Lemma~\ref{l:LW}. By \eqref{e:Sinf} $\int|S_i|\lesssim1$. The weighted integrals of the derivatives with respect to the parameters are $\lesssim_*D^{-2}$: $|M'|$, $|v'|$, $|S'|/b$ are at most $V\nu$, with $\int|\pt_{M,v}S_i|+b\int|\pt_SS_i|\lesssim1$; $|c'|\lesssim_*D^{-5/2}$ with $\int_{|y|\le3\la}w^{-3}\lesssim\ell$; and $|(x_i-x_c)'|/\la\lesssim V/\la\le\nu$, with an integral $\lesssim\int_{|y|\ge\la/2}(|y|^{-4}+D^{-1}|y|^{-3})\lesssim D^{-1}$. The second integral is $\lesssim\int_{|y|\ge\la/2}(|y|^{-4}+D^{-1}|y|^{-3})|\xi-y|^{-1}dy\lesssim D^{-1}\la^{-1}$; derivatives fall on the factor in brackets and cost $1/\la$ in $x$ and $\nu$ in $t$. This proves \eqref{e:Ii}, since $\mathcal K$ and $\pt_t$ at fixed $\xi$ differ by $(W-v_i)\cdot\pt_x$, which vanishes for $|x-x_i|\le D/8$ and costs $V/w\lesssim\om$ elsewhere.

Lemma~\ref{l:near} with $B=b^{-3}(b/w_i)^4+w_i^{-4}+D^{-1}w_i^{-3}$ gives $|\mathcal K^j\pt_x^kR_i|\lesssim\nu_\varpi^jw_i^{-1}(D^\varpi/w)^k$ in $|x-x_c|\le4\la$. [$S_i$ is slow with respect to $\mathcal K$ by the remark just made.] Lemma~\ref{l:nearfar} gives $R_i\in\mathcal W(C,C)$ for $\rho\ge\la/64$, for both values of $\varpi$. [In $\la/64\le\rho\le4\la$ the fields $\Gamma$ are combinations of $\la\mathcal K$ and $\la\pt_x$ with bounded coefficients, and we may use Lemma~\ref{l:near}, for all $k$, since $S_i$ is explicit.] In the same way $H_e\in\mathcal W(D^{-1/2+2\eps},D^{-1/2+2\eps})$, because $\int|p_e|\lesssim_*D^{-1/2}$ and $p_e$ has its support in $|x|\le4AD$. These statements hold for all $\Gamma^a$ with $|a|\le J-1$.

\subsection{Proof: the norm and one step of the iteration}\label{ss:pf2}
The norms belong to domains that become slightly smaller, and to numbers of derivatives that decrease. For $0\le m\le n_0+1$ put
\[
J_m:=J-10m-5,\qquad K_m:=K-10m,\qquad r_m:=\Bigl(1+\frac m{n_0+1}\Bigr)\frac\la{64}\in\Bigl[\frac\la{64},\frac\la{32}\Bigr],
\]
and let $|U'|_m$ be the least number $X$ such that $U'$ satisfies
\begin{itemize}
\item[(n)] $|\mathcal K^j\pt_x^kU'|\le X\nu^j(D^e/w)^k\,\Lambda(w)$, $\Lambda(w):=\dfrac1{D(D+w)}+D^{-2+\theta/4}$, for $|x-x_c|\le4\la$, $j+k\le J_m$, $k\le K_m$;
\item[(f)] $U'\in\mathcal W(XD^{-1/2+\theta/4},XD^{-1/2+\theta/4})+\mathcal F(XD^{-3})$ for $\rho\ge r_m$, $\varpi=e$, for all $\Gamma^a$ with $|a|\le J_m$; the $\mathcal F$-part and $\pt_u$ of the $\mathcal W$-part vanish for $u\le-5\la$.
\end{itemize}
Near the balls only a few derivatives in $x$ are available, because of the matter. In the wave zone all derivatives $\Gamma$ have equal rights. This is necessary: $\la\pt_u$ falls also on $x_c(u)-x_c(u-s)$ in \eqref{e:W1}, and becomes a derivative in $n$ or $\rho$ of the source.

\begin{lemma}\label{l:step}
Let $0\le m\le n_0$, and let $U'$ satisfy $|U'|_m\le D^{\theta/10}$. Then $\Ret G(R+H_e+U')$ has $|\cdot|_{m+1}\le D^{\theta/20}$. If $\tilde U'$ is a second such function, then
\[
\bigl|\Ret\bigl(G(R+H_e+U')-G(R+H_e+\tilde U')\bigr)\bigr|_{m+1}\le D^{-\theta/8}|U'-\tilde U'|_m .
\]
\end{lemma}
\begin{proof}
Let $H=R+H_e+U'$ and $X=|U'|_m$. Constants may depend on $n_0$.

\emph{1. Near a ball.} Let $|\xi|\le D/8$, $\xi=x-x_i$, $w=b+|\xi|$. The deviation from the reference field is
\begin{equation}\label{e:ki}
k_i=H-H_i^\circ=\bigl(H_j^b-c_i^N\bigr)+\bigl(H_e-H_e(t,x_i)\bigr)+I_1+I_2+U'.
\end{equation}
By \eqref{e:refb}, $H_j^b(x_i)-c_i^N=O(D^{-2})$, and $H_j^b$ is smooth on the scale $D$. By \eqref{e:He} the second bracket is $\lesssim_*D^{-5/2}w+D^{-2}$. \emph{This is the place where the term $H_e(t,x_i)$ in \eqref{e:ci} is needed.} Together
\begin{equation}\label{e:kib}
|\mathcal K^j\pt_x^kk_i|\lesssim_*\nu^j\Bigl(\frac{D^e}w\Bigr)^k\bigl(D^{-2}w+D^{-2}+XD^{-2+\theta/4}\bigr).
\end{equation}
We estimate $G(H)$, always together with derivatives; $\mathcal K$ costs $\nu$, $\pt_x$ costs $D^e/w$, and $\pt_t=\mathcal K-v_i\cdot\pt_x$ costs at most $D^e/w$.

(1a) $N(H_i^\circ+k_i)-N(H_i^\circ)$ is a sum of terms $k_i\pt\pt H_i^b$, $H_i^\circ\pt\pt k_i$, $\pt H_i^\circ\pt k_i$ and terms of higher order in $k_i$. As $|H_i^\circ|\lesssim w^{-1}$, $|k_i|\lesssim w^{-1}$ for $w\lesssim D$, it is $\lesssim_*w^{-3}|k_i|$, where $|k_i|$ stands for the bracket in \eqref{e:kib}.

(1b) $N(H_i^\circ)-N_{\rm fr}(H_i^\circ)$: $\pt_tH_i^\circ+v_i\cdot\pt_xH_i^\circ=q_i'\cdot\pt_qH_i^\circ$ is $\lesssim_*D^{-2}w^{-1}+D^{-5/2}$, where the second term is $c_i'$. The second time derivatives contain $q_i''$ with a further factor $\nu$, or $v_i\cdot\pt_x$ of the first. So this part is $\lesssim_*D^{-2}w^{-3}+D^{-5/2}w^{-2}$.

(1c) $N_{\rm fr}(H_j^\circ)\lesssim D^{-4}$.

(1d) $P_i[H;s]-P_i^\circ$: by \eqref{e:kib} and (1b), the number $d$ of Proposition~\ref{p:quiet}, for all Sobolev orders $\le K_m-1$, is $\lesssim_*bD^{-2}+XD^{-2+\theta/4}$, and $\zeta\lesssim_*D^{-2}$. [In $k_0$ of \eqref{e:kdef}, $\pt_tH+v\cdot\pt_\xi H^\circ_q=D_tk_i+q_i'\cdot\pt_qH_i^\circ-v\cdot\pt_\xi k_i$.] So this part is supported in the ball and
\[
\lesssim_*b^{-3}\bigl(bD^{-2}+XD^{-2+\theta/4}\bigr).
\]

\emph{2. Away from the balls}, $w\ge D/8$ and $|x-x_c|\le2\la$. There $|H|\lesssim_*w^{-1}$ with derivatives, because $D^{-2+\theta/2}\ll\la^{-1}\lesssim w^{-1}$. So $N(H)\lesssim_*w^{-4}$, and $\chi N_{\rm fr}(H_i^\circ)\lesssim w^{-4}+D^{-1}w^{-3}$.

\emph{Losses.} $G$ contains two derivatives of $H$. For $l$ derivatives in $x$ of the matter Proposition~\ref{p:quiet} uses up to $l+3$ derivatives of $H$ in $x$ and one more in $t$. So altogether $|\mathcal K^i\pt_x^l(\chi G)|\lesssim_*\nu^i(D^e/w)^lB$ for $i+l\le J_m-5$, $l\le K_m-5$, with
\begin{equation}\label{e:Bdef}
B=\frac1{D(D+w)w^2}+XD^{-2+\theta/4}\frac{D}{D+w}w^{-3}+\bigl(bD^{-2}+XD^{-2+\theta/4}\bigr)b^{-3}\Bigl(\frac bw\Bigr)^4 .
\end{equation}

\emph{3. Potentials of the near sources.} We use Lemma~\ref{l:near}. The potential of the first term of $B$ is $\lesssim\ell D^{-1}(D+w)^{-1}$: the part of the source in $w\le D$ has the potential $\lesssim D^{-2}\ell$ for $w\le D$ and $D^{-2}\cdot D/w$ beyond, the part in $w\ge D$ gives $D^{-1}\ell(D+w)^{-1}$. The second term has the potential $\lesssim XD^{-2+\theta/4}\ell w^{-1}\le X\ell D^{-3\theta/4}D^{-2}$ for $w\le D$ and $XD^{-2+\theta/4}\ell w^{-1}$ beyond. The third term has the integral $\lesssim bD^{-2}+XD^{-2+\theta/4}$, and its potential is this number divided by $w$. So all is $\lesssim_*(1+XD^{-3\theta/4})\,D^{-1}(D+w)^{-1}$. This is (n) for the potential $U_n$ of $\chi G$, in $|x-x_c|\le4\la$.

\emph{4. The potential $U_f$ of $(1-\chi)G$ for $|x-x_c|\le\la/16$.} The matter and $P_i^\circ$ are zero in $\rho\ge\la/64$, so there
\begin{equation}\label{e:Gfar}
G(H)=N(H)-\chi\bigl(N_{\rm fr}(H_1^\circ)+N_{\rm fr}(H_2^\circ)\bigr).
\end{equation}
The second part is explicit, supported in $\rho\le3\la$, and $\lesssim D^{-1}\rho^{-3}+\rho^{-4}\lesssim D^{1/2}\rho^{-4}$ with all $\Gamma^a$. By (iv), (v) of Proposition~\ref{p:W4} its potential is in $\mathcal W(CD^{-1},CD^{-1})$, and $\lesssim D^{-5/2}$ for $|x-x_c|\le\la/16$. For $N(H)$ we use Corollary~\ref{c:prod} with $H\in\mathcal W(C,C)+\mathcal F(XD^{-3})$; terms of higher order in $H$ are products of the same kind with additional factors that are $\lesssim\rho^{-1}+XD^{-3}$ with all $\Gamma^a$. With $A_0=A=A_0'=A'=C$, $\Phi=\Phi'=XD^{-3}$ and $v_\#\le1$ the potential of $\chi_\infty N(H)$ is, for all $\Gamma^a$ with $|a|\le J_m-5$, in
\[
\mathcal W(A'',A'')+\mathcal F(\Phi''),\qquad A''\lesssim_*D^{-3/2}+XD^{-1/2}+X^2D^{-2},\qquad\Phi''\lesssim_*D^{-3}+XD^{-9/2}+X^2D^{-6}.
\]
With $\chi_\infty=1-\chi$ it is for $|x-x_c|\le\la/16$, with $(\la\pt)^\alpha$ and up to the factor $D^{e|\alpha|}$, $\lesssim_*\Phi''+\om A''\lesssim_*D^{-3}+XD^{-2}$. We have $XD^{-1/2}=D^{-\theta/4}\cdot XD^{-1/2+\theta/4}$ and $XD^{-2}=D^{-\theta/4}\cdot XD^{-2+\theta/4}$.

\emph{5. The norm} (f). Let $\psi$ be a smooth function of $\rho/\la$, $1$ for $\rho\le r_m+\frac13(r_{m+1}-r_m)$ and $0$ for $\rho\ge r_m+\frac23(r_{m+1}-r_m)$. Now we divide $G=\psi G+(1-\psi)G$. For $\rho\ge r_{m+1}$ Lemma~\ref{l:nearfar} applies to $\psi G=\psi\chi G$ and needs only the bounds for $\mathcal K^i(\chi G)$. So this part is in $\mathcal W(\mathsf A,\mathsf A)$ with $\mathsf A\lesssim_*\int B\lesssim_*D^{-1}+XD^{-2+\theta/4}$, which is much smaller than $D^{-1/2}$. The source $(1-\psi)G$ is supported in $\rho\ge r_m$, where (f) holds for $U'$ and Section~\ref{ss:pf1} for $R$, $H_e$. So step 4 with $\chi_\infty=1-\psi$ shows that its potential is in $\mathcal W(CD^{-1}+A'',CD^{-1}+A'')+\mathcal F(\Phi'')$. This is (f). In $\la/16\le|x-x_c|\le4\la$ the bounds (f) give (n), since $\la^{-1}D^{-1/2+\theta/4}=D^{-2+\theta/4}$ and $\la\mathcal K$, $\la\pt_x$ are combinations of the $\Gamma$ there.

\emph{6. Conclusion.} The new norm is $\lesssim_*1+XD^{-\theta/4}$. This is less than $D^{\theta/20}$. For the difference of two fields every term above that is not explicit is linear in $\delta=U'-\tilde U'$, with a second factor that was estimated already. In 2.\ the linear terms are $H\pt\pt\delta$ etc., bounded by $\lesssim_*w^{-3}\Lambda(w)|\delta|_m$, whose potential is, as in 3., $\lesssim_*|\delta|_mD^{-3\theta/4}D^{-1}(D+w)^{-1}$. For the matter use the statement on differences in Proposition~\ref{p:quiet}. In 4.\ and 5.\ the sum of the terms with $\delta$ is $\lesssim_*D^{-\theta/4}|\delta|_m$. So the factor is $\lesssim_*D^{-\theta/4}\le D^{-\theta/8}$.
\end{proof}

\subsection{Proof: conclusion}\label{ss:pf3}
Start with $U^{(0)}-H_e=0$. Lemma~\ref{l:step} gives $|U^{(m)}-H_e|_m\le D^{\theta/10}$ for $m\le n_0+1$, and
\begin{equation}\label{e:contr}
|U^{(m+1)}-U^{(m)}|_{m+1}\le D^{-m\theta/8}D^{\theta/10}.
\end{equation}
Note that $J_{n_0+1}\ge J-K_1+10$ and $K_{n_0+1}\ge K-K_1+10$.

(a) All operations are causal. For $t\le-\la$ the path and $p_e$ are constant. So by induction all sources and fields do not depend on $t$ for $t\le-\la$. The sources $S_i$, $p_e$, $P$ and the cut-offs are concentrated in $|x-x_c|\le2\la$; for $u\le-5\la$ this means $t\le-\la$. A retarded potential of sources that do not depend on $t$ for $u\le-5\la$ has the same property, since the past light cone of a point with $u\le-5\la$ lies in $u\le-5\la$.

(b) is $|U-H_e|_{n_0}\le D^{\theta/10}$, with the potentials $U_n$, $U_f$ of $\chi G$ and $(1-\chi)G$, formed with $U^{(n_0-1)}$, and the bounds in 3.\ and 4.

(c) For orders up to $j_0$ the statement for $R$ holds with $\varpi=0$, by Section~\ref{ss:pf1} and the second bounds in Definition~\ref{d:quiet} and in \eqref{e:qb}. The other parts are small: $D^{e j_0}\le D^{\theta/100}$, and $\Lambda(w)D^{\theta/5}+D^{-3/2+\theta/5}\frac{D}{D+w}\le w^{-1}$ for $|x-x_c|\le4\la$. The same applies in the wave zone; for $\la/64\le\rho\le\la/32$ the statement on the classes follows from the bounds near the balls, because $\la\mathcal K$ and $\la\pt_x$ have bounded coefficients in terms of $\Gamma$ and conversely.

(d) By \eqref{e:iter}, with $H^{(m)}=R+U^{(m)}$,
\[
e_a=G(H^{(n_0)})-G(H^{(n_0-1)}) .
\]
By \eqref{e:contr} this is smaller than the bounds of $G$ by the factor $D^{-(n_0-1)\theta/8+\theta}$. The bounds of $G$ itself are at most $D^{4}w^{-4}$ in $|x-x_c|\le2\la$, $\rho^{-2}$ for $\rho\ge\la$, and $D\rho^{-4}$ for $u\le-5\la$, with derivatives, which are $\pt$ in the first region and $\Gamma$ in the others. Choose $n_0\ge(16N+100)/\theta$.

(e) We apply Lemma~\ref{l:newton} to the ball $i$ in the field $H_a$. In \eqref{e:ki}, with $U'=U_n+U_f$, let
\[
\beta=4M_j\,\nabla\frac1{|x-x_j|}\Big|_{x=x_i}=-\frac{4M_j(x_i-x_j)}{|x_i-x_j|^3},\qquad\alpha=U_f(t,x_i),
\]
and let $k''$ be the rest. Then, in the notation of that lemma, $|\beta|_*\lesssim D^{-2}$, $|\alpha|_*\lesssim D^{-2+\theta/4}$ by (b), since $\mathcal K$ is $\frac d{dt}$ along $x_i(t)$, and $d''\lesssim_*D^{-2}+D^{-2+\theta/10}+bD^{-5/2}+b^2D^{-3}+bD^{-2+\theta/2}\la^{-1}$: the terms come from $H_j^b(x_i)-c_i^N$ and $I_1$, $I_2$, $H_e''$; from $U_n$; from $H_e'$ and from the gradient of $H_j^{b,0k}$ and from $q_i'\cdot\pt_qH_i^\circ$ in $k_0$; from the second derivative of $H_j^b$; and from $U_f-\alpha$. [The gradient of $H_j^{b,00}$ is $\beta+O(D^{-3})$ by \eqref{e:refb}.] Moreover $|c_i'|_*\lesssim_*D^{-5/2}$, $\zeta\lesssim_*D^{-2}$ and $d\lesssim_*bD^{-2}$. So the error in Lemma~\ref{l:newton} is
\[
\lesssim_*b^{-1}D^{-2+\theta/10}+b^{-2}D^{-2+\theta/2}+D^{-5/2}\le D^{-2-\theta/2}.
\]
The components of $x$ in the plane are the only ones, by the symmetry. For $j\le2j_0$ use $\nu^j\le D^{2ej_0}\om^j$. This proves Theorem~\ref{t:field}. \qed

\subsection{Dependence on parameters}\label{ss:param}
Let $s=s_\varkappa$ and $p_e=p_{e,\varkappa}$ be smooth functions of a parameter $\varkappa\in[0,1]$ that satisfy the assumptions of this section for each $\varkappa$. In this subsection $\varkappa$ has nothing to do with $T_D$. We need a derivative with respect to $\varkappa$ at points that move with the balls. Let $\Theta(t,x)$ be formed like the field $W$ of Section~\ref{ss:flow}, with $\pt_\varkappa x_i$ in place of $v_i$ and $\pt_\varkappa x_c(u)$ in place of $x_c'(u)$, and let
\[
\delta:=\pt_\varkappa+\Theta\cdot\pt_x .
\]
Near the ball $i$, $\delta$ is $\pt_\varkappa$ at fixed $(t,\xi)$, and for $|x-x_c|\ge8AD$ it is $\pt_\varkappa$ at fixed $(u,\rho,n)$. Let $\eta>0$ be a number such that $\pt_\varkappa x_i$, $\pt_\varkappa v_i$, $\pt_\varkappa M_i$, $\pt_\varkappa S_i$ and $\pt_\varkappa$ of the derivatives in Definition~\ref{d:quiet} are at most $\eta$ times $D$, $V$, $1$, $1$ and the bounds given there, and $\delta p_e$ is at most $\eta$ times the bounds \eqref{e:pe}.

\begin{lemma}\label{l:param}
$\delta(U-H_e)$, $\pt_\varkappa\bigl(F_{v,i}+M_j(x_i-x_j)|x_i-x_j|^{-3}\bigr)$, $\pt_\varkappa F_{M,i}$, $\pt_\varkappa F_{S,i}$ and $\delta(H_a-H_i^\circ)$ near the ball $i$ are at most $\eta$ times the bounds of the same functions without $\delta$ in \eqref{e:Ub}, \eqref{e:Flaw} and \eqref{e:kib}, up to factors $\lesssim_*$, for orders that are smaller by $10$ in $J$ and by $10$ in $K$.
\end{lemma}
\begin{proof}
We show that $\delta$ acts on all steps of the construction as $\eta\nu^{-1}\mathcal K$ does.

\emph{The fields.} $\Theta$ satisfies \eqref{e:Wb} with $\eta D$ in place of $V$. The commutator $[\delta,\mathcal K]$ is $Q\cdot\pt_x$ with $Q=\pt_\varkappa W+\Theta\cdot\pt_xW-\mathcal K\Theta$. $Q$ is zero near the balls, because $\pt_\varkappa v_i=\pt_t\pt_\varkappa x_i$, and for $|x-x_c|\ge8AD$, because $\pt_\varkappa$ and $\pt_u$ commute at fixed $(\rho,n)$. In between $|Q|\lesssim\eta V$ and $w\gtrsim D$, so $Q\cdot\pt_x$ costs $\lesssim_*\eta\om$. Hence commutators of $\delta$ and $\mathcal K$ are harmless.

\emph{Near sources.} Let $Y_\varkappa(t,z)$ be the flow of $W_\varkappa$ with labels such that $\pt_\varkappa Y_\varkappa=\Theta$ at $t=t_0$. By the bound for $Q$, $\pt_\varkappa Y_\varkappa(t,z)=\Theta(t,Y)+O_*(\eta V|t-t_0|)$ with derivatives, and the second term is zero near the balls. In \eqref{e:LW}, with $x=Y_\varkappa(t,\zeta)$ and at fixed $\zeta,z$, we get as in \eqref{e:sigt}
\[
(1-m\cdot W)\pt_\varkappa\si=m\cdot\bigl(\pt_\varkappa Y(t,\zeta)-\pt_\varkappa Y(\tau,z)\bigr)=O_*(\eta\si),
\]
because $|\pt_x\Theta|\lesssim_*\eta$ and $|\pt_t\Theta|\lesssim\eta V$. So $\pt_\varkappa$ falls on the kernel, at a cost $\eta$, on $\tilde S$ at the cost of $\delta S$, and through $\tau$ at the cost $\eta\si\,\mathcal K\tilde S\lesssim_*\eta\tilde S$. Lemmas~\ref{l:near}, \ref{l:nearfar} and \ref{l:LW} therefore hold for $\delta\Ret S$ with the bounds for $\delta S$ and $\eta S$. In Lemma~\ref{l:LW} it is used that $\pt_\varkappa$ of $x(t)-x(t-\si)$ is $\si$ times a mean of $\pt_\varkappa v$.

\emph{Far sources.} In \eqref{e:W1} $\pt_\varkappa$ at fixed $(u,\rho,n)$ falls on $\mathsf s$, or on $x_c(u)-x_c(u-s)$, where it gives at most $\eta Vs$. The field $s\pt_z$ is bounded by the fields $Z$ of Lemma~\ref{l:W3}. So Proposition~\ref{p:W4} and Corollary~\ref{c:prod} hold for the derivatives.

\emph{The iteration.} Differentiate \eqref{e:iter}. The explicit terms in the proof of Lemma~\ref{l:step} are smooth functions of the state, with a derivative $\lesssim_*\eta$ times their bounds; for the matter this is Remark~\ref{r:cauchy}, where $b|\pt_\varkappa v_i|\lesssim bV\eta\le\eta$ and $b|\pt_\varkappa c_i|\le\eta$ are used. The terms that contain $\delta U^{(m)}$ are linear in it with the factor $D^{-\theta/8}$, by the second statement of Lemma~\ref{l:step}. So $|\delta(U^{(m)}-H_e)|\lesssim_*\eta D^{\theta/10}$ in the norm of that lemma, for all $m\le n_0$. By \eqref{e:ki} this gives the statement on $H_a-H_i^\circ$, and $\delta(H_e-H_e(t,x_i))$ is bounded as \eqref{e:He}.

\emph{The force.} In the proof of Lemma~\ref{l:newton} the force is written as $\frac14\beta$ plus terms, each of which is a product of a bounded smooth function of the state with one of the quantities $b^{-1}\beta$, $b^{-2}\alpha$, $b^{-1}k''$, $c'$, $b^{-1}Z$, $\pt_tk$, or a quadratic term. $\pt_\varkappa$ of these quantities is bounded by $\eta$ times their bounds, by what we have shown and since $\pt_\varkappa\beta$ belongs to Newton's law.
\end{proof}

\section{Gauge condition and waves}\label{sec:waves}

\subsection{A linear estimate with two moving centres}\label{ss:lin}
Let $\rho_*(t,x):=b+\min_i|x-x_i(t)|$ for $|x-x_c|\le\la$, and let it be comparable to $|x-x_c(t)|$ beyond. [So $\rho_*\sim w$ everywhere at a fixed time; we write $w$ for it.] For a function $h$ on $[t_0,t_1]\times\R^3$ put $E(h)=\frac12\int(h_t^2+|\nabla h|^2)dx$ and, with $r_i=|x-x_i(t)|$,
\begin{equation}\label{e:LE}
LE(h)^2=\sup_{i}\ \sup_{b\le\varrho=2^mb\le D^6}\ \varrho^{-1}\int_{t_0}^{t_1}\!\!\int_{r_i\le2\varrho}\bigl(h_t^2+|\nabla h|^2+\varrho^{-2}h^2\bigr)dx\,dt .
\end{equation}
A sum over dyadic shells gives
\begin{equation}\label{e:LElog}
\int_{t_0}^{t_1}\!\!\int_{w\le D^6}\bigl(w^{-1}(h_t^2+|\nabla h|^2)+w^{-3}h^2\bigr)dx\,dt\le C\ell\,LE(h)^2 .
\end{equation}

\begin{lemma}\label{l:lin}
Let $t_1-t_0\le2T_D$, $|x_i'|\le CV$, $|H|\le Cb^{-1}$ and $|\pt H|\le C(b^{-1}w^{-1}+D^{-10})$. Let $h$ be a smooth solution of $(\eta-H)^{ab}\pt_a\pt_bh=f_1+f_2$ on $[t_0,t_1]$ with finite energy, that is a limit of functions with compact support in $x$. Then, for $D\ge D_0$,
\begin{equation}\label{e:lin}
\sup_tE(h)^{1/2}+LE(h)\le C\Bigl(E(h)(t_0)^{1/2}+\ell^{1/2}\|w^{1/2}f_1\|_{L^2_tL^2(w\le D^6)}+\|f_2\|_{L^1_tL^2}\Bigr)
\end{equation}
where $f_1=0$ for $w\ge D^6$. If $f_1$ is supported in $w\le2b$, the factor $\ell^{1/2}$ may be omitted.
\end{lemma}
\begin{proof}
For a vector field $X=X^j(t,x)\pt_j$ and a function $q(t,x)$ one has
\begin{equation}\label{e:mult}
\Box h\,(X^jh_j+qh)=\pt_a\mathcal J^a-h_kh_j\pt_kX^j+\bigl(\tfrac12\dive X-q\bigr)(|\nabla h|^2-h_t^2)+\tfrac12h^2\Delta q+\bigl\{h_th_j\pt_tX^j+hh_t\pt_tq\bigr\},
\end{equation}
$\mathcal J^0=-h_t(X^jh_j+qh)$. [Write $\Delta h\,X^jh_j=\pt_k(h_kX^jh_j)-h_kh_j\pt_kX^j-\frac12X^j\pt_j|\nabla h|^2$, $-h_{tt}X^jh_j=-\pt_t(h_tX^jh_j)+h_th_j\pt_tX^j+\frac12X^j\pt_jh_t^2$, $qh\Delta h=\dive(qh\nabla h-\frac12h^2\nabla q)-q|\nabla h|^2+\frac12h^2\Delta q$, and $-qhh_{tt}=-\pt_t(qhh_t)+qh_t^2+q_thh_t$.] For a centre $x_i$ and $\varrho>0$ take
\[
X=\frac{x-x_i(t)}{r_i+\varrho},\qquad q=\frac1{r_i+\varrho}.
\]
With $r=r_i$ we have $h_kh_j\pt_kX^j=\frac{\varrho}{(r+\varrho)^2}h_r^2+\frac1{r+\varrho}|\slashed\nabla h|^2$, $\frac12\dive X-q=\frac{\varrho}{2(r+\varrho)^2}$ and $\Delta q=-\frac{2\varrho}{r(r+\varrho)^3}$. So the terms on the right of \eqref{e:mult} other than $\pt_a\mathcal J^a$ and $\{\cdot\}$ are $-\mathcal B$,
\[
\mathcal B=\frac{\varrho}{2(r+\varrho)^2}(h_t^2+h_r^2)+\Bigl(\frac1{r+\varrho}-\frac{\varrho}{2(r+\varrho)^2}\Bigr)|\slashed\nabla h|^2+\frac{\varrho}{r(r+\varrho)^3}h^2 .
\]
$\mathcal B\ge0$ in all of space, and $\mathcal B\ge\frac c\varrho(h_t^2+|\nabla h|^2+\varrho^{-2}h^2)$ for $r\le2\varrho$. So we may use every centre on all of space, without a cut-off. The terms $\{\cdot\}$ are $\lesssim V(r_i+\varrho)^{-1}(h_t^2+|\nabla h|^2+h^2w^{-2})$ because $r_i+\varrho\ge w$ up to a constant. By Hardy's inequality $\int|\mathcal J^0|\lesssim E$.

The term $-H^{ab}h_{ab}\,(Yh+qh)$ with $Y=\pt_t$, $q=0$, or $Y=X$, is a divergence of terms $\lesssim|H|(|\pt h|^2+|h||\pt h|w^{-1})$ plus terms $\lesssim(|\pt H|+|H|w^{-1})(|\pt h|^2+h^2w^{-2})$. Integrate over $[t_0,t]\times\R^3$ and take the multiplier $\pt_t$ and all the multipliers for $b\le\varrho\le D^6$:
\[
\begin{aligned}
\sup E+LE^2\lesssim E(t_0)&+\iint|f|(|\pt h|+|h|w^{-1})+(b^{-1}+V)\iint w^{-1}(|\pt h|^2+h^2w^{-2})\\
&+D^{-10}\iint(|\pt h|^2+h^2w^{-2}).
\end{aligned}
\]
By \eqref{e:LElog} and Hardy's inequality the third term is $\lesssim(b^{-1}+V)(\ell LE^2+T_DD^{-6}\sup E)$ and the last $\lesssim T_DD^{-10}\sup E$. Both are absorbed. In the integral with $f$ use \eqref{e:LElog} for $f_1$, and $\sup E^{1/2}$ with Hardy's inequality for $f_2$. If $f_1$ lives in $w\le2b$, one shell in \eqref{e:LE} suffices.
\end{proof}

\subsection{The statement}\label{ss:wst}
Let $H_a$ be the field of Theorem~\ref{t:field}. We assume now that the matter is conserved up to a small error,
\begin{equation}\label{e:bal}
\pt_m(P[H_a;s]+p_e)^{mn}=\Phi^n[H_a](P[H_a;s]+p_e)+\mathfrak c^n,\qquad |\pt^\alpha\mathfrak c|\le D^{-N}\ (|\alpha|\le j_0),
\end{equation}
where $\mathfrak c=0$ for $|x-x_c|\ge5AD$ and $\mathfrak c$ is constant in $t$ for $t\le-\la$.
Let $\mathcal V^n:=\pt_mH_a^{mn}$ and $\tau^{mn}:=-\Box H_a^{mn}=(P+p_e+N(H_a)-e_a)^{mn}$. For $\chi_1$ a cut-off, $1$ for $|x-x_c|\le\la/8$ and $0$ for $|x-x_c|\ge\la/4$, and a fixed point $z$ let
\[
\mathcal M^{mn}_{i_1\dots i_q}(t;z):=\int\chi_1\tau^{mn}(t,z+\eta)\,\eta_{i_1}\cdots\eta_{i_q}\,d\eta .
\]
Derivatives $\pt_t$ of $\mathcal M(t;z)$ are taken at fixed $z$, and then $z=x_c(u)$, $t=u$ is inserted.

\begin{proposition}\label{p:waves}
Let $N\ge N_0$, and let $s$ be as in Theorem~\ref{t:field} with \eqref{e:bal}, for $t\le t_1\le T_D$. There is an absolute constant $c_2>0$ such that for orders of derivatives up to $j_0-50$, with $\varpi=0$ and constants independent of $J$:
\begin{enumerate}
\item[(a)] $|\pt^\alpha\mathcal V|\le D^{-c_2N}$. For $t\le0$: $|\pt^\alpha\mathcal V|\le D^{-c_2N}(1+|x|)^{-7/4-\min(|\alpha|,1)}$.
\item[(b)] For $\rho\ge\la/2$: $H_a=H_0+H_1+f$ with $H_0\in\mathcal W(C,C/D)$, $H_1\in\mathcal W(\ell^CD^{-3/2},D^{-2})$, $f\in\mathcal F(\ell^CD^{-5})$.
\item[(c)] For $\rho\ge\la/2$: $|\pt\pt H_a|\le C\bigl(D^{-4}\rho^{-1}+D^{-5/2}\rho^{-2}+\rho^{-3}\bigr)$ and $|\pt H_a|\le C\bigl(D^{-5/2}\rho^{-1}+\rho^{-2}\bigr)$, $|H_a|\le C(\rho^{-1}+\ell^CD^{-5})$.
\item[(d)] $H_0=\sum_{q\le2}\frac{(-1)^q}{q!}\pt_{i_1}\cdots\pt_{i_q}\Bigl[\dfrac{\mathcal M^{mn}_{i_1\dots i_q}(t-r;z)}{4\pi r}\Bigr]_{z=x_c(u)}+\mathcal W(CD^{-3/2},CD^{-3/2})$, $r=|x-z|$, and
\begin{equation}\label{e:mom}
\pt_t\mathcal M^{0n}=O(\la^{-2}),\quad \pt_t\mathcal M_k^{0n}=\mathcal M^{kn}+O(\la^{-1}),\quad \pt_t\mathcal M^{0n}_{kl}=\mathcal M^{kn}_l+\mathcal M^{ln}_k+O(1),
\end{equation}
where a further $\pt_t$ gives a factor $\om$; and $\mathcal M^{jk}=\frac12\pt_t^2\mathcal M^{00}_{jk}+O(D^{-3/2})$, $\mathcal M^{jk}_l=O(D^{2\eps})$, and for $l\le j_0-50$, with $\pt_t^l$ at fixed $z$, at $z=x_c(t)$,
\begin{equation}\label{e:quad}
\pt_t^l\Bigl(\mathcal M^{00}_{jk}-16\pi\sum_iM_i(x_i-z)_j(x_i-z)_k\Bigr)=O(\om^lD^{2-\theta/8}).
\end{equation}
\item[(e)] $|x_c''|\le CD^{-5/2-\theta/8}$, and $|x_c^{(j+2)}|\le CD^{-5/2-\theta/8}\om^j$ for $j\le j_0-50$.
\item[(f)] In \eqref{e:Ub}, $|(\la\pt)^\alpha U_f|\le\ell^CD^{-3}$ for $|x-x_c|\le\la/64$.
\end{enumerate}
\end{proposition}

The amplitude of the waves is $C/D$, and not the $C$ of Theorem~\ref{t:field}~(c). This uses the conservation laws \eqref{e:mom}. The bound $D^{-4}\rho^{-1}$ in (c), with no logarithm, is what makes the time $D^4$ accessible in Section~\ref{sec:exact}.

\subsection{Proof, first part: moments}\label{ss:mom}
\emph{Bootstrap.} Let $t_2\le t_1$ and assume
\begin{equation}\label{e:bootV}
|\pt^\alpha\mathcal V|\le D^{-c_2N/2}\qquad(t\le t_2,\ |\alpha|\le j_0-20).
\end{equation}
Then $\pt_m\tau^{mn}=-\Box\mathcal V^n$ is smaller than any power of $D$ that we use, if $N_0$ is large. We call such terms tiny and leave them out. We derive (b) to (f) for $t\le t_2$.

\emph{Sizes.} By Theorem~\ref{t:field}~(c), $|N(H_a)|\lesssim w^{-4}$. In the ball $P^{00}=O(b^{-3})$, $\int P_i^{00}=16\pi M_i(1+O(b^{-1}))$, $\int|P_i^{jk}|\lesssim b^{-1}$, by \eqref{e:ballb}, \eqref{e:ref} and $P_i-P_i^\circ=O(b^{-3}D^{-2+2\theta})$. Every term of $N(H)^{0k}$ contains an odd number of factors $H^{0j}$ or $\pt_t$ [invariance of the equations under $t\mapsto-t$]. Near the ball $i$ let $\tau_{i}$ be the source \eqref{e:Sinf} of the reference ball. Its components $0k$ are the sum of terms with a factor $v_i$, of terms with a factor $S$, which are odd in $\xi$ and $O(w^{-5})$ outside the ball, and, for $t\le0$, of terms with a factor $c_i^{0j}=O_*(D^{-3/2})$, which are $\lesssim_*D^{-3/2}w^{-3}$ outside the ball and have an integral $\lesssim_*D^{-3/2}b^{-1}$ in it. The difference $\tau-\tau_i$ is $\lesssim_*w^{-3}(D^{-2}w+D^{-2+\theta/2})+D^{\eps}(D^{-7/2}+D^{-2}w^{-2})$, by step 1 in the proof of Lemma~\ref{l:step} and \eqref{e:pe}. Hence, for $\psi$ with $|\psi|\le|\eta|^m$, $|\pt\psi|\le m|\eta|^{m-1}$, $m\ge1$,
\begin{equation}\label{e:absmom}
\begin{gathered}
\int\chi_1|\tau^{00}||\eta|^m\lesssim D^m+\la^{m-1}\ell_m,\\
\Bigl|\int\chi_1\tau^{0k}\psi\Bigr|\lesssim_*D^{m-1/2}+\la^{m-1},\qquad\Bigl|\int\chi_1\tau^{jk}\psi\Bigr|\lesssim_*D^mb^{-1}+\la^{m-1}
\end{gathered}
\end{equation}
where $\ell_1=\ell$, $\ell_m=1$ for $m\ge2$. [For $\tau^{0k}$ in $\la\gtrsim w\gtrsim D$: $|\tau^{0k}|\lesssim Vw^{-4}+\om w^{-3}$, and in the past $H_e^{0k}w^{-3}$ with $H_e^{0k}\lesssim_*D^{-1/2}w^{-1}$.] A time derivative of a moment at fixed $z$ is
\begin{equation}\label{e:dtm}
\pt_t\int\chi_1\tau\,\psi=\int\bigl(\psi\,\mathcal K(\chi_1\tau)+\dive(\psi W)\chi_1\tau\bigr),
\end{equation}
and $|W|\lesssim V=\om D$ for $|\eta|\lesssim D$, $|W|\lesssim v_*$ beyond, $|\dive W|\lesssim\om$. So it costs a factor $\om$ in \eqref{e:absmom} [as $v_*\ell\lesssim1$].

\emph{Conservation.} Multiply $\pt_m\tau^{mn}=0$ by $\chi_1$, $\chi_1\eta_k$, $\chi_1\eta_k\eta_l$ and integrate. The terms with $\pt\chi_1$ live in $\la/8\le|\eta|\le\la/4$, where $|\tau|\lesssim\la^{-4}$ and $\tau$ is slow, so they are $O(\la^{-2})$, $O(\la^{-1})$, $O(1)$ and cost $\om$ for each $\pt_t$. This is \eqref{e:mom}. From it
\[
\mathcal M^{jk}=\tfrac12\pt_t(\mathcal M^{0j}_k+\mathcal M^{0k}_j)+O(\la^{-1})=\tfrac12\pt_t\bigl(\pt_t\mathcal M^{00}_{jk}+O(1)\bigr)+O(\la^{-1})=\tfrac12\pt_t^2\mathcal M^{00}_{jk}+O(D^{-3/2}),
\]
and with $B^{j,kl}:=\mathcal M^{jk}_l+\mathcal M^{jl}_k=\pt_t\mathcal M^{0j}_{kl}+O(1)$, which is $\lesssim_*\om(D^{3/2}+\la)+1\lesssim_*1$,
\[
\mathcal M^{jk}_l=\tfrac12(B^{j,kl}+B^{k,jl}-B^{l,jk})\lesssim_*1 .
\]

\emph{The dipole of the energy.} At $z=x_c$
\begin{equation}\label{e:dip}
\pt_u^l\,\mathcal M^{00}_k(u;x_c(u))=O(\om^lD^{1/2-\theta/8}).
\end{equation}
For this let $\mathcal B_i=\{|x-x_i|\le D/8\}$. Since $\tau^{00}=-\Box H_a^{00}$,
\begin{equation}\label{e:massball}
\int_{\mathcal B_i}\tau^{00}=-\oint\pt_nH_a^{00}+\int_{\mathcal B_i}\pt_t^2H_a^{00}=16\pi M_i+O(D^{-1/2-\theta/4+\eps}) .
\end{equation}
Here $\oint\pt_nH_i^{b,00}=-16\pi M_i+O(D^{-1})$ by \eqref{e:refb}. The integral $\oint\pt_n(H_a-H_i^\circ)^{00}$ is the volume integral of $\Delta k_i^{00}$, which has the parts $\Delta H_j^{b,00}=O(D^{-4})$, $\Delta H_e^{00}=-p_e^{00}+\pt_t^2H_e^{00}$, and the parts of $I_1$, $I_2$, $U-H_e$, whose gradients on the sphere are $\lesssim_*D^{-3+\theta/10}$. The integral of $\pt_t^2H_a^{00}\lesssim V^2w^{-3}$ is $O(\ell/D)$. The first moments $\int_{\mathcal B_i}(x-x_i)\tau^{00}$ are $\lesssim_*1+D^{1/2-\theta/4}$, because $\tau_i^{00}$ is even in $\xi$ up to terms with a factor $V|S|$, and the difference $\tau-\tau_i$ was estimated above. Outside $\mathcal B_1\cup\mathcal B_2$ the first moment is $\lesssim\int w^{-4}|\eta|+D\cdot D^{-1/2-\theta/4+\eps}$. The sum over $i$ of $16\pi M_i(x_i-x_c)$ is zero. This proves \eqref{e:dip}; the time derivatives cost $\om$, by \eqref{e:dtm} and the quietness of all terms.

From \eqref{e:mom}, at $z=x_c(u)$,
\[
\mathcal M^{0k}=\pt_t\mathcal M^{00}_k+O(\om)=\pt_u\bigl[\mathcal M_k^{00}(u;x_c(u))\bigr]+x_c'^k\mathcal M^{00}+O(\om),
\]
and a further derivative costs $\om$. As $\pt_t\mathcal M^{0k}=O(\om^2)$, $\pt_t\mathcal M^{00}=O(\om^2)$ and $\mathcal M^{00}=16\pi(M_1+M_2)+O(D^{-1/2})$, we get with \eqref{e:dip} $x_c''=O(\om^2D^{1/2-\theta/8})$. This is (e).

In the same way \eqref{e:quad} follows from \eqref{e:massball}, from $\int_{\mathcal B_i}|\xi||\tau^{00}|\lesssim b+\ell\lesssim b\ell$ and $\int_{w\ge D/8}w^{-4}|\eta|^2\lesssim\la$, and from $\int|p_e^{00}||\eta|^2\lesssim D^{3/2}$.

\subsection{Proof, second part: the field in the wave zone}\label{ss:wz}
We split $\tau=\chi_1\tau+(1-\chi_1)\chi\tau+(1-\chi)\tau$ with $\chi$ as in Section~\ref{sec:field}; $(1-\chi)\tau=(1-\chi)(N(H_a)-e_a)$.

\emph{The middle part} is $O(\rho^{-4})$ in $\la/8\le\rho\le2\la$ and slow. Its potential is in $\mathcal W(C/\la,C/\la)$ by Proposition~\ref{p:W4}~(iv).

\emph{The near part.} Let $\rho\ge\la/2$, $z=x_c(u)$. We have $\Ret[\chi_1\tau](t,x)=\frac1\rho\int\mathsf k(\eta)\,(\chi_1\tau)(u+Q(\eta),z+\eta)\,d\eta$ with $\mathsf k=\rho/(4\pi|\rho n-\eta|)$ and $Q=\rho-|\rho n-\eta|=n\cdot\eta+O(|\eta|^2/\rho)$. Expand in the time argument to second order and expand $\mathsf kQ^l$, $l\le2$, in $\eta$, in total to second order in $\eta$. This gives the sum in (d) [it is the multipole expansion about the fixed point $z$, evaluated on the cone $t-r=u$], and remainders of two kinds. The first are integrals $\int\psi_l(\eta)\pt_t^l(\chi_1\tau)(u,z+\eta)d\eta$ with $|\psi_l|\lesssim|\eta|^3\rho^{l-3}$, $l\le2$. By \eqref{e:absmom} for $m=3$ and \eqref{e:dtm} they are $\lesssim_*\om^3(D^3+\la^2)$. The second is the remainder of the expansion in time, $\int_0^1\frac{(1-r)^2}2\int\mathsf kQ^3(\pt_t^3\tau)(u+rQ,z+\eta)d\eta dr$. Here
\[
\bigl(1-rW\cdot\pt_\eta Q\bigr)(\pt_t\tau)(u+rQ,z+\eta)=\bigl[\mathcal K\tau\bigr](u+rQ,z+\eta)-W\cdot\pt_\eta\bigl[\tau(u+rQ,z+\eta)\bigr],
\]
and an integration by parts shows that every $\pt_t$ costs $\om$ or $|W|/|\eta|$, as in \eqref{e:dtm}; so this is $\lesssim_*\om^3(D^3+\la^2)$ too. For the components $00$ there is no factor $D^{C\eps}$, since the first bound in \eqref{e:absmom} has none, and for the others $D^{3-1/2}$ and $D^3b^{-1}$ in the place of $D^3$ compensate it; the terms with $\la^2$ come from $w^{-4}$ and $\om w^{-3}$, without a loss. Hence the remainders are in $\mathcal W(CD^{-3/2},CD^{-3/2})$. [$\rho\pt_\rho$, $\pt_n$ act on $\mathsf k$, $Q$; $\la\pt_u$ gives $\la\pt_t$ and $\la x_c'\cdot\pt_z$, and $\la v_*\le D$.]

\emph{The sum is in $\mathcal W(C,C/D)$.} All $\pt_i$ in (d) give $\om$ or $1/\rho\lesssim\om$. The first slot is clear from \eqref{e:absmom}, \eqref{e:mom}. For the second we need $\la\pt_u$ of the coefficients.
\begin{itemize}
\item[] $00$: $\la\pt_t\mathcal M^{00}=O(\la^{-1})$. The dipole term is $-\pt_k[\mathcal M_k(t-r)/r]=n_k\pt_t\mathcal M_k/r+n_k\mathcal M_k/r^2$. Here $\pt_t\mathcal M_k^{00}|_z=\mathcal M^{0k}+O(\om)$, and $\la\pt_u\mathcal M^{0k}=O(\la^{-1})$; and $\la\pt_u$ of $\rho^{-1}\mathcal M_k(u;x_c(u))$ is $O(D^{1/2-\theta/8}\om)$ by \eqref{e:dip}. The quadrupole term is $\lesssim\om^2(D^2+\la)\lesssim D^{-1}$ with all derivatives.
\item[] $0k$: $\la\pt_t\mathcal M^{0k}=O(\la^{-1})$. Dipole: $n_l\pt_t\mathcal M^{0k}_l=n_l\mathcal M^{lk}+O(\om)=O(D^{-1})$, and at $z=x_c(u)$
\[
\rho^{-1}\la\,\pt_u\mathcal M_l^{0k}\lesssim|\mathcal M^{lk}|+\om+|x_c'||\mathcal M^{0k}|=O(D^{-1}).
\]
Here we used
\[
\mathcal M^{0k}=\pt_t\mathcal M^{00}_k+O(\om)=\pt_u[\mathcal M^{00}_k(u;x_c(u))]+x_c'^k\mathcal M^{00}+O(\om)=O(v_*) .
\] Quadrupole: $\lesssim_*\om^2(D^{3/2}+\la)\lesssim_*D^{-3/2}$.
\item[] $jk$: $\mathcal M^{jk}=\frac12\pt_t^2\mathcal M_{jk}^{00}+O(D^{-3/2})=O(D^{-1})$. Dipole: $\lesssim_*\om$. Quadrupole: $\lesssim_*\om^2(D^2b^{-1}+\la)\lesssim_*D^{-1-\theta}$.
\end{itemize}

\emph{The far part.} Let $H_a\in\mathcal W(C,A)+\mathcal F(\Phi)$. At the beginning, by Theorem~\ref{t:field}~(c), $A=C$ and $\Phi=D^{-3+\theta/2}$. By what we proved and Corollary~\ref{c:prod}, with $v_\#\le v_*$, it is also in such a class with
\[
A_{\rm new}\le\frac CD+\ell^C\bigl(\om A+\om v_*+D^{5/2}\Phi A+\Phi+D^4\Phi^2\bigr),\qquad\Phi_{\rm new}\le\ell^C\bigl(\om^2A^2+\om\Phi A+\Phi^2\bigr).
\]
[$e_a$ is a source $D^{-N}\rho^{-2}$ in $u\ge-5\la$ and $D^{-N}\rho^{-4}$ in $u\le-5\la$: negligible.] Four passes give, up to $\ell^C$,
\[
(C,D^{-3+\theta/2})\to(D^{-1/2+\theta/2},D^{-3})\to(D^{-1+\theta/2},D^{-4+\theta})\to(C/D,D^{-5+\theta})\to(C/D,D^{-5}).
\]
From the third pass on, $A\le C/D$ without a logarithm, because all other terms carry a negative power of $D$ beyond $D^{-1}$. This proves (b), with $H_1$ the $\mathcal W$-part of the potential of $(1-\chi)N(H_a)$: its entries are $\ell^C(\om+\ldots)$ and $\ell^C(\om D^{-1}+\om v_*+D^{5/2}D^{-5}D^{-1}+D^{-5})\le D^{-2}$. (c) follows from \eqref{e:dcone}: $|\pt\pt(g/\rho)|\lesssim\om^2A\rho^{-1}+(\om A+|x_c''|A_0)\rho^{-2}+A_0\rho^{-3}$ [the coefficients in \eqref{e:dcone} depend on $x_c'(u)$], where $|x_c''|\le D^{-5/2}$ by (e), and $|\pt\pt f|\lesssim\om\Phi\rho^{-1}+\Phi\rho^{-2}$. (f) is the last statement of Corollary~\ref{c:prod}, together with the bound for the explicit part in step 4 of the proof of Lemma~\ref{l:step}, now with $e_a$ neglected, for the source $(1-\chi)\tau$; we let $U_f:=\Ret[(1-\chi)\tau]$ and put the smooth rest, a potential of slow sources in $\la\le\rho\le2\la$ of size $\rho^{-3}D^{-1}$, with $U_n$ [it is $\lesssim D^{-5/2}\lesssim D^{-1}(D+w)^{-1}$ for $w\le\la$].

\subsection{Proof, third part: the gauge}\label{ss:gauge}
By \eqref{e:LL} for the metric of $H_a$, Bianchi's identity, \eqref{e:bal} and the definition of $e_a$,
\begin{equation}\label{e:gaugeeq}
(\eta-H_a)^{ab}\pt_a\pt_b\mathcal V^n=O(\pt H_a)\pt\mathcal V+O(|\pt\pt H_a|+|\pt H_a|^2)\mathcal V+O(|\pt e_a|+|\pt H_a||e_a|+|\mathfrak c|).
\end{equation}
Apply $\pt^\alpha$, $|\alpha|\le j_0-15$, also. By Theorem~\ref{t:field}~(c) and Proposition~\ref{p:waves}~(c), which hold for $t\le t_2$,
\[
|\pt H_a|\lesssim b^{-1}w^{-1},\qquad |\pt\pt H_a|+|\pt H_a|^2\lesssim b^{-1}w^{-2}+D^{-4}w^{-1}.
\]
[For $w\sim\rho\ge\la$: $D^{-5/2}\rho^{-1}\le b^{-1}\rho^{-1}$, $|\pt H_a|^2\lesssim D^{-5}\rho^{-2}+\rho^{-4}$.] When $\pt^\alpha$ is applied, terms $\pt^\beta\pt\pt H_a\,\pt^{\alpha-\beta}\mathcal V$ with $|\beta|\ge1$ occur. For them Theorem~\ref{t:field}~(c) suffices, since $\pt^\beta\pt\pt H_a=O(\om^3\rho^{-1}+\om^2\rho^{-2}+\rho^{-3})$ for $\rho\ge\la$ and $\om^3\le D^{-4}$. The terms $\pt^\beta H_a\,\pt\pt\pt^{\alpha-\beta}\mathcal V$ with $|\beta|\ge1$ are $\lesssim b^{-1}w^{-1}|\pt\pt^{\alpha'}\mathcal V|$ with $|\alpha'|\le|\alpha|$, since every derivative of $\pt H_a$ keeps the bound $b^{-1}w^{-1}$ and $b\ge1$. They are of the kind of the first term in \eqref{e:gaugeeq}. All these terms contain only orders $\le|\alpha|$ of $\pt^{\alpha'}\mathcal V$, so that the estimates below hold for the sum over $|\alpha|\le j_0-15$.

For $t\le-\la$, and also for $u\le-5\la$, the field does not depend on $t$. Consider the time $t=-2\la$. There \eqref{e:gaugeeq} is elliptic on all of $\R^3$, $\mathcal V=\pt_jH_a^{jn}=O(|x|^{-2})$, $\pt\mathcal V=O(|x|^{-3})$. The coefficients satisfy $|\pt\pt H_a|\lesssim b^{-1}w^{-2}$, without the second term: for $\rho\ge3\la$, that is $u\le-5\la$, the $\mathcal F$-part of $H_a$ and $\pt_u$ of the $\mathcal W$-part vanish, and for $w\lesssim\la$ we have $D^{-4}w^{-1}\le b^{-1}w^{-2}$. Multiply by $\mathcal V$ and integrate. With Hardy's inequality the terms with coefficients are $\lesssim b^{-1}\|\nabla\mathcal V\|^2$, and $\|\nabla\mathcal V\|\lesssim\|w(\pt e_a,e_a,\mathfrak c)\|_{L^2}\lesssim D^{-N+C}$. Derivatives are treated in the same way. For $t\ge-2\la$ we use Lemma~\ref{l:lin} with $H=H_a$. The first term on the right of \eqref{e:gaugeeq} and $b^{-1}w^{-2}\mathcal V$ are taken as $f_1$, and by \eqref{e:LElog} they contribute $\lesssim b^{-1}\ell\,LE$, which is absorbed; beyond $w=D^6$ they and the term $D^{-4}w^{-1}\mathcal V$ are $f_2$ and contribute $\lesssim D^{-4}\int E^{1/2}dt$, by Hardy's inequality. So Gronwall's lemma gives, for $t\le t_2$,
\[
\sum_{|\alpha|\le j_0-15}\sup_tE(\pt^\alpha\mathcal V)^{1/2}\le e^{C\varkappa}D^{-N+C}.
\]
Sobolev's inequality yields $|\pt^\alpha\mathcal V|\le D^{-N+C'}$ for $|\alpha|\le j_0-20$. This is better than \eqref{e:bootV} if $c_2\le\frac12$ and $N_0$ is large. The set of $t_2$ for which \eqref{e:bootV} holds contains $t_2=-\la$, it is closed, and by continuity it is open in $(-\infty,t_1]$. So $t_2=t_1$. For $t\le0$ and $|x|\ge5\la$ we have $u\le-5\la$ and $|\pt^\alpha\mathcal V|\lesssim|x|^{-2-\min(|\alpha|,1)}$; interpolation between this bound and $D^{-N+C'}$ gives the second statement of (a) with a smaller $c_2$. \qed

\section{The past: two balls are set in motion and let go}\label{sec:past}

The comparison field must be retarded, so the pair needs a past. A pair that has been in orbit for ever would have radiated for ever. So we start from rest. For $t\le-\frac58\la$ two balls are held at rest by extra matter, a \emph{hand}. Then the hand sets them in motion, and at $t=-\frac14\la$ it lets go. The angular momentum of the later orbit is stored in the hand from the beginning, because angular momentum is a surface integral at infinity.

\subsection{Statement}\label{ss:pst}
Let $\mu_1,\mu_2\in[2\mu,C_M-1]$ be the masses of the balls at rest. Fix a smooth curve $X_N$ in the plane $x_3=0$, which is a function of $t/\la$ with values of size $D$, which is constant for $t\le-\frac58\la$, a Kepler orbit
\[
X_N''=\mathsf n(X_N),\qquad \mathsf n(X):=-(\mu_1+\mu_2) X/|X|^3\qquad\text{for } t\ge-\tfrac12\la,
\]
and which satisfies $(1+c_1)D\le|X_N|\le(1-c_1)AD$ for a $c_1>0$. Let $\zeta(t)$ and $\zeta_1(t)$ be smooth functions of $t/\la$ with $\zeta=0$ for $t\le-\frac12\la$, $\zeta=1$ for $t\ge-\frac14\la$, and $\zeta_1=1$ for $t\le-\frac16\la$, $\zeta_1=0$ for $t\ge-\frac18\la$.

\begin{theorem}\label{t:past}
For given $N$ and $j_0\ge20$, for $K$ and $J$ large as in Section~\ref{ss:scales}, and for $D\ge D_0$, there are a quiet path $s$ on $(-\infty,0]$ and matter $p_e$ that satisfies the assumptions of Section~\ref{ss:refballs}, such that for the field $H_a=H_a[s,p_e]$ of Theorem~\ref{t:field}:
\begin{enumerate}
\item[(a)] $\pt_m(P[H_a;s]+p_e)^{mn}=\Phi^n[H_a](P[H_a;s]+p_e)+\mathfrak c^n$ with $|\pt^\alpha\mathfrak c|\le D^{-N}$ for $|\alpha|\le j_0$ and $\mathfrak c=0$ for $|x-x_c|\ge5AD$. The path, $p_e$ and $\mathfrak c$ do not depend on $t$ for $t\le-\frac58\la$.
\item[(b)] For $-\frac18\la\le t\le0$ we have $p_e=0$ and the balls are free up to $D^{-N}$: $|\pt_t^j(Z_i-F_i[H_a;s])|\le D^{-N}$, $j\le j_0$. For all $t\le0$ and $j\le J-1$, $|\pt_t^jZ_i|\le CD^{-2}\nu^j$.
\item[(c)] $|M_i-\mu_i|+b^{-1}|S_i|\le D^{-1/2}$. With $X=x_1-x_2$ we have $|\pt_t^j(X-X_N)|\le\om^jD^{1-\theta/4}$ for $j\le j_0$.
\end{enumerate}
\end{theorem}

\subsection{The step of the iteration}\label{ss:pstep}
Let $(s,p_e)$ be given on $(-\infty,0]$, constant for $t\le-\frac58\la$. Let $H=H_a[s,p_e]$, let $F_i$ be the force law of the ball $i$ in $H$, $N_i$ the reaction term \eqref{e:N} for the given path, and
\[
\mathcal F^n:=\Phi^n[H](p_e)-N_1^n-N_2^n .
\]
If $\pt_mp_e^{mn}=\mathcal F^n$, then $P+p_e$ is conserved. For a function $f(t)$ write $f^\natural(t):=f(t)-f(-\la)$. We define a new pair $(\hat s,\hat p_e)$.

\emph{The path.} $\hat X$, $\hat M_i$, $\hat S_i$, $\hat x_c$ are the solutions of
\begin{equation}\label{e:p1}
\hat X''=\zeta\,\mathsf n(\hat X)+\zeta\bigl(F_{v,1}-F_{v,2}-\mathsf n(X)\bigr)+(1-\zeta)X_N'',\qquad \hat M_i'=\zeta F_{M,i},\qquad\hat S_i'=\zeta F_{S,i},
\end{equation}
\begin{equation}\label{e:p2}
16\pi M\,\hat x_c''=16\pi M\,x_c''+\Bigl(\int\mathcal F\,dx\Bigr)^\natural-\mathsf P',\qquad M=M_1+M_2,
\end{equation}
that for $t\le-\frac58\la$ are equal to $X_N$, $\mu_i$, $0$, $0$; and $\hat x_1=\hat x_c+(\hat M_2/\hat M)\hat X$, $\hat x_2=\hat x_c-(\hat M_1/\hat M)\hat X$.

\emph{The hand.} The force $\mathcal F$ acts at the old balls, and the new hand must hold the new ones. So we first transport it. Let $\Omega_t(x):=x+\sum_i\chi_0(4(x-x_i)/D)(\hat x_i-x_i)$, where $\chi_0(y)$ is $1$ for $|y|\le\frac12$ and $0$ for $|y|\ge1$. If $|\hat x_i-x_i|\le D/100$, this is a diffeomorphism. It translates $x_i$ to $\hat x_i$ near the ball, and it is the identity for $|x-x_i|\ge D/4$, $i=1,2$, and for $t\le-\frac58\la$. Let
\[
\hat{\mathcal F}:=(\mathcal F\circ\Omega_t^{-1})\,|\det\pt_x\Omega_t^{-1}| .
\]
It has the same integrals as $\mathcal F$. The momentum of the new hand is prescribed, $\mathsf P(t):=(1-\zeta(t))\mathsf P_0$ with $\mathsf P_0^k:=-\int x^k\mathcal F^0dx$ at $t=-\la$. Its energy $\mathsf E$, dipole $\mathsf D$ and angular momentum $\mathsf J$ are the functions with
\begin{equation}\label{e:p3}
\mathsf E'=\Bigl(\int\hat{\mathcal F}^0\Bigr)^\natural,\quad\mathsf D_k'=\mathsf P^k+\int x^k\hat{\mathcal F}^0,\quad\mathsf J^{kl}{}'=\Bigl(\int(x^k\hat{\mathcal F}^l-x^l\hat{\mathcal F}^k)\Bigr)^\natural,\quad\mathsf E=\mathsf D=\mathsf J=0\ \text{at }t=0 .
\end{equation}
Let $\Bo_1$, $\Bo_2$ be the operators of Lemma~\ref{l:bog} for the ball $|x|\le4AD$, that is with $48AD$ in the place of $b$, and let $\psi$ be their function $\ka$, a radial bump of the size $D$ with $\int\psi=1$. Put
\begin{align}
\bar p^{00}&=\mathsf E\psi-\mathsf D_k\pt_k\psi,\label{e:p4}\\
\bar p^{0j}&=\mathsf P^j\psi+\Bo_1\bigl[\hat{\mathcal F}^0-\pt_t\bar p^{00}-\mathsf P^k\pt_k\psi\bigr]^j-\tfrac12\mathsf J^{kj}\pt_k\psi,\notag\\
\bar p^{jl}&=\Bo_2\bigl[\hat{\mathcal F}-\pt_t\bar p^{0\,\cdot}\bigr]^{jl},\qquad \hat p_e:=\zeta_1\bar p .\notag
\end{align}

\begin{lemma}\label{l:hand}
With the constants $\mathsf c^0:=\int\mathcal F^0$, $\mathsf a^{jl}:=\int(x^j\mathcal F^l-x^l\mathcal F^j)$, both taken at $t=-\la$, and $\mathsf c^l(t):=\int\mathcal F^l-\mathsf P^l{}'$ we have
\begin{equation}\label{e:p5}
\pt_m\bar p^{m0}=\hat{\mathcal F}^0-\mathsf c^0\psi,\qquad\pt_m\bar p^{ml}=\hat{\mathcal F}^l-\mathsf c^l\psi+\tfrac12\mathsf a^{jl}\pt_j\psi .
\end{equation}
All the functions are constant for $t\le-\frac58\la$.
\end{lemma}
\begin{proof}
$\int\bar p^{00}=\mathsf E$ and $\int x^k\bar p^{00}=\mathsf D_k$. Let $f$ be the function in the bracket after $\Bo_1$. Then $\int f=\int\hat{\mathcal F}^0-\mathsf E'=\mathsf c^0$ and $\int x^kf=\int x^k\hat{\mathcal F}^0-\mathsf D_k'+\mathsf P^k=0$. By \eqref{e:B1} and the antisymmetry of $\mathsf J$ this gives the first equation. By Lemma~\ref{l:bog} $\int\Bo_1[f]^j=-\int x^jf=0$ and $\Bo_1[f]$ has no angular momentum. [The first formula holds for $\int f\ne0$ too, since $\int x\psi=0$.] So $\int\bar p^{0j}=\mathsf P^j$, and $\int(x^k\bar p^{0l}-x^l\bar p^{0k})=-\frac12(-\mathsf J^{kl}+\mathsf J^{lk})=\mathsf J^{kl}$. Therefore the vector $\hat{\mathcal F}^l-\pt_t\bar p^{0l}$ has the integral $\mathsf c^l$ and the moment $\int\{x^j(\cdot)^l-x^l(\cdot)^j\}=\mathsf a^{jl}$, and \eqref{e:B2} gives the second equation. For $t\le-\frac58\la$, $H$ does not depend on $t$ in $|x|\le5AD$ by Theorem~\ref{t:field}~(a) [here with $\frac58\la$ in place of $\la$], so $\mathcal F=\hat{\mathcal F}$ is constant, $\zeta=0$, and by the choice of $\mathsf P_0$ and the sign $\natural$ all the derivatives in \eqref{e:p2}, \eqref{e:p3} vanish.
\end{proof}

So a stationary state stays stationary in the iteration, without any condition. We shall see at the end that the constants $\mathsf c^0,\mathsf c^l,\mathsf a^{jl}$ at rest are very small. This is not a matter of choice. It is a property of stationary fields (Lemma~\ref{l:rest}).

\subsection{Bounds}\label{ss:pb}
\begin{lemma}\label{l:bogp}
Let $f$ be supported in $|x|\le4AD$, $|\mathcal K^i\pt_x^kf|\le\nu^i(D^e/w)^kB$ for $i\le J'$, $k\le K'+2$, with $B$ as in Lemma~\ref{l:near}. Then for $|x|\le4AD$ and $i\le J'$, $k\le K'$
\[
|\mathcal K^i\pt_x^k\Bo_1f|\lesssim\nu^i\Bigl(\frac{D^e}w\Bigr)^k\!\int_{|y|\le4AD}\!\frac{B(y)\,dy}{|x-y|^2},\quad|\mathcal K^i\pt_x^k\Bo_2f|\lesssim\nu^i\Bigl(\frac{D^e}w\Bigr)^{k+1}\iint\frac{B(y)\,dy\,dz}{|x-z|^2|z-y|^2}+\ldots,
\]
where the dots stand for the first bound, and for $D^{-3}\int|x||f|$ in the place of the double integral.
\end{lemma}
\begin{proof}
The kernel $\mathsf N(x,y)$ of $\Bo_1$ satisfies $|\pt_x^k\mathsf N|\lesssim|x-y|^{-2-k}$ by its formula, and $\pt_x+\pt_y$ costs a factor $1/D$ by the proof of Lemma~\ref{l:bog}. Cut the integral at $|x-y|\sim w(x)/8$. Near $x$ let $\pt_x$ fall on $f$ or, as $\pt_x+\pt_y$, on $\mathsf N$. Elsewhere it falls on $\mathsf N$ and costs $1/w$. Further, $\mathcal K\Bo_1f-\Bo_1\mathcal Kf$ is the integral of $f$ with the kernel $(W(x)\cdot\pt_x+W(y)\cdot\pt_y+\dive W(y))\mathsf N$. As $|W(x)-W(y)|\lesssim\om|x-y|$ and $V/D=\om$, it has all the bounds of $\mathsf N$ with a factor $\om$, and this can be repeated. The operator $\Bo_2$ is a combination of $\Bo_1$, $\pt\Bo_1\Bo_1$ and $\psi$ times a moment.
\end{proof}

\begin{lemma}[one step]\label{l:pb}
Let $s$ be quiet and let $p_e$ satisfy the assumptions of Section~\ref{ss:refballs}, both up to the orders $J$, $K$. Let also
\begin{equation}\label{e:phyp}
\begin{gathered}
|\pt_t^j(X-X_N)|\le\om^jD^{1-\theta/4}\ (j\le j_0),\qquad|M_i-\mu_i|\le D^{-1/2},\\
|\pt_t^jZ_i|\le C_1D^{-2}\nu^j,\qquad|\pt_t^jM_i'|\le D^{-2-2\theta/5}\nu^j .
\end{gathered}
\end{equation}
Then $(\hat s,\hat p_e)$ has the same properties up to the orders $J-K_1-30$ and $K-K_1-30$, with $K_1$ as in Theorem~\ref{t:field}; the constants $C_0$ in Definition~\ref{d:quiet} and $C_1$ do not change. Moreover $\hat s$ satisfies (c) of Theorem~\ref{t:past}, and there is room: the first bounds in Definition~\ref{d:quiet} hold with a factor $CD^{-e}$, the second ones with $\frac12C_0$, the bounds for $x_c$ with a factor $D^{-\theta/20}$, and \eqref{e:pe} with a factor $CD^{e-\eps}$.
\end{lemma}
\begin{proof}
\emph{The path.} By Theorem~\ref{t:field}~(e), and since $|M_i-\mu_i|\le D^{-1/2}$, the terms $F_{v,1}-F_{v,2}-\mathsf n(X)$, $F_{M,i}$, $F_{S,i}/b$ are $\le3D^{-2-\theta/2}\nu^j$, and $\le3D^{-2-\theta/3}\om^j$ for $j\le2j_0$, with their derivatives. So $\hat X-X_N$ solves a linear equation with coefficients $O(\om^2)$ and a right side $O(D^{-2-\theta/2})$ on an interval of length $\la$. This gives $O(\la^2D^{-2-\theta/2})=O(D^{1-\theta/2})$, and (c), as well as the bounds \eqref{e:phyp} for $\hat s$; there $C_1$ is given by Newton's force and $X_N''$. The first bounds of Definition~\ref{d:quiet} for $\hat v_i$ follow from $|\pt_t^j\hat X''|\lesssim D^{-2}\nu^j=D^{-e}V\nu^{j+1}$, and the second ones from the smoothness of $X_N$ and of $\mathsf n$, by induction on $j$, with constants that depend on $X_N$ and $j_0$ only. We take for $C_0$ twice these constants.

For $x_c$: by \eqref{e:N}, \eqref{e:reac} and Proposition~\ref{p:resp}~(ii)
\[
-\int N_i^l=\mathfrak r_i^l+v_i^l\mathfrak r_i^0=16\pi M_i(F_{v,i}-v_i')^l+O(b^{-1})(F_i-Z_i).
\]
Newton's forces cancel in $\sum_iM_iF_{v,i}$. From $Mx_c=\sum M_ix_i$ we have $Mx_c''-\sum M_iv_i'=\sum_iM_i''(x_i-x_c)+2M_i'(v_i-x_c')$. So
\begin{equation}\label{e:p6}
16\pi Mx_c''+\int\mathcal F^l=\int\Phi^l[H](p_e)+16\pi\sum_i\bigl[M_iF_{v,i}+M_i''(x_i-x_c)+2M_i'(v_i-x_c')\bigr]^l+O(b^{-1}D^{-2}),
\end{equation}
and the term $x_c''$ has disappeared. By \eqref{e:pe} and $|\pt H|\lesssim w^{-2}$
\begin{equation}\label{e:p7}
\int(1+|x|/D)\,|\Phi[H](p_e)|\,dx\lesssim_*D^{-5/2}+b^{-1}D^{-2}.
\end{equation}
So the right side of \eqref{e:p6} is $O(D^{-2-\theta/2})$ up to $D^{C\eps}$. We shall see that $\mathsf P'=O(\om\cdot D^{-1-2\theta/5})$. Hence $\hat x_c''=O(D^{-2-\theta/3})$, $\hat x_c'=O(D^{-1/2-\theta/3})$, with a factor $\nu$ for each derivative, and $\om$ up to the order $2j_0$ since $D^{2ej_0}\le D^{\theta/1000}$. This is less than $v_*$. So $|\hat x_i-x_i|\lesssim D^{1-\theta/4}$, and $\Omega_t$ is defined and has the derivatives of a smooth function of $x/D$. The balls and the hand stay in $|x|\le4AD$.

\emph{The hand.} All bounds in this part are meant with derivatives, where $\pt_t$ or $\mathcal K$ costs $\nu$. The function $\hat{\mathcal F}$ has at the new balls the bounds that $\mathcal F$ has at the old ones: $\Omega_t$ is a translation near the balls, it carries $\mathcal K$ there to the field $\hat{\mathcal K}$ of the new path, and for $w\gtrsim D$ the difference of the two fields is $O(V)\pt_x$ and costs $O(VD^{e-1})=O(\nu)$. So we may estimate $\mathcal F$. We have $F_i-Z_i=O(D^{-2})$ and $F_{M,i}-M_i'=O(D^{-2-2\theta/5})$, so $\mathfrak r_i=O(D^{-2})$ and $\mathfrak r_i^0=O(D^{-2-2\theta/5})$ [$\Lambda$ is diagonal up to $O(b^{-1})$]. So $|N_i^0|\lesssim b^{-3}D^{-2-2\theta/5}$, $|N_i^l|\lesssim b^{-3}D^{-2}$, with support in the ball $i$, and with \eqref{e:p7}
\[
\Bigl|\int\mathcal F^0\Bigr|+D^{-1}\Bigl|\int x\mathcal F^0\Bigr|\lesssim D^{-2-2\theta/5},\qquad\Bigl|\int(x^k\mathcal F^l-x^l\mathcal F^k)\Bigr|\lesssim D^{-1}.
\]
After integration over a time $\la$: $|\mathsf P_0|\lesssim D^{-1-2\theta/5}$, $|\mathsf E|+D^{-1}|\mathsf D|\lesssim D^{-1/2-2\theta/5}$, $|\mathsf J|\lesssim D^{1/2}$. So $|\bar p^{00}|\lesssim D^{-7/2-2\theta/5}$, as \eqref{e:pe} asks, and the terms with $\mathsf P$, $\mathsf J$ in $\bar p^{0j}$ are $\lesssim D^{-7/2}$. Next
\[
|\Phi[H](p_e)|\lesssim D^\eps\bigl(D^{-7/2}w^{-2}+D^{-2}w^{-4}\bigr),
\]
and the integrals of Lemma~\ref{l:bogp} give for this source $\lesssim_*D^{-7/2}w^{-1}+D^{-2}b^{-1}w^{-2}$, and for the sources $N_i$: $\lesssim D^{-2}w^{-2}$ for $\Bo_1$, and the same with a factor $D^e$ for $\Bo_2$. The source $\pt_t\bar p^{00}+\mathsf P\cdot\pt\psi$ is $\lesssim_*\om D^{-7/2}+D^{-5}$ and gives $\lesssim_*D^{-4}$. Finally $\pt_t\bar p^{0j}=\mathcal K\bar p^{0j}-W\cdot\pt\bar p^{0j}$ is $\lesssim_*\om D^{-7/2}+(\om+Vw^{-1})D^{-2}w^{-2}$, and $\Bo_2$ gives $\lesssim_*D^{-4}+D^{-3}w^{-1}+D^{-5/2}w^{-2}$, where $D^{-3}w^{-1}\le D^{-1/4}(D^{-7/2}+D^{-2}w^{-2})$. In sum
\[
|\bar p^{0j}|+|\bar p^{jl}|\lesssim D^e\bigl(D^{-7/2}+D^{-2}w^{-2}\bigr),
\]
where the terms with $\lesssim_*$ have been absorbed by $b^{-1}$ or $D^{-1/2}$. As $D^e$ times a constant is less than $D^\eps$, \eqref{e:pe} follows, for $\bar p^{00}$ with a factor $CD^{-3\theta/20}$. The multiplication with $\zeta_1$ costs a constant.
\end{proof}

\subsection{Convergence}\label{ss:pc}
Start with $s^{(0)}$: $X=X_N$, $M_i=\mu_i$, $S_i=0$, $x_c=0$, and $p_e^{(0)}=0$, and let $(s^{(n+1)},p_e^{(n+1)})$ be the new pair for $(s^{(n)},p_e^{(n)})$. Take $n_1$ steps, and one more for the comparison \eqref{e:p8}. At the end we need orders $\ge K_1+2j_0+3n_1+100$ in $x$ and as many more as Theorem~\ref{t:field} asks for in $t$. Start with orders that are larger than these by $(K_1+30)(n_1+1)$. [So we choose $n_1$ and the power $N'$ in Theorem~\ref{t:field} first, then $n_0$ and $K_1$, then the final and the first number of orders in $x$. The number $K$ in $\eps=\theta/(1000K)$ is the first one. The number of orders in $t$ is chosen after $\eps$ and $e$.] By Lemma~\ref{l:pb} all pairs have the properties stated there. For two pairs let $\eta$ be the least number such that the following holds. The differences of $x_i$, $v_i$, $S_i$, of the derivatives of $v_i$, $S_i/b$ and of those of $x_c$ are at most $D^{-\theta/8}\eta$ in the units of Section~\ref{ss:param}; for $x_c^{(j)}$ the unit is $v_*\om^{j-1}$. The differences of $M_i$ are at most $D^{-1/2-3\theta/8}\eta$, and those of $\pt_t^jM_i'$ at most $\nu^jD^{-2-3\theta/8}\eta$. The differences of $p_e$ are at most $\eta$ times the bounds \eqref{e:pe}, at points that move with the balls.

\begin{lemma}\label{l:pc}
One step maps differences of size $\eta$ to differences of size $D^{-\theta/10}\eta$, with a loss of $K_1+30$ orders.
\end{lemma}
\begin{proof}
Join the two pairs by a segment $\varkappa'\in[0,1]$ [in the variables $X,x_c,M_i,S_i$; $p_e$ is joined at points that move with the balls] and differentiate all formulas with respect to $\varkappa'$. All pairs on the segment satisfy the assumptions of Lemma~\ref{l:param}: a convex combination, and the products in $x_i=x_c\pm(M_j/M)X$, change the bounds by constant factors at most, and for this there is room by Lemma~\ref{l:pb}; $D\le|X|\le AD$ holds because both $X$ are near $X_N$. By Lemma~\ref{l:param} the derivative of $F_i$ minus that of Newton's law is $\lesssim_*D^{-2-\theta/2}\eta$. Now we follow the proof of Lemma~\ref{l:pb}. In \eqref{e:p1} the term $\mathsf n(\hat X)$ belongs to the unknown. The inhomogeneous terms change by $\lesssim_*D^{-2-\theta/2}\eta$; the change of $(M_1+M_2-\mu_1-\mu_2)X|X|^{-3}$ is smaller, $\lesssim D^{-5/2}\eta$. In particular $\hat M_i'$ changes by $\lesssim_*D^{-2-\theta/2}\eta\le D^{-\theta/10}D^{-2-3\theta/8}\eta$. In \eqref{e:p6} and \eqref{e:p7} all terms change by $\lesssim_*D^{-2-\theta/2}\eta$. $\mathsf P_0$ contains the reactions $\mathfrak r_i^0$ and changes by $\lesssim_*D^{-1-3\theta/8}\eta$. It enters \eqref{e:p2} through $\mathsf P'=-\zeta'\mathsf P_0$ only, that is with $\lesssim_*D^{-5/2-3\theta/8}\eta$. So $\hat x_c''$ changes by $\lesssim_*D^{-2-\theta/2}\eta$, which is $D^{-\theta/4}\eta$ in its unit $v_*\om$, and the other parts of $\hat s$ change by $\lesssim_*D^{-\theta/2}\eta$. All this is less than $D^{-\theta/10}D^{-\theta/8}\eta$. The source $\mathcal F$ consists of $\Phi[H](p_e)$, where we found a factor $b^{-1}$ or $D^{-1/2}$ in comparison with \eqref{e:pe}, and of $N_i$, which is linear in $\mathfrak r_i=\Lambda(F_i-Z_i)$. The latter changes by the change of the paths in natural units, that is by $\lesssim_* D^{-2}\cdot D^{-\theta/8}\eta$, and by $\lesssim_*D^{-2-3\theta/8}\eta$ in the component $0$. At points that move with the balls the same is true for $\hat{\mathcal F}$, because $\Omega_t$ carries the old balls to the new ones, for each value of the parameter; the bounds for $\pt_{\varkappa'}\Omega_t$ on the scale $D$ are $\lesssim D\cdot D^{-\theta/8}\eta$. So $\hat p_e$ changes by $\lesssim_* D^{-\theta/8}\eta$ in the units of \eqref{e:pe}, where the factor $D^\eps$ in \eqref{e:pe} again absorbs $D^e$.
\end{proof}

Let $s:=s^{(n_1)}$, $p_e:=p_e^{(n_1)}$. The first difference has $\eta\le D^{\theta}$, so
\begin{equation}\label{e:p8}
\text{the pair }(s,p_e)\text{ and the new pair }(\hat s,\hat p_e)\text{ differ by }\eta\le D^{-(n_1-10)\theta/10}.
\end{equation}
From now on we call a quantity \emph{tiny} if it is at most $D^{C-n_1\theta/10}$ or $D^{C-N'}$, with $C$ independent of $n_1$, $N'$, where $D^{-N'}$ is the bound for $e_a$ in Theorem~\ref{t:field}~(d). So by \eqref{e:p5}, with $\bar p$ formed from $(s,p_e)$,
\begin{equation}\label{e:p9}
\pt_m\bigl(P[H_a;s]+\bar p\bigr)^{mn}=\Phi^n[H_a](P[H_a;s]+p_e)+\mathfrak c_1^n+(\hat{\mathcal F}-\mathcal F)^n,\quad\mathfrak c_1^0=-\mathsf c^0\psi,\quad\mathfrak c_1^l=-\mathsf c^l\psi+\tfrac12\mathsf a^{jl}\pt_j\psi,
\end{equation}
$\hat{\mathcal F}-\mathcal F$ is tiny because $\hat x_i-x_i$ is, and it is zero for $t\le-\frac58\la$; $\zeta_1\bar p-p_e$ is tiny, and by \eqref{e:p2} $\mathsf c^l(t)-\mathsf c^l(-\la)$ is tiny.

\subsection{The rest state}\label{ss:prest}
\begin{lemma}\label{l:rest}
$\mathsf c^0$, $\mathsf c^l$ and $\mathsf a^{jl}$ are tiny.
\end{lemma}
\begin{proof}
Consider $t=-\la$. There $H=H_a$ does not depend on $t$, on all of $\R^3$, and $\zeta_1=1$. We have
\[
\Delta H^{mn}=-\tau^{mn},\qquad\tau=N(H)+P+p_e-e_a=O(|x|^{-4}),
\]
so $H^{mn}=\mathsf m^{mn}/(4\pi|x|)+O(|x|^{-2}\log|x|)$ and this may be differentiated. Let $\mathcal V^n=\pt_jH^{jn}$. Then $\mathcal V=O(|x|^{-2})$. By \eqref{e:LL}, Bianchi's identity, \eqref{e:p9} and the definition of $e_a$
\begin{equation}\label{e:r1x}
\Delta\mathcal V^n=-\mathfrak c_1^n+g^n+\pt_je_a^{jn}+g_1^n,\qquad |g|\lesssim|H||\pt\pt\mathcal V|+|\pt H||\pt\mathcal V|+(|\pt\pt H|+|\pt H|^2)|\mathcal V|,
\end{equation}
where $g_1$ is tiny, with the decay $|x|^{-6}$. Let $\mathfrak c_*:=|\mathsf c^0|+|\mathsf c^l|+D^{-1}|\mathsf a|$ and $\Xi:=\sup(D+|x|)^2|\mathcal V|<\infty$. In a ball of radius $w(x)/4$ about $x$, scaled to the unit ball, \eqref{e:r1x} is an elliptic equation for $\mathcal V$ with leading coefficients $\delta_{jk}+O(b^{-1})$ and bounded coefficients that are H\"older continuous. The interior estimates of Schauder \cite[Theorem 6.2]{GT} give
\[
w|\pt\mathcal V|+w^2|\pt\pt\mathcal V|\lesssim(D+|x|)^{-2}\Xi+w^2D^{-3}\mathfrak c_*1_{|x|\le5AD}+\text{tiny}\cdot(D+|x|)^{-3/2}.
\]
Because of $|H|\lesssim w^{-1}$, $|\pt H|\lesssim w^{-2}$, $|\pt\pt H|\lesssim w^{-3}$,
\begin{equation}\label{e:r2x}
|g|\lesssim w^{-3}(D+|x|)^{-2}\Xi+w^{-1}D^{-3}\mathfrak c_*1_{|x|\le5AD}+\text{tiny}\cdot w^{-3}(D+|x|)^{-3/2}.
\end{equation}
So $\int|g|\lesssim\ell D^{-2}\Xi+D^{-1}\mathfrak c_*$ and $\int|x||g|\lesssim\ell D^{-1}\Xi+\mathfrak c_*$, up to tiny terms.

\emph{First moments of the equation.} Since $\mathcal V=O(|x|^{-2})$ and $\pt\mathcal V=O(|x|^{-3})$, $\int\Delta\mathcal V^n=0$. With $\int\mathfrak c_1^n=-\mathsf c^n$ this gives $|\mathsf c^n|\lesssim\ell D^{-2}\Xi+D^{-1}\mathfrak c_*+\text{tiny}$.
Next $\mathcal V^l=\mathsf m^{jl}\pt_j(4\pi|x|)^{-1}+O(|x|^{-3}\log|x|)$ for $|x|\to\infty$, so
\[
\int x^k\Delta\mathcal V^l=\lim_{R\to\infty}\oint_{|x|=R}(x^k\pt_r\mathcal V^l-n^k\mathcal V^l)=\mathsf m^{kl},
\]
which is \emph{symmetric}. Also $\int x^k\pt_je_a^{jl}=-\int e_a^{kl}$ is symmetric, and the part of $\int x^k\mathfrak c_1^l$ that is antisymmetric in $k,l$ is $-\frac12\mathsf a^{kl}$. Hence $|\mathsf a|\lesssim\int|x||g|+\text{tiny}\lesssim\ell D^{-1}\Xi+\mathfrak c_*+\text{tiny}$.

\emph{The bound of $\Xi$.} $\mathcal V$ is the Newtonian potential of the right side of \eqref{e:r1x} with the opposite sign. The potential of $\pt_je_a^{jn}$ is, after an integration by parts, $\lesssim\text{tiny}\int|x-y|^{-2}(1+|y|)^{-4}dy\lesssim\text{tiny}\cdot(1+|x|)^{-2}$. For the other terms we argue as follows. For $|x|\le8AD$ it is $\lesssim D^{-1}\mathfrak c_*+\int|g(y)||x-y|^{-1}dy+\text{tiny}$, and by \eqref{e:r2x} the integral is $\lesssim\ell b^{-1}D^{-2}\Xi+D^{-1}\mathfrak c_*$. For $|x|\ge8AD$ use that the integral of the right side of \eqref{e:r1x} without $\pt_je_a^{jn}$ is zero, and subtract $|x|^{-1}$ from the kernel $|x-y|^{-1}$. The result is
\begin{multline*}
\lesssim|x|^{-2}\int_{|y|\le|x|/2}|y|\,(|\mathfrak c_1|+|g|)dy+\int_{|y|\ge|x|/2}\Bigl(\frac{|g|}{|x-y|}+\frac{|g|}{|x|}\Bigr)dy+\text{tiny}\cdot|x|^{-2}\\
\lesssim|x|^{-2}\bigl(D\mathfrak c_*+\ell D^{-1}\Xi\bigr)+\text{tiny}\cdot|x|^{-2}.
\end{multline*}
Therefore $\Xi\lesssim D\mathfrak c_*+\ell b^{-1}\Xi+\text{tiny}$, that is $\Xi\lesssim D\mathfrak c_*+\text{tiny}$. Insert this above: $\mathfrak c_*\lesssim\ell D^{-1}\mathfrak c_*+\text{tiny}$.
\end{proof}

\begin{remark}
The antisymmetric tensor $\mathsf a$ is a torque and $\mathsf c^l$ is a force. The lemma says that in a stationary field that is regular at infinity no torque and no force can be left over. The symmetry of $H^{jk}$ is essential.
\end{remark}

\subsection{The balls are let go}\label{ss:pgo}
\begin{lemma}\label{l:go}
For $-\frac14\la\le t\le0$ the matter $\bar p$, $p_e$ and the reactions $\mathfrak r_1$, $\mathfrak r_2$ are tiny.
\end{lemma}
\begin{proof}
There $\zeta=1$ and $\mathsf P=0$. By \eqref{e:p1} and \eqref{e:p8}, $F_{M,i}-M_i'$ and $F_{S,i}-S_i'$ are tiny, and $F_{v,1}-v_1'=F_{v,2}-v_2'=:h$ up to a tiny error. Since $\mathsf c^l(t)=\int\mathcal F^l$ is tiny by \eqref{e:p2}, \eqref{e:p8} and Lemma~\ref{l:rest},
\[
(16\pi M+O(b^{-1}))h=-\int\Phi[H_a](p_e)+\text{tiny}.
\]
So $\mathcal F$ is, up to a tiny part, a linear function of $p_e$ at the same time. $\mathsf E$, $\mathsf D$, $\mathsf J$ are integrals of linear functions of $p_e$ over $[t,0]$, up to tiny terms, because the constants subtracted in \eqref{e:p3} are tiny. Let $\Pi$ be the least number such that on $[-\frac14\la,0]$ $p_e$ satisfies \eqref{e:pe} with the factor $\Pi$, for a given number of orders. The proof of Lemma~\ref{l:pb}, where now all of $\mathcal F$ is estimated as $\Phi[H](p_e)$ was, shows that $\bar p$ satisfies it with $D^{-\theta/4}\Pi+\text{tiny}$ for a number of orders that is smaller by $3$: the forces are now $\lesssim_*b^{-1}D^{-2}\Pi$, and so are $\mathsf E/\la$, $\mathsf D/(\la D)$ and $\mathsf J/(\la D)$. As $p_e=\zeta_1\bar p+\text{tiny}$, we may repeat this $n_1$ times.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:past}]
Let $n_1$ and $N'$ be large depending on $N$, $\theta$. By \eqref{e:p9}
\[
\pt_m(P+p_e)^{mn}-\Phi^n[H_a](P+p_e)=\mathfrak c_1^n+(\hat{\mathcal F}-\mathcal F)^n+\pt_m(p_e-\zeta_1\bar p)^{mn}+\pt_m((\zeta_1-1)\bar p)^{mn}.
\]
The first term is tiny by Lemma~\ref{l:rest} and since $\mathsf c^l(t)-\mathsf c^l(-\la)$ is tiny. The second and the third are tiny by \eqref{e:p8}. The last one lives in $t\ge-\frac16\la$ and is tiny by Lemma~\ref{l:go}. The statement on derivatives holds because all bounds include derivatives, and $\pt_t$, $\pt_x$ cost less than $1$. This is (a). (b) follows from Lemma~\ref{l:go} and \eqref{e:reac}, and (c) from Lemma~\ref{l:pb}.
\end{proof}

\section{The exact solution stays next to the comparison field}\label{sec:exact}

We now let the pair go at $t=0$ and solve the equations exactly. The main point is that the exact solution stays within $D^{-N+C}$ of a comparison field for the whole time $\varkappa D^4$, although a small error in the position of a free pair would grow from one revolution to the next. We do not compare two free pairs. The comparison path is steered so that it stays near the true path.

\subsection{Statement}\label{ss:xst}
Let $\hat s$ be the path and $\hat H=H_a[\hat s,p_e]$ the field of Theorem~\ref{t:past} on $(-\infty,0]$. The exact system is
\begin{equation}\label{e:x1}
(\eta-H)^{ab}\pt_a\pt_bH=-P[H;s]+\cQ(H)[\pt H,\pt H],\qquad x_i'=v_i,\quad (v_i,M_i,S_i/b)'=Z_i=F_i[H;s].
\end{equation}
Here $F_i[H;s]$ is the free law of Proposition~\ref{p:resp}~(iii), with $c_i=c_i^N$ of \eqref{e:ci}, and $\si_i$ solves \eqref{e:sig} for $t\ge0$ and starts with the value of the comparison field at $t=0$. [$c_i'$ is a function of $(s,Z)$ with $|\pt c_i'/\pt Z|\lesssim D^{-1}$, so \eqref{e:r4} determines $Z$ uniquely.] The balls are free, so $P$ is conserved.
Let $s_0\ge10$ and $j_0\ge2s_0+100$. An orbit is called \emph{admissible} on $[0,t_1]$ if
\begin{equation}\label{e:adm}
\tfrac54D\le|x_1-x_2|\le\tfrac45AD,\qquad|x_c'|\le\tfrac12v_*,\qquad|M_i-\mu_i|\le\tfrac12\mu,\qquad|S_i|\le\tfrac12 .
\end{equation}

\begin{theorem}\label{t:exact}
There is a constant $C$ that depends on $s_0$, $\theta$, $\varkappa$, $A$, $\mu$, $C_M$ but not on $N$, with the following property. Let $N\ge N_0(s_0,j_0)$ and $D\ge D_0$. There is a quiet path $s_q$ on $(-\infty,t_*]$, equal to $\hat s$ for $t\le-\frac1{16}\la$, with the field $H_q:=H_a[s_q,p_e]$, and there are data at $t=0$ with $\mathcal V=0$, $\pt_t\mathcal V=0$ and
\begin{equation}\label{e:x2}
|\pt^\alpha(H-H_q)|\le D^{-N+C}(1+|x|)^{-3/4-\min(|\alpha|,1)}\qquad(\pt^\alpha=\pt_x^\beta\text{ or }\pt_x^\beta\pt_t,\ |\alpha|\le s_0+2,\ t=0),
\end{equation}
and a smooth solution $(H,s)$ of \eqref{e:x1} on $[0,t_*]$, $s(0)=s_q(0)$, where $t_*=\varkappa D^4$ or the first time at which the orbit is no longer admissible. It satisfies $G=8\pi T$, with $T=0$ outside the balls $|x-x_i|<b/12$. The path $s_q$ satisfies (c) of Theorem~\ref{t:past} on $[-\la,0]$, up to a constant factor, and the assumption \eqref{e:bal} of Proposition~\ref{p:waves} with $N/3$ in place of $N$. For $0\le t\le t_*$
\begin{equation}\label{e:x3}
|\pt^\alpha(H-H_q)|\le D^{-N+C}\ (|\alpha|\le s_0-2),\qquad|\pt_t^j(s-s_q)|\le D^{-N+C}\ (j\le s_0-2).
\end{equation}
\end{theorem}

A quantity is \emph{tiny} in this section if it is at most $D^{-N+C}$ with such a $C$. We take for $N$ in Theorems~\ref{t:field}, \ref{t:past} a number that is larger by a constant factor, which depends on $c_2$ in Proposition~\ref{p:waves}~(a) only, and use this freely.

\subsection{The data}\label{ss:data}
By \eqref{e:LL} and \eqref{e:x1}, $\mathcal V^n=\pt_mH^{mn}$ and $\pt_t\mathcal V^n$ are at $t=0$
\[
\mathcal V^n=\pt_tH^{0n}+\pt_jH^{jn},\quad\pt_t\mathcal V^n=\pt_j\pt_tH^{jn}+\tfrac1{1+H^{00}}\bigl[(\delta-H)^{jk}\pt_j\pt_kH^{0n}-2H^{0j}\pt_j\pt_tH^{0n}+P^{0n}-\cQ^{0n}\bigr].
\]
By \eqref{e:ansatz} the components $P^{0n}=p_q^{\circ\,0n}+\pi^{0n}$ depend on $s$ and $\si$ only, and not on $H$. The path $s_q$ and the field $H_q$ for $t\le0$ are defined in Section~\ref{ss:steer} without reference to $H$. We look for $H=H_q+h$ with $h^{jk}=\pt_th^{jk}=0$, $h^{0n}=:z^n$, $\pt_th^{0n}=-\mathcal V_q^n-\pt_jh^{jn}$, where $\mathcal V_q$ belongs to $H_q$. Then $\mathcal V=0$, and $\pt_t\mathcal V=0$ becomes
\[
\begin{gathered}
\Delta z^n=f^n+\mathsf G^n(z),\qquad|f|\lesssim D^{-N}(1+|x|)^{-11/4},\\
|\mathsf G(z)|\lesssim|H_q||\pt^2z|+|\pt H_q||\pt z|+|\pt^2H_q||z|+|\pt z|^2+|z||\pt^2z|,
\end{gathered}
\]
up to terms of the same kind with factors $\mathcal V_q$. Here $f$ consists of $\pt\mathcal V_q$ and $e_a$, and Proposition~\ref{p:waves}~(a) gives its bound, since \eqref{e:bal} holds for $s_q$ and $t\le0$ with $N$ [Lemma~\ref{l:sq}; $n=0$ for $t<0$].
Consider the norm $\sup(w^{3/4}|z|+w^{7/4}|\pt z|+w^{11/4}|\pt^2z|)$ plus the H\"older norm of $\pt^2z$ on the scale $w$. The map $\Delta^{-1}$ is bounded from the weight $w^{-11/4}$ to this norm, uniformly in $D$, because $\int|x-y|^{-1}|y|^{-11/4}dy\lesssim|x|^{-3/4}$ for each centre, and by Schauder's estimate \cite[Theorem 6.2]{GT}. At $t=0$ we have $|\pt^kH_q|\lesssim w^{-1-k}$ for $k\le2$ [for $\rho\ge5\la$ the field is static, and for $\rho\le5\la$ use Theorem~\ref{t:field}~(c) and $D^{-3+\theta/2}\le\la^{-1}$], so $z\mapsto\Delta^{-1}(f+\mathsf G(z))$ is a contraction in a ball of radius $D^{-N+C}$. This gives \eqref{e:x2}, with higher derivatives by elliptic regularity. If we first replace $H_q$, $\pt_tH_q$, $\si_i$ at $t=0$ by smooth functions that differ from them by $D^{-2N}$, all data are smooth [for $H_q$ take a convolution with a very small radius: the differences decay like the next derivatives of $H_q$, so the bound for $f$ is kept; for $\si_i$: contract it a little towards the centre of the ball, then take a convolution; this keeps $\int\si_i=0$ and the support in the ball].

\begin{lemma}[local existence]\label{l:loc}
With these data \eqref{e:x1}, together with \eqref{e:sig} for $\si_1$, $\si_2$, has exactly one smooth solution on a short interval. It can be continued as long as the orbit is admissible, the norm of $\pt H$ in $H^{s_0}(\R^3)$ is bounded, and $|H|\le\frac12\delta_0$, $|v_i|\le b^{-1}$, $\de\le\frac12b^{-1}$, $\bn{\si_i}_{s_0}\le\frac12b^{-1}$ hold, where $\de$ is formed with the index $s_0$.
\end{lemma}
\begin{proof}
Here $D$ is fixed, and constants may depend on it.

\emph{The source.} Let $H$, $s$, $\si$ be given at one time. Proposition~\ref{p:resp}~(iii) with the index $s_0$ gives $Z_i=F_i$ and $\varsigma_i$, and then $\tau_i$ and $P$. It uses $H$ in $H^{s_0+1}$ and $\pt_tH$ in $H^{s_0}$ near the ball, and $\si_i\in\mathcal H_{s_0}$. It gives $\varsigma_i,P_i\in\mathcal H_{s_0}$ as functions of $\xi=x-x_i(t)$, and a translation does not change the norm. So $P$ is not local in space, but it costs no derivative.

\emph{Iteration.} Consider $(H,s,\si)$ on $[t_0,t_0+\delta]$ with the given data at $t_0$, for which $\pt H$ in $H^{s_0}$ and $\si_i$ in $\mathcal H_{s_0}$ are bounded by twice their initial bounds. From such functions we get new ones: $\hat H$ is the solution of the linear equation $(\eta-H)^{ab}\pt_a\pt_b\hat H=-P+\cQ(H)[\pt H,\pt H]$, and $\hat s$, $\hat\si$ are the integrals of $v_i$, $Z_i$ and of $D_t\hat\si_i=\varsigma_i$. The bounds are kept if $\delta$ is small. [Apply $\pt_x^\alpha$, $|\alpha|\le s_0$, to the linear equation, multiply by $\pt_t\pt_x^\alpha\hat H$ and integrate. As $s_0\ge10$, in each product all factors but one are bounded by Sobolev's inequality, and the last one is in $L^2$. So the energy grows at most by a factor $1+C\delta$ and a term $C\delta$. For the existence of $\hat H$ approximate the coefficients and the right side by smooth functions. For local existence with fewer derivatives see \cite{HKM}.] Two elements are compared in the norms with the index $s_0-1$. If the centres $x_i$ differ, the differences of $H(t,x_i+\xi)$ and of the translated sources cost one derivative, which is available. Proposition~\ref{p:resp}~(iv) with the index $s_0-1$ bounds all other differences. So the map is a contraction for small $\delta$. This gives a solution and its uniqueness, and $\delta$ depends on the bounds only.

\emph{Smoothness.} Let $m>s_0$. In \eqref{e:A}, \eqref{e:tau} the matter $\pi$ enters $\Phi[H](\pi)$ without derivatives, and $\Bo_1$, $\Bo_2$ gain one derivative. So if $\tau_i$ has the index $j<m$, then $\varsigma_i=A^0-\ga\si_i$ has the index $j$, too, and $\tau_i=\Bo_2[R]$ has the index $j+1$. No small constant is needed here. After $m-s_0$ steps
\[
\bn{\varsigma_i}_m+\bn{P_i}_m\le C_m\bigl(1+\|\pt H\|_{H^m}+\bn{\si_i}_m\bigr),
\]
where $C_m$ depends on the norms with the index $m-1$. For the iteration this holds with the old element on the right side. By induction on $m$, the energy estimate and Gronwall's lemma bound the index $m$ of all elements of the iteration on the interval $[t_0,t_0+\delta]$ found for the index $s_0$, and so that of the limit. The same estimate for the solution bounds the index $m$ on every interval on which the index $s_0$ is bounded. Derivatives in $t$ follow from the equations.
\end{proof}

By Section~\ref{ss:eqs} $\mathcal V=0$ at all times.

\subsection{The steered path}\label{ss:steer}
The construction of the field $H_a[s]$ costs $K_1$ derivatives of the path $s$. The path must win them back, and for this we take averages over a short past. Fix $\phi\in C_c^\infty((\frac14,1))$ with $\int\phi=1$ and $\int\phi(r)r^ldr=0$ for $1\le l\le J$, and $\phi_2\in C_c^\infty((\frac14,1))$ with $\int\phi_2=1$, $\int r\phi_2=0$. For functions of time put
\[
\mathcal T f(t)=\int_0^1\phi(r)f(t-r/\hat\nu)dr,\qquad\mathcal Af(t)=\int_0^1\phi_2(r)f(t-r/\nu)dr .
\]
Let $|f^{(i)}|\le\nu^iB$ for $i\le m\le J$. Then
\begin{equation}\label{e:PP}
\begin{aligned}
|(1-\mathcal T)f|&\lesssim(\nu/\hat\nu)^mB=D^{-\eps m/(2K_1)}B,\\
|(\mathcal Tf)^{(j)}|&\lesssim(\hat\nu/\nu)^{j-m}\nu^jB\le D^{\eps/2}\nu^jB\qquad(m\le j\le m+K_1).
\end{aligned}
\end{equation}
[Use Taylor's formula to the order $m$, where the moments vanish, and let $j-m$ derivatives fall on $\phi$.]
We write $F[H_q;s_q]$ for the force law \eqref{e:reac} of the comparison field, which does not require that the balls are free. Let
\begin{equation}\label{e:noise}
n=(n_v,n_M,n_S/b):=Z-F[H_q;s_q]\quad(t\ge0),\qquad n:=0\quad(t<0) .
\end{equation}
The path $s_q=(x_q,v_q,M_q,S_q)$ is $\hat s$ for $t\le-\frac1{16}\la$, and later it solves
\begin{equation}\label{e:sq}
x_q'=v_q,\qquad(v_q,M_q,S_q/b)'=\mathcal TF[H_q;s_q]+\mathcal An+m_0,\qquad m_0:=\chi_-\cdot\bigl(\hat Z-\mathcal TF[\hat H;\hat s]\bigr),
\end{equation}
where $\chi_-(t)$ is a function of $t/\la$, $1$ for $t\le-\frac1{16}\la$ and $0$ for $t\ge-\frac1{32}\la$. The right side at the time $t$ contains $F[H_q;s_q]$ and $n$ at times $\le t-1/(4\hat\nu)$ only, and these depend on $s_q$ at earlier times only, by Theorem~\ref{t:field}~(a). So \eqref{e:sq} is solved by integration in steps of length $1/(4\hat\nu)$. By Theorem~\ref{t:past}~(b) and \eqref{e:PP}, $m_0$ is tiny for $t\ge-\frac1{10}\la$, with derivatives. [For $t\le-\frac1{16}\la$ \eqref{e:sq} is an identity.] For $t<0$ we put $s:=s_q$. For the orders $j\le J-1$ we have $|\pt_t^jm_0|\lesssim D^{\eps/2}D^{-2}\nu^j$, by Theorem~\ref{t:past}~(b) and \eqref{e:Flaw}. Interpolation between this bound for $j=J-1$ and the tiny one for $j\le j_0$ shows that $|\pt_t^jm_0|\le D^{-N/2}$ for $j\le j_0+20$, if $J$ is large.

\begin{lemma}\label{l:sq}
Suppose that on $[0,t_1]$ the orbit $s$ is admissible, $\sup|n|\le D^{-N/2+C}$ and $|s-s_q|\le1$. Then $s_q$ is quiet on $(-\infty,t_1]$ and \eqref{e:bal} holds for it with $N/3$.
\end{lemma}
\begin{proof}
We go through the steps of length $1/(4\hat\nu)$ by induction. The hypothesis is that $s_q$ is quiet up to the time $t$ and that \eqref{e:fb} below holds up to $t$. Then \eqref{e:Flaw} holds up to $t$ for the orders $\le J-K_1$. For $t'\le t+1/(4\hat\nu)$ and $j\le J-1$ we have by \eqref{e:PP}
\[
|\pt_t^j\mathcal TF|\lesssim D^{\eps/2}D^{-2}\nu^j,\qquad|\pt_t^j\mathcal An|\lesssim\nu^jD^{-N/2+C},
\]
and $\pt_t^jm_0$ was estimated above. Since $D^{-2}\nu^{j}=D^{-e}V\nu^{j+1}$ and $e>\eps/2$, this gives the first bounds in Definition~\ref{d:quiet} for $D\ge D_0$. For the orders $\le j_0+20$ write $F=F_{\rm N}+E$, where $F_{\rm N}$ is Newton's force, an explicit function of the path $s_q$. At times $\le t$ we have $|\pt_t^jE|\le D^{-2-\theta/3}\om^j$ by \eqref{e:Flaw}, and so $\mathcal TE$ has this bound up to the time $t'$. $F_{\rm N}$ is defined up to $t'$, and by the first bounds, which we have just proved up to $t'$, and \eqref{e:PP} the function $\pt_t^j(\mathcal T-1)F_{\rm N}$ is tiny there. So up to $t'$ $v_{q,i}'$ is Newton's force up to terms that are $\le D^{-2-\theta/4}\om^j$ with $j$ derivatives. From $|X_q|\le2AD$ and $|X_q''|\lesssim D^{-2}$ in an interval of length $\la$ we get $|X_q'|\lesssim V$, and then all constants $C_0$ in the second bounds by induction on $j$: they depend only on $A$, the masses and $j_0$. For $x_c$: in $\sum M_iv_i'$ Newton's forces cancel, and $x_c''$ is by the formula before \eqref{e:p6} a sum of terms $\le D^{-2-\theta/3}\om^{j}\ll v_*\om^{1+j}$; at the time $t$ we have $|x_c'|\le\frac12v_*+\text{tiny}$ by \eqref{e:adm} and \eqref{e:fb}, and until $t'$ $x_c'$ changes by $\lesssim D^{-2-\theta/3}\la\ll v_*$; $D\le|X_q|\le AD$ by \eqref{e:adm} and $|s-s_q|\le1$; $M_{q,i}\in[\mu,C_M]$ and $|S_{q,i}|\le1$, because at the time $t$ they differ from $M_i$, $S_i$ by tiny terms by \eqref{e:fb}, and until $t'$ they change by $\lesssim bD^{-2}\la$; for $t\le0$ the bound for $x_c''$ and the past of $\hat s$ give $|x_c'|\lesssim D^{-\theta/12}v_*$. On $[-\frac1{16}\la,0]$ $X_q-X_N$ solves the same linear equation as in the proof of Lemma~\ref{l:pb}, and (c) of Theorem~\ref{t:past} follows. So $s_q$ is quiet up to $t'$, and Theorem~\ref{t:field} holds up to $t'$. The proof of \eqref{e:fb} uses this and $\sup|n|\le D^{-N/2+C}$ only, so \eqref{e:fb} holds there too, and the induction goes on. Finally the reaction of the balls in $H_q$ is $\Lambda(F-Z_q)$ with $F-Z_q=(1-\mathcal T)F-\mathcal An-m_0$. Its derivatives are $\le D^{-N/2+C}$.
\end{proof}

Let $f:=s-s_q=(f_x,f_v,f_M,f_S)$. From \eqref{e:sq}
\[
(f_v,f_M,f_S/b)'=n-\mathcal An+(1-\mathcal T)F[H_q;s_q]-m_0=n-\mathcal An+\text{tiny}.
\]
The kernel of $1-\mathcal A$ has its zeroth and first moment equal to zero. So its first two primitives have support in $[0,1/\nu]$, and are bounded by $C$, $C/\nu$. From now on $|\cdot|$ for a function of time is the norm in $L^2([0,t_1])$, or everywhere the norm in $L^\infty$. We get
\begin{equation}\label{e:fb}
|f_x|\lesssim\nu^{-2}|n|,\qquad|f_v|+|f_M|+b^{-1}|f_S|\lesssim\nu^{-1}|n|,\qquad|f_v'|\lesssim|n|,\quad|f_M'|\lesssim|n_M|,\quad b^{-1}|f_S'|\lesssim|n|,
\end{equation}
up to tiny terms, and a further derivative replaces $|n|$ by $|n'|+\nu|n|$, $|n_M|$ by $|n_M'|+\nu|n_M|$. For the constant $f_c$, the change of $c_i^N$, we get $|f_c|\lesssim D^{-2}|f_x|+D^{-1}(|f_v|+|f_M|)$, $|f_c'|\lesssim D^{-1/2}|n|$, $|f_c''|\lesssim D^{-1}(|n|+|n'|)$.
\emph{The number $D^{-3}\nu^{-2}=D^{-2e}$ is the reason for the small exponent $e>0$.} It is the effect of the tide $D^{-3}$ on the displacement $f_x$, and it is small because the path is corrected in less than a revolution.

\subsection{The comparison field with the true balls}\label{ss:Hb}
Let $U=H_q-R_1[s_q]-R_2[s_q]$, as in Section~\ref{sec:field}. Let $\Psi_t(x)=x+\sum_i\chi_0\bigl(4(x-x_{q,i})/D\bigr)f_{x,i}(t)$, $\chi_0(y)=1$ for $|y|\le\frac12$ and $0$ for $|y|\ge1$. We compare $H$ with
\begin{equation}\label{e:Hb}
H_b:=R_1[s]+R_2[s]+U\circ\Psi^{-1},\qquad h:=H-H_b .
\end{equation}
The sources of $R_i[s]$ contain no derivative of $s$ besides $v$. Terms that are quadratic in $f$ are at most $D^{-N/2+C}$ times linear ones. We leave them out.

\begin{lemma}\label{l:J}
Let $|\xi|\le\la$, $w=b+|\xi|$, and let $\mathsf d$ stand for $D_t$ [that is, $\pt_t$ at fixed $\xi$] and $\pt_\xi$. Then
\[
R_i[s](t,x_i+\xi)-R_i[s_q](t,x_{q,i}+\xi)=H^b_{q_i}(\xi)-H^b_{q_{q,i}}(\xi)+J_i(t,\xi),
\]
and for each $\xi$, up to tiny terms and for $k\le s_0+2$,
\[
|J_i|\lesssim|n|,\qquad|\pt_\xi^k\mathsf dJ_i|\lesssim b^{-k}w^{-1}|n|,\qquad|\pt_\xi^k\mathsf d\mathsf dJ_i|\lesssim b^{-k}w^{-1}(b^{-1}|n|+|n'|).
\]
For $|x-x_c|=:\varrho\ge\la/16$ and at fixed $x$ the difference $\delta R=R_i[s]-R_i[s_q]$ satisfies
\[
|\delta R|\lesssim\nu^{-1}\varrho^{-1}|n|,\qquad|\pt_x^k\pt\delta R|\lesssim b^{-k}\varrho^{-1}|n|,\qquad|\pt_x^k\pt\pt\delta R|\lesssim b^{-k}\varrho^{-1}(b^{-1}|n|+|n'|),
\]
and $\delta R=0$ for $\varrho\ge2t+4\la$.
\end{lemma}
\begin{proof}
By Section~\ref{ss:pf1}, $J_i$ is the difference of the two functions $I_i$, which are integrals over $\zeta$ of $S_{q(t-\si)}(\xi-\zeta)\kappa_1-S_{q(t)}(\xi-\zeta)\kappa_0$. In the notation of Lemma~\ref{l:LW} the integrand is a smooth function of $\zeta/|\zeta|$, of $q(t),v(t)$, and of the \emph{differences} $q(t-\si)-q(t)$, $v(t-r\si)-v(t)$, divided by $|\zeta|$. It vanishes if the differences vanish. So its linearization in $f$ consists of terms
\[
\pt_qS(\xi-\zeta)\frac{f_q(t-\si)-f_q(t)}{|\zeta|},\qquad S(\xi-\zeta)\frac{f_v(t-r\si)-f_v(t)}{|\zeta|},
\]
and of terms with $f_q(t)$, $f_v(t)$ or $\si f$ and a difference of the quiet path $s_q$; the latter is $\lesssim D^{-2+\theta}\si$. In $L^2_t$ the first terms are $\lesssim\int|S|dy\,|f'|\lesssim|n|$, where $|f_S'|\lesssim b|n|$ is compensated by $\pt_SS=O(b^{-1})$, and $f_c'$ was estimated above. The others are $\lesssim D^{-2+\theta}\nu^{-1}|n|$. A first derivative $D_t$ gives $f'(t-\si)$, $f'(t)$ in place of the difference and so $\int|S(\xi-\zeta)||\zeta|^{-1}d\zeta\,|n|\lesssim w^{-1}|n|$. A first derivative $\pt_\xi$ costs $1/w$ if it falls on $S(\xi-\zeta)$ for $|\zeta|\le|\xi|/4$ or if $|\xi|\le b$. In the remaining part we integrate by parts, and it falls on the functions of $\zeta$, where it gives $|\zeta|^{-2}(f(t-\si)-f(t))$ or $|\zeta|^{-1}f'(t-\si)$; again we get $w^{-1}|n|$. All further derivatives $\pt_\xi$ fall on $S$ and cost $1/b$. A second $D_t$ gives $f''$. [At $t=0$ $f'$ has a jump, which is tiny.] The cut-off $\chi$ in $S_i$ and the term with $(1-\chi)$ in $I_i$ contribute $\lesssim D^{-1/2}|n|$ in the same way.

For $\varrho\ge\la/16$, $\delta R$ is the retarded potential of $\pt_qS\cdot f_q-\pt_yS\cdot f_x$. Integrate $\pt_y$ by parts. As $\int|S|\lesssim1$, $\delta R$ is $\lesssim(|f_q|+|f_v|)\varrho^{-1}+|f_x|\varrho^{-2}$. A first derivative gives $(|f_q'|+|f_v'|)\varrho^{-1}+(|f_q|+|f_v|)\varrho^{-2}+|f_x|\varrho^{-3}\lesssim\varrho^{-1}|n|$ since $\nu\varrho\ge c$, and later ones fall on $S$ or, for a second $\pt_t$, on $f'$. $f=0$ for $t\le0$, and $|x_c(t)-x_c(0)|\le t$.
\end{proof}

\subsection{Noise and matter}\label{ss:noise}
Let $s_0$ be the order of Sobolev norms, and
\[
\mathsf W:=\sum_{|\alpha|\le s_0}b^{|\alpha|}\bigl(\sup_{[0,t_1]}E(\pt_x^\alpha h)^{1/2}+LE(\pt_x^\alpha h)\bigr)
\]
with \eqref{e:LE}. We use the norms $\|\cdot\|$, $\bn\cdot$ of Section~\ref{ss:bog} for the index $s_0$. In the balls \eqref{e:LE} gives, in $L^2_t$,
\begin{equation}\label{e:Wb2}
\|h\|+b\|\pt h\|\lesssim \mathsf W .
\end{equation}

\begin{lemma}\label{l:noise}
Assume $\mathsf W\le D^{-N/2}$ and the assumptions of Lemma~\ref{l:sq}. Let $\delta\pi$ be the difference of $P[H;s]-p_{q_i}^\circ$ and $P[H_q;s_q]-p^\circ_{q_{q,i}}$ in the ball $i$ at equal $\xi$. In $L^2_t$, up to tiny terms,
\[
|n|\lesssim b^{-1/2}\mathsf W,\qquad|n'|\lesssim b^{-1}\mathsf W,\qquad\bn{\delta\pi}\lesssim b^{1/2}\mathsf W .
\]
In $L^\infty_t$ the same bounds hold with a factor $D^C$ on the right.
\end{lemma}
\begin{proof}
\emph{The change of the deviation.} In the ball $i$ let $k_i=H-H_i^\circ$ for $(H,s)$, minus the same for $(H_q,s_q)$, at equal $\xi$. Since $\Psi$ is a translation there and $H_e=0$, $U$ cancels, and by Lemma~\ref{l:J} this difference is
\[
\delta k=h+J_i+J_j+T,\qquad T=\text{change of }R_j[s_q](x_i+\xi)-c_i^N\text{ if }x_i-x_j\text{ and }q_j\text{ are changed by }f.
\]
Put $X:=\|h+J_i+J_j\|+b\|\mathsf d(h+J_i+J_j)\|$. By \eqref{e:Wb2} and Lemma~\ref{l:J}, $X\lesssim \mathsf W+|n|$. Since $R_j=H_j^b+I_j$, we have $T=T'+T''$, where $T''$ is the change of $I_j$ and of the part $O(|x-x_j|^{-2})$ of $H_j^b$, and $T'$ that of $4M_j|x-x_j|^{-1}$ times the matrix in \eqref{e:refb} minus its value at $x_i$. By \eqref{e:Ii} $T''\lesssim D^{-3+\theta/50}|f_x|+\ldots\lesssim D^{\theta/50}|n|$ with $b\,\mathsf dT''$ of the same size, and we include it in $X$:
\begin{equation}\label{e:X}
X\lesssim \mathsf W+D^{\theta/50}|n| .
\end{equation}
$T'$ is the change of the tide. It is not small in this sense, but slow:
\begin{equation}\label{e:T}
\begin{gathered}
T'=\beta\cdot\xi\,\delta^m_0\delta^n_0+O(bD^{-1/2}|n|),\qquad|\beta|\lesssim D^{-3}|f_x|+D^{-2}|f_M|\lesssim D^{-2e}|n|,\\
|\pt_t\beta|\lesssim D^{-1}|n|,\qquad|\pt_t^2\beta|\lesssim D^{-2}(|n|+|n'|).
\end{gathered}
\end{equation}

\emph{The equations for the differences.} All maps of Proposition~\ref{p:resp} are smooth, and we take their linearization at the comparison state, for which $\de$, $\bn\si$, $\bn\varsigma$, $z$, $c'$ are $\lesssim D^{-2+2\theta}$. By Remark~\ref{r:cauchy} the change of $q$ alone contributes at most
\[
D^{-2+2\theta}\bigl(|f_M|+|f_S|+b|f_v|+b|f_c|\bigr)\lesssim D^{-1/4}|n| .
\]
The equations are linear. We split $\delta\si=\si_1+\si_2$, $\delta\varsigma=\varsigma_1+\varsigma_2$ [$\varsigma=D_t\si$], $\delta A^0=a_1+a_2$, where the index $2$ belongs to the inhomogeneity that comes from $T'$, and the index $1$ to all others, that is to $X$, to $\delta Z=(f_v',f_M',f_S'/b)$, $f_c'$ and the term just estimated.

\emph{Part 2.} As in the proof of Lemma~\ref{l:newton}, $\beta$ enters $A^0$ and the reaction $\mathfrak r^0$ only with a factor $b^{-1}$, and $\mathfrak r$ with a factor $O(1)$. It changes slowly, so as in Proposition~\ref{p:quiet} $\bn{\varsigma_2}\lesssim\ga^{-1}\bn{D_ta_2}\lesssim D^{-1/2}|n|$ [the part of $a_2$ with $b\,\pt_t\beta\lesssim D^{-3/4}|n|$ is estimated without the derivative], and also $\bn{D_t\varsigma_2}\lesssim D^{-1/2}(|n|+|n'|)$. [$f=0$ for $t\le0$, so $\varsigma_2$ starts from zero.] Hence the contributions of part 2 to $\delta F$ are $\lesssim D^{-2e}|n|$, to $\delta F_M$ they are $\lesssim b^{-1}|n|$, and $\bn{\si_2}\lesssim b^{1/2}b^{-1}|n|$.

\emph{Part 1.} In $L^2_t$ we have $\bn{\si_1}\le\ga^{-1}\bn{a_1}C$ and $\bn{\varsigma_1}\le C\bn{a_1}$, from \eqref{e:sig} with $\si_1(0)=0$. By \eqref{e:r2} and \eqref{e:r3}, $|f_M'|\lesssim|n_M|$, and since $\Lambda^{-1}$ is diagonal up to $O(b^{-1})$,
\begin{align*}
\bn{a_1}&\lesssim b^{-1}X+|n_M|+b^{-1}|n|+b^{-3/2}\bn{\si_1}+b^{-1/2}\bn{\varsigma_1}\lesssim b^{-1}(X+|n|)+|n_M|,\\
|n_M|&\lesssim b^{-1}X+b^{-1}|n|+b^{-3/2}\bn{\si_1}+b^{-1/2}\bn{\varsigma_1}\lesssim b^{-1}(X+|n|)+b^{-1/2}\bn{a_1} .
\end{align*}
[The first inequality was used with the term $b^{-1/2}\bn{a_1}$ absorbed.] So $\bn{a_1}+|n_M|\lesssim b^{-1}(X+|n|)$. The full noise is
\[
|n|\lesssim b^{-1}X+b^{-3/2}\bn{\si_1}+b^{1/2}\bn{\varsigma_1}+(D^{-2e}+b^{-1})|n|\lesssim b^{-1/2}(X+|n|)+D^{-2e}|n| ,
\]
and with \eqref{e:X} $|n|\lesssim b^{-1/2}\mathsf W$.

\emph{The derivative.} In the same way with $D_t$ applied to all equations. We have $\bn{D_t\varsigma_1}\lesssim\bn{D_ta_1}+\ga\bn{\varsigma_1}$. Let $X'$ be the quantity $X$ for $D_t(h+J_i+J_j+T'')$, with the Sobolev index $s_0-1$. The second time derivative of $h$ is given by \eqref{e:heq} below, where $\|\delta\pi\|\lesssim b^{-5/2}\mathsf W$, so $X'\lesssim b^{-1}\mathsf W+b^{-1+\theta'}|n|+|n'|$ with $b^{\theta'}=D^{\theta/50}$. [We have $\|f\|=b^{-3}\bn f$ in $\mathcal H_{s_0}$, and $\bn{\delta\pi}\lesssim b^{1/2}\mathsf W$ is shown at the end of this proof without use of $n'$. The error $e_b$ in \eqref{e:heq} is estimated in part (I) of the proof of Lemma~\ref{l:eb} by $|n|$ and $|n'|$ only; for $w\sim b$ this gives $b\|e_b\|\lesssim b^{-1+\theta'}|n|+b^{-1}|n'|$. By \eqref{e:Wb2} $b\|\pt_x\pt h\|\lesssim b^{-1}\mathsf W$ with the index $s_0-1$, and the other terms are smaller.] Then
\[
\begin{aligned}
\bn{D_ta_1}+|n_M'|&\lesssim b^{-1}(X'+|n'|)+b^{-1}\bn{a_1},\\|n'|&\lesssim b^{-1}(X'+|n'|)+b^{-3/2}\bn{\varsigma_1}+b^{1/2}\bn{D_t\varsigma_1}+b^{1/2}D^{-1/2}(|n|+|n'|)\\&\lesssim b^{-1/2}(X'+|n'|)+\bn{a_1}+b^{1/2}D^{-1/2}(|n|+|n'|) .
\end{aligned}
\]
Here $D_t\si_1=\varsigma_1$ and $b^{1/2}\ga=1$ were used. The last term of the second line is part 2, and a $D_t$ on a coefficient costs $\om$. So $|n'|\lesssim b^{-3/2}\mathsf W+b^{-1}(X+|n|)\lesssim b^{-1}\mathsf W$.

\emph{The source.} By \eqref{e:r1} and $\bn{\pi_\si}\lesssim b^{1/2}\bn\si$
\[
\bn{\delta\pi}\lesssim X+b|\beta|+b|n|+b^{1/2}\bn{\delta\si}+b^{3/2}\bn{\delta\varsigma}\lesssim \mathsf W+b^{1/2}\mathsf W+b\,\bn{a_1}+b^{3/2}\bn{a_1}\lesssim b^{1/2}\mathsf W .
\]
For $L^\infty_t$ replace \eqref{e:Wb2} by Sobolev's inequality, which gives $D^C\mathsf W$.
\end{proof}

\begin{lemma}\label{l:tder}
Under the same assumptions, in $L^\infty_t$ and up to tiny terms, for $j\le s_0-2$
\[
|n^{(j)}|\le D^C\mathsf W,\qquad |\pt_x^kD_t^{j+1}J_i|\le D^C\mathsf W\ (w\le\la,\ k\le s_0-j),
\]
and $|\pt_x^k\pt_t^{i}h|\le D^C\mathsf W$ everywhere for $i\le j+1$, $i+k\le s_0-1$.
\end{lemma}
\begin{proof}
All norms are suprema in $t$ of norms in $L^2$ in space, and we use Sobolev's inequality only at the end. For $0\le j\le s_0-2$ let ($\mathrm P_j$) be the statement
\[
|n^{(i)}|+\bn{D_t^i\delta\pi}_{s_0-i}+\bn{D_t^i\delta\si}_{s_0-i}+\bn{D_t^i\delta\varsigma}_{s_0-i}+\sum_{k\le s_0-i}\|\pt_x^k\pt\pt_t^{i}h\|_{L^2(\R^3)}\le D^C\mathsf W\quad(i\le j),
\]
with $\pt=(\pt_t,\pt_x)$. ($\mathrm P_0$) is the definition of $\mathsf W$ and Lemma~\ref{l:noise}. First, the proof of Lemma~\ref{l:J} gives
\begin{equation}\label{e:Jhigh}
\begin{aligned}
|\pt_\xi^kD_t^{i+1}J|&\le Cb^{-k}w^{-1}\sup|n^{(i)}|+D^C\sum_{l<i}\sup|n^{(l)}|,\\
\varrho|\pt_x^k\pt\pt_t^i\delta R|&\le Cb^{-k}\sup|n^{(i)}|+D^C\sum_{l<i}\sup|n^{(l)}|,
\end{aligned}
\end{equation}
the first in $w\le\la$ and the second in $\varrho\ge\la/16$; the suprema are over $[0,t_1]$. Indeed a derivative $D_t$ falls on the quiet path or on $f(t-\si)$, and $f^{(l+1)}$ contains $n^{(l)}$. The highest one, $n^{(i)}$, occurs only through $f^{(i+1)}(t-\si)$ and $f^{(i+1)}(t)$, with the same weights as $f'$ in the first derivative $D_t$ in the proof of Lemma~\ref{l:J}; so it has the same factor, now with the supremum in $t$. The function $f^{(l+1)}$ may have a jump at $t=0$, which is at most $\sup|n^{(l)}|$ and lower terms. It is seen only after a further derivative, so $l<i$. Then it gives an integral over the surface $\si=t$, and there we let the derivatives fall on the smooth function $S$ of $\xi-\zeta$.

Let ($\mathrm P_{j-1}$) hold, $1\le j\le s_0-2$. Apply $\pt_x^k\pt_t^{j-1}$, $k\le s_0-j$, to \eqref{e:heq}. This expresses $\pt_x^k\pt_t^{j+1}h$ by $\pt_x^{k'}\pt_t^{i}h$ with $i\le j$ and at most $k+2$ derivatives in $x$ if $i\le j-1$, $k+1$ if $i=j$, all of which are contained in ($\mathrm P_{j-1}$), by $\pt_t^{j-1}\delta\pi$, and by $\pt_t^{j-1}e_b$. The last one contains $n^{(i)}$, $i\le j$, by \eqref{e:Jhigh}, and $n^{(j)}$ only through $f^{(j+1)}$ and $D_t^{j+1}J$ with a coefficient $\lesssim w^{-2}$, or through $f_c^{(j+1)}$ with a smaller one. Now apply $D_t^j$ to the equations for the differences in the proof of Lemma~\ref{l:noise}, with the Sobolev index $s_0-j\ge2$. As in the paragraph on the derivative, $n^{(j)}$ occurs on the right with a coefficient $\lesssim b^{-1/2}+D^{-2e}$, by the first term on the right of \eqref{e:Jhigh}, and is absorbed. [In products of several factors that contain $h$ or $f$ all factors but one are bounded in $L^\infty$, since $s_0\ge10$ and $\mathsf W\le D^{-N/2}$.] All other terms are at most $D^C\mathsf W$. This is ($\mathrm P_j$). The function $h$ itself is bounded by Hardy's inequality, and Sobolev's inequality costs two derivatives.
\end{proof}

\subsection{The error of the comparison field}\label{ss:err}
Put $N_*(H;s):=N(H)-\chi\sum_iN_{\rm fr}(H_i^\circ)$. By the definition of $R_i$ and of $e_a$, and as $p_e=0$ for $t\ge0$,
\[
\Box U=e_a-N_*(H_q;s_q)-\bigl(P[H_q;s_q]-\sum P^\circ_i[s_q]\bigr).
\]
So $h$ satisfies
\begin{equation}\label{e:heq}
\Box h+N(H)-N(H_b)=-\delta\pi-\bigl[N_*(H_b;s)-N_*(H_q;s_q)\circ\Psi^{-1}\bigr]-C_\Psi-e_a\circ\Psi^{-1},
\end{equation}
where $\delta\pi$ is taken at $x-x_i$ in the ball $i$ and $C_\Psi=\Box(U\circ\Psi^{-1})-(\Box U)\circ\Psi^{-1}$.

\begin{lemma}\label{l:eb}
Let $-e_b$ be the sum of the last three terms in \eqref{e:heq}. Up to tiny terms
\[
\sum_{|\alpha|\le s_0}b^{|\alpha|}\|w^{1/2}\pt_x^\alpha e_b\|_{L^2_tL^2(w\le D^6)}\lesssim b^{2/5}|n|+\ell b^{1/2}|n'|\lesssim b^{-1/20}\mathsf W .
\]
\end{lemma}
\begin{proof}
All bounds below are in $L^2_t$ at fixed $\xi$ or fixed $x$, a derivative $\pt_x$ costs at most $1/b$, and then we integrate over space. Note that $\|w^{1/2}w^{-a}\|_{L^2(b\le w\le D)}$ is $\lesssim D$, $\ell^{1/2}$, $b^{-1}$ for $a=1,2,3$. Let $|n|_1:=b^{-1}|n|+|n'|$.

\emph{(I) $|\xi|\le D/8$.} We compare at equal $\xi$. Here $H=H_i^\circ+k_i$ and the change of $k_i$ between $H_q$ and $H_b$ is $J_i+J_j+T$, as in the proof of Lemma~\ref{l:noise}, now with $|T|\lesssim w(D^{-2e}+D^{-1/4})|n|+D^{\theta/50}|n|$, $|\mathsf dT|\lesssim|T|/w$, and
\[
|\mathsf d\mathsf dT|\lesssim\bigl(D^{-1-2e}+D^{\theta/50}w^{-2}\bigr)|n|+wD^{-2}(|n|+|n'|),
\]
where the first term is the second $\xi$-derivative of the tide.
\begin{itemize}
\item[(a)] $N(H_i^\circ)-N_{\rm fr}(H_i^\circ)$ contains $s$ through $q_i$, $q_i'$, $q_i''$, and each term has a factor $q_i'$ or $q_i''$. The terms with $q''$ are $H_i^{\circ}\pt_qH_i^\circ\cdot q''$, those with $q'$ are $w^{-1}\pt_x\pt_qH_i^\circ q'$, $\pt_xH_i^\circ\pt_qH_i^\circ q'$. By \eqref{e:fb} the change is $\lesssim w^{-2}|n|_1+w^{-3}|n|+w^{-1}|f_c''|+w^{-2}|f_c'|$. The norm of the third term is $\lesssim D|f_c''|\lesssim|n|+|n'|$.
\item[(b)] $N(H_i^\circ+k_i)-N(H_i^\circ)$. The change by $J$ is $\lesssim w^{-1}|\mathsf d\mathsf dJ|+w^{-2}|\mathsf dJ|+w^{-3}|J|\lesssim w^{-2}|n|_1+w^{-3}|n|$. The change by $T$ is $\lesssim w^{-3}|T|+w^{-1}|\mathsf d\mathsf dT|\lesssim(w^{-2}+D^{-1-2e}w^{-1}+D^{\theta/50}w^{-3})|n|+D^{-2}(|n|+|n'|)$, with the norm $\lesssim\ell(|n|+|n'|)$. The change by $f_M$, $f_v$, $f_S$ at fixed $k_i$ is $\lesssim w^{-3}|k_i|\nu^{-1}|n|\lesssim D^{-1/4}w^{-2}|n|$, since $|k_i|\lesssim D^{-2+\theta}w$. The change by $f_c$ needs care, because $\pt_cH_i^\circ=1+O(w^{-1})$ does not decay and $f_c$ is large: $|f_c^{00}|\lesssim D^{1-2e}|n|$, $|f_c^{0k}|\lesssim D^{1/2-e}|n|$. But $f_c^{kl}=0$. So the terms without a factor $w^{-1}$ from $H_i^\circ$ are $f_c^{00}\pt_t^2k_i$ and $2f_c^{0k}\pt_t\pt_kk_i$, and a derivative $\pt_t=D_t-v\cdot\pt_\xi$ gives a factor $V$. Both are $\lesssim D^{-2+\theta}w^{-1}|n|$, with the norm $D^{-1+\theta}|n|$. The other terms with $f_c$ are $\lesssim|f_c|w^{-3}|k_i|\lesssim D^{-1+\theta}w^{-2}|n|$.
\item[(c)] $N_{\rm fr}(H_j^\circ)$ changes by $\lesssim D^{-5}|f_x|+D^{-4}|f_q|+D^{-3}|f_c|\lesssim D^{-2}|n|$, and $\|w^{1/2}\|_{L^2(w\le D)}\lesssim D^2$.
\item[(d)] $C_\Psi=2f_v\cdot\pt\pt_tU+f_v'\cdot\pt U+\ldots$ is by \eqref{e:Ub} $\lesssim D^{-2+\theta}(V\nu^{-1}w^{-2}+w^{-1})|n|$, with norm $\lesssim D^{-1+2\theta}|n|$.
\end{itemize}
The sum has the norm $\lesssim\ell(|n|+|n'|)$.

\emph{(II) $w\ge D/8$ and $\varrho\le\la/16$}, at fixed $x$. By Lemma~\ref{l:J} and \eqref{e:refb} the change $\delta H=H_b-H_q$ satisfies
\[
|\delta H|\lesssim\bigl(1+\tfrac1{\nu w}+\tfrac1{\nu^2w^2}\bigr)|n|,\quad|\pt\delta H|\lesssim\tfrac1w(\cdot)|n|,\quad|\pt\pt\delta H|\lesssim\tfrac1w|n|_1+\bigl(\tfrac1{\nu w^3}+\tfrac1{\nu^2w^4}\bigr)|n|,
\]
with the same bracket $(\cdot)$. With $|\pt^kH_q|\lesssim w^{-1-k}$ the change of $N$ is $\lesssim w^{-2}|n|_1+(w^{-3}+\nu^{-1}w^{-4}+\nu^{-2}w^{-5})|n|$, with the norm $\lesssim\ell|n|_1+(D^{-1}+\nu^{-1}D^{-2}+\nu^{-2}D^{-3})|n|$. The changes of $\chi N_{\rm fr}(H_i^\circ)$ are bounded by the same expressions and by $D^{-1}w^{-4}|f_x|+w^{-3}|f_c|$, whose norm is $\lesssim D^{-3}\nu^{-2}|n|$. For $D/8\le|x-x_i|\le D/4$ we must also compare $N_*(H_q)\circ\Psi^{-1}$ with $N_*(H_q)$. By Theorem~\ref{t:field}~(c) $|\pt N_*(H_q)|\le Cw^{-5}$, so the difference is $\lesssim D^{-5}|f_x|$, with the norm $\lesssim D^{-2e}|n|$. By \eqref{e:Ub} $C_\Psi$ is there $\lesssim|f_x|(D^{-1}|\pt\pt U|+D^{-2}|\pt U|)+\ldots\lesssim_*D^{-5+7\theta/20}|f_x|$, with the norm $\lesssim b^{2/5}|n|$.

\emph{(III) $\varrho\ge\la/16$.} $\delta H=\sum\delta R$ is zero for $\varrho\ge2t+4\la$. By Lemma~\ref{l:J} and Proposition~\ref{p:waves}~(c), the change of $N$ is
\[
\lesssim(\varrho^{-1}+\ell^CD^{-5})\varrho^{-1}|n|_1+(D^{-5/2}\varrho^{-1}+\varrho^{-2})\varrho^{-1}|n|+(D^{-4}\varrho^{-1}+D^{-5/2}\varrho^{-2}+\varrho^{-3})\nu^{-1}\varrho^{-1}|n| .
\]
The norm of $\varrho^{-2}$ over $\la\lesssim\varrho\lesssim D^4$ is $\ell^{1/2}$ and that of $\varrho^{-1}$ is $D^4$. So the norm of the sum is $\lesssim\ell|n|_1+D^{-1}|n|$. The explicit part $\chi N_{\rm fr}(H_i^\circ)$ in $\varrho\le2\la$ changes by $\lesssim D^{-1}\la^{-3}(|f_q|+\la^{-1}|f_x|)+\la^{-3}|f_c|$, whose norm is $\lesssim D^{-1/2}|n|$.

By Lemma~\ref{l:noise} $|n|\lesssim b^{-1/2}\mathsf W$ and $|n'|\lesssim b^{-1}\mathsf W$. The part $e_a$ is tiny.
\end{proof}

\subsection{End of the proof}\label{ss:end}
Assume $\mathsf W\le D^{-N/2}$, $\sup|n|\le D^{-N/2+C}$, $|s-s_q|\le1$ and admissibility on $[0,t_1]$. Put $f_1$ for the sum of $\delta\pi$, $e_b$. Write \eqref{e:heq} as
\[
(\eta-H)^{ab}\pt_a\pt_bh=h^{ab}\pt_a\pt_bH_b+\cQ(H)[\pt H,\pt H]-\cQ(H_b)[\pt H_b,\pt H_b]-\delta\pi-e_b ,
\]
apply $b^{|\alpha|}\pt_x^\alpha$, $|\alpha|\le s_0$, and use Lemma~\ref{l:lin}. By Theorem~\ref{t:field}~(c), Proposition~\ref{p:waves}~(c) and Lemma~\ref{l:J}, $H_b$ satisfies $|\pt H_b|\lesssim b^{-1}w^{-1}$ and
\begin{equation}\label{e:ddHb}
|\pt_x^k\pt\pt H_b|\lesssim b^{-k}\bigl(b^{-1}w^{-2}+D^{-4}w^{-1}\bigr),\qquad k\le s_0 .
\end{equation}
\begin{itemize}
\item[(1)] By Lemma~\ref{l:noise} $\sum b^{|\alpha|}\|w^{1/2}\pt^\alpha\delta\pi\|_{L^2L^2}\lesssim b^{1/2}b^{-3/2}\bn{\delta\pi}\lesssim b^{-1/2}\mathsf W$. By Lemma~\ref{l:eb} $e_b$ contributes $b^{-1/40}\mathsf W$ to \eqref{e:lin}. [For $w\ge D^6$ the part $e_a$ is $O(D^{-N}\rho^{-4})$, because $\rho\ge D^6$ implies $u\le-5\la$; it is taken as $f_2$.]
\item[(2)] The terms with $\pt H_b\,\pt\pt_x^\alpha h$, and those from the commutator of $H_b^{ab}\pt_a\pt_b$ with $b^{|\alpha|}\pt_x^\alpha$, are bounded by $b^{-1}w^{-1}b^{|\beta|}|\pt\pt_x^\beta h|$, $|\beta|\le s_0$, because $b^{k-1}|\pt_x^kH_b|\lesssim b^{-1}w^{-1}$ for $k\ge1$. [A second time derivative of $h$ is eliminated by means of the equation; this also gives $b^{-1}$ times the terms $\delta\pi$, $e_b$ of order $\le s_0-1$, which are bounded as in (1).] For $w\le D^6$ they contribute $\ell b^{-1}\mathsf W$ as $f_1$, by \eqref{e:LElog}, and beyond, as $f_2$, less than $D^{-1}\mathsf W$.
\item[(3)] The terms $\pt_x^\beta h\,\pt_x^{\alpha-\beta}\pt\pt H_b$ are, with their factors $b$, at most $(b^{-1}w^{-2}+D^{-4}w^{-1})b^{|\beta|}|\pt_x^\beta h|$. The first part contributes $\ell b^{-1}\mathsf W$ as in (2). The second part is taken as $f_2$, and by Hardy's inequality it contributes $\lesssim D^{-4}\int_0^t\mathsf W(t')dt'$.
\item[(4)] The terms that are quadratic in $h$ contribute $D^C\mathsf W^2$.
\end{itemize}
Let $\mathsf W(t)$ be $\mathsf W$ for the interval $[0,t]$. We have shown
\[
\mathsf W(t)\le C\Bigl[\mathsf W(0)+b^{-1/40}\mathsf W(t)+D^{-4}\int_0^t\mathsf W(t')dt'+D^C\mathsf W(t)^2\Bigr]+\text{tiny}.
\]
$\mathsf W(0)$ is tiny by \eqref{e:x2}, since $f(0)=f_v(0)=0$ gives $H_b=H_q$, $\pt_tH_b=\pt_tH_q$ at $t=0$. The second and the last term are absorbed. Gronwall's lemma on an interval of length $\varkappa D^4$ gives $\mathsf W\le Ce^{C\varkappa}\cdot\text{tiny}$, that is $\mathsf W\le D^{-N+C}$. By Lemma~\ref{l:noise} $\sup|n|\le D^{-N+C}$, and by \eqref{e:fb} $s-s_q$ is tiny. This is better than the assumptions when $N\ge N_0$. The solution is continuous in time with values in the spaces used, and the conditions of Lemma~\ref{l:loc} hold with a margin, because by Lemma~\ref{l:noise} the state differs from the comparison state by tiny terms. So the assumptions hold on $[0,t_*]$. Sobolev's inequality, \eqref{e:fb}, Lemma~\ref{l:J}, Lemma~\ref{l:tder} and the equation \eqref{e:heq} give \eqref{e:x3}. This proves Theorem~\ref{t:exact}. \qed

\begin{remark}
In the wave zone $D^{-4}w^{-1}$ in \eqref{e:ddHb} is the size of the second derivatives of the waves. It gives the factor $e^{C\varkappa}$, which is real: a slow and weak field shifts the phase of a wave by an amount of order one in the time $D^4$. A logarithm in this term would spoil the argument.
\end{remark}

\section{The masses and the spins hardly change}\label{sec:masses}

In this section $(H,s)$ is the exact solution of Theorem~\ref{t:exact} on $[0,t_*]$. We show that $M_i$ changes by less than $D^{-1-1/20}$ and $S_i$ by less than $D^{-1/5}$ in the whole time. Absolute values of the forces would give changes of the order $D^{4}D^{-2-\theta/2}$. The proof uses the frame that falls with the body, and the Killing fields of the ball at rest.

\subsection{The field near a body}\label{ss:mnear}
We write $\varLambda$ for factors that are at most $CD^{C'\theta}$ with an absolute constant $C'$. \emph{We now fix $\theta$ so small that $\varLambda\le D^{1/100}$ for all factors $\varLambda$ below.} A function $f(t,\xi)$ is $O_*(B)$ if $|D_t^j\pt_\xi^kf|\le\varLambda\om^jw^{-k}B$ for $j+k\le k_1$, $w=b+|\xi|$, with a fixed number $k_1$, and $s_0$, $j_0$ are large compared to $k_1$. Let $j\ne i$ be the other body and
\[
\mathsf g:=M_j\nabla\frac1{|x-x_j|}\Big|_{x=x_i}=-\frac{M_j(x_i-x_j)}{|x_i-x_j|^3} .
\]
By Theorem~\ref{t:exact}, \eqref{e:ki} with $H_e=0$, \eqref{e:refb}, \eqref{e:Ii} and \eqref{e:Ub} we have for $|\xi|\le D/8$ and $H_i^\circ=H^\circ_{q_i(t)}(x-x_i(t))$
\begin{equation}\label{e:m1}
H=H_i^\circ+k,\qquad k^{mn}=4\,\mathsf g\cdot\xi\ \delta^m_0\delta^n_0+O_*\bigl(D^{-2}+D^{-5/2}w+D^{-3}w^2\bigr),
\end{equation}
\begin{equation}\label{e:m2}
|v_i'|\lesssim D^{-2},\qquad|M_i'|+b^{-1}|S_i'|\lesssim D^{-2},\qquad|c_i'|\lesssim D^{-5/2},
\end{equation}
and each further derivative costs $\om$.

\subsection{An exact flux law}\label{ss:kbl}
We use Einstein's canonical conservation law in the covariant form of Katz, Bi\v c\'ak and Lynden-Bell \cite{KBL}. Let
\begin{equation}\label{e:Lag}
\mathcal L:=|g|^{1/2}R-\pt_m\mathsf k^m,\qquad \mathsf k^m:=|g|^{1/2}\bigl(g^{ab}\Gamma^m_{ab}-g^{ma}\Gamma^b_{ab}\bigr).
\end{equation}
$\mathcal L=|g|^{1/2}g^{ab}(\Gamma^c_{ad}\Gamma^d_{bc}-\Gamma^c_{ab}\Gamma^d_{cd})$ contains first derivatives of $g$ only and is quadratic in them.

\begin{lemma}\label{l:kbl}
Let $\mathsf z$ be a vector field with components that are affine functions of the coordinates, and
\begin{equation}\label{e:j}
\mathsf j^m_{\mathsf z}:=\frac{\pt\mathcal L}{\pt(\pt_mg_{ab})}\,\pounds_{\mathsf z}g_{ab}-\mathsf z^m\mathcal L,\qquad
\mathsf W^{mc}_{\mathsf z}:=|g|^{1/2}(\nabla^c\mathsf z^m-\nabla^m\mathsf z^c)+\mathsf z^m\mathsf k^c-\mathsf z^c\mathsf k^m .
\end{equation}
Then $\mathsf j_{\mathsf z}^m=2|g|^{1/2}G^m{}_n\mathsf z^n+\pt_c\mathsf W^{mc}_{\mathsf z}$ for every metric $g$.
\end{lemma}
\begin{proof}
We have $\delta(|g|^{1/2}R)=-|g|^{1/2}G^{ab}\delta g_{ab}+\pt_m\vartheta^m$ with $\vartheta^m=|g|^{1/2}(\nabla_a\delta g^{am}-\nabla^m\delta g^a{}_a)$. For $\delta g=\pounds_{\mathsf z}g$ we get $|g|^{-1/2}\vartheta^m=\nabla_a\nabla^a\mathsf z^m-\nabla^m\nabla_a\mathsf z^a+R^m{}_n\mathsf z^n$, so
\[
\vartheta^m-\mathsf z^m|g|^{1/2}R-2|g|^{1/2}G^m{}_n\mathsf z^n=|g|^{1/2}\nabla_a(\nabla^a\mathsf z^m-\nabla^m\mathsf z^a)=\pt_c\bigl(|g|^{1/2}(\nabla^c\mathsf z^m-\nabla^m\mathsf z^c)\bigr).
\]
Under affine changes of coordinates $\Gamma$ is a tensor and $\mathsf k$ a vector density. So $\pounds_{\mathsf z}\mathsf k^m=\pt_c(\mathsf z^c\mathsf k^m)-\mathsf k^c\pt_c\mathsf z^m$. We claim that $\frac{\pt\mathcal L}{\pt(\pt_mg_{ab})}\delta g_{ab}=\vartheta^m-\delta\mathsf k^m$. Since $g^{ab}\delta\Gamma^m_{ab}-g^{ma}\delta\Gamma^b_{ab}=\nabla_a\delta g^{am}-\nabla^m\delta g^a{}_a$, the right side contains $\delta g$ without derivatives. Both sides have the same divergence up to terms without derivatives of $\delta g$, because $\mathcal L$ is of first order. So the coefficients of $\pt_m\delta g_{ab}$ agree, and this is the claim. Therefore $\mathsf j^m_{\mathsf z}=\vartheta^m-\pounds_{\mathsf z}\mathsf k^m-\mathsf z^m|g|^{1/2}R+\mathsf z^m\pt_c\mathsf k^c$, and $\mathsf z^m\pt_c\mathsf k^c-\pounds_{\mathsf z}\mathsf k^m=\pt_c(\mathsf z^m\mathsf k^c-\mathsf z^c\mathsf k^m)$.
\end{proof}

So in the vacuum, for a surface $\Sigma$ that does not move,
\begin{equation}\label{e:flux}
-\frac d{dt}\oint_\Sigma\mathsf W^{0j}_{\mathsf z}n_j\,dS=\oint_\Sigma\mathsf j^j_{\mathsf z}n_j\,dS .
\end{equation}
\emph{Normalization.} For a static metric with $h_{00}=h_{jj}=2M/r$, $h=g-\eta$, to first order $|g|^{1/2}(\nabla^l\mathsf z^0-\nabla^0\mathsf z^l)=2Mn_l/r^2$ and $\mathsf k^l=2Mn_l/r^2$ for $\mathsf z=\pt_t$. So $\oint\mathsf W^{0j}_{\pt_t}n_j=16\pi M$. From $\mathsf j^0-2|g|^{1/2}G^0{}_n\mathsf z^n=\pt_l\mathsf W^{0l}$ we see that $\oint\mathsf W^{0j}_{\pt_k}n_j$ is $-16\pi$ times the momentum.

\emph{Quadratic part.} For $g=\eta+h$, indices moved with $\eta$, $h=h^a{}_a$,
\begin{equation}\label{e:L2}
\mathcal L=\tfrac14\pt_ch\pt^ch-\tfrac14\pt_ch_{ab}\pt^ch^{ab}+\tfrac12\pt_ah_{bc}\pt^bh^{ac}-\tfrac12\pt_ah^{ab}\pt_bh+O(|h||\pt h|^2).
\end{equation}
For a static field with $h_{00}=h_{jj}=2\phi$ this gives
\begin{equation}\label{e:tN}
\mathsf j^j_{\pt_k}=-4\pt_j\phi\,\pt_k\phi+2\delta_{jk}|\nabla\phi|^2+O(|\phi||\nabla\phi|^2).
\end{equation}
[$h=4\phi$. The four terms of \eqref{e:L2} contribute $8$, $-8$, $4$, $-8$ to the coefficient of $\pt_j\phi\pt_k\phi$, and $\mathcal L=-2|\nabla\phi|^2$.]

\subsection{Newton's law with a better error}\label{ss:newt}
\begin{lemma}\label{l:a}
$|v_i'-\mathsf g|\le\varLambda D^{-5/2}$, and each derivative costs $\om$.
\end{lemma}
\begin{proof}
Fix a time $t_0$ and the sphere $\Sigma=\{|x-x_i(t_0)|=r\}$, $r=D^{1/2}$, which lies in the vacuum. In $\mathsf W[H_i^\circ]$, $\mathsf j[H_i^\circ]$ the derivative $\pt_t$ of $H_i^\circ$ is taken with constant $q_i$, that is, as $-v_i\cdot\pt_\xi$. Let $\Pi_k(q,\zeta)$ be the integral $\oint_\Sigma\mathsf W^{0j}_{\pt_k}n_j$ for the field $H_q^\circ(x-x_i(t_0)-\zeta)$. For a ball in uniform motion \eqref{e:flux} says $-v\cdot\pt_\zeta\Pi_k=\oint\mathsf j^j_{\pt_k}[H_q^\circ]n_j$. Subtract this identity from \eqref{e:flux} for $H$ at $t=t_0$:
\begin{equation}\label{e:m4}
-q_i'\cdot\pt_q\Pi_k-\frac{d}{dt}\oint\bigl(\mathsf W^{0j}_{\pt_k}[H]-\mathsf W^{0j}_{\pt_k}[H_i^\circ]\bigr)n_j=\oint\bigl(\mathsf j^j_{\pt_k}[H]-\mathsf j^j_{\pt_k}[H_i^\circ]\bigr)n_j .
\end{equation}
\emph{Left side.} The momentum of a ball with small velocity gives $\Pi_k=-16\pi Mv^k(1+O(r^{-1}+|v|^2+|c|))+O(|c^{0\,\cdot}|)$, and $\pt_S\Pi_k=O(r^{-1})$. By \eqref{e:m2} the first term is $16\pi M_iv_i'^k+O(\varLambda D^{-5/2})$. The equations are invariant under $t\mapsto-t$. So each term of $\mathsf W^{0j}_{\pt_k}$ contains a component $h_{0l}$ or a derivative $\pt_t$. On $\Sigma$, $\pt_t=D_t-v\cdot\pt_\xi$ gives $\lesssim\varLambda VD^{-2}$ for the component $k^{00}$ of \eqref{e:m1}, and the other components of $\pt k$ are $\lesssim\varLambda D^{-5/2}$. Products with factors without derivatives, as $k^{00}\pt H_i^{0l}$, $H_i^{0l}\pt k^{00}$, $k^{0l}\pt H_i^{00}$, are $\lesssim\varLambda D^{-3}$. So the difference of the two integrals is $\lesssim r^2\varLambda D^{-5/2}=\varLambda D^{-3/2}$, and $d/dt$ costs at most $\om+V/r\lesssim D^{-1}$.

\emph{Right side.} By \eqref{e:m1} $\pt H_i^\circ=O(r^{-2})$, and $\pt k$ is $4\mathsf g$ in the component $00$ up to $\varLambda D^{-5/2}$. The terms that are quadratic in $\pt k$ contribute $\lesssim r^2D^{-4}$, and those with $k(\pt H_i^\circ)^2$ contribute $\lesssim r^2\varLambda D^{-3/2}r^{-4}=\varLambda D^{-5/2}$. In the bilinear terms $H_i^\circ$ may be replaced by the field with $H^{00}=4M_i/r$ up to a relative error $O(r^{-1}+V^2)$ [terms of first order in $V$ do not occur by the invariance under $t\mapsto-t$ up to factors $\pt_t$]. A field with $H^{00}=4\phi$ has $h_{00}=h_{jj}=2\phi$ to first order. So by \eqref{e:tN} the right side is
\[
-4\oint\bigl(\pt_j\tfrac{M_i}r\,\mathsf g_k+\pt_k\tfrac{M_i}r\,\mathsf g_j-\delta_{jk}\,\mathsf g\cdot\nabla\tfrac{M_i}r\bigr)n_jdS+O(\varLambda D^{-5/2})=16\pi M_i\mathsf g_k+O(\varLambda D^{-5/2}).
\]
[$\pt_jr^{-1}=-n_j/r^2$; the last two terms cancel after the contraction with $n_j$.] This is the claim, and derivatives in $t_0$ cost $\om$.
\end{proof}

\subsection{The falling frame}\label{ss:frame}
Let $g_{M,S}$ be the metric with $\gog=\eta-H_{M,S}(y)$ in coordinates $(\tau,y)$, the ball at rest of Lemma~\ref{l:ball}. For the body $i$ let $E(\si)$ be the matrix of Section~\ref{ss:motion} for $(v_i,c_i)(\si)$, and define $\si(\tau)$ by $d\si/d\tau=E_0{}^0(\si)$. Let $\mathsf r(y)=b\,\mathsf r_1(y/b)$ with a fixed smooth function $\mathsf r_1$ that is equal to $|y|$ for $|y|\ge1$, and put
\begin{equation}\label{e:q}
\begin{gathered}
\mathsf f(y):=-(\mathsf g\cdot y)\,y+\tfrac12|y|^2\mathsf g+2M_i\mathsf r(y)\,\mathsf g,\\
\Psi(\tau,y):=\bigl(\si,x_i(\si)\bigr)+\sum_jE_j(\si)\bigl(y^j+\mathsf f^j(y)\bigr),\quad\si=\si(\tau),
\end{gathered}
\end{equation}
for $|y|\le2D^{5/8}$. The quadratic part of $\mathsf f$ is the inversion that makes a uniform field flat. Let $\hat g:=\Psi^*g$, and $\hat k:=\hat g-g_{M_i(\si),S_i(\si)}$.

\begin{lemma}\label{l:frame}
$\hat k=O_*(D^{-2}+D^{-5/2}w+D^{-3}w^2)$ in the coordinates $(\tau,y)$, $w=b+|y|$.
\end{lemma}
\begin{proof}
Fix $\si$. The point $\Psi(\tau,y)$ has the time $t=\si+O(V|y|)$. The change of $q_i$ and the bending of the path in the time $t-\si$ change $H_i^\circ$ by $O_*(D^{-2}V|y|w^{-1}+D^{-5/2}V|y|)=O_*(D^{-5/2}+D^{-3}w)$. So we may replace $H_i^\circ$ by the field of the uniform motion with the constants at the time $\si$. The linear part of $\Psi$ maps $g_{M,S}$ exactly to it. The shift by $\mathsf f=O(D^{-2}w^2)$ changes $g_{M,S}(y)$ by $O_*(D^{-2}w^2w^{-2})$. All products of $g_{M,S}-\eta=O(w^{-1})$ with terms of the size $D^{-2}w$ are $O_*(D^{-2})$. There remain the terms that are linear in $y$ and have no factor $w^{-1}$. By \eqref{e:m1} the metric has the part $2\mathsf g\cdot y\,(d\tau^2+|dy|^2)$, since $H^{00}=4\phi$ gives $h_{00}=2\phi$, $h_{jk}=2\phi\delta_{jk}$.
\begin{itemize}
\item[] $00$: $\pt_\tau\Psi=E_0+\si'E_j'(y^j+\mathsf f^j)+\ldots$, and with the constant metric $\ga_\si$ for which $E$ is orthonormal, $\ga_\si(E_0,E_j')=-\ga_\si(E_0',E_j)+O(c_i')=-v_i'^j+O(D^{-5/2})$. So the sum is $2(\mathsf g-v_i')\cdot y+O_*(D^{-5/2}w)$, which is $O_*(D^{-5/2}w)$ by Lemma~\ref{l:a}.
\item[] $jk$: $\pt_j\mathsf f_k+\pt_k\mathsf f_j=-2(\mathsf g\cdot y)\delta_{jk}+O(D^{-2})$ cancels $2(\mathsf g\cdot y)\delta_{jk}$.
\item[] $0j$: $\ga_\si(E_l',E_j)=O(V|v_i'|+|c_i'|)=O(D^{-5/2})$, and $\pt_\tau\mathsf f=O_*(D^{-7/2}w^2)$.
\end{itemize}
A derivative $\pt_\tau$ at fixed $y$ is $\mathcal K$ up to $O(D^{-2}w)\pt_x$ and costs $\om$.
\end{proof}

\begin{lemma}\label{l:decay}
There is a linear change of the coordinates $(\tau,y)$, slow in $\tau$, that keeps $y=0$ and after which
\begin{equation}\label{e:m5}
\hat k=O_*\bigl(D^{-2}w^{-1}+D^{-5/2}w\bigr)\qquad\text{for }|y|\le\tfrac14D^{1/2}.
\end{equation}
\end{lemma}
\begin{proof}
Let $R=D^{1/2}$. \emph{Gauge.} The functions $x^m$ are harmonic for $g$. So with $\hat{\mathcal V}^c:=\Box_{\hat g}y^c$ we have $\hat{\mathcal V}^c\pt_c\Psi=-\hat g^{ab}\pt_a\pt_b\Psi$. Here $\hat g^{00}=-(1+2M_i/w)+O_*(w^{-2})$, $\hat g^{jk}=(1-2M_i/w)\delta^{jk}+O_*(w^{-2})$ and $\hat g^{0j}=O_*(w^{-2})$. We have $\pt_\tau^2\Psi=v_i'^jE_j+O_*(D^{-5/2})$, $\pt_\tau\pt_y\Psi=O_*(D^{-2})$ and $\Delta\mathsf f=\mathsf g+4M_i\mathsf g/w$ [for $|y|<b$ up to a factor $\varLambda$ in the second term]. So the components of $\hat{\mathcal V}$ are
\[
\Bigl(1+\frac{2M_i}w\Bigr)v_i'-\Bigl(1-\frac{2M_i}w\Bigr)\mathsf g-\frac{4M_i}w\mathsf g+O_*(D^{-2}w^{-2}+D^{-5/2})=O_*(D^{-2}w^{-2}+D^{-5/2})
\]
by Lemma~\ref{l:a}. Here we need the last term of $\mathsf f$.

\emph{Equation.} The Ricci tensor is $-2\operatorname{Ric}_{ab}=\hat g^{cd}\pt_c\pt_d\hat g_{ab}+(\text{quadratic in }\pt\hat g)+(\text{linear in }\pt\hat{\mathcal V},\hat{\mathcal V}\pt\hat g)$. At each fixed $\tau$ the metric $g_{M(\tau),S(\tau)}$ satisfies the same equation without the terms with $\pt_\tau$ and with $\hat{\mathcal V}=0$. The difference is $\Delta\hat k=\mathsf F$ with
\begin{equation}\label{e:m6}
\mathsf F=O_*(D^{-2}w^{-3}+D^{-5/2}w^{-1}).
\end{equation}
Indeed, the terms linear in $\hat k$ have a factor $w^{-1}$, $w^{-2}$, $w^{-3}$ with two, one, no derivatives on $\hat k$; for $|y|\le R$, $\hat k=O_*(D^{-2}+D^{-5/2}w)$. Quadratic terms are $O_*(D^{-4}w^{-2}+D^{-5})$. Terms with $\pt_\tau$ are $\lesssim|\pt_\tau g_{M,S}||\pt g_{M,S}|+|\pt_\tau^2g_{M,S}|\lesssim\varLambda(D^{-2}w^{-3}+D^{-7/2}w^{-1})$, or contain $\pt_\tau\hat k$ and are smaller. The matter in $|y|\le b$ differs from that of the ball at rest by $\varLambda D^{-2}$: for $(H_q,s_q)$ by Proposition~\ref{p:quiet}, for $(H,s)$ by Lemma~\ref{l:noise} and \eqref{e:x3}; the shift by $\mathsf f$ is of the same size.

\emph{Solution.} In $|y|<R$ let $\hat k=k_h+k_1+k_2$, where $k_1$, $k_2$ are the Newtonian potentials of the two parts of $\mathsf F$ and $k_h$ is harmonic. Then $|k_1|\le\varLambda D^{-2}w^{-1}$, $|k_2|\le\varLambda D^{-2}$ and $|k_2(y)-k_2(0)|\le\varLambda D^{-5/2}w$. So $|k_h|\le\varLambda D^{-2}$ and for $|y|\le R/2$ $|k_h(y)-k_h(0)|\le\varLambda D^{-2}|y|/R$. With $c(\tau):=k_h(0)+k_2(0)$, $\hat k=c+O_*(D^{-2}w^{-1}+D^{-5/2}w)$; derivatives follow from interior estimates in balls of radius $w/4$, and $\pt_\tau$ is applied to the equation.

\emph{The constant.} Replace $y^l$ by $y^l-\frac12c_{lj}y^j$ and $\tau$ by $\tau+\frac12\int c_{00}d\tau+c_{0j}y^j$. This changes $\hat g$ by $-c$, by terms $O_*(D^{-2}w^{-1})$ since $g_{M,S}-\eta=O_*(w^{-1})$, and by terms $O(|c'|w)=O_*(D^{-7/2}w)$. We write $(\tau,y)$ again for the new coordinates, and take $M$, $S$ at the time $\si$ of the point $y=0$ of the slice.
\end{proof}

\subsection{The balance of mass and spin}\label{ss:mbal}
\begin{proposition}\label{p:masses}
For $0\le t\le t_*$
\[
|M_i(t)-M_i(0)|\le\varLambda D^{-3/2},\qquad|S_i(t)|\le\varLambda D^{-1/4},\qquad|M_i'|\le\varLambda D^{-7/2},\quad|S_i'|\le\varLambda D^{-13/4}.
\]
Each further derivative costs $\om$. Since $|M_i(0)-\mu_i|\lesssim D^{-1/2}$ by Theorems~\ref{t:past}~(c) and \ref{t:exact}, the last two conditions in \eqref{e:adm} hold with a large margin.
\end{proposition}
\begin{proof}
We write $M,S$ for $M_i,S_i$. Let $\mathsf z=\pt_\tau$ or $\mathsf z=\pt_\varphi$, the rotation about $e_3$. Both are Killing fields of $g_o:=g_{M(\tau_0),S(\tau_0)}$ for each fixed $\tau_0$, and $g_o$ is a vacuum metric for $|y|\ge b/16$. For a metric $g$ let $\mathsf E^m[g]:=2|g|^{1/2}G^m{}_n[g]\mathsf z^n$. The linearization of $\mathsf E$ at $g_o$ is a divergence for \emph{every} perturbation $K$. To see this, let $\vartheta^m[K]$ be the vector density of the proof of Lemma~\ref{l:kbl} at $g_o$ for $\delta g=K$, and $\mathsf q^{mc}[g]:=|g|^{1/2}(\nabla^c\mathsf z^m-\nabla^m\mathsf z^c)$. That proof gives $\mathsf E^m[g]=\vartheta^m(g;\pounds_{\mathsf z}g)-\mathsf z^m|g|^{1/2}R-\pt_c\mathsf q^{mc}[g]$ for every $g$. At $g_o$, $\pounds_{\mathsf z}g_o=0$ and $R_{ab}=0$. So the variation of the first term is $\vartheta^m[\pounds_{\mathsf z}K]=\pounds_{\mathsf z}\vartheta^m[K]=\pt_c(\mathsf z^c\vartheta^m)-\vartheta^c\pt_c\mathsf z^m$, and that of $|g|^{1/2}R$ is $\pt_c\vartheta^c[K]$. Together
\[
\delta\mathsf E^m=\pt_c\mathsf Y^{mc}[K],\qquad\mathsf Y^{mc}[K]:=\mathsf z^c\vartheta^m[K]-\mathsf z^m\vartheta^c[K]-\delta\mathsf q^{mc}[K]=-\mathsf Y^{cm}[K].
\]
This is well known \cite{AD,IW}. $\mathsf Y$ is linear in $K$ and $\pt K$, with coefficients formed from $\mathsf z$, $\pt\mathsf z$, $g_o$ and $\pt g_o$. In the vacuum, with $K:=\hat g-g_o$,
\[
\begin{gathered}
0=\mathsf E^m[\hat g]=\pt_c\mathsf Y^{mc}[K]+\mathsf Q^m[K],\\|\mathsf Q|\lesssim|\mathsf z|\bigl(|K||\pt^2K|+|\pt K|^2+|\pt g_o||K||\pt K|+(|\pt^2g_o|+|\pt g_o|^2)|K|^2\bigr).
\end{gathered}
\]
Integrate the components $m=j$ over the sphere $|y|=r_1:=D^{1/4}$. The part $\pt_l\mathsf Y^{jl}$ is a curl. So
\begin{equation}\label{e:m7}
\frac d{d\tau}\oint\mathsf Y^{0j}[K]n_jdS=\oint\mathsf Q^j[K]n_jdS .
\end{equation}
At $\tau=\tau_0$ we have $K=\hat k$ and $\pt_\tau K=\pt_\tau\hat k+M'\pt_Mg_{M,S}+S'\pt_Sg_{M,S}$. The field $\pt_Mg_{M,S}$ solves the linearized vacuum equations and is stationary, so the integral $\oint\mathsf Y^{0j}[\pt_Mg_{M,S}]n_j$ does not depend on the sphere. At infinity it is a number $c_1\ne0$ for $\mathsf z=\pt_\tau$ and $0$ for $\mathsf z=\pt_\varphi$; for $\pt_Sg_{M,S}$ it is $0$ and a number $c_2\ne0$. [$M$ and $S$ are the mass and the angular momentum at infinity.] The form $\mathsf Y$ contains $\pt_\tau K$, and so $\mathsf Y[\pt_\tau K]$ contains also $M''\pt_Mg_{M,S}$, $S''\pt_Sg_{M,S}$ and terms with $M'^2$, $M'S'$, $S'^2$. Their flux at $\tau_0$ is the flux of a field $(\tau-\tau_0)\mathsf h$ with $\mathsf h$ stationary and invariant under rotations about $e_3$. It is zero: the map $(\tau-\tau_0,\varphi)\mapsto(\tau_0-\tau,-\varphi)$ is an isometry of $g_o$ under which $\mathsf h$ is invariant, and it changes the signs of $(\tau-\tau_0)\mathsf h$ and of $\mathsf z$. So $\mathsf Y$, which is bilinear in $\mathsf z$ and $K$, is invariant. But the map also reverses the index $0$ of $\mathsf Y^{0j}$. So the flux at $\tau_0$ is equal to its negative. Let $\mathsf X(\tau):=\oint\mathsf Y^{0j}_{M(\tau),S(\tau)}[\hat k(\tau)]n_j$. Then \eqref{e:m7} at every $\tau_0$ is
\begin{equation}\label{e:m8}
\left.\begin{array}{r}c_1M'\\c_2S'\end{array}\right\}=-\mathsf X'+\oint\mathsf Q^j[K]n_j+\oint\bigl(M'\pt_M+S'\pt_S\bigr)\mathsf Y^{0j}[\hat k]n_j\qquad\text{for}\ \mathsf z=\begin{cases}\pt_\tau\\\pt_\varphi.\end{cases}
\end{equation}
By Lemma~\ref{l:decay}, on the sphere $|\pt^k\hat k|\le\varLambda\kappa r_1^{-k}$ with $\kappa:=D^{-9/4}$, and $\pt_\tau$ costs $\om$.

\emph{$\mathsf z=\pt_\varphi$}, $|\mathsf z|\le r_1$. $|\mathsf X|\le\varLambda r_1^2\kappa=\varLambda D^{-7/4}$. The second term is $\le\varLambda(r_1\kappa^2+r_1(M'^2+S'^2))\le\varLambda(D^{-17/4}+D^{-7/4}(|M'|+|S'|))$, where we used \eqref{e:m2} for one factor. Terms with $\pt_\tau^2K$ add $\varLambda D^{-7/4}(|M''|+|S''|)$, which is $\le\varLambda D^{-21/4}$ by \eqref{e:m2}. The last term is $\le\varLambda(|M'|+|S'|)r_1\kappa$, because $\pt_M$, $\pt_S$ of $\mathsf Y$ contain a factor $r_1^{-1}$ more.

\emph{$\mathsf z=\pt_\tau$.} $|\mathsf X|\le\varLambda r_1\kappa=\varLambda D^{-2}$. The flux of $\mathsf Q$ is zero for a field that does not depend on $\tau$. For let $\bar k$ be the field $\hat k(\tau_0,\cdot)$ for all $\tau$. Then $\pt_\tau$ is a Killing field of $\bar g=g_o+\bar k$, and
\[
\mathsf E^j[\bar g]=2|\bar g|^{1/2}R^j{}_0=-2\pt_c\bigl(|\bar g|^{1/2}\nabla^c\mathsf z^j\bigr)
\]
is a curl, as is $\pt_c\mathsf Y^{jc}[\bar k]$. So $\oint\mathsf Q^j[\bar k]n_j=0$, and in $\mathsf Q^j[K]$ only terms with at least one $\pt_\tau K$ are left:
\[
\begin{aligned}
\Bigl|\oint\mathsf Q^j[K]n_j\Bigr|&\le\varLambda r_1^2\cdot r_1^{-1}\kappa\bigl(\om\kappa+(|M'|+|S'|)r_1^{-1}\bigr)+\varLambda(M'^2+S'^2)\\&\le\varLambda\bigl(D^{-23/4}+D^{-9/4}(|M'|+|S'|)+M'^2+S'^2\bigr),
\end{aligned}
\]
and terms with $\pt_\tau^2K$ add $\varLambda D^{-2}(|M''|+|S''|)$, which is $\le\varLambda D^{-11/2}$ by \eqref{e:m2}.

\emph{Conclusion.} As $|\mathsf X'|\le\varLambda\om|\mathsf X|$, \eqref{e:m8} and \eqref{e:m2} give $|M'|\le\varLambda(D^{-7/2}+D^{-2}(|M'|+|S'|))$, $|S'|\le\varLambda(D^{-13/4}+D^{-7/4}(|M'|+|S'|))$. So $|M'|\le\varLambda D^{-7/2}$ and $|S'|\le\varLambda D^{-13/4}$. Derivatives of \eqref{e:m8} with respect to $\tau$ give in the same way the bounds with a factor $\om$ for each derivative; in particular $|M''|+|S''|\le\varLambda D^{-19/4}$. Now integrate \eqref{e:m8} over a time $\lesssim D^4$:
\begin{align*}
|S(\tau)-S(\tau_1)|&\le\varLambda\bigl(D^{-7/4}+D^4(D^{-17/4}+D^{1/4-13/2}+D^{-13/4-7/4}+D^{-7/4-19/4})\bigr)\le\varLambda D^{-1/4},\\
|M(\tau)-M(\tau_1)|&\le\varLambda\bigl(D^{-2}+D^4(D^{-23/4}+D^{-9/4-13/4}+D^{-13/2}+D^{-2-19/4})\bigr)\le\varLambda D^{-3/2}.
\end{align*}
By Theorems~\ref{t:past}~(c) and \ref{t:exact} $|S_i(0)|\lesssim bD^{-1/2}$, so the first line bounds $S$ itself. The hypersurfaces $\tau=$ const in $|y|\le2D^{5/8}$ contain times $t$ with $|t-\si|\lesssim D^{1/8}$. So this holds for times with a distance $\ge CD^{1/8}$ from $0$ and $t_*$. In the two short remaining intervals $|M_i'''|\le\varLambda\om^2D^{-2}$ by \eqref{e:m2}, and Taylor's formula at a time with the distance $CD^{1/8}$ gives $|M_i'|\le\varLambda(D^{-7/2}+D^{1/8}D^{-5}+D^{1/4}D^{-5})$, and in the same way $|S_i'|\le\varLambda D^{-13/4}$. For each further derivative use one order more. [If $t_*\le2CD^{1/8}$, use $H_q$ for $-CD^{1/8}\le t\le0$, where $p_e=0$ and the balls are free up to tiny terms.]
\end{proof}

\begin{remark}
A tide exerts a torque on a body that it deforms, if the deformation lags behind. The proposition does not say that this effect is zero. It is at most of the second order in the tide, and this is small enough here. The comparison with an exact spinning ball at rest is essential: no term is linear in the spin.
\end{remark}

\section{Energy, momentum and Peters' equations}\label{sec:balance}

We apply the flux law \eqref{e:flux} to one large sphere that moves with the centre. It gives the loss of energy and angular momentum, and it shows that the recoil is small. Let
\[
R:=D^{21/10},\qquad\Sigma_t:=\{|x-x_c(t)|=R\},\qquad M:=M_1+M_2 .
\]
$\varLambda$ is as in Section~\ref{sec:masses}, and now we demand that $\varLambda\le D^{1/100}$ also for the factors $\ell^C$ and $D^{C\eps}$ below. We work on $[0,t_1]$, $t_1\le t_*$, and we assume in addition
\begin{equation}\label{e:vc}
|x_c'|\le D^{-3/2+1/20}\qquad(0\le t\le t_1),
\end{equation}
which we improve in Section~\ref{ss:recoil}. By the proof of Lemma~\ref{l:pb} and Proposition~\ref{p:waves}~(e), in the past we have only $|x_c'|\le v_*$, $|x_c''|\lesssim D^{-5/2}$, hence $|x_c|\lesssim D^{1/2}$ and $|x_c'|\lesssim D^{-1}$ for $t\le0$. For $\mathsf z=\pt_t$, $\pt_k$, the rotations and the boosts about $x_c(t)$,
\[
\mathsf z_{(a)}=\epsilon_{kal}(x-x_c(t))^l\pt_k,\qquad\mathsf z^{(k)}=(x-x_c(t))^k\pt_t+(t'-t)\pt_k\quad\text{at the time }t'=t ,
\]
we define the energy, momentum, angular momentum and the moment of energy inside $\Sigma_t$ by
\begin{equation}\label{e:charges10}
\oint_{\Sigma_t}\mathsf W_{\mathsf z}^{0j}n_j\,dS=16\pi\mathsf E,\ -16\pi\mathsf P_k,\ -16\pi\mathsf L_a,\ 16\pi\mathsf G_k .
\end{equation}

\subsection{The field on the sphere}\label{ss:ffar}
Let $J_{jk}(u):=4\sum_iM_i(x_i-x_c)_j(x_i-x_c)_k$ at the time $u$, $\mathsf m:=M(0)$, and
\[
F^{00}:=\tfrac12n\cdot J''n,\qquad F^{0j}:=\tfrac12(J''n)^j,\qquad F^{jk}:=\tfrac12J''^{jk},\qquad\ka_a:=\pt_au .
\]
Let $\mathsf p$ be the reflection $n\mapsto-n$ at fixed $(u,\rho)$. We call a field even if the components $00$, $jk$ are even in $n$ and the components $0j$ are odd, and we write $H_{\rm od}$ for the odd part.

\begin{lemma}\label{l:ffar}
There is $c_4\in(0,\theta/8]$, depending on $\theta$ only, such that on and near $\Sigma_t$, $0\le t\le t_1$,
\begin{equation}\label{e:f1}
\begin{gathered}
H=\frac{4\mathsf m}{|x-x_c(t)|}e_{00}+\frac{F(u,n)}\rho+H_r,\qquad|F|\lesssim D^{-1},\qquad|H_r|\le\varLambda D^{-1}\rho^{-1},\\
\pt_a\frac F\rho=\ka_a\frac{F'}\rho+O\bigl(D^{-1}\rho^{-2}\bigr),\qquad|\pt H_r|\lesssim D^{-5/2-c_4}\rho^{-1},
\end{gathered}
\end{equation}
and $|\pounds_{\mathsf z}H_r|\lesssim D^{-1-c_4}\rho^{-1}$ for the rotations $\mathsf z$ about $x_c(t)$. For $u\ge0$ and $\rho\ge\la/2$ the odd part is $H_{\rm od}=g_{\rm od}/\rho+f_{\rm od}$ with
\begin{equation}\label{e:f2}
|g_{\rm od}|+|\la\pt_ug_{\rm od}|\le\varLambda D^{-3/2+1/20},\quad|\pt H_{\rm od}-\ka\,\pt_ug_{\rm od}/\rho|\le\varLambda D^{-3/2+1/20}\rho^{-2}+\ell^CD^{-5}\rho^{-1} .
\end{equation}
\end{lemma}
\begin{proof}
$H-H_q$ is tiny. Use Proposition~\ref{p:waves}~(b), (d) and \eqref{e:quad}. By \eqref{e:mom} and \eqref{e:quad} $F/\rho$ is the leading part of the quadrupole in $H_0^{00}$, of the dipole in $H_0^{0k}$ and of the monopole in $H_0^{jk}$, up to terms $D^{-1-\theta/8}\rho^{-1}$ [with a factor $\om$ for a derivative], $D^{-1}\rho^{-2}\la$. The monopole is $\mathcal M^{00}/4\pi\rho$ in the component $00$ and $\mathcal M^{00}=16\pi\mathsf m+O(D^{-1}\varLambda)$ for $u\ge0$ by \eqref{e:massball}, without $p_e$, and Proposition~\ref{p:masses}. By \eqref{e:mom} $\pt_t\mathcal M^{00}=O(\om^2)$, and $\mathcal M^{00}$ is constant for $u\le-\la$; so this holds for $u<0$, too. We have $|x_c(t)-x_c(u)|\lesssim R|x_c'|\lesssim D^{7/10}$. This changes the monopole by $D^{7/10}\rho^{-2}$, and the gradient by $D^{7/10}\rho^{-3}\le D^{-5/2-1/2}\rho^{-1}$. [For $u<0$ the same holds with $|x_c'|\lesssim D^{-1}$ on an interval of length $\la$.] The other parts of the dipoles and of the monopoles $0k$, $jk$ are $\lesssim D^{-1-\theta/8}\rho^{-1}$ or $\varLambda D^{1/2}\rho^{-2}$, with a factor $\om$ or $\rho^{-1}$ for a derivative; and $D^{1/2}\rho^{-3}=D^{-37/10}\rho^{-1}$. The remainder of $H_0$, $H_1$ and $f$ satisfy the bound for $H_r$. The only part of $H_r$ that is not $\lesssim D^{-1-c_4}\rho^{-1}$ is the change $(\mathcal M^{00}(u)-16\pi\mathsf m)/4\pi\rho$ of the monopole. It is invariant under rotations about $x_c(u)$, and $|x_c(t)-x_c(u)|\lesssim D^{7/10}$. This is \eqref{e:f1} and the bound for $\pounds_{\mathsf z}H_r$.

For the odd part let first $u\ge0$ and consider $H_0$. We have $p_e=0$. So in the proof of \eqref{e:massball} the error is $O(\varLambda D^{-1})$, and \eqref{e:dip} becomes $\mathcal M_k^{00}(u;x_c(u))=O(\varLambda)$, with $\om$ for each derivative. Since $\pt_t\mathcal M_k^{00}|_z=\mathcal M^{0k}+O(\om)$ and $\mathcal M^{0k}=x_c'^k\mathcal M^{00}+O(\varLambda\om)$, the odd terms in Proposition~\ref{p:waves}~(d) are
\begin{align*}
00:&\quad n_k\bigl(\pt_t\mathcal M_k^{00}\rho^{-1}+\mathcal M_k^{00}\rho^{-2}\bigr)/4\pi=O\bigl((|x_c'|+\varLambda\om)\rho^{-1}+\varLambda\rho^{-2}\bigr),\\
0k:&\quad\mathcal M^{0k}/4\pi\rho\ \text{ and the quadrupole, }O_*(\om^2(D^{3/2}+\la))\rho^{-1},\\
jk:&\quad\text{the dipole, }\ O(\varLambda)(\om\rho^{-1}+\rho^{-2}),
\end{align*}
and the remainder in $\mathcal W(CD^{-3/2},CD^{-3/2})$. All this has the form \eqref{e:f2}. By Proposition~\ref{p:waves}~(b) $H_1\in\mathcal W(\ell^CD^{-3/2},D^{-2})$ and $f\in\mathcal F(\ell^CD^{-5})$, which is of this form as well, with $|\la\pt_ug|\lesssim D^{-2}$.
\end{proof}

Let $K:=g-\eta$, an analytic function of $H$, and let $K=K_0+K_1$, where $K_0$ is the value for $4\mathsf m|x-x_c(t)|^{-1}e_{00}$. Then on $\Sigma_t$
\begin{equation}\label{e:f3}
|K_0|\lesssim R^{-1},\ |\nabla K_0|\lesssim R^{-2},\qquad|K_1|\le\varLambda D^{-1}R^{-1},\ |\pt K_1|\lesssim D^{-5/2}R^{-1}.
\end{equation}

\subsection{The fluxes}\label{ss:fluxes}
\begin{lemma}\label{l:flux}
Let $Q$ be the trace-free part of $J/4$. For $0\le t<t'\le t_1$, and with $c_5:=\frac12\min(c_4,\frac1{100})$,
\begin{align}
\mathsf E(t)-\mathsf E(t')&=\tfrac15\int_t^{t'}|Q'''|^2ds+O(D^{-1-c_5}),\label{e:fE}\\
\mathsf L_a(t)-\mathsf L_a(t')&=\tfrac25\int_t^{t'}\epsilon_{akl}Q''_{kj}Q'''_{lj}ds+\int_t^{t'}(x_c'\times\mathsf P)_ads+O(D^{1/2-c_5}),\label{e:fL}\\
|\mathsf P(t)-\mathsf P(t')|&\le\varLambda D^{-3/2},\qquad|\mathsf P'|\le D^{-9/2},\label{e:fP}\\
\mathsf G'&=\mathsf P-\mathsf E\,x_c'+\mathsf b'+\mathsf r,\qquad|\mathsf b|\lesssim D^{-1},\quad|\mathsf r|\le D^{-13/4},\label{e:fG}
\end{align}
where in an interval of length $\lesssim\la$, in which $\Sigma_t$ meets $-5\la\le u\le0$, only $|\mathsf r|\le D^{-11/4}$ holds.
\end{lemma}
\begin{proof}
\emph{The moving sphere.} The law \eqref{e:flux} holds for a sphere at rest. Since $\pt_l\mathsf W^{0l}=\mathsf j^0$ in the vacuum, the motion of $\Sigma_t$ adds $\oint(x_c'\cdot n)\mathsf j^0_{\mathsf z}dS$ to $\frac d{dt}\oint\mathsf W^{0j}n_j$. The vector fields $\mathsf z$ for $\mathsf L$ and $\mathsf G$ depend on $x_c(t)$. As $\mathsf W$ is linear in $\mathsf z$, this adds $-(x_c'\times\mathsf P)$ to $\mathsf L'$ and $\mathsf P-\mathsf Ex_c'$ to $\mathsf G'$.

\emph{Order of the terms.} $\mathsf j$ is quadratic in $\pt K$, with coefficients that are analytic in $K$, where for rotations and boosts one factor $\pt K$ may be replaced by $\pt\mathsf z\cdot K$. So $\mathsf j=\mathsf j[K_0]+\mathsf j[K_0;K_1]+\mathsf j[K_1,K_1]$, where the second term is linear in $K_1$ and the third contains the rest. A further factor $K$ costs $R^{-1}$.

\emph{Terms without $K_1$.} $K_0(x-x_c(t))$ is symmetric under rotations and reflections about $x_c(t)$, and we put $\pt_tK_0=-x_c'\cdot\nabla K_0$. For $x_c'=0$ the field is static, and all the fluxes vanish: the energy flux contains $\pt_t$, $\pounds_{\mathsf z}K_0=0$ for the rotations, the momentum flux is odd in $n$, and the boost flux contains $\pt_t$ or a component $h_{0j}$. Terms with one factor $x_c'$ occur with one factor $\pt_t$; so they do not occur in the momentum or angular momentum flux. In the energy flux they are $\oint\pt K_0(x_c'\cdot\nabla)K_0$ and $\oint(x_c'\cdot n)\mathsf j^0[K_0]$, which are odd and vanish. In the boost flux they are $\lesssim R\cdot R^2\cdot|x_c'|R^{-4}\lesssim D^{-7/2}$. Terms with $|x_c'|^2$ are smaller than $D^{-3+1/10}R^{-2}$, resp. $R$ times this for rotations, which vanish by symmetry up to $x_c'\times x_c'=0$.

\emph{Terms linear in $K_1$: energy.} Each term contains $\pt_t$. If it falls on $K_1$, then, since $K_0$ moves with $\Sigma_t$,
\[
\oint_{\Sigma_t}\beta(\nabla K_0)\pt_tK_1dS=\frac d{dt}\oint_{\Sigma_t}\beta(\nabla K_0)K_1dS-\oint_{\Sigma_t}\beta(\nabla K_0)(x_c'\cdot\nabla)K_1dS .
\]
The first integral on the right is $\le\varLambda R^2R^{-2}D^{-1}R^{-1}$, a boundary term. The second is $\lesssim|x_c'|D^{-5/2}R^{-1}\ll D^{-5-c_5}$. All other terms contain a factor $x_c'$ as well.

\emph{Rotations.} $\pounds_{\mathsf z}K_0=0$, and $\mathsf z$ is tangential to $\Sigma_t$. The linear term is $\oint n_j\beta^j(\pt K_0;\pounds_{\mathsf z}K_1)dS$. As $\beta$ is covariant under rotations and $K_0$ is invariant, this is $\oint\mathsf z\cdot\nabla\{n_j\beta^j(\pt K_0;K_1)\}dS=0$. [Terms with $\pt_tK_0$ are $\lesssim|x_c'|D^{-1}R^{-1}\ll D^{-7/2-c_5}$.]

\emph{Momentum and boosts.} Because of the reflection only the odd part of $K_1$ about $x_c(t)$ counts. The even part about $x_c(u)$ contributes to it, since $|x_c(t)-x_c(u)|\lesssim D^{7/10}$, at most $D^{7/10}\nabla K_1$, but this is again a derivative, and we include it in what follows. The monopole of $K_1$ is centred at $x_c(u)$ and its odd part is $\lesssim D^{7/10}R^{-2}$, with the derivative $\lesssim D^{7/10}R^{-3}$; in the momentum flux it gives $\lesssim D^{7/10}R^{-3}\le D^{-28/5}$, and in $\mathsf b$ $D^{7/10}R^{-1}$. For the momentum use \eqref{e:f2}. The term with $\ka\,\pt_ug_{\rm od}/\rho$ is, up to a relative error $O(|x_c'|)$, a derivative along $\Sigma_t$ at fixed $n$; so it gives a boundary term $\lesssim|g_{\rm od}|R^{-1}$ [for the part from the shift, $D^{7/10}D^{-5/2}R^{-1}$]. The factor $x_c'\cdot n$ in this step, in $\pt_tK_0$ and in $(x_c'\cdot n)\mathsf j^0$ is odd. So here also the even part of $K_1$ counts, and the error is $\lesssim|x_c'|D^{-5/2}R^{-1}\le D^{-6}$. The rest of \eqref{e:f2} gives $\varLambda D^{-3/2+1/20}R^{-2}\le D^{-28/5}$ and the shift of the terms $O(D^{-1}\rho^{-2})$, $\lesssim D^{7/10}D^{-1}\om R^{-2}$. After integration over a time $\lesssim D^4$ all this is $\le\varLambda D^{-8/5}$. In the boost flux the weight is $\lesssim R$ and the linear terms contain $\pt_tK_1$ or $h_{0j}$ together with $\pt_tK_0$, or $\pt_jh_{0k}$ multiplied by $K_0$ [from $\pt\mathsf z\cdot K_0$], or a component $h_{0j}$ of $K_1$ without a derivative, multiplied by $\pt K_0$. The first two are, by \eqref{e:f2}, up to $\varLambda D^{-3/2+1/20}R^{-1}$, time derivatives of functions $\lesssim R\cdot|K_{1,\rm od}|\lesssim\varLambda D^{-3/2+1/20}+D^{7/10}R^{-1}$. The last are $\oint\pt K_0h_{0j}$, where only the odd part, that is $|h_{0j}|\lesssim D^{-3/2+1/20}\varLambda R^{-1}$, counts; they are $\lesssim D^{-3/2+1/20}\varLambda R^{-1}\le D^{-13/4}$.

\emph{Terms quadratic in $K_1$.} By \eqref{e:f3} they are $O(D^{-5})$ for energy and momentum, $O(D^{-7/2})$ for rotations. For the momentum the product of two even parts vanishes, up to the shift, $\lesssim D^{-5}\cdot D^{7/10}\om$. The product of an even and an odd part is $\lesssim R^2\cdot D^{-5/2}R^{-1}\cdot\varLambda D^{-3+1/20}R^{-1}$. This bound contains $D^{1/20}$, from the bound \eqref{e:vc} for $\mathcal M^{0k}\approx x_c'\mathcal M^{00}$. But $\pt_u\mathcal M^{0k}$ and $\pt_u\pt_t\mathcal M_k^{00}$ are $O(\om^2)$ by \eqref{e:mom}, so for the part $\ka\pt_ug_{\rm od}$ we have the bound $\varLambda D^{-3}R^{-1}$ without $D^{1/20}$, and the rest of \eqref{e:f2} is multiplied by $R^{-2}$. So the product is $\lesssim\varLambda D^{-11/2}$. For $u\le-5\la$ the field on $\Sigma_t$ is static up to the motion of $x_c(t)$, and the fluxes are $\lesssim D^{-1}R^{-2}$; for the boosts they are $\lesssim|x_c'|R^{-1}$ for the terms with $x_c'(t)$ and $\le\varLambda D^{-3/2}R^{-1}$ for the static odd part of $h_{0k}$, both $\le D^{-13/4}$. The part $-5\la\le u\le0$ lasts for a time $\lesssim\la$. There we use the bound $D^{-5/2}R^{-1}+D^{-5}$ for the momentum. For the boosts the terms with $\pt_tK_1$ and $\pt_jh_{0k}$ are treated as for $u\ge0$. The remainder $H_r$ is in $\mathcal W$ up to $\ell^CD^{-5}/\rho$ by Proposition~\ref{p:waves}, so $\pt_aH_r=\ka_a\pt_u(\cdot)/\rho+O(\varLambda D^{-1}\rho^{-2})$. This gives a boundary term $\lesssim D^{-1}$ and an error $\le\varLambda D^{-1}R^{-1}$, and the quadratic terms are $\lesssim RD^{-5}$. Both are $\le D^{-11/4}$. This proves the first bound in \eqref{e:fP}. The second one follows from the bounds without integration in time: the linear terms are $\lesssim D^{-5/2}R^{-1}$. For the boosts the quadratic terms are $R$ times $\varLambda D^{-11/2}$ plus terms with $\pt\mathsf z\cdot K$, $\le\varLambda R^2\cdot D^{-5/2}R^{-1}\cdot D^{-1}R^{-1}=\varLambda D^{-7/2}$. This proves \eqref{e:fG}, where $\mathsf b$ collects the boundary terms.

For energy and rotations we need the main part. By \eqref{e:f1} and the bound for $\pounds_{\mathsf z}H_r$ we may replace $\pt K_1$ and $\pounds_{\mathsf z}K_1$ by those of the metric perturbation $h$ of $F/\rho$, with an error $O(D^{-c_4})$ in units of the main term. Let $\bar h_{ab}=h_{ab}-\frac12\eta_{ab}h$; to first order $\bar h^{ab}=H^{ab}$. By definition
\begin{equation}\label{e:Fl}
F^{ab}\ka_b=0\quad\text{for }\ka=(1,-n),\qquad\text{hence}\quad h_{ab}\ka^b=\tfrac12h\,\ka_a\quad\text{and the same for }h',\ \pounds_{\mathsf z}h .
\end{equation}
[$F^{00}-F^{0j}n_j=0$, $F^{0j}-F^{jk}n_k=0$. The vector $\ka$ is invariant under rotations.] From \eqref{e:L2}, for a variation $\delta h$ and in harmonic gauge, $\pt^ah_{ab}=\frac12\pt_bh$,
\[
\frac{\pt\mathcal L}{\pt(\pt_mh_{ab})}\delta h_{ab}=-\tfrac12\pt^mh_{ab}\delta h^{ab}+\tfrac14\pt^mh\,\delta h+\pt^ah^{mc}\delta h_{ac}-\tfrac12\delta h^{mb}\pt_bh .
\]
Put $\pt_a=\ka_a\pt_u$. By \eqref{e:Fl} the last two terms are $\frac12\delta h\cdot\frac12h'\ka^m-\frac12\cdot\frac12\delta h\,\ka^mh'=0$. As $\ka^a\ka_a=0$, $\mathcal L=0$. So with $m=j$, $\ka^j=-n_j$,
\[
\oint_{\Sigma_t}\mathsf j^j_{\mathsf z}n_jdS=\tfrac12\int_{S^2}\bigl(h'_{ab}(\pounds_{\mathsf z}h)^{ab}-\tfrac12h'\pounds_{\mathsf z}h\bigr)\rho^2dn\,(1+O(D^{-c_4}))\quad\text{in size} .
\]
For tensors with \eqref{e:Fl} the bracket is the scalar product of the projections $\mathsf p_nh'_{jk}$, $\mathsf p_n\pounds_{\mathsf z}h_{jk}$ to the tangential trace-free parts. [The bilinear form does not change if $h_{ab}$ is changed by $\ka_aY_b+Y_a\ka_b$ with $h\ka$ still satisfying \eqref{e:Fl}, and every such tensor is of this form modulo a tangential trace-free one.] The spatial part is $\rho h_{jk}=\frac12J''_{jk}+\delta_{jk}(\cdot)$, whose tangential trace-free part is that of $2Q''$. For symmetric trace-free $A$, $B$
\begin{equation}\label{e:85}
\int_{S^2}\mathsf p_nA:\mathsf p_nB\,dn=\frac{8\pi}5\operatorname{tr}AB .
\end{equation}
[$\mathsf p_nA:\mathsf p_nB=\operatorname{tr}AB-2\,n\cdot ABn+\frac12(n\cdot An)(n\cdot Bn)$, and the means over the sphere are $1$, $\frac13$ and $\frac2{15}$ times $\operatorname{tr}AB$.]
For $\mathsf z=\pt_t$ we get $\frac12\cdot4\cdot\frac{8\pi}5|Q'''|^2$, and division by $16\pi$ gives \eqref{e:fE}; the shift of the argument from $t$ to $u=t-\rho$ costs $RD^{-5}$. Let $\mathsf z=\mathsf z_{(a)}$. The field $h$ is a covariant function of $Q''(u)$ and $x$. So $\pounds_{\mathsf z}h$ is the field with $\pounds_{\mathsf z}Q''$ in place of $Q''$, where $(\pounds_{\mathsf z}Q'')_{ij}=Q''_{kj}\epsilon_{kai}+Q''_{ik}\epsilon_{kaj}$. Thus $16\pi\mathsf L_a'=\frac12\cdot4\cdot\frac{8\pi}5\cdot2Q'''_{ij}Q''_{kj}\epsilon_{kai}+\ldots$, that is $\mathsf L_a'=-\frac25\epsilon_{aki}Q''_{kj}Q'''_{ij}$, which is \eqref{e:fL}.
\end{proof}

\subsection{The charges of the pair}\label{ss:near10}
\begin{lemma}\label{l:near10}
For $0\le t\le t_1$, with $r_{12}=|x_1-x_2|$,
\begin{align*}
\mathsf E&=M+E_N+O(\varLambda D^{-3/2}),&E_N&:=\tfrac12\sum M_i|v_i|^2-M_1M_2/r_{12},\\
\mathsf P&=\sum M_iv_i+O(\varLambda D^{-3/2}),&\mathsf L&=L_N+O(\varLambda),\quad L_N:=\sum M_i(x_i-x_c)\times v_i,\qquad\mathsf G=O(\varLambda).
\end{align*}
\end{lemma}
\begin{proof}
Let $\Sigma^i=\{|x-x_i|=r_1\}$, $r_1=D^{1/2}$, and let $\mathcal R$ be the region between $\Sigma^1$, $\Sigma^2$ and $\Sigma_t$ at the time $t$. As $\pt_l\mathsf W^{0l}=\mathsf j^0$ in $\mathcal R$,
\begin{equation}\label{e:n1}
\oint_{\Sigma_t}\mathsf W^{0j}_{\mathsf z}n_j=\sum_i\oint_{\Sigma^i}\mathsf W^{0j}_{\mathsf z}n_j+\int_{\mathcal R}\mathsf j^0_{\mathsf z}dx .
\end{equation}
\emph{One ball.} Consider the reference ball $H_q^\circ$ alone, $q=(M_i,S_i,v_i,c_i)$, with constant $q$, and a constant vector field $\mathsf z$. The number $\oint_{\Sigma^i}\mathsf W_{\mathsf z}^{0j}n_j+\int_{|\xi|>r_1}\mathsf j^0_{\mathsf z}$ does not depend on $r_1$. It is the integral of $\mathsf W^{0j}_{\mathsf z}n_j$ over the sphere at infinity, where $\mathsf W$ is linear in $g-\ga_\infty$, with $\ga_\infty$ the constant metric at infinity. As $\mathsf W^{mc}$ is a tensor density of weight one under linear maps, $\frac12\epsilon_{mcab}\mathsf W^{mc}$ is a $2$-form, and its integral over a sphere that surrounds the ball can be computed in the rest frame of the ball. There it is $16\pi M_i$ for the unit vector $E_0$ and $0$ for $E_1,E_2,E_3$. So the number is $16\pi M_i\mathsf z^{\hat0}$, where $\mathsf z^{\hat0}=-\ga_\infty(\mathsf z,E_0)$. Now $\ga_\infty=-(1-2\phi_i)dt^2+(1+2\phi_i)|dx|^2+O(D^{-3/2})$ with $\phi_i:=M_j/r_{12}$. So the number is
\[
16\pi M_i\bigl(1+\tfrac12|v_i|^2-\phi_i\bigr)+O(D^{-3/2})\ \ (\mathsf z=\pt_t),\qquad-16\pi M_iv_i^k+O(D^{-3/2})\ \ (\mathsf z=\pt_k).
\]

\emph{The field $k$ on $\Sigma^i$.} By \eqref{e:m1} the difference $H-H_i^\circ$ contributes to $\mathsf W$, which is linear in $\pt K$ for translations, a constant vector from $4\mathsf g\cdot\xi$, whose flux is zero, products with $H_i^\circ$, $\lesssim r_1^2\cdot D^{-2}r_1^{-1}$, and $r_1^2\varLambda D^{-5/2}$. This is $\lesssim\varLambda D^{-3/2}$.

\emph{The volume, translations.} Consider $\mathsf j^0[H]-\mathsf j^0[H_1^\circ]-\mathsf j^0[H_2^\circ]$ in $\mathcal R$. The parts of the one-ball integrals outside of $\mathcal R$ are $\lesssim D^{-4}r_1^3+R^{-1}$. We have $H=H_i^\circ+k$ near the ball $i$. For $D/8\le w\le\la$ we have $H=H_1^b+H_2^b+\varLambda O_*(D^{-2})$ by \eqref{e:Ii} and \eqref{e:Ub}, where for $w\ge\la/16$ the term $H_e=O(D^{-1/2+2\eps}w^{-1})$ of \eqref{e:He} may be present. The leading part is the bilinear form of the two static fields $4\psi_ie_{00}$, $\psi_i=M_i/|x-x_i|$. For a static field with $h_{00}=h_{jj}=2\phi$ and $\mathsf z=\pt_t$ we have $\mathsf j^0=-\mathcal L=2|\nabla\phi|^2$. So the leading part gives
\begin{equation}\label{e:n2}
\int4\,\nabla\psi_1\cdot\nabla\psi_2\,dx=16\pi\frac{M_1M_2}{r_{12}} ,
\end{equation}
where the parts of space that are left out contribute $O(D^{-2}r_1)$, $O(\la^{-1})$. By the invariance under $t\mapsto-t$, velocities occur in the energy in pairs and give $O(V^2D^{-1})$, and in the momentum they occur linearly and give $O(VD^{-1})$. The other errors are $\lesssim\varLambda\int w^{-2}(D^{-2}w^{-1}+D^{-5/2})dx$ over $w\le D$, that is $\varLambda D^{-3/2}$, then $\varLambda\int w^{-2}D^{-2}w^{-1}dx=\varLambda D^{-2}$ over $D\le w\le\la$, and $\varLambda D^{-1/2}\la^{-1}$ from $H_e$; and terms with a further factor $K$, $\lesssim\ell D^{-2}$. For $\la\le\rho$ up to $\Sigma_t$ we have $\mathsf j^0\lesssim\rho^{-4}+\rho^{-2}D^{-5/2}\rho^{-1}+D^{-5}\rho^{-2}$, with the integral $\lesssim\la^{-1}+\ell D^{-5/2}+D^{-5}R$.

The sum is as claimed: each ball contributes $-M_1M_2/r_{12}$, and the volume contributes $+M_1M_2/r_{12}$.

\emph{Rotations and boosts.} Near the ball $i$, $\mathsf z$ is the sum of the same field about $x_i$ and a translation, multiplied by $x_i-x_c=O(D)$. The translations give $\sum(x_i-x_c)\times M_iv_i$ and $\sum M_i(x_i-x_c)=0$, up to $D\cdot\varLambda D^{-3/2}$ for $\mathsf L$ and $D\cdot O(D^{-1})$ for $\mathsf G$. The ball itself has the angular momentum $S_i$ and a moment of energy $O(1)$. The volume integrals are $\lesssim\int(D+w)(\ldots)$ of the terms above and of $|K||\pt K|\lesssim w^{-3}$, that is $O(\varLambda)$ for $w\le\la$. For $\rho\ge\la$ the terms are $\lesssim\rho\cdot\rho^{-4}$, $\rho\cdot\rho^{-3}D^{-5/2}$, $\rho D^{-5}\rho^{-2}$, with integrals $\lesssim\ell+D^{-5/2}R+D^{-5}R^2=O(\varLambda)$.
\end{proof}

\subsection{The recoil}\label{ss:recoil}
\begin{proposition}\label{p:recoil}
$|x_c'(t)|\le\varLambda D^{-3/2}$ for $0\le t\le t_*$, and the statements of this section hold with $t_1=t_*$. In particular \eqref{e:vc} and the second condition in \eqref{e:adm} hold with a margin, and $|x_c(t)|\le\varLambda D^{5/2}$. Moreover $\int_0^{t}x_c'\times\mathsf P\,ds=O(D^{-1/4})$ for these $t$.
\end{proposition}
\begin{proof}
At $t=0$ the field on $\Sigma_0$ and outside does not depend on the time. We have $H^{0j}=\mathsf m^{0j}/4\pi|x|+O(\varLambda D^{1/2}|x|^{-2})$, and a derivative costs $|x|^{-1}$ in the error. By the gauge condition $0=\pt_jH^{0j}=-\mathsf m^{0j}n_j/4\pi|x|^2+O(\varLambda D^{1/2}|x|^{-3})$, up to tiny terms. At the point with $|x|=R':=D^4$ at which $n$ is parallel to $\mathsf m^{0j}$ this shows that $|\mathsf m^{0j}|\le\varLambda D^{1/2}R'^{-1}$ up to tiny terms. Every term of $\mathsf W^{0j}_{\pt_k}$ and $\mathsf j^0_{\pt_k}$ contains a component $h_{0l}$. So for $R\le|x|\le R'$ $\mathsf W^{0j}_{\pt_k}=O(\varLambda D^{1/2}|x|^{-3})$ and $\mathsf j^0_{\pt_k}=O(\varLambda D^{1/2}|x|^{-5})$ up to tiny terms and those with $\mathsf m^{0j}$. The integral over the sphere with the radius $R'$ is $\lesssim\varLambda D^{1/2}R'^{-1}$, and so $|\mathsf P(0)|\lesssim\varLambda(D^{-7/2}+D^{1/2}R^{-2})$. With \eqref{e:fP}, $|\mathsf P(t)|\le\varLambda D^{-3/2}$. By Lemma~\ref{l:near10} and Proposition~\ref{p:masses}, $Mx_c'=\sum M_iv_i+\sum M_i'(x_i-x_c)=O(\varLambda D^{-3/2})$. This is better than \eqref{e:vc}. As $x_c'$ is continuous and \eqref{e:vc} holds at $t=0$ by the same argument, the largest $t_1$ is $t_*$.

By \eqref{e:fG}, $x_c'\times\mathsf P=-\mathsf E^{-1}\bigl((\mathsf G-\mathsf b)'-\mathsf r\bigr)\times\mathsf P$. Integrate by parts. Here $|\mathsf G|+|\mathsf b|\le\varLambda$, $|\mathsf P|\le\varLambda D^{-3/2}$, $|\mathsf P'|\le D^{-9/2}$ and $|\mathsf E'|\lesssim D^{-9/2}$, so the integral is $\lesssim\varLambda D^{-3/2}+D^4\varLambda D^{-9/2}+\varLambda D^{-3/2}(D^4D^{-13/4}+\la D^{-11/4})=O(\varLambda D^{-1/2})$.
\end{proof}

\subsection{Peters' equations}\label{ss:peters}
Let $a$, $e$ be the semi-major axis and the eccentricity of the Kepler orbit through $(X,X')$, $X=x_1-x_2$, for the masses $M_i(0)$, $M=M(0)$. We combine Lemmas~\ref{l:flux}, \ref{l:near10} and Propositions~\ref{p:masses}, \ref{p:recoil}:
\begin{equation}\label{e:bal10}
\begin{aligned}
E_N(t)-E_N(t')&=\tfrac15\int_t^{t'}|Q'''|^2+O(D^{-1-c_5}),\\
L_N(t)_a-L_N(t')_a&=\tfrac25\int_t^{t'}\epsilon_{akl}Q''_{kj}Q'''_{lj}+O(D^{1/2-c_5}).
\end{aligned}
\end{equation}
Up to $O(D^{-2})$ and $O(D^{-9/10})$, $E_N$ and $L_N$ are the energy and the angular momentum of the relative motion with the masses $M_i(0)$. By Lemma~\ref{l:a}, $X''=-MX/|X|^3+O(\varLambda D^{-5/2})$. In $Q'''$ and $Q''$ derivatives may be formed with Newton's law; this changes the integrals by a relative error $\varLambda D^{-1/2}$. [Third derivatives of the path exist and are bounded by Theorem~\ref{t:exact}.]

Let $a_0$, $e_0$ be the elements of $X_N$, $s:=t/a_0^4$, and let $\mathcal E(s):=a_0E_N$, $\mathcal L(s):=a_0^{-1/2}|L_N|$. Bound Kepler orbits with $c\le|X|/a_0\le C$ correspond to $(\mathcal E,\mathcal L)$ in a compact set $\mathcal C$ [the elements at a time $s$ belong to a neighbourhood of $\mathcal C$, because the true orbit is admissible and follows the Kepler orbit for one period, forwards or backwards in time; if $t_*\lesssim\la$, then by \eqref{e:bal10} they differ by $O(D^{-c_5})$ from those at $t=0$, which are near $(a_0,e_0)$ by Theorem~\ref{t:past}~(c)], with $e^2=1+2\mathcal E\mathcal L^2/(M_1^3M_2^3M^{-1})$, and the period is a smooth function on $\mathcal C$. In one period the orbit differs from the Kepler orbit with the elements at its beginning by $O(\varLambda D^{1/2})$, and its velocity by $O(\varLambda D^{-1})$. So the integrals in \eqref{e:bal10} over one period are those for the Kepler orbit up to a relative error $\varLambda D^{-1/2}$. Peters and Mathews \cite{PM,Peters} computed them. Here is the calculation. Let $X=r\,n$, let $m$ be the unit vector normal to $n$ in the plane and in the direction of the motion, $\phi$ the angle from the pericentre, $h=r^2\dot\phi$, $p=a(1-e^2)=h^2/M$, $\mathsf u=1+e\cos\phi=p/r$, so $\dot r=(h/p)\,e\sin\phi$. With $\mu:=M_1M_2/M$, $Q$ is the trace-free part of $\mu X\otimes X$. From $\ddot X=-Mn/r^2$
\[
(X\otimes X)''=2\dot X\otimes\dot X-\frac{2M}rn\otimes n,\qquad(X\otimes X)'''=-\frac{2M}{r^2}\Bigl[\dot r\,n\otimes n+\frac{2h}r(n\otimes m+m\otimes n)\Bigr],
\]
and with $\dot X=\dot r\,n+(h/r)\,m$
\[
\frac15|Q'''|^2=\frac{8\mu^2M^2}{15\,r^4}\Bigl(\frac{12h^2}{r^2}+\dot r^2\Bigr),\qquad\frac25\epsilon_{3kl}Q''_{kj}Q'''_{lj}=\frac{8\mu^2Mh}{5\,r^3}\Bigl(\frac{2M}r+\frac{2h^2}{r^2}-\dot r^2\Bigr).
\]
We integrate over a period $2\pi a^{3/2}M^{-1/2}$ with $dt=r^2d\phi/h$, and use
\[
\begin{aligned}
\int_0^{2\pi}\mathsf u^2(12\mathsf u^2+e^2\sin^2\phi)\,d\phi&=24\pi\bigl(1+\tfrac{73}{24}e^2+\tfrac{37}{96}e^4\bigr),\\
\int_0^{2\pi}\mathsf u\,(2\mathsf u+2\mathsf u^2-e^2\sin^2\phi)\,d\phi&=8\pi\bigl(1+\tfrac78e^2\bigr).
\end{aligned}
\]
So the averages are
\[
-\langle\dot E\rangle=\frac{32}5\frac{M_1^2M_2^2M}{a^5}\,\frac{1+\frac{73}{24}e^2+\frac{37}{96}e^4}{(1-e^2)^{7/2}},\qquad-\langle\dot L\rangle=\frac{32}5\frac{M_1^2M_2^2M^{1/2}}{a^{7/2}}\,\frac{1+\frac78e^2}{(1-e^2)^2}.
\]
With $a=-M_1M_2/2E$ these are functions $-\Phi_1,-\Phi_2$ of $(\mathcal E,\mathcal L)$ in the scaled variables, which are \emph{smooth on a neighbourhood of $\mathcal C$, also at circular orbits}, because only $e^2$ occurs. Adding up the periods we get for $0\le s\le t_*/a_0^4$
\begin{equation}\label{e:pet}
(\mathcal E,\mathcal L)(s)=(\mathcal E,\mathcal L)(0)+\int_0^s(\Phi_1,\Phi_2)(\mathcal E,\mathcal L)ds'+O(D^{-c_5}).
\end{equation}
Peters' equations \eqref{e:Pet} are \eqref{e:pet} without the last term. [Use $E=-M_1M_2/2a$, $L^2=\mu^2Ma(1-e^2)$, hence $-2e\dot e/(1-e^2)=2\dot L/L-\dot a/a$, and $1+\frac{73}{24}e^2+\frac{37}{96}e^4-(1-e^2)(1+\frac78e^2)=\frac{19}6e^2(1+\frac{121}{304}e^2)$.] By Gronwall's lemma the two solutions differ by $O(D^{-c_5})$ plus the difference of the values at $s=0$, which is $O(D^{-\theta/4})$ by Theorem~\ref{t:past}~(c). The masses $M_i(0)$ differ from $\mu_i$ by $O(D^{-1/2})$, and this changes $\Phi_1$, $\Phi_2$ and the values at $s=0$ by $O(D^{-1/2})$.

\begin{proposition}\label{p:pet}
Let $(\alpha,\mathsf e)(s)$ be the solution of Peters' equations with the masses $\mu_i$ and $\alpha(0)=1$, $\mathsf e(0)=e_0<1$, let $0<\mathsf q<1$ and $\alpha(s_{\mathsf q})=\mathsf q$. Choose $D:=c_0a_0$ with $c_0=\frac14\mathsf q(1-e_0)$, $A:=4/c_0$, and $\varkappa$ with $\varkappa D^4=(s_{\mathsf q}+s_1)a_0^4$, where $s_1>0$ is so small that $\alpha\ge\frac34\mathsf q$ up to the time $s_{\mathsf q}+s_1$. For $a_0$ large the solution of Theorem~\ref{t:exact} exists on $[0,\varkappa D^4]$, it is admissible there, and
\[
|a(t)/a_0-\alpha(t/a_0^4)|+|e(t)^2-\mathsf e(t/a_0^4)^2|\lesssim D^{-c_6},\qquad c_6:=\min(c_5,\theta/4).
\]
\end{proposition}
\begin{proof}
On $[0,t_*]$ the elements are as stated. $\mathsf e$ does not increase, so $\alpha(1-\mathsf e)\ge\frac34\mathsf q(1-e_0)=3c_0$ and $\alpha(1+\mathsf e)\le2$. So $2D\le|X|\le3a_0<\frac45AD$ on $[0,t_*]$ for $a_0$ large. The other conditions in \eqref{e:adm} hold with a margin by Propositions~\ref{p:masses} and \ref{p:recoil}. If $t_*<\varkappa D^4$, one of the conditions would be violated immediately after $t_*$, a contradiction.
\end{proof}

\section{The law of Einstein, Infeld and Hoffmann}\label{sec:eih}

For two masses put $\mathsf N_1:=-M_2(x_1-x_2)/r_{12}^3$, $n:=(x_1-x_2)/r_{12}$, $r_{12}=|x_1-x_2|$, and
\begin{equation}\label{e:EIH}
\begin{aligned}
\mathrm{EIH}_1:=\frac{M_2}{r_{12}^2}\Bigl\{&n\Bigl[-|v_1|^2-2|v_2|^2+4v_1\cdot v_2+\tfrac32(n\cdot v_2)^2+\frac{5M_1+4M_2}{r_{12}}\Bigr]\\
&+\bigl(n\cdot(4v_1-3v_2)\bigr)(v_1-v_2)\Bigr\},
\end{aligned}
\end{equation}
and exchange the names for the other body.

\begin{theorem}\label{t:eih}
For $0\le t\le t_*$ the centres $x_i$ of the balls and the masses $M_i=M_i(t)$ of Theorem~\ref{t:exact} satisfy
\[
|x_i''-\mathsf N_i-\mathrm{EIH}_i|\le\varLambda D^{-7/2} .
\]
\end{theorem}

Here $\mathsf N_i\sim D^{-2}$ and $\mathrm{EIH}_i\sim D^{-3}$. Einstein, Infeld and Hoffmann \cite{EIH} found this law with surface integrals around the bodies. We also use a surface integral, but we do not compute it. We compare the pair with one body in an accelerated frame.

We take $i=1$. As the two bodies have the same role, this is sufficient. $\varLambda$ and $O_*$ are as in Section~\ref{sec:masses}.

\subsection{The field to the first post-Newtonian order}\label{ss:pn}
Write $\xi_i=x-x_i$, $n_i=\xi_i/|\xi_i|$, and define the potential $\mathsf V$ by $g_{00}=-e^{-2\mathsf V}$ [not to be confused with the size $V=D^{-1/2}$ of the velocities]. Let
\begin{gather}
\mathsf V_0:=\sum_i\frac{M_i}{|\xi_i|},\qquad \mathsf V_1:=\sum_i\Bigl[\frac{M_i}{|\xi_i|}\Bigl(\frac32|v_i|^2-\frac{M_{j(i)}}{r_{12}}\Bigr)+\frac12\pt_t^2\bigl(M_i|\xi_i|\bigr)\Bigr],\qquad A:=\sum_i\frac{M_iv_i}{|\xi_i|},\label{e:V01}\\
K^{jk}:=\sum_i\Bigl[M_i^2\frac{n_i^jn_i^k}{|\xi_i|^2}+\frac{4M_iv_i^jv_i^k}{|\xi_i|}\Bigr]+K_{12}^{jk},\qquad k_{jk}:=K^{jk}-\delta_{jk}K^{ll},\label{e:Kjk}
\end{gather}
where $j(i)$ is the other body and $K_{12}$ is the decaying solution of
\begin{equation}\label{e:K12}
\Delta K_{12}^{jk}=-4\bigl(\pt_j\psi_1\pt_k\psi_2+\pt_k\psi_1\pt_j\psi_2-\delta_{jk}\nabla\psi_1\cdot\nabla\psi_2\bigr),\qquad\psi_i=M_i/|\xi_i| .
\end{equation}
Then $\Delta \mathsf V_0=0$, $\Delta \mathsf V_1=\pt_t^2\mathsf V_0$, $\Delta A=0$ and
\begin{equation}\label{e:Keq}
\Delta K^{jk}=-4\pt_j\mathsf V_0\pt_k\mathsf V_0+2\delta_{jk}|\nabla \mathsf V_0|^2
\end{equation}
away from the centres.

\begin{lemma}\label{l:pn}
Let $0<\zeta<1$ be fixed. For $|\xi_1|,|\xi_2|\ge\zeta D$, $|x-x_c|\le D/\zeta$, $0\le t\le t_*$,
\[
g=-e^{-2\mathsf V}dt^2-8A_jdx^jdt+e^{2\mathsf V}(\delta_{jk}+k_{jk}+a_{jk}(t))dx^jdx^k+g_r,\qquad \mathsf V=\mathsf V_0+\mathsf V_1+a_{00}(t)+\mathsf V_r,
\]
where $|a_{00}|\le\varLambda D^{-13/6}$ and $|a_{jk}|\le\varLambda D^{-7/3}$ are functions of $t$ only, $|\mathsf V_r|\le\varLambda D^{-5/2}$, $|\nabla \mathsf V_r|\le\varLambda D^{-7/2}$, $(g_r)_{00}=0$, $|(g_r)_{0j}|\le\varLambda D^{-2}$, $|(g_r)_{jk}|\le\varLambda D^{-5/2}$. $\pt_x$ costs $D^{-1}$ in $\mathsf V_r$ and $g_r$, and $D_t$ costs $\om$ in all these functions. The constants depend on $\zeta$.
\end{lemma}
\begin{proof}
Let $r_1=D^{1/2}$, $\varrho_1=D^{4/3}$, $\Omega=\{w\ge r_1,\ |x-x_c|\le\varrho_1\}$. It is sufficient to consider $H_q$, $s_q$. As $\varrho_1\ll\la$, this field has all the properties below also for $t$ near $0$: $s_q$ is quiet through $t=0$, and $p_e=0$ for $t\ge-\la/8$. In $\Omega$ we have by \eqref{e:refb}, \eqref{e:Ii} and \eqref{e:Ub}
\begin{equation}\label{e:pn1}
\begin{gathered}
H^{00}=4\mathsf V_0+O_*(w^{-2}+D^{-1}w^{-1}+D^{-2}),\qquad H^{jk}=O_*(w^{-2}+D^{-1}w^{-1}+D^{-2}),\\
H^{0k}=4A_k+O_*(w^{-2}+D^{-3/2}w^{-1}+D^{-2}).
\end{gathered}
\end{equation}
[In $H^{0k}$ the term with $|v|^2+|c|$ in \eqref{e:refb} has a further factor $D^{-1/2}$, by the invariance under $t\mapsto-t$.] This gives $g_{0j}$.

\emph{The equation for $\mathsf V$.} For a static metric $-e^{-2\mathsf V}dt^2+e^{2\mathsf V}\ga_{jk}dx^jdx^k$ we have $R_{00}=-e^{-4\mathsf V}\Delta_\ga \mathsf V$ and $\gog^{jk}=|\ga|^{1/2}\ga^{jk}$. So in harmonic coordinates the equation $R_{00}=0$ is $\gog^{jk}\pt_j\pt_k\mathsf V=0$. In the general case there are further terms with two elements of the kind $\pt_t$, $g_{0j}$. The only linear one is $\pt_t^2\mathsf V$, by the harmonic gauge condition. The others have at least one more factor $w^{-1}$, and each of the two elements costs $D^{-1/2}$. So
\begin{equation}\label{e:pn2}
(\delta_{jk}-H^{jk})\pt_j\pt_k\mathsf V=\pt_t^2\mathsf V+O_*(D^{-1}w^{-4})\qquad\text{in }\Omega .
\end{equation}
Let $\mathsf V_{\rm app}:=\mathsf V_0+\mathsf V_1+\sum_iM_i^3/3|\xi_i|^3$ and $\mathsf V_e:=\mathsf V-\mathsf V_{\rm app}$. Near the ball $i$, $H^{jk}=M_i^2n_i^jn_i^k|\xi_i|^{-2}+\varLambda O_*(D^{-1}w^{-1}+D^{-3/4}w^{-2}+D^{-1/2}w^{-3})$. [This is the field of Schwarzschild in harmonic coordinates; the last two terms contain $S_iv_i$ and $S_i^2$, and $|S_i|\le\varLambda D^{-1/4}$ by Proposition~\ref{p:masses}.] As
\[
M_i^2\frac{n^jn^k}{r^2}\,\pt_j\pt_k\frac{M_i}r=\frac{2M_i^3}{r^5}=\Delta\frac{M_i^3}{3r^3},
\]
the largest terms cancel, and we find in $\Omega$
\begin{equation}\label{e:pn3}
|\Delta \mathsf V_e|\le\varLambda\bigl(D^{-2}w^{-3}+D^{-1}w^{-4}+D^{-3/4}w^{-5}+D^{-1/2}w^{-6}+D^{-4}w^{-1}+D^{-5}\bigr).
\end{equation}
[The last two terms come from $\pt_t^2(\mathsf V-\mathsf V_0)$ for $w\ge D$.]

\emph{The inner boundary.} On $|\xi_i|=r_1$ we use \eqref{e:m1}. For the ball $H_i^\circ$ let $\phi_i=M_{j(i)}/r_{12}$. In the inertial frame of the constant metric at infinity the ball has the velocity $v_i(1+2\phi_i)$. So with $y=(1+\phi_i)(\xi+\frac12v_i(v_i\cdot\xi))$, up to relative errors $O(D^{-3/2})$,
\[
\mathsf V[H_i^\circ]=\phi_i+\frac{M_i(1+2|v_i|^2)}{|y|}+\ldots=\phi_i+\frac{M_i}{|\xi|}\Bigl(1+2|v_i|^2-\phi_i-\frac{(v_i\cdot n_i)^2}2\Bigr)+\frac{M_i^3}{3|\xi|^3}+\ldots,
\]
and this is $\phi_i$ plus the part of $\mathsf V_{\rm app}$ that belongs to $M_i$, for a uniform motion. The omitted terms are $O_*(D^{-2}+D^{-1}w^{-2}+D^{-1/2}w^{-3})$ and a dipole $\varLambda O(D^{-3/4})\cdot\nabla|\xi|^{-1}$ from $S_iv_i$. The part of the other mass is $\phi_i+\mathsf g\cdot\xi+O(D^{-2}+D^{-3}w^2)$. So on $|\xi_i|=r_1$ $\mathsf V_e$ is $\varLambda O(D^{-2})$ plus this dipole.

\emph{The outer boundary.} On $|x-x_c|=\varrho_1$ we have $\mathsf V=\frac14(H^{00}+H^{ll})+O(\varrho_1^{-2})$ and $H=R_1+R_2+U$. By \eqref{e:Ub} and Proposition~\ref{p:waves}~(f) $|U|\le\varLambda D^{-1}\varrho_1^{-1}$. The source $\mathsf S_i$ of $R_i$ in \eqref{e:iter} is $O(w^{-4}+D^{-1}w^{-3})$ outside of the ball, with $\int\mathsf S_i^{00}=16\pi M_i+\varLambda O(D^{-1})$ and $\int\mathsf S_i^{jk}=\varLambda O(D^{-1})$ [for a ball at rest $\int\mathsf S^{jk}=0$, since $H^{jk}=O(|y|^{-2})$]. The part of $\mathsf S_i$ in $|y-x_i|\ge\frac12\varrho_1$ contributes $O(\varrho_1^{-2}+D^{-1}\varrho_1^{-1})$ to $R_i$. For the other part put $y=x_i(t')+\eta$, $\mathsf m(t'):=\mathsf S_i(t',x_i(t')+\eta)$ and $r(t'):=|x-x_i(t')-\eta|$ for fixed $x$ and $|\eta|\le\frac12\varrho_1$. Then $r\sim\varrho_1$, and its contribution to $4\pi R_i(t,x)$ is $\int\Phi_1d\eta$, where for $0\le s\le1$
\[
\Phi_s(t):=\int\frac{\mathsf m(t')}{r(t')}\,\delta\bigl(t-t'-s\,r(t')\bigr)dt',\qquad
\pt_s^l\Phi_s=(-1)^l\pt_t^l\int\mathsf m\,r^{l-1}\delta(t-t'-s\,r)\,dt',
\]
since $\pt_s\delta(t-t'-sr)=-\pt_t[r\,\delta(t-t'-sr)]$. Taylor's formula in $s$ of the order $6$ at $s=0$ reads
\begin{equation}\label{e:pnT}
\Phi_1=\sum_{l=0}^5\frac{(-1)^l}{l!}\pt_t^l\bigl(\mathsf m\,r^{l-1}\bigr)(t)+\int_0^1\frac{(1-s)^5}{5!}\,\pt_t^6\Bigl[\frac{\mathsf m\,r^5}{1+s\,r'}\Bigr]_{t'=t_s}ds,\qquad t_s=t-s\,r(t_s).
\end{equation}
Here $\eta$ is fixed. So $\pt_t$ falls on $x_i$ or on the parameters $q_i$, $(x_i-x_c)/\la$ of $\mathsf S_i$ only, and costs $\om$ [$|x_i^{(k)}|\lesssim V\om^{k-1}$, $V/\varrho_1\le\om$, and a derivative with respect to $c_i$ occurs with $c_i^{(k)}=O(D^{-1}\om^k)$, see \eqref{e:Sinf}]. As $\int|\mathsf m|d\eta\lesssim1$, the remainder contributes $O(\om^6\varrho_1^5)$. In the sum we replace $r^{l-1}$ by $|\xi_i|^{l-1}$, with an error $\lesssim|\eta|\varrho_1^{l-2}$, where $\int|\eta||\mathsf m|d\eta\le\varLambda D^{-1}\varrho_1$, and then $\int\mathsf m^{00}d\eta$ by $16\pi M_i$. Together
\[
\begin{aligned}
\frac14R_i^{00}&=\sum_{l=0}^5\frac{(-1)^l}{l!}\pt_t^l\bigl(M_i|\xi_i|^{l-1}\bigr)+\varLambda O\bigl(D^{-1}\varrho_1^{-1}+\varrho_1^{-2}+\om^6\varrho_1^5\bigr)\\&=\frac{M_i}{|\xi_i|}+\frac12\pt_t^2(M_i|\xi_i|)+\varLambda O\bigl(D^{-1}\varrho_1^{-1}+\varrho_1^{-2}+\om^6\varrho_1^5+\om^3D\varrho_1\bigr).
\end{aligned}
\]
[Note that $\om\varrho_1\le1$. For $l=1$ the term is $-M_i'$, and for $l\ge3$ it is $\lesssim\varLambda\om^lD\varrho_1^{l-2}$: a time derivative falls on $x_i$ and lowers the power of $\varrho_1$ by one, or on $M_i$, where $M_i'=O(\varLambda D^{-7/2})$.] The four errors are $\le\varLambda D^{-13/6}$. In the same way, now with $\int\mathsf m^{jk}d\eta=\varLambda O(D^{-1})$ and without a main term,
\begin{equation}\label{e:pn4}
H^{jk}=\varLambda O\bigl(D^{-1}\varrho_1^{-1}+\varrho_1^{-2}+\om^6\varrho_1^5\bigr)=\varLambda O(D^{-7/3})\qquad\text{on }|x-x_c|=\varrho_1 .
\end{equation}
So $|\mathsf V_e|\le\varLambda D^{-13/6}$ on the outer boundary.

\emph{End.} $\mathsf V_e$ minus the Newtonian potential of $\Delta \mathsf V_e$ is harmonic in $\Omega$. So it is the sum of a harmonic function in $|x-x_c|<\varrho_1$, $\varLambda O(D^{-13/6})$, with the gradient $\varLambda D^{-13/6}/\varrho_1=\varLambda D^{-7/2}$, whose value at $x_1$ we call $a_{00}(t)$, and of functions that are harmonic for $|\xi_i|>r_1$ and decay, $\le\varLambda(D^{-2}r_1/|\xi_i|+D^{-3/4}|\xi_i|^{-2})$. For $w\sim D$ these are $\varLambda D^{-5/2}$. The potential of the source \eqref{e:pn3} is for $w\sim D$ bounded by $\varLambda(D^{-3}+D^{-2}r_1^{-1}+D^{-7/4}r_1^{-2}+D^{-3/2}r_1^{-3}+D^{-4}\varrho_1+D^{-5}\varrho_1^2)$, where the last two terms are slowly varying and their value at $x_1$ is included in $a_{00}$, with a gradient $\le\varLambda D^{-7/2}$. As $|\xi_i|^{-3}\sim D^{-3}$, this is the statement for $\mathsf V$. Interior estimates give the higher derivatives.

\emph{The components $jk$.} In the vacuum \eqref{e:red} reads $\Delta H^{jk}=\mathfrak N^{jk}[H]$ with
\[
\mathfrak N^{jk}[H]:=\pt_t^2H^{jk}+H^{ab}\pt_a\pt_bH^{jk}+\cQ^{jk}(H)[\pt H,\pt H].
\]
\emph{Its main part.} Let $\cQ_0[\phi]$ be the value of $\cQ^{jk}(0)$ for a static field with $H^{00}=4\phi$ as the only component. By invariance under rotations $\cQ_0[\phi]=\al\,\pt_j\phi\,\pt_k\phi+\beta\,\delta_{jk}|\nabla\phi|^2$ with numbers $\al$, $\beta$. The field of Schwarzschild in harmonic coordinates has $H^{00}=4M/r+O(M^2)$, $H^{jk}=M^2n^jn^kr^{-2}$, and in the order $M^2$ the equation is $\Delta(M^2n^jn^kr^{-2})=\cQ_0[M/r]$. The left side is $M^2r^{-4}(2\delta_{jk}-4n^jn^k)$. So $\al=-4$, $\beta=2$, and by \eqref{e:Keq} $\Delta K^{jk}=\cQ_0[\mathsf V_0]$. Therefore $K_e:=H^{jk}-K^{jk}$ satisfies $\Delta K_e=\mathfrak N^{jk}[H]-\cQ_0[\mathsf V_0]$.

\emph{The rest.} First take the terms with two elements of the kind $\pt_t$, $H^{0l}$. The ball with $v_i=0$, $c_i^{0l}=0$, $S_i=0$ is static, so the part of $H^{0l}$ of the order $w^{-2}$ near the ball $i$ has one of these numbers as a factor. By \eqref{e:pn1} these terms are at most the right side of \eqref{e:pn3}. For $w\ge D/8$ the other terms of $\mathfrak N[H]-\cQ_0[\mathsf V_0]$ contain three factors $H$, or two factors $\pt H$ of which one is $\pt(H^{00}-4\mathsf V_0)$ or $\pt H^{lm}$. By \eqref{e:pn1} they are $O_*(w^{-5}+D^{-1}w^{-4}+D^{-2}w^{-3})$, and $w^{-5}\lesssim D^{-1}w^{-4}$ there.

For $w\le D/8$, near the ball $i$, let $H_{\rm S}$ be the field of Schwarzschild with the mass $M_i$ and the centre $x_i$, and $\phi_*:=4M_{j(i)}/|\xi_{j(i)}|$. The bounds that gave \eqref{e:pn1} give
\[
\begin{gathered}
H^{00}=H_{\rm S}^{00}+\phi_*+h^{00},\qquad H^{lm}=H^{lm}_{\rm S}+h^{lm},\\
h=O_*(D^{-1}w^{-1}+D^{-2})+\varLambda O_*(D^{-3/4}w^{-2}+D^{-1/2}w^{-3}) .
\end{gathered}
\]
[The first term contains $|v_i|^2+|c_i|$, the last two $S_iv_i$ and $S_i^2$.] As $H_{\rm S}$ is an exact solution with $\Delta H_{\rm S}^{jk}=\cQ_0[M_i/|\xi_i|]$, we have $\mathfrak N[H_{\rm S}]-\cQ_0[M_i/|\xi_i|]=0$. We subtract this from $\mathfrak N[H]-\cQ_0[\mathsf V_0]$. What is left are the following products, where $H,H_{\rm S}=O_*(w^{-1})$, $\phi_*=O(D^{-1})$ and $\pt\phi_*=O(D^{-2})$:
\begin{itemize}
\item from $H^{ab}\pt_a\pt_bH^{jk}$: $H\,\pt\pt h^{jk}$ and $(\phi_*+h)\,\pt\pt H_{\rm S}^{jk}$, where $H_{\rm S}^{jk}=O_*(w^{-2})$;
\item from $\cQ(0)$: $\pt h$ times $\pt H$, $\pt H_{\rm S}$ or $\pt\phi_*$, and $\pt\phi_*$ times $\pt(H_{\rm S}^{00}-4M_i/|\xi_i|)=O(w^{-3})$ or $\pt H^{lm}_{\rm S}=O(w^{-3})$;
\item from $\cQ(H)-\cQ(0)$: products of three factors, of the size $w^{-1}w^{-2}w^{-2}$, in which at least one factor $H$ or $\pt H$ is replaced by $\phi_*+h$ or $\pt(\phi_*+h)$.
\end{itemize}
Each of them is at most the right side of \eqref{e:pn3}. So $K_e$ satisfies \eqref{e:pn3} as well.

\emph{End of the proof.} On $|\xi_i|=r_1$ we have $K_e=\varLambda O(D^{-2})$ plus a dipole as above, by \eqref{e:m1} and since $K_{12}=O(\ell D^{-2})$ there. On the outer boundary $K_e$ is $\varLambda O(D^{-7/3})$ by \eqref{e:pn4}. So $K_e=\varLambda O(D^{-5/2})$ for $w\sim D$, up to a function with the size $\varLambda D^{-7/3}$ and the gradient $\varLambda D^{-7/2}$, whose value at $x_1$ gives $a_{jk}(t)$. Finally $|\ga|^{1/2}\ga^{jk}=\delta_{jk}-H^{jk}+O(D^{-3})$ gives $\ga_{jk}=\delta_{jk}+K^{jk}-\delta_{jk}K^{ll}+\ldots$.
\end{proof}

\emph{The usual form.} Put $t=\tilde t+\frac12\sum_iM_i\pt_t|\xi_i|$. As $\pt_j\pt_t|\xi_i|=(-v_i^j+(v_i\cdot n_i)n_i^j)/|\xi_i|$, this changes $\mathsf V$ into $\mathsf V-\frac12\sum_i\pt_t^2(M_i|\xi_i|)$ and $g_{0j}$ into
\[
-4\sum_i\frac{M_i}{|\xi_i|}\Bigl(\frac78v_i^j+\frac18(v_i\cdot n_i)n_i^j\Bigr),
\]
and it changes the other terms by less than the errors in Lemma~\ref{l:pn}. The function $a_{00}(t)$ disappears if we use $\int e^{-a_{00}}dt$ as the time. So with a change of the time alone the metric has the form that is usual for the law of Einstein, Infeld and Hoffmann: $g_{00}=-e^{-2\mathsf U}$, $\mathsf U=\sum_iM_i(1+\frac32|v_i|^2-M_{j(i)}/r_{12})/|\xi_i|$, $g_{jk}=e^{2\mathsf U}(\delta_{jk}+O(\varLambda D^{-2}))$.

\subsection{A functional of the field on a sphere}\label{ss:FF}
Let $\Sigma_t=\{|x-x_1(t)|=\mathsf RD\}$ with a number $\frac1{20}\le\mathsf R\le\frac18$. For a metric $g$ define $\mathsf E,\mathsf P,\mathsf G$ by \eqref{e:charges10} with $x_1$ in place of $x_c$, and
\[
\mathsf J_{\mathsf z}:=\frac1{16\pi}\oint_{\Sigma_t}\bigl(\mathsf j^j_{\mathsf z}n_j-(v_1\cdot n)\mathsf j^0_{\mathsf z}\bigr)dS,\qquad
\mathfrak F_k:=\mathsf G_k''+(\mathsf E\,v_1^k)'+(\mathsf J_{\mathsf z^{(k)}})'-\mathsf J_{\pt_k} .
\]
By \eqref{e:flux} and the first paragraph of the proof of Lemma~\ref{l:flux}, $\mathsf G_k'=\mathsf P_k-\mathsf Ev_1^k-\mathsf J_{\mathsf z^{(k)}}$ and $\mathsf P_k'=\mathsf J_{\pt_k}$ \emph{for a vacuum metric}. So
\begin{equation}\label{e:FF0}
\mathfrak F[g]=0\quad\text{if $g$ is a vacuum metric near }\Sigma_t .
\end{equation}
The point of this combination is that the momentum $\mathsf P$ has been eliminated. It contains $g_{0j}$ linearly, and we do not know $g_{0j}$ with the precision that would be needed. $\mathfrak F$ does not change under $t\mapsto-t$. So $\pt_t$, $v_1$ and $g_{0j}$ occur in even number only.

Consider metrics as in Lemma~\ref{l:pn} without $g_r$ and $\mathsf V_r$, for any functions $\mathsf V_0,\mathsf V_1,A,k$ near $\Sigma_t$ of the sizes $D^{-1},D^{-2},D^{-3/2},D^{-2}$, where $\pt_x$, $\pt_t$ cost $D^{-1}$, $D^{-3/2}$, and with $\Delta \mathsf V_0=0$ near $\Sigma_t$. $\mathsf j$ is quadratic in $\pt g$, where for $\mathsf z^{(k)}$ one factor $\pt g$ may be replaced by $g\,\pt\mathsf z$. By \eqref{e:tN}
\begin{equation}\label{e:FF1}
\mathfrak F=\mathfrak F_0+\mathfrak F_1+O(D^{-4}),\qquad\mathfrak F_0=m\,(v_1'-\nabla\phi_0(x_1))\quad\text{if }\mathsf V_0=\frac m{|\xi_1|}+\phi_0,
\end{equation}
with $\phi_0$ harmonic in the ball. $\mathfrak F_1=\mathfrak F_1[\mathsf V_0,\mathsf V_1,A,k]$ is of the size $D^{-3}$. It is an integral over the sphere of polynomials in the fields and their derivatives, and it depends on $\mathsf V_1$ and $k$ linearly. [The values for $\mathsf V_0$: The linear parts of $\mathsf G$ and $\mathsf E$ and the flux of the quadratic form \eqref{e:tN} do not depend on $\mathsf R$ for harmonic functions. Let $\mathsf R\to0$. Then $\phi_0$ contributes nothing to $\mathsf G$ and $\mathsf E$, and $m/|\xi_1|$ gives $0$ and $m$. In $\mathsf J_{\pt_k}$ the square of $\phi_0$ gives $0$, the square of $m/|\xi_1|$ gives $0$ by symmetry, and the product gives $m\nabla\phi_0(x_1)$ as in the proof of Lemma~\ref{l:a}.] The next orders of the fields, $D^{-3}$ in $g_{00}$, $g_{jk}$ and $D^{-5/2}$ in $g_{0j}$, enter only in $O(D^{-4})$, since every $g_{0j}$ has a partner $\pt_t$, $v_1$ or $g_{0j}$. \emph{Here it matters that $\mathsf P$ has been eliminated.} A constant added to $\mathsf V_1$ or a constant matrix added to $k$ does not change $\mathfrak F_1$: without derivatives $\mathsf V_1$ and $k$ occur in $\mathfrak F_1$ only through the linear part of $\mathsf G$, and $\oint n_jdS=0$.

For the exact solution, \eqref{e:FF0} and Lemma~\ref{l:pn} give
\begin{equation}\label{e:FF2}
0=M_1(x_1''-\mathsf N_1)+\mathfrak F_1[\mathsf V_0,\mathsf V_1,A,k]+O(\varLambda D^{-7/2}),
\end{equation}
since $\mathsf V_r$ and $g_r$ change $\mathsf G$ by $\varLambda D^{-1/2}$, $\mathsf E$ by $\varLambda D^{-3/2}$, $\mathsf J_{\mathsf z^{(k)}}$ by $\varLambda D^{-2}$ and $\mathsf J_{\pt_k}$ by $\varLambda D^{-7/2}$, where again $(g_r)_{0j}$ occurs with a partner. [For example $(g_r)_{0j}\pt_t$ gives $D^3\cdot\om\cdot\varLambda D^{-2}$ in $\mathsf G$ and $D^2D^{-3}\varLambda D^{-5/2}$ in $\mathsf J_{\pt_k}$.] The functions $a_{00}(t)$, $a_{jk}(t)$ drop out of the linear parts, because $\oint n_jdS=0$, and in the nonlinear terms they give less than this. The term $\mathsf E'v_1$ in $\mathfrak F$ contains $M_1'v_1=O(\varLambda D^{-4})$ by Proposition~\ref{p:masses}. It remains to find $\mathfrak F_1$. In $\mathfrak F_1$ second and higher derivatives of $x_i$ may be formed with Newton's law, by Lemma~\ref{l:a}, and $M_i'=0$.

\subsection{The model}\label{ss:model}
So let $y_1(\si),y_2(\si)$ be a solution of Newton's equations with the masses $M_1,M_2$ and $|y_1-y_2|\ge1$. For small $\ve>0$ we take $x_i(t)=\ve^{-1}y_i(\ve^{3/2}t)$ and the metric $g_\ve$ that is given by \eqref{e:V01}, \eqref{e:Kjk}. In the variables $\si=\ve^{3/2}t$, $y=\ve x$ it is
\begin{equation}\label{e:mod}
\ve^2g_\ve=-\ve^{-1}e^{-2\ve\mathsf V}d\si^2-8\ve\,\mathsf A_jdy^jd\si+e^{2\ve\mathsf V}(\delta_{jk}+\ve^2\mathsf k_{jk})dy^jdy^k,\qquad\mathsf V=\mathsf V_0+\ve\mathsf V_1,
\end{equation}
where $\mathsf V_0,\mathsf V_1,\mathsf A,\mathsf k$ are the functions \eqref{e:V01}, \eqref{e:Kjk} for $y_i(\si)$. They do not depend on $\ve$. We write $Y=y-y_1(\si)$ and $'$ for $\pt_\si$. Then $\mathfrak F[g_\ve]=\ve^3\mathfrak F_1(\mathsf R)+O(\ve^4)$, and $\mathfrak F_1(\mathsf R)$ is defined for all $0<\mathsf R\le\frac18$.

For a metric \eqref{e:mod} with any smooth functions $\mathsf V_0,\mathsf V_1,\mathsf A,\mathsf k$ one finds
\begin{equation}\label{e:Ric}
\begin{aligned}
R_{\si\si}&=-\Delta\mathsf V_0+\ve\bigl[-\Delta\mathsf V_1+4\mathsf V_0\Delta\mathsf V_0-\pt_\si(4\dive\mathsf A+3\mathsf V_0')\bigr]+O(\ve^2),\\
R_{\si j}&=2\ve\bigl[\Delta\mathsf A_j-\pt_j(\dive\mathsf A+\mathsf V_0')\bigr]+O(\ve^2),\\
R_{jk}&=-\ve\,\delta_{jk}\Delta\mathsf V_0+\ve^2\bigl[\operatorname{Ric}^{(3)}_{jk}[\mathsf k]-2\pt_j\mathsf V_0\pt_k\mathsf V_0+\delta_{jk}(\mathsf V_0''-\Delta\mathsf V_1)+2\pt_\si(\pt_j\mathsf A_k+\pt_k\mathsf A_j)\bigr]+O(\ve^3),
\end{aligned}
\end{equation}
where $\operatorname{Ric}^{(3)}$ is the linear Ricci tensor in three dimensions. [Put $f=\ve\mathsf V$, $\mathcal N=\ve^{-1/2}e^{-f}$, $\beta_j=-4\ve\mathsf A_j$, and let $\bar g$ be the metric in the space. For $\beta=0$ and without $\pt_\si$ the Ricci tensor is $R_{\si\si}=\mathcal N\Delta_{\bar g}\mathcal N=-\ve^{-1}e^{-4f}\Delta f$ up to terms with $\mathsf k$, which are smaller, and $R_{jk}=\operatorname{Ric}[\bar g]_{jk}-\mathcal N^{-1}\bar\nabla_j\bar\nabla_k\mathcal N$. In the latter
\[
\begin{aligned}
\operatorname{Ric}[\bar g]_{jk}&=-\pt_j\pt_kf-\delta_{jk}\Delta f+\pt_jf\pt_kf-\delta_{jk}|\nabla f|^2+\ve^2\operatorname{Ric}^{(3)}_{jk}[\mathsf k],\\
-\mathcal N^{-1}\bar\nabla_j\bar\nabla_k\mathcal N&=\pt_j\pt_kf-3\pt_jf\pt_kf+\delta_{jk}|\nabla f|^2
\end{aligned}
\]
up to $O(\ve^3)$. The terms with $\pt_\si$ and $\beta$ are needed to first order only. They are $\pt_\si\dive\beta-\frac12\pt_\si^2\bar g_{ll}$ in $R_{\si\si}$, $\frac12(\pt_j\dive\beta-\Delta\beta_j)+\frac12\pt_\si(\pt_k\bar g_{jk}-\pt_j\bar g_{ll})$ in $R_{\si j}$, and $\frac\ve2\pt_\si(\pt_\si\bar g_{jk}-\pt_j\beta_k-\pt_k\beta_j)$ in $R_{jk}$, with $\pt_\si\bar g_{jk}=2\ve\mathsf V_0'\delta_{jk}$.]

\begin{lemma}\label{l:model}
The terms that are written in \eqref{e:Ric} vanish for the model. $\mathfrak F_1(\mathsf R)$ does not depend on $\mathsf R$.
\end{lemma}
\begin{proof}
$\dive\mathsf A=-\mathsf V_0'$ by \eqref{e:V01}, and $\Delta\mathsf V_1=\mathsf V_0''$. This leaves $R_{jk}$. Let $\mathsf D^k:=\pt_j\mathsf K^{jk}+4\mathsf A_k'$. By \eqref{e:Keq} and $\Delta\mathsf V_0=0$, $\mathsf D^k$ is harmonic away from the centres, and it decays. Near $y_1$ its singular part is
\[
\frac{4M_1y_1''^k}{|Y|}+4M_1v_1^k\frac{v_1\cdot Y}{|Y|^3}-4M_1v_1^k\frac{v_1\cdot Y}{|Y|^3}-\frac{4M_1\mathsf N_1^k}{|Y|}=0 .
\]
Here $\pt_j(Y^jY^k|Y|^{-4})=0$ was used, and the last term is the divergence of $\mathsf K_{12}$: by \eqref{e:K12} $\Delta\pt_j\mathsf K_{12}^{jk}=-4\Delta\psi_1\pt_k\psi_2-4\Delta\psi_2\pt_k\psi_1$, and near $y_1$ this is $16\pi M_1\mathsf N_1^k$ times the delta function. So $\mathsf D=0$. \emph{This is Newton's law as an integrability condition.} With $\mathsf k_{jk}=\mathsf K^{jk}-\delta_{jk}\mathsf K^{ll}$ we compute
\[
\operatorname{Ric}^{(3)}_{jk}[\mathsf k]=\tfrac12(\pt_j\pt_l\mathsf K^{lk}+\pt_k\pt_l\mathsf K^{lj})-\tfrac12\Delta\mathsf K^{jk}+\tfrac12\delta_{jk}\Delta\mathsf K^{ll}=-2(\pt_j\mathsf A_k'+\pt_k\mathsf A_j')+2\pt_j\mathsf V_0\pt_k\mathsf V_0,
\]
and $R_{jk}=O(\ve^3)$ follows.

In the original variables these are $G^0{}_0,G^j{}_k=O(\ve^5)$, $G^0{}_j,G^j{}_0=O(\ve^{9/2})$. Put $\mathsf t^m_{\mathsf z}:=2|g|^{1/2}G^m{}_n\mathsf z^n$. If the metric is not a vacuum metric, Lemma~\ref{l:kbl} replaces $\mathsf j$ by $\mathsf j-\mathsf t$ in \eqref{e:flux}. Hence $\mathfrak F_k=(\mathsf T_{\mathsf z^{(k)}})'-\mathsf T_{\pt_k}$, where $\mathsf T$ is defined as $\mathsf J$ with $\mathsf t$ in place of $\mathsf j$. By Bianchi's identity \[\pt_m\mathsf t^m_{\mathsf z}=|g|^{1/2}G^{mn}\pounds_{\mathsf z}g_{mn},\] and $\pounds_{\mathsf z}\eta=0$ for both fields. So for the shell $B$ between two spheres, up to $O(\ve^4)$ in $\mathfrak F$,
\[
16\pi\,\mathsf T_{\mathsf z}\Big|_{\rm inner}^{\rm outer}=-\frac d{dt}\int_B\mathsf t^0_{\mathsf z}+\int_B\mathsf t^0_{\pt_t\mathsf z},\qquad\pt_t\mathsf z^{(k)}=-v_1^k\pt_t-\pt_k,\quad\pt_t\pt_k=0 .
\]
[We have left out the volume integral of $|g|^{1/2}G^{mn}\pounds_{\mathsf z}g_{mn}$. As $\pounds_{\mathsf z}g=\pounds_{\mathsf z}(g-\eta)$, it is $\ve^{-3}O(\ve^5\ve^2+\ve^{9/2}\ve^{5/2})$ for $\mathsf z=\pt_k$, and $\ve^{-3}O(\ve^5\ve^{3/2}+\ve^{9/2}\ve)$ for $\mathsf z^{(k)}$, where $\pt_t$ gives a further factor $\ve^{3/2}$. Both are $O(\ve^4)$.] In $\mathfrak F_k$ the two terms $\frac d{dt}\int_B\mathsf t^0_{\pt_k}$ cancel. The others are $\ve^3\cdot\ve^{-3}\cdot\ve^{-1}\ve^5$ and $\ve^{3/2}\ve^{1/2}\ve^{-3}\ve^5$, that is $O(\ve^4)$.
\end{proof}

So we may let $\mathsf R\to0$. In this limit only the immediate neighbourhood of the first body counts, and there the pair looks like one body in an accelerated frame.

\subsection{One body in an accelerated frame}\label{ss:acc}
The metric of Schwarzschild with the mass $M_1$ in harmonic coordinates $(S,X)$ and in the scaled variables is
\[
\begin{gathered}-\ve^{-1}e^{-2\ve\mathsf V_S}dS^2+e^{2\ve\mathsf V_S}(\delta_{jk}+\ve^2\mathsf k_{S,jk})dX^jdX^k,\\ \mathsf V_S=\frac{M_1}{|X|}+O(\ve^2),\qquad\mathsf k_S=M_1^2\frac{X^jX^k-|X|^2\delta_{jk}}{|X|^4}+O(\ve).\end{gathered}
\]
Let $Z$, $\mathsf w$, $q$ be functions of $\si$ with values in $\R^3$ and $c$ a function of $\si$. Put
\begin{gather*}
S=\si+\ve F+\ve^2F_2,\qquad X=y+Z+\ve Q+\ve^2Q_2,\\
F=Z'\cdot y+f,\quad f'=\tfrac12|Z'|^2-c,\qquad Q=c\,y+\tfrac12Z'(Z'\cdot y)-(Z''\cdot y)y+\tfrac12|y|^2Z''+\mathsf w\times y+q,\\
F_2=\tfrac16(Z'\cdot Z''-c')|y|^2+\tfrac1{10}(Z'''\cdot y)|y|^2+(\text{a harmonic polynomial of degree }2\text{ in }y),
\end{gather*}
where the coefficients of the polynomial are any functions of $\si$, and $Q_2(\si,y)$ is a vector field that is smooth for $y\ne z(\si)$. [For fixed $\mathsf R$ we let first $\ve\to0$ and then $\mathsf R\to0$. So we need the coordinates and the vacuum equations near the sphere only.] Let $z(\si)$ be the position of the body, $X(\si,z)=0$ for $Q_2=0$, and $v:=z'$, $Y:=y-z$.

\begin{lemma}\label{l:acc}
In the coordinates $(\si,y)$ the metric has the form \eqref{e:mod} up to terms that do not influence $\mathfrak F_1$, with
\begin{gather*}
\mathsf V_0=\frac{M_1}{|Y|}+\phi_{G0},\qquad\mathsf V_1=\frac{M_1}{|Y|}\Bigl(\frac32|v|^2-\phi_{G0}(z)\Bigr)+\frac12\pt_\si^2(M_1|Y|)+\phi_{G1},\qquad\mathsf A=\frac{M_1v}{|Y|}+\al_G,\\
\mathsf k=M_1^2\frac{Y^jY^k-|Y|^2\delta_{jk}}{|Y|^4}+\frac{4M_1(v^jv^k-|v|^2\delta_{jk})}{|Y|}+\pt_jQ_2^k+\pt_kQ_2^j+\text{(smooth near $Y=0$)} .
\end{gather*}
Here $\phi_{G0}$ is the part of $c-Z''\cdot y$ of the order $\ve^0$, when $c$ and $Z$ are expanded in $\ve$; the rest, which is smooth, is counted in $\phi_{G1}$. The functions $\phi_{G1}$, $\al_G$ are smooth, do not depend on $M_1$ and satisfy $\dive\al_G=-\phi_{G0}'$. For given smooth functions $z(\si)$, $\phi_*(\si)$, $\al_*(\si)$, and a matrix $\mathsf a_*(\si)$ with the trace $-\phi_*'+v\cdot z''$, the functions can be chosen such that $z(\si)$ is the position up to $O(\ve^2)$, and at $y=z(\si)$, for $\ve=0$, $\phi_{G0}=\phi_*$, $\al_G=\al_*$, $\nabla\al_G=\mathsf a_*$.
\end{lemma}
\begin{proof}
$F$ removes the terms $d\si\,dy$ of order $1$, and $\pt_jQ_k+\pt_kQ_j=2\phi_{G0}\delta_{jk}+Z_j'Z_k'$. The coefficient of $2\,d\si^2$ in the order $\ve^0$ gives $\mathsf V_0=\mathsf V_S-F'+\frac12|Z'|^2=\mathsf V_S+\phi_{G0}$. In the next order, with $\mathsf V_S$ at $X=Y+\ve(Q(y)-Q(z))$,
\[
\mathsf V=\mathsf V_S+\phi_{G0}+\ve\bigl\{\mathsf V_0^2-\mathsf V_S^2+2\mathsf V_SF'-\tfrac12F'^2-F_2'+\mathsf V_S|Z'|^2+Z'\cdot Q'\bigr\}+O(\ve^2).
\]
The terms with $M_1$ in the braces are $2\mathsf V_S(\phi_{G0}+F'+\frac12|Z'|^2)=2M_1|v|^2/|Y|$. The shift of $X$ gives
\[
-M_1\frac{Y\cdot(Q(y)-Q(z))}{|Y|^3}=M_1\Bigl[-\frac{\phi_{G0}(z)}{|Y|}-\frac{(v\cdot Y)^2}{2|Y|^3}+\frac{Z''\cdot Y}{2|Y|}\Bigr].
\]
As $\frac12\pt_\si^2|Y|=\frac12\bigl[|v|^2/|Y|-(v\cdot Y)^2/|Y|^3-v'\cdot Y/|Y|\bigr]$ and $v'=-Z''$ up to $O(\ve)$, the sum is as stated. The component $g_{\si j}$ in the order $\ve$ is
\[
-4\mathsf A_j=4\mathsf V_SZ_j'-F'Z_j'+Z'\cdot\pt_jQ+Q_j'-\pt_jF_2 ,
\]
and $Z'=-v$. The divergence follows from $\Delta Q=Z''$, $\dive Q=3\phi_{G0}+\frac12|Z'|^2$ and $\Delta F_2=Z'\cdot Z''-\phi_{G0}'$. In the order $\ve^2$ the coefficient of $dy^jdy^k$ minus the one of $e^{2\ve\mathsf V}\delta_{jk}$ contains $M_1$ in $\mathsf k_S$, in $2\mathsf V_SZ_j'Z_k'$ twice, and in $-2\delta_{jk}\cdot2M_1|v|^2/|Y|$. This is $\mathsf k$. $Q_2$ contributes only to $\mathsf k$ in the orders considered.

\emph{Choice.} $Z$ is found from $z=-Z-\ve Q(\si,-Z)$, $c$ from $\phi_*$, the linear part of $F_2$ or $q$ from $\al_*$. The symmetric trace-free part of $\nabla\al_G$ is that of $\nabla^2F_2/4$ plus given terms, and the antisymmetric part contains $\mathsf w'$. The trace is fixed by $\dive\al_G=-\phi_{G0}'$.
\end{proof}

\begin{lemma}\label{l:geo}
In the situation of Lemma~\ref{l:acc}, at $y=z(\si)$, $v=z'=O(1)$,
\begin{gather*}
z''=\nabla\phi_{G0}+\ve\bigl(\nabla\phi_{G1}+\Gamma[v;\phi_{G0},\al_G]\bigr)+O(\ve^2),\\
\Gamma[v;\phi,\al]:=|v|^2\nabla\phi-4\phi\nabla\phi-4(v\cdot\nabla\phi)v-3\phi'v+4\al'+4(v\cdot\nabla)\al-4\nabla(\al\cdot v)|_{v\ \rm fixed}.
\end{gather*}
\end{lemma}
\begin{proof}
The curve $z$ and the functions $\phi_{G0},\phi_{G1},\al_G$ do not depend on $M_1$. So put $M_1=0$. Then the metric is flat, and $z$ is the straight line $X=0$, a geodesic, in the metric \eqref{e:mod} with $\mathsf V=\phi:=\phi_{G0}+\ve\phi_{G1}$, $\mathsf A=\al_G$. Up to a constant and a factor its Lagrangian is $\frac12|v|^2+\phi+\ve\bigl(\frac18|v|^4+\frac32\phi|v|^2-\frac12\phi^2-4\al\cdot v\bigr)+O(\ve^2)$, and its equation is the one stated, when $z''$ is replaced by $\nabla\phi_{G0}$ in the terms with the factor $\ve$.
\end{proof}

\subsection{Comparison and end of the proof}\label{ss:cmp}
Near $y_1$ the model has the form of Lemma~\ref{l:acc} with
\begin{equation}\label{e:phi01}
\phi_0=\frac{M_2}{|y-y_2|},\qquad\phi_1=\frac{M_2}{|y-y_2|}\Bigl(\frac32|v_2|^2-\frac{M_1}{|y_1-y_2|}\Bigr)+\frac12\pt_\si^2\bigl(M_2|y-y_2|\bigr),\qquad\al=\frac{M_2v_2}{|y-y_2|}
\end{equation}
in place of $\phi_{G0},\phi_{G1},\al_G$. Choose the metric $G_\ve$ of one body as in Lemma~\ref{l:acc} for $z=y_1$, $\phi_*=\phi_0(y_1)$, $\al_*=\al(y_1)$, $\mathsf a_*=\nabla\al(y_1)$; the condition for the trace holds because of $\dive\al=-\phi_0'$. By Lemma~\ref{l:geo} for $\ve=0$ and Newton's law $\nabla\phi_{G0}(y_1)=y_1''=\nabla\phi_0(y_1)$. So for the differences of model and $G_\ve$ we have
\begin{equation}\label{e:dif}
\delta\mathsf V_0=E_{jk}Y^jY^k+O(|Y|^3),\qquad\delta\mathsf V_1=\text{const}+\beta\cdot Y+O(|Y|^2),\qquad\delta\mathsf A=O(|Y|^2),
\end{equation}
where $\beta=\nabla(\phi_1-\phi_{G1})(y_1)$, and the $\si$-derivatives at fixed $Y$ have the same form.

\emph{The difference of the $\mathsf k$.} Let first $Q_2=0$. The terms of the order $|Y|^{-2}$, $|Y|^{-1}$ are equal. So $\delta\mathsf k$ consists of the contribution of $\mathsf K_{12}$ and smooth terms. In \eqref{e:K12} expand $\nabla\psi_2=\nabla\phi_0$ at $y_1$: the source is a term of degree $-2$, which is odd in $Y$, a term of degree $-1$, which is even, and $O(1)$. So
\[
\delta\mathsf k=\mathsf k^{(0)}+\mathsf k^{(1)}+(\text{a polynomial of degree}\le1)+O(|Y|^2\log|Y|),
\]
where $\mathsf k^{(0)}$ is homogeneous of degree $0$ and odd, and $\mathsf k^{(1)}$ is homogeneous of degree $1$ and even. [A solution of $\Delta u=s$ with $s$ homogeneous of degree $d-2$ and of the opposite parity to the harmonic polynomials of degree $d$ is homogeneous of degree $d$, without logarithms.] By Lemma~\ref{l:model} and since $G_\ve$ is a vacuum metric,
\[
\operatorname{Ric}^{(3)}_{jk}[\delta\mathsf k]=2\,\delta(\pt_j\mathsf V_0\pt_k\mathsf V_0)-2\pt_\si(\pt_j\delta\mathsf A_k+\pt_k\delta\mathsf A_j)=O(|Y|^{-1})
\]
by \eqref{e:dif}. The part of degree $-2$ on the left is $\operatorname{Ric}^{(3)}[\mathsf k^{(0)}]$, so it is zero. In three dimensions the curvature is determined by the Ricci tensor. So $\mathsf k^{(0)}$ and the polynomial have the linear curvature zero. As $\{Y\ne0\}$ is simply connected, their sum is $\pt_jQ_2^k+\pt_kQ_2^j$ with a smooth vector field $Q_2$ on $\{0<|Y|\le\frac18\}$. We use this $Q_2$ in $G_\ve$. Then
\begin{equation}\label{e:dk}
\delta\mathsf k=\mathsf k^{(1)}+O(|Y|^2\log|Y|),\qquad\mathsf k^{(1)}\text{ even}.
\end{equation}

\begin{lemma}\label{l:lim}
$\mathfrak F_1(\mathsf R)=-M_1\beta$.
\end{lemma}
\begin{proof}
$\mathfrak F_1=0$ for $G_\ve$ by \eqref{e:FF0}. So $\mathfrak F_1(\mathsf R)$ is the difference for the two metrics. We let $\mathsf R\to0$. Each term contains at least one factor from \eqref{e:dif}, \eqref{e:dk}. The other factors are at most $\mathsf V_0=O(|Y|^{-1})$, $\mathsf V_1$, $\mathsf A=O(|Y|^{-1})$, $\mathsf k=O(|Y|^{-2})$, and each derivative costs $|Y|^{-1}$.

\emph{$\mathsf G$, $\mathsf E$, $\mathsf J_{\mathsf z^{(k)}}$.} In $\mathsf G$ the linear terms are $\oint(Y\pt\delta+\delta)$, with $\delta=\delta\mathsf V_1$, $\delta\mathsf k$, hence $O(\mathsf R^3)$, where the constant does not contribute. The quadratic ones are $\oint|Y||\mathsf V_0||\pt\delta\mathsf V_0|+\ldots=O(\mathsf R^3)$. In $\mathsf E$ there is a factor $\mathsf R$ less. In $\mathsf J_{\mathsf z^{(k)}}$ the terms are bilinear, with one time derivative or one $\mathsf A$, and are $O(\mathsf R^2)$. The same holds for the derivatives with respect to $\si$.

\emph{$\mathsf J_{\pt_k}$.} The bilinear term of $M_1/|Y|$ and $\beta\cdot Y$ gives $M_1\beta$ by the computation in the proof of Lemma~\ref{l:a}. This is the only term that is not small. To see this, count powers. A term with two derivatives and two factors $|Y|^{-1}$, $\delta$ gives $\mathsf R^2\mathsf R^{-2}\mathsf R^{-1}\delta$. So the terms with $\mathsf V_1\delta\mathsf V_0$, the terms with $\mathsf A$, those with time derivatives [$\delta\mathsf V_0'=O(|Y|)$], and the part $O(|Y|^2\log|Y|)$ of $\delta\mathsf k$ tend to $0$. The terms that do not tend to $0$ by this count are
\[
\mathsf V_0\,\mathsf V_0\,\delta\mathsf V_0,\qquad\mathsf k\,\delta\mathsf V_0,\qquad\mathsf V_0\,\mathsf k^{(1)}
\]
with two derivatives, where the leading parts $M_1/|Y|$, $M_1^2(\ldots)|Y|^{-2}$, $E_{jk}Y^jY^k$, $\mathsf k^{(1)}$ are inserted; they are of the order $\mathsf R^0$. But all these parts are even in $Y$. Two derivatives do not change the parity, and the factor $n_j$ is odd. So the integral over the sphere is zero. All other parts have one more factor $\mathsf R$, up to a logarithm.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:eih}]
By Lemma~\ref{l:geo} for $z=y_1$, where $y_1''=\nabla\phi_{G0}(y_1)$ holds exactly by the choice of $c$, $Z$ [the term of order $\ve$ belongs to $\phi_{G1}$], we have $\nabla\phi_{G1}(y_1)=-\Gamma[v_1;\phi_0,\al]$. So $\beta=\nabla\phi_1(y_1)+\Gamma[v_1;\phi_0,\al]$, and \eqref{e:FF2} becomes
\begin{equation}\label{e:law11}
x_1''=\nabla\phi_0+\nabla\phi_1+\Gamma[v_1;\phi_0,\al]+O(\varLambda D^{-7/2})\qquad\text{at }x=x_1,
\end{equation}
now with \eqref{e:phi01} in the original variables. \emph{In words: each body moves on a geodesic of the regular part of the field.} We insert \eqref{e:phi01}. With $n=(x_1-x_2)/r$, $v_2'=M_1n/r^2$ one has
\begin{align*}
\nabla\phi_1&=\frac{M_2}{r^2}\Bigl\{n\Bigl[-2|v_2|^2+\frac32(n\cdot v_2)^2+\frac{M_1}r\Bigr]-(n\cdot v_2)v_2\Bigr\},\\
|v_1|^2\nabla\phi_0-4\phi_0\nabla\phi_0&=\frac{M_2}{r^2}n\Bigl[-|v_1|^2+\frac{4M_2}r\Bigr],\\
-4(v_1\cdot\nabla\phi_0)v_1-3\phi_0'v_1&=\frac{M_2}{r^2}\bigl(n\cdot(4v_1-3v_2)\bigr)v_1,\\
4\al'+4(v_1\cdot\nabla)\al-4\nabla(\al\cdot v_1)&=\frac{M_2}{r^2}\Bigl\{n\Bigl[\frac{4M_1}r+4v_1\cdot v_2\Bigr]-4\bigl(n\cdot(v_1-v_2)\bigr)v_2\Bigr\}.
\end{align*}
The sum is $\mathrm{EIH}_1$.
\end{proof}

\section{The bodies and their clouds; end of the proof}\label{sec:bodies}

The solution of Theorem~\ref{t:exact} contains two balls of artificial matter. We now cut out each ball with its surroundings up to the radius $2b$ and put a black hole or a star in its place. The mass of the ball is chosen slightly larger than the mass of the body. The surplus becomes a thin cloud, and its positive density pays for the errors of the gluing.

\subsection{The cloud}\label{ss:cloud}
Let $S_m=-(1-\frac{2m}r)dt^2+(1-\frac{2m}r)^{-1}dr^2+r^2d\Omega^2$, on $r=|y|>2m$. A tensor $T$ satisfies the dominant energy condition if for every future directed causal vector $X$ the vector $-T^a{}_cX^c$ is future directed causal or zero.

\begin{lemma}\label{l:cloud}
There are absolute constants $C_1,C_2$ with the following property. Let $0<m<M$, $b\ge C_2M$, let $\mathsf U$ be a subset of $\R\times\{\frac b2<r<3b\}$ that is open, or open up to a smooth boundary, and let $g_1=S_m+k_1$, $g_2=S_M+k_2$ be smooth vacuum metrics on $\mathsf U$ with
\[
\sum_{j\le2}b^j|\pt^jk_i|\le\kappa\quad(i=1,2),\qquad C_1b\kappa\le M-m,
\]
in the components of the coordinates $(t,y)$. Then there are a constant $\la_1=1+O((M-m)/b)$ and a smooth Lorentz metric $g$ on $\mathsf U$, equal to $g_2$ for $r\ge2b$ and to $g_1$ with $t$ replaced by $\la_1t$ for $r\le b$ [where $g_1$ is defined on the corresponding set], such that $T=G[g]/8\pi$ satisfies the dominant energy condition. The density of $T$ is at most $C(M-m)/b^3$.
\end{lemma}
\begin{proof}
The construction is local: $g$ at a point depends on $g_1$, $g_2$ at this point only. We may assume $\mathsf U=\R\times\{\frac b2<r<3b\}$ in the notation.

\emph{The model.} We use the static clouds of Einstein \cite{Ei39}, in which there is no radial pressure. Let $\mathsf s$ be a smooth function of $r/b$, $0$ for $r\le b$, $1$ for $r\ge2b$, with $\mathsf s'>0$ between, $\mathsf s'$ increasing for $r\le1.4b$ and decreasing for $r\ge1.6b$. Put $m(r)=m+(M-m)\mathsf s$,
\[
g_c:=-e^{2\varphi}dt^2+\Bigl(1-\frac{2m(r)}r\Bigr)^{-1}dr^2+r^2d\Omega^2,\qquad\varphi'=\frac{m(r)}{r(r-2m(r))},\qquad e^{2\varphi}=1-\frac{2M}r\ (r\ge2b).
\]
Then $G^t{}_t=-2m'/r^2$, $G^r{}_r=0$, $G^\vartheta{}_\vartheta=G^\varphi{}_\varphi=\frac{m'}{r^2}\frac{m(r)}{r-2m(r)}$, and the other components are zero. So the density is $\varrho_c/8\pi$ with $\varrho_c:=2m'/r^2$, and the tangential pressures are at most $CM/b$ times this. For $r\le b$, $g_c$ is $S_m$ with $dt$ replaced by $\la_1dt$. In the inner part we use the time $\la_1t$ and write $S_m$, $g_1$, $k_1$ again.

Let $\chi$ be a smooth function of $r/b$, $1$ for $r\ge1.6b$ and $0$ for $r\le1.4b$, and
\[
g:=g_c+\chi k_2+(1-\chi)k_1 .
\]

\emph{$1.4b\le r\le1.6b$.} Here $\varrho_c\ge c(M-m)/b^3\ge cC_1\kappa/b^2$. So $|G[g]-G[g_c]|\le C\kappa/b^2\le(C/C_1)\varrho_c$, in an orthonormal frame.

\emph{$1.6b\le r\le2b$.} Here $g=S_M+k_2+\delta$ with $\delta:=g_c-S_M=\mathsf A(r)dr^2+\mathsf B(r)dt^2$. As $\mathsf s'$ decreases, $\mathsf n(r):=M-m(r)=\int_r^{2b}m'\le b\,m'(r)$. It follows that
\[
|\mathsf A|+b|\mathsf A'|+|\mathsf B|+b|\mathsf B'|+b^2|\mathsf B''|\le C(m'+\mathsf n/b)\le Cm'(r) ;
\]
for $\mathsf B$ use $\mathsf B(2b)=0$, and that $\varphi'$ depends on $m(r)$ but not on $m'$. The second derivative $\mathsf A''$ contains $m''$, and near $r=2b$ this is not bounded by $m'$. But \emph{the Ricci tensor of a metric does not contain $\pt_r\pt_rg_{rr}$}: in
\[
2R_{ab}=g^{cd}(\pt_c\pt_ag_{bd}+\pt_c\pt_bg_{ad}-\pt_a\pt_bg_{cd}-\pt_c\pt_dg_{ab})+\ldots
\]
it could occur for $a=b=r$ only, and there with the factor $1+1-1-1=0$. So $b^2G[g]$ is a smooth function $\mathsf\Phi(j,d)$ of the scaled jets $j=(k_2,b\pt k_2,b^2\pt\pt k_2)$ and $d=(\mathsf A,b\mathsf A',\mathsf B,b\mathsf B',b^2\mathsf B'')$ and of $y/b$, $M/b$. We have $\mathsf\Phi(j,0)=b^2G[g_2]=0$ and $\mathsf\Phi(0,d)=b^2G[g_c]$. Hence
\[
b^2\bigl|G[g]-G[g_c]\bigr|=\Bigl|\int_0^1\!\!\int_0^1\pt_\alpha\pt_\beta\mathsf\Phi(\alpha j,\beta d)\,d\alpha\,d\beta\Bigr|\le C|j||d|\le C\kappa m'(r)\le C\kappa b^2\varrho_c .
\]

\emph{$b\le r\le1.4b$.} The same argument holds with $S_m$, $k_1$ and $\mathsf n(r):=m(r)-m\le b\,m'(r)$, since $\mathsf s'$ increases.

\emph{The energy condition.} In all parts $G[g]=\varrho_c(e_0\otimes e_0+\mathsf e)$ in an orthonormal frame with $e_0$ close to $e^{-\varphi}\pt_t$ and $|\mathsf e|\le C(M/b+\kappa+1/C_1)$. If this is small, then $-T(X)$ is a positive multiple of $e_0+O(|\mathsf e|)$ for each future directed causal $X$ with $X^0=1$, and this is a future directed timelike vector. Since $\kappa\le M/(C_1b)$, it is enough that $C_1$, $C_2$ are large.
\end{proof}

For $m=M$ the construction fails.

\subsection{The exact solution near a ball}\label{ss:outer}
Let $M_1,M_2>0$ be the masses of the two bodies that are given in Theorem~\ref{t:main}. We choose the masses of the balls at rest in Section~\ref{sec:past} as
\begin{equation}\label{e:mui}
\mu_i:=M_i+D^{-\theta/2}.
\end{equation}
They lie in a fixed interval $[2\mu,C_M-1]$. From now on the masses of the balls of Theorem~\ref{t:exact} are called $\mathsf m_i(t)$, and $M_i^*:=\mathsf m_i(0)$. By Theorem~\ref{t:past}~(c) and Proposition~\ref{p:masses}
\begin{equation}\label{e:mstar}
M_i^*-M_i=D^{-\theta/2}+O(D^{-1/2}),\qquad|\mathsf m_i(t)-M_i^*|\le\varLambda D^{-3/2},\qquad|S_i(t)|\le\varLambda D^{-1/4}.
\end{equation}

Extend the path of the ball $i$ smoothly to $-1\le t\le t_*+1$ with the same bounds, and let $\Psi$ be the map \eqref{e:q}. For $|y|\le4b$, $\Psi(\tau,y)$ has the time $t=\si(\tau)+O(Vb)$. The proof of Lemma~\ref{l:frame} works at each point, and it gives $\Psi^*g=g_{\mathsf m_i(\si),S_i(\si)}+O_*(D^{-2})$ at the points with $0\le t\le t_*$ and $\frac b4\le|y|\le4b$. For $|y|\ge b/16$ the metric $g_{M,0}$ is the one of Schwarzschild in harmonic coordinates. So with $r=|y|+M_i^*$ and the same angles, by \eqref{e:mstar},
\begin{equation}\label{e:g2}
\Psi^*g=S_{M_i^*}+k_2,\qquad\sum_{j\le2}b^j|\pt^jk_2|\le\varLambda D^{-1/4},
\end{equation}
where $\tau$ is the time. This metric is defined where $0\le t\le t_*$, and it is a vacuum metric for $|y|\ge b/11$.

\emph{The centre.} Let $\frac b4\le|y|\le4b$ and $(t,x)=\Psi(\tau,y)$. By its construction in Section~\ref{ss:motion}, $E_j$ is $\pt_j+(v_i)_j\pt_t$ up to $O(|v_i|^2+|c_i|)=O(D^{-1})$. Moreover $|\mathsf f(y)|\lesssim b^2D^{-2}$. So $t-\si=O(Vb)$, $x_i(\si)=x_i(t)+O(V^2b)$, and \eqref{e:q} gives
\begin{equation}\label{e:pin}
x=x_i(t)+y+O(bD^{-1}).
\end{equation}

\subsection{Black holes and stars}\label{ss:bh}
\emph{The inner metric} $g_1$ has \emph{exactly} the mass $M_i$. For a black hole it is the metric of Kerr with the mass $M_i$ and $|a_i|<M_i$, with any axis, in the coordinates of Boyer and Lindquist. For $\frac b2<r<3b$ it is $S_{M_i}+k_1$ with $\sum b^j|\pt^jk_1|\le CM_i^2/b^2$. For a star it is the given static metric, and if $b$ is more than twice the fixed radius we have $k_1=0$ there.

Put $\kappa:=(M_i^*-M_i)/(C_1b)$. By \eqref{e:mstar} $\kappa\sim D^{-3\theta/2}$. This is larger than the numbers $\varLambda D^{-1/4}$ and $CM_i^2D^{-2\theta}$ for $D\ge D_0$. So Lemma~\ref{l:cloud} applies with $M=M_i^*$, $m=M_i$. \emph{If the balls had the masses $M_i$, there would be no room for the cloud.} We obtain a metric that is the exact solution for $r_i:=r\ge2b$, exactly the metric of the chosen body for $r_i\le b$, with the time $\la_1\tau$, and that has a cloud with the mass $M_i^*-M_i$ between. The field for $r_i\ge2b$ does not depend on the choice of the bodies, only on their masses. For $b\le r_i\le4b$ let $y_i:=r_i\,y/|y|$. As $|y|=r_i-M_i^*$, \eqref{e:pin} is \eqref{e:Ypin}.

\emph{The time function.} Let $\chi_1$ be a smooth function of $r_i/b$, $1$ for $r_i\ge2b$ and $0$ for $r_i\le b$. For a star put $\tau_*:=\tau$, $\varphi_*:=\varphi$. For a black hole with $\mathsf\Delta=r^2-2M_ir+a_i^2$ let $\chi_2(r)\in[0,1]$ be a smooth function, $1$ near the horizon and inside, $0$ near $r=b$ and beyond, and
\[
\la_1\tau_*:=\la_1\tau+\int_b^r\chi_2\frac{2M_ir}{\mathsf\Delta}dr,\qquad\varphi_*:=\varphi+\int_b^r\chi_2\frac{a_i}{\mathsf\Delta}dr .
\]
$(\tau_*,r,\vartheta,\varphi_*)$ are regular coordinates at the future horizon. For $r_i\le b$ let $y_i$ be the point with the radius $r$ and the angles $\vartheta$, $\varphi_*$; near $r=b$ we have $\varphi_*=\varphi$. We define
\begin{equation}\label{e:that}
\hat t:=\chi_1t+(1-\chi_1)\bigl(\si(\tau_*)-1\bigr)
\end{equation}
near the body $i$, and $\hat t:=t$ for $r_1,r_2\ge2b$. The space-time of Theorem~\ref{t:main} is $\{0\le\hat t\le T\}$, where for a black hole we cut at some $r=r_0$ between the two horizons [$0<r_0<2M_i$ if $a_i=0$].

\begin{lemma}\label{l:time}
$\hat t$ is a time function. The part of $\{0\le\hat t\le T\}$ with $r_i\ge b$ lies in $\{0\le t\le T+2\}$.
\end{lemma}
\begin{proof}
For $r_1,r_2\ge2b$ the function $t$ is a time function, since $H$ is small. For a star and $r_i\le b$ the function $\tau$ is the static time. For $b\le r_i\le2b$ we have $\tau_*=\tau$, $t=\si+O(Vb)$, $dt=d\si+O(V)$ and $|d\chi_1|\le C/b$. So $d\hat t=d\si+O(V)+(t-\si+1)d\chi_1=d\si+O(1/b)$, which is timelike. If $\hat t\ge0$ there, then $t\ge(1-\chi_1)(1-CVb)\ge0$, and similarly for the upper bound. Now let $r_i\le b$ in the metric of Kerr, with the time $\tau'=\la_1\tau_*$ and $\mathsf\Sigma=r^2+a^2\cos^2\vartheta$
\[
g^{-1}(d\tau',d\tau')=-\frac{(r^2+a^2)^2-\mathsf\Delta a^2\sin^2\vartheta-\chi_2^2\,4M^2r^2}{\mathsf\Sigma\mathsf\Delta},\qquad(r^2+a^2)^2=(\mathsf\Delta+2Mr)^2 .
\]
For $\mathsf\Delta>0$ this is at most $-(\mathsf\Delta+4Mr-a^2\sin^2\vartheta)/\mathsf\Sigma\le-(r^2+2Mr)/\mathsf\Sigma<0$. For $\mathsf\Delta\le0$ we have $\chi_2=1$, and it is equal to $-(\mathsf\Delta+4Mr-a^2\sin^2\vartheta)/\mathsf\Sigma=-(r^2+2Mr+a^2\cos^2\vartheta)/\mathsf\Sigma<0$.
\end{proof}

\emph{They are black holes.} For $\mathsf\Delta<0$ the spheres on which $r$ and $\tau_*$ are constant are closed trapped surfaces: nothing depends on $\varphi_*$, and the metric has no components $dr\,d\vartheta$, $d\tau_*d\vartheta$, so the expansion along a normal null vector $X$ is $X^r\pt_r\ln\mathsf a^{1/2}$ with $\mathsf a=(r^2+a^2)^2-\mathsf\Delta a^2\sin^2\vartheta$. We have $\pt_r\mathsf a=4r(r^2+a^2)-2(r-M)a^2\sin^2\vartheta>0$ for $r>0$, and $X^r<0$ for both future directed normal null vectors where $\mathsf\Delta<0$. No future directed causal curve leaves $\{r\le r_+\}$, where $r_+$ is the larger zero of $\mathsf\Delta$.

\subsection{Proof of the main theorem}\label{ss:end12}
Let $M_i$, $e_0$, $\mathsf q$, $N$, $k_0$, $\zeta$, $c'$ and the two bodies be given. We take $\theta$ so small that all statements above hold and that $\varLambda\le D^{c'/4}$ for all factors $\varLambda$ [these are finitely many upper bounds for $\theta$: the number $\frac1{100}$, the bounds $\varLambda\le D^{1/100}$ of Sections~\ref{sec:masses} and~\ref{sec:balance}, and this one, which depends on $c'$]. Then we choose $s_0:=k_0+s_*$ with a fixed $s_*\ge10$ for which Sections~\ref{sec:masses} to \ref{sec:eih} have enough derivatives, $j_0:=2s_0+100$, and for $N$ in Theorem~\ref{t:exact} a number that is much larger than the $N$ of Theorem~\ref{t:main}. We put $D=c_0a_0$, $A=4/c_0$ and $\varkappa$ as in Proposition~\ref{p:pet}, $\mu_i$ by \eqref{e:mui}, and $X_N$ as a Kepler orbit with the elements $a_0$, $e_0$. By Proposition~\ref{p:pet} the solution exists and the orbit is admissible for $0\le t\le t_*=\varkappa D^4$. The solutions of Peters' equations depend continuously on the masses, so $t_*\ge T+2$ for $a_0$ large, where $T$ belongs to the masses $M_i$. [$\mu_i$ depends on $D$ but converges to $M_i$. So $\varkappa$ and all bounds for $X_N/D$, which enter in the constants of Sections~\ref{sec:pot} to \ref{sec:eih}, can be chosen independent of $D$.] Let $c:=\frac14\min(c_6,c')$ with $c_6$ from Proposition~\ref{p:pet}; $c_6\le\theta/16$ depends on $\theta$ only. The constants below are absorbed by a power $D^c$. The metric is that of Section~\ref{ss:bh}. For the masses in the law of motion we take $m_i(t):=\mathsf m_i(t)$.

\emph{(a) and (b).} The equations outside the bodies hold by Theorem~\ref{t:exact}, as $b/12<b$ and the balls lie in the parts that were cut out. The rest of (a) was shown in Section~\ref{ss:bh}. The time of the body $i$ is $\la_1\tau_*$ with $\la_1=1+O(D^{-3\theta/2})$, and at fixed $y_i$ the time function \eqref{e:that} has the derivative $1+O(D^{-1})$ with respect to $\tau_*$.

\emph{(c) The field.} \eqref{e:Ypin} was shown in Section~\ref{ss:bh}. $g$ is an analytic function of $H$, and $|\pt^\alpha(H-H_q)|\le D^{-N+C}$. For $H_q$ we use Theorem~\ref{t:field}~(c) in $|x-x_c|\le4\la$ [there $\om w\lesssim1$, so a derivative $\pt_t=\mathcal K-W\cdot\pt_x$ costs $C/w$], and $H_q\in\mathcal W(C,C)+\mathcal F(\ell^CD^{-5})$ beyond. For $\rho\ge\la$ a derivative of the first part costs $\om$. For the second part $|\pt^kf|\le C\ell^CD^{-5}\om^{k-1}\rho^{-1}$ for $k\ge1$, which is less than $\om^k\rho^{-1}$, and $|f|\le\ell^CD^{-5}\le C\rho^{-1}$ in $u\ge-5\la$, where $\rho\lesssim D^4$. In $4\la\le|x-x_c|\le1/\om_0$, with $1/\om_0=c_0^{-3/2}\la$, both forms of the bound are the same up to a constant. At $t=0$ use \eqref{e:x2}, and $|H_q|\lesssim|x|^{-1}$, $|\pt H_q|\lesssim|x|^{-2}$ in the static part. As $|x|^{-3/4}$ falls faster than $|x|^{-1/2}$, and as the scalar curvature of the slice $t=0$ is $O(|x|^{-7/2})$ by the constraint equation and so integrable at infinity, the mass is defined.

\emph{No incoming waves.} Let $g_a$ be the metric that belongs to $H_q$ on $(-\infty,T]$. By \eqref{e:iter} $H_q$ is a sum of retarded integrals. It satisfies the reduced equations up to $e_a$, by Theorem~\ref{t:field}~(d), and the harmonic gauge condition up to Proposition~\ref{p:waves}~(a). So the equations of Einstein hold for $g_a$ up to $a_0^{-N}$. Its matter lies in the balls $|x-x_{q,i}|\le b/12$ and in the support of $p_e$, which is contained in $|x|\le4AD=16a_0$ and is empty for $t\ge0$. $H_q$ does not depend on $t$ for $u\le-5\la$. Here $5\la=5c_0^{3/2}a_0^{3/2}\le\frac58a_0^{3/2}$, and $H_q$ does not depend on $t$ for $t\le-\la$ either. Let $|x|\ge t+a_0^{3/2}$. Then $u\le t-|x|+|x_c(u)|\le-a_0^{3/2}+|x_c(u)|$, and $|x_c(u)|\le D^{1/2}+v_*\max(u,0)$. So $u\ge0$ is impossible, and $u\le-a_0^{3/2}+D^{1/2}\le-5\la$ for $a_0$ large. So $H_q$ does not depend on $t$ in the sets $t\le-a_0^{3/2}$ and $|x|\ge t+a_0^{3/2}$.

\emph{(d) The motion.} This is Theorem~\ref{t:eih}, with $\varLambda D^{-7/2}\le a_0^{-7/2+c'}$, and \eqref{e:mstar} with Proposition~\ref{p:masses}. \eqref{e:Ypn} is Lemma~\ref{l:pn} with $\frac12c_0\zeta$ in place of $\zeta$. There the metric is that of Theorem~\ref{t:exact}, since $\zeta a_0$ is larger than $3b$ for $a_0$ large.

\emph{(e) The decay.} This is Proposition~\ref{p:pet}. The numbers $a/a_0$, $e^2$ of the Kepler orbit and Peters' solution $\alpha$, $\mathsf e^2$ change by $O(D^{-\theta/2})$ if the masses $\mu_i$ or $M_i^*$ are replaced by $M_i$. The estimate for $e^2$ gives one for $e$ with half of the exponent $c_6$. For $e_0=0$ Peters' equation is $da/dt=-\frac{64}5M_1M_2M/a^3$, and this gives $T$.

\emph{(f) The waves.} The balances are \eqref{e:bal10}. If $\mathsf m_i$ is replaced by $M_i$, then $E_N$ and $\int|Q'''|^2$ change by $O(D^{-1-\theta/2})$, $L_N$ and the integral for it by $O(D^{1/2-\theta/2})$. The bound $|x_c|\le\varLambda D^{5/2}$ is in Proposition~\ref{p:recoil}. For the field let $\rho\ge a_0^{3/2+c'}$, $u\ge0$. By Proposition~\ref{p:waves}~(b), (d) and the proof of Lemma~\ref{l:ffar},
\[
\rho\,\pt_tH^{jk}=\tfrac12J'''_{jk}(u)+O\bigl(D^{-5/2-\theta/8}\bigr)+O\bigl(D^{-5/2}\la/\rho\bigr)+O(\ell^CD^{-7/2})+O(\ell^CD^{-5}),
\]
where the last two terms come from $H_1$ and $f$. The quadratic terms in $g_{jk}$ contribute $O(D^{-5/2}/\rho)$. We have $g_{jk}=H^{jk}+\delta_{jk}(\cdot)$ to first order, and $J=4Q+\delta_{jk}(\cdot)$, so $\rho\,\mathsf p_n\pt_tg=2\,\mathsf p_nQ'''$ up to these errors. Third derivatives of $x_i$ may be replaced by those from Newton's law by Lemma~\ref{l:a}, and the masses $\mathsf m_i$ by $M_i$. This completes the proof of Theorem~\ref{t:main}. \qed

\section*{Acknowledgments}
This work was produced with material assistance from Beyond, a research system operated by Nth Research Collective. Beyond assisted with the search for the argument, the development and checking of the proofs, and the text. The author accepts full responsibility for all mathematical claims and proofs. This preprint has not been peer reviewed.

\end{document}